\documentclass[11pt,leqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[nopatch=eqnum]{microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{aliascnt}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!45!black,
  citecolor=magenta,
  urlcolor=blue!45!black,
  pdftitle={High-persistence scaling in active single-file dynamics},
  pdfauthor={Matthew Rosenzweig}
}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newaliascnt{lemma}{thm}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{prop}{thm}
\newtheorem{prop}[prop]{Proposition}
\aliascntresetthe{prop}
\Crefname{prop}{Proposition}{Propositions}

\newaliascnt{cor}{thm}
\newtheorem{cor}[cor]{Corollary}
\aliascntresetthe{cor}
\Crefname{cor}{Corollary}{Corollaries}

\theoremstyle{remark}
\newaliascnt{remark}{thm}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\Crefname{thm}{Theorem}{Theorems}
\Crefname{lemma}{Lemma}{Lemmas}
\Crefname{remark}{Remark}{Remarks}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}
\crefformat{equation}{(#2#1#3)}
\renewcommand{\eqref}[1]{\hyperref[#1]{\textup{(\ref*{#1})}}}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Var}{Var}

\date{December 26, 2026}
\newcommand{\pair}[2]{\left\langle #1,#2\right\rangle}

\newcommand{\grad}{\nabla}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\av}[1]{\overline{#1}}

\usepackage{booktabs,tabularx}
\newcommand{\cnd}{\,\middle|\,}

\newcommand{\osc}{\operatorname{osc}}
\newcommand{\spt}{\operatorname{supp}}

\newcommand{\sgn}{\operatorname{sgn}}
\title[High-persistence scaling in active single files]{High-persistence scaling in active single-file dynamics}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\address{Matthew Rosenzweig, Department of Mathematical Sciences, Carnegie Mellon University, 7127 Wean Hall, 5000 Forbes Avenue, Pittsburgh, PA 15213, USA}
\email{mrosenz2@andrew.cmu.edu}
\urladdr{https://matthewrosenzweigwork-max.github.io/}
\thanks{I am an ``author'' in the armchair sense: I directed the work, but OpenAI's Astra-6.3 wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and DMS-2342349, and by OpenAI through their academic researcher initiative.}

\hypersetup{bookmarksdepth=3}
\begin{document}
\begingroup\fontencoding{OT1}\footnotesize\endgroup
\begingroup\fontencoding{OT1}\fontsize{6}{7}\selectfont\endgroup

\begin{abstract}
It is a classical observation of G.~I.~Taylor that the mean-square displacement of a particle moving on the line with stationary velocity is completely determined by the autocorrelation of its velocity. In particular, if the autocorrelation is given by~$u^2e^{-|t|/\tau}$, then the mean-square displacement of the particle in one persistence time~$\tau$ is~$2u^2\tau^2/e$.

In this article, we are interested in the extent to which one can determine the mean-square displacement of an interacting particle from the autocorrelation of its \emph{self-propulsion}, i.e., the velocity it would have in the absence of interactions. To this end, we consider a system of~$N$ particles moving on a ring with a short-range repulsive interaction between nearest neighbors which prevents the particles from passing one another. The self-propulsions are independent copies of~$uG(t/\tau)$, where~$G$ is a fixed, centered stationary process with autocorrelation~$e^{-|t|}$.

Dolai et al.~\cite{Dolai} studied this system numerically for three different choices of~$G$, corresponding to run-and-tumble, projected active Brownian and active Ornstein--Uhlenbeck particles. They observed the formation of large clusters, i.e., maximal chains of consecutive particles in contact. At fixed~$u$ and particle density, their proposed scaling laws give orders~$\tau^{1/2}$ and~$\tau^{3/2}$ for the mean cluster size and the mean-square displacement of a tagged particle in time~$\tau$, respectively.

We refute both predictions for all three models in the limit as~$\tau\to\infty$ with~$N/\tau^{2/3}\to\infty$, keeping~$u$ and the particle density fixed. For any stationary solution, the mean cluster size, computed by counting each cluster once across observations, is of order~$\tau^{2/3}$, while the mean-square displacement of a uniformly chosen particle in time~$\tau$ is asymptotic to~$c\tau^{4/3}$, where~$c>0$ depends only on~$u$ and the density.

In fact, upon measuring time in units of~$\tau$ and dividing both the displacement process of the particle and the size of its initial cluster by~$\tau^{2/3}$, we obtain the same joint limiting law for all three models. The same joint limit and the same orders of magnitude hold whenever~$G$ is bounded. They also hold if~$G$ has finite fourth moment and, for every~$h\ge0$, the conditional expectation of~$G(t+h)$ given the past of~$G$ through time~$t$ is~$e^{-h}G(t)$. The key to the proof is to identify a limiting evolution for the interparticle spacings and prove uniqueness in law of its stationary solution at fixed asymptotic mean spacing. The driving noise is Gaussian with covariance determined by the autocorrelation of~$G$.

There is, however, a distinction between sampling particles and sampling clusters. Indeed, a positive fraction of the clusters may together contain a vanishing fraction of the particles. We show that for run-and-tumble particles this gives rise to an atom of mass~$1/5$ at the origin in the limiting distribution of rescaled cluster sizes obtained by counting each cluster once. The remaining mass is distributed according to the common limiting law for the other two models, which has no atom at the origin.

Finally, we show that neither the exponent~$2/3$ nor the exponent~$4/3$ follows from the autocorrelation of the self-propulsion alone. We construct a mixing process~$G$ with the prescribed autocorrelation and finite fourth moment for which, along a sequence in the above regime, the mean cluster size grows faster than~$\tau^{2/3}$ and the mean-square displacement is~$o(\tau^{4/3})$.
\end{abstract}
\maketitle
\addtolength{\abovedisplayskip}{-1.25pt}
\addtolength{\belowdisplayskip}{-1.25pt}
\clearpage
\begingroup
\makeatletter
\def\l@section{\@tocline{1}{4pt}{1pc}{}{\bfseries}}
\def\l@subsection{\@tocline{2}{1pt}{2.5pc}{2.4em}{}}
\renewcommand{\tocsubsection}[3]{\@ifempty{#2}{\hspace*{2.4em}#3}{\tocsection{#1}{#2}{#3}}}
\makeatother
\hypersetup{linktoc=all}
\fontsize{10.5}{13.25}\selectfont
\renewcommand{\contentsnamefont}{\large\scshape}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

\subsection{Background and motivation}\label{sec:opening}

Consider a particle moving on the line and denote by~$X(t)$ its position at time~$t$. Suppose that its velocity~$U$ is a centered stationary process of finite second moment. As G.~I.~Taylor~\cite[p.~207, Eq.~(18)]{Taylor} observed in his study of diffusion, the autocorrelation of~$U$ suffices to determine the mean-square displacement of the particle. Indeed, for~$t\geq 0$,
\begin{align}
 \E\big[|X(t)-X(0)|^2\big]
 &=\E\left[\left|\int_0^t U(s)\,\dd s\right|^2\right]
 =2\int_0^t\int_0^s \E[U(s)U(r)]\,\dd r\,\dd s\notag\\
 &=2\int_0^t\int_0^s \E[U(a)U(0)]\,\dd a\,\dd s
 =2\int_0^t(t-a)\E[U(a)U(0)]\,\dd a\,.\label{eq:taylor}
\end{align}
Of particular interest to us is the case where~$\E[U(t)U(0)]=u^2e^{-|t|/\tau}$, with~$u,\tau>0$. The parameter~$u$ is the root mean square speed of the particle, while~$\tau$, referred to as the \emph{persistence time}, is the time over which its velocity decorrelates. In this case,
\begin{equation}\label{eq:free}
 \E\big[|X(t)-X(0)|^2\big]
 =2u^2\int_0^t(t-s)e^{-s/\tau}\,\dd s
 =2u^2\tau^2(t/\tau-1+e^{-t/\tau})\,.
\end{equation}
For instance, suppose that the particle has initial velocity~$\pm u$ with equal probability and reverses its velocity at the times of an independent Poisson process of rate~$1/(2\tau)$. Its mean-square displacement is precisely the same, at \emph{every} time, as that of a particle whose velocity is a centered stationary Gaussian process with the above autocorrelation.

Suppose now that we have~$N$ such particles and that we allow them to interact. We refer to the velocity that a particle would have in the absence of the other particles as its \emph{self-propulsion}. Provided the velocities are stationary and have finite second moments,~\eqref{eq:taylor} still holds for each particle. The difficulty is that we are given the law of the self-propulsion of each particle, whereas the right-hand side of~\eqref{eq:taylor} involves the autocorrelation of its velocity in the presence of the other particles.

For a linear interaction, we can still compute the mean-square displacement from the autocorrelation of the self-propulsion. Indeed, consider a chain of particles coupled by harmonic springs and denote by~$Y$ the vector of displacements from an equispaced configuration. With~$L$ the matrix of the interaction and~$U$ the vector of self-propulsions, we have
\begin{equation}
 \dot Y=-LY+U,\qquad
 Y(t)=e^{-tL}Y(0)+\int_0^t e^{-(t-s)L}U(s)\,\dd s\,.
\end{equation}
Suppose that~$Y(0)$ is deterministic and that the self-propulsions are independent copies of the process considered above. Since~$\E[U(s)U(r)^{\mathsf T}]=u^2e^{-|s-r|/\tau}\mathrm{Id}$, we obtain
\begin{align}
 \E\big[|Y_i(t)-Y_i(0)|^2\big]
 &=\big|\big[(e^{-tL}-\mathrm{Id})Y(0)\big]_i\big|^2\notag\\
 &\quad+u^2\int_0^t\int_0^t
 \big[e^{-(t-s)L}e^{-(t-r)L^{\mathsf T}}\big]_{ii}e^{-|s-r|/\tau}\,\dd r\,\dd s\,.
\end{align}
We refer to~\cite{Caprini,Singh,Paul} for studies of harmonic chains of active particles.

In this article, we consider a nonlinear interaction for which this argument no longer applies. The particles repel one another when sufficiently close and cease to interact upon separating by a prescribed distance. Thus, even the set of pairs of particles which interact at a given time depends on the past self-propulsions. Our interest in this problem stems from the numerical work of Dolai et al.~\cite{Dolai},\footnote{Whenever we also list a preprint in the bibliography, we use the numbering of the preprint.} who observed remarkably similar behavior for three different choices of the self-propulsion having the same autocorrelation. Our purpose is to understand to what extent this agreement persists as~$\tau\to\infty$ and which properties of the self-propulsion account for it.

\subsection{The microscopic model}\label{sec:model}

We consider~$N$ particles moving on a one-dimensional torus of length~$N\ell$, so that the particle density is~$\rho=1/\ell$. We label the particles in cyclic order and lift their positions to the line so as to keep track of the displacement of each particle. Thus, we write
\begin{equation}
 X_i(t)<X_{i+1}(t),\qquad X_{i+N}(t)=X_i(t)+N\ell,\qquad
 r_i(t)=X_{i+1}(t)-X_i(t)\qquad(i\in\Z)\,.
\end{equation}
We refer to~$i$ as the rank of the particle and to the pair of consecutive ranks~$i,i+1$ as bond~$i$. The equations of motion are
\begin{equation}\label{eq:model}
 V_i=\dot X_i=uG_i+p_{i-1}-p_i,\qquad p_i=-W'(r_i)\,,
\end{equation}
where~$uG_i$ is the self-propulsion of particle~$i$ and~$p_i$, which we call the \emph{pressure} across bond~$i$, is the magnitude of the repulsive force multiplied by the mobility. Following~\cite[Eqs.~(1)--(2)]{Dolai}, we take for~$W$ the repulsive Weeks--Chandler--Andersen potential~\cite{WCA}, with the mobility incorporated into~$A$,
\begin{equation}
 W(r)=A\left[\left(\frac{\sigma}{r}\right)^{12}-\left(\frac{\sigma}{r}\right)^6+\frac14\right]\one_{\{0<r<r_c\}},
 \qquad r_c=2^{1/6}\sigma,\qquad A,\sigma>0\,.
\end{equation}
Thus,~$p_i>0$ if and only if~$r_i<r_c$. We emphasize that each particle interacts only with its two nearest neighbors in the ordering, even when several particles lie within distance~$r_c$ of it. We do not add any translational noise.

The potential~$W$ is convex, has locally Lipschitz derivative on~$(0,\infty)$ and diverges at the origin. The singularity prevents the particles from passing one another, whence the terminology \emph{single-file dynamics}. We understand~\eqref{eq:model} to hold almost everywhere in time for locally absolutely continuous paths~$X_i$, and use the right-hand side to define~$V_i$ also at jump times of the self-propulsion.

We prescribe the self-propulsions by fixing a stationary real-valued process~$G$ on~$\R$ with right-continuous paths having left limits and satisfying
\begin{equation}\label{eq:moments}
 \E[G(0)]=0,\qquad \E[G(s)G(t)]=e^{-|t-s|}\qquad (s,t\in\R)\,.
\end{equation}
Given independent copies~$G^{(1)},\ldots,G^{(N)}$ of~$G$, we set
\begin{equation}
 G_i(t)=G^{(i)}(t/\tau),\qquad \gamma=\frac1\tau,\qquad
 \E[uG_i(s)uG_j(t)]=u^2\one_{\{i=j\}}e^{-\gamma|t-s|}
 \qquad (1\le i,j\le N)\,.
\end{equation}
We extend the~$G_i$ periodically in the rank. We will sometimes refer to~$G$ as the \emph{drive}. In varying the persistence time, we change only the time scale of this process.

By a \emph{stationary solution}, we mean one for which the spacings and drives are jointly stationary in time and for which, conditionally on the drives up to any time~$s$, the spacings up to~$s$ are independent of the future drives. We prove existence of such solutions in~\Cref{lem:vp}. The distinction between stationarity of the spacings and that of the lifted positions is important. Indeed, summing~\eqref{eq:model} and using periodicity, we find that the center of mass~$\bar X=N^{-1}\sum_{i=1}^N X_i$ satisfies
\begin{equation}
 \dot{\bar X}=\frac uN\sum_{i=1}^N G_i,\qquad
 \E\big[|\bar X(t)-\bar X(0)|^2\big]
 =\frac{2u^2\tau^2}N(t/\tau-1+e^{-t/\tau})\qquad(t\ge0)\,,
\end{equation}
where the second equality follows from independence and~\eqref{eq:free}. Thus, even in the presence of the interaction, the mean-square displacement of the center of mass is known exactly.

To explain the additional hypotheses we impose on~$G$, let~$\mathcal H_s=\sigma(G(a):a\le s)$. It follows from~\eqref{eq:moments} that for~$a\le s\le t$,
\begin{equation}
 \E\big[(G(t)-e^{-(t-s)}G(s))G(a)\big]
 = e^{-(t-a)}-e^{-(t-s)}e^{-(s-a)}=0\,.
\end{equation}
In other words, the orthogonal projection of~$G(t)$ onto the closed linear span in~$L^2$ of the past values of~$G$ is~$e^{-(t-s)}G(s)$. The position of a particle relative to its neighbors, however, depends nonlinearly on the past. It is therefore natural to consider whether projecting~$G(t)$ onto the larger space~$L^2(\mathcal H_s)$ gives the same result.

\Needspace{6\baselineskip}
For our positive results, we assume, in addition to~\eqref{eq:moments}, that at least one of the following holds.
\begin{itemize}
 \item[(i)] $G(0)$ is bounded.
 \item[(ii)] $\E[G(0)^4]<\infty$ and~$G$ satisfies the exponential regression identity
 \begin{equation}\label{eq:predict}
  \E[G(t)\mid\mathcal H_s]=e^{-(t-s)}G(s)\qquad(s\le t)\,.
 \end{equation}
\end{itemize}
Denoting by~$\mathcal F_s$ the joint past of the spacings and drives in physical time, we have, for~$s\le t$,
\begin{equation}\label{eq:regress}
 \E[G_i(t)G_i(s)]=e^{-\gamma(t-s)},\qquad
 \E[G_i(t)\mid\mathcal F_s]=e^{-\gamma(t-s)}G_i(s)\quad\text{under (ii)}\,.
\end{equation}
Only the first equality follows from~\eqref{eq:moments} alone. For the second, the conditional independence in the definition of a stationary solution allows us to condition on the drives alone. Independence across ranks then reduces the assertion to~\eqref{eq:predict}.

Let us verify these hypotheses for the three models considered in~\cite[Eqs.~(3)--(5), (9)]{Dolai} (see also the review~\cite{Granek}). We use the stationary law in each case. Below,~$h\ge0$ and the~$B_i$ are independent standard Brownian motions.
\begin{itemize}
\item For \emph{run-and-tumble particles},~$G_i$ takes values~$\pm1$ with equal probability and changes sign at rate~$\omega=\gamma/2$. The number~$K$ of sign changes during~$(s,s+h]$ is Poisson with mean~$\omega h$ and independent of the past through~$s$. Hence,
\begin{equation}
 \E[G_i(s+h)\mid G_i(a),\,a\le s]
 =G_i(s)\E[(-1)^K]=G_i(s)e^{-2\omega h}\,.
\end{equation}
\item For \emph{projected active Brownian particles},~$G_i=\sqrt2\cos\theta_i$, where~$\dd\theta_i=\sqrt{2\gamma}\,\dd B_i$ on~$\R/(2\pi\Z)$. Since
\begin{equation}
 \E[e^{\mathrm i\theta_i(s+h)}\mid\theta_i(a),\,a\le s]
 =e^{\mathrm i\theta_i(s)}\E[e^{\mathrm i\sqrt{2\gamma}(B_i(s+h)-B_i(s))}]
 =e^{-\gamma h}e^{\mathrm i\theta_i(s)}\,,
\end{equation}
taking real parts and conditioning once more on the past of the cosine gives the desired identity.
\item For \emph{active Ornstein--Uhlenbeck particles},~$\dd G_i=-\gamma G_i\,\dd t+\sqrt{2\gamma}\,\dd B_i$. In this case,
\begin{equation}
 G_i(s+h)=e^{-\gamma h}G_i(s)+\sqrt{2\gamma}\int_s^{s+h}e^{-\gamma(s+h-r)}\,\dd B_i(r)\,,
\end{equation}
and the stochastic integral is centered and independent of the past through~$s$.
\end{itemize}
All three processes are centered with variance one and have fourth moments~$1,3/2,3$, respectively. Thus, all three satisfy (ii), and the first two also satisfy (i). In the notation of~\cite{Dolai}, our~$\omega$ is their~$\gamma$ and the three speed parameters are~$u,\sqrt2u,u$, respectively.

More generally, one obtains examples satisfying (ii) by independently resampling~$G_i$ at rate~$\gamma$ from any centered law of variance one and finite fourth moment. Indeed, only the event that no resampling occurs, which has probability~$e^{-\gamma h}$, contributes to the conditional expectation at time~$s+h$. We emphasize that neither (i) nor (ii) requires a mixing or Markov assumption, and that neither implies the other. The Ornstein--Uhlenbeck process is unbounded, while in~\Cref{sec:x} we construct a bounded process satisfying~\eqref{eq:moments} for which~\eqref{eq:predict} fails.

\subsection{Scaling predictions and the questions addressed in this work}\label{sec:predictions}

Dolai et al.~\cite{Dolai} observed that, despite the purely repulsive nature of the interaction, the particles tend to form large clusters for large persistence times. To see how such a cluster might form, consider two particles whose self-propulsions point towards one another. In the absence of forces from the exterior particles, we have
\begin{equation}
 \dot r_i=u(G_{i+1}-G_i)+2p_i\,.
\end{equation}
Suppose, for simplicity, that~$G_i=1$ and~$G_{i+1}=-1$ and that initially~$r_i>r_c$. As long as the self-propulsions remain unchanged, the particles approach one another at relative speed~$2u$ until~$r_i=r_c$. Thereafter, the spacing continues to decrease, now at speed~$2(u-p_i)$, towards the unique value at which~$p_i=u$. In the meantime, other particles may join the pair.

By a \emph{cluster} at a given time, we mean a maximal chain of consecutive particles in contact, where two neighbors are in contact if their spacing is strictly less than~$r_c$.

Let~$P(n)$ denote the distribution of cluster sizes,~$\langle n\rangle$ its mean, and~$\Delta X(t)$ the displacement of a tagged particle in time~$t$. We make the convention for sampling clusters precise in~\Cref{sec:sampling}. The first relation below for the mean cluster size is suggested by the numerical results of Dolai et al.~\cite[Eq.~(11) and Fig.~2]{Dolai}. They conjecture the scaling forms for the distribution of cluster sizes and the mean-square displacement in~\cite[Eqs.~(12), (15) and Figs.~3, 7]{Dolai}. With the normalization~$\omega=1/(2\tau)$ of~\cite[Eq.~(9)]{Dolai}, their predictions read
\begin{align}
 \langle n\rangle&\asymp s,\qquad P(n)\simeq s^{-1}F(n/s),\qquad
 s=(\rho u/\omega)^{1/2}\,,\label{eq:prediction-cluster}\\
 \E[|\Delta X(t)|^2]&\simeq \rho^{-2}(\rho u/\omega)^{3/2}\mathcal G(\omega t)\,.\label{eq:prediction}
\end{align}
Here and below,~$\asymp$ denotes comparability up to positive multiplicative constants. We have used~$\simeq$ to indicate the approximate agreement of the rescaled curves observed numerically. A particularly striking feature of these predictions is that the functions~$F$ and~$\mathcal G$ are the same for the three models. In particular, at fixed~$\rho,u$ and at time~$t=\tau$, so that~$\omega t=1/2$, the predicted orders of magnitude are~$\tau^{1/2}$ and~$\tau^{3/2}$ for the mean cluster size and the mean-square displacement, respectively.

It is instructive to recall how the prediction~\eqref{eq:prediction} is related to~\eqref{eq:prediction-cluster}. In a separate numerical experiment, Dolai et al.~\cite[Eqs.~(13)--(14) and Fig.~6]{Dolai} consider an isolated cluster of~$n$ run-and-tumble particles and reject reversals which would split the cluster. They find that both the mean-square velocity of the cluster and the rate at which it reverses direction are inversely proportional to~$n$. This suggests an effective diffusivity of order~$(u^2/n)/(\omega/n)=u^2/\omega$, independently of~$n$. If one now treats the clusters as Brownian particles which cannot pass one another, of density~$\rho/\langle n\rangle$, the long-time asymptotic for the mean-square displacement of a tagged particle~\cite{Harris} would give, up to constants,
\begin{equation}
 \frac{\sqrt{(u^2/\omega)t}}{\rho/\langle n\rangle}
 \asymp\frac1{\rho^2}\left(\frac{\rho u}{\omega}\right)^{3/2}\sqrt{\omega t}\,.
\end{equation}
The prediction~\eqref{eq:prediction} retains this prefactor also for times comparable to the persistence time.

Let us give a different heuristic for the two exponents. For any \emph{fixed} group of~$n$ consecutive particles, the internal forces cancel in the equation for its center of mass, so that
\begin{equation}
 \frac{\dd}{\dd t}\left(\frac1n\sum_{j=1}^n X_{i+j}\right)
 =\frac un\sum_{j=1}^n G_{i+j}+\frac{p_i-p_{i+n}}n\,.
\end{equation}
By independence, the first term on the right-hand side has autocorrelation~$(u^2/n)e^{-|t|/\tau}$, as noted for run-and-tumble particles in~\cite[p.~7]{Dolai}. If we neglect the forces at the two ends, it follows from~\eqref{eq:free} that the root mean square displacement of the center of mass in time~$\tau$ is~$\sqrt{2/e}\,u\tau/\sqrt n$. On the other hand, if all clusters had size~$n$, the mean distance between the left endpoints of consecutive clusters would be~$(N/\rho)/(N/n)=n/\rho$. Equating the distance traveled by a cluster in one persistence time with the distance to the next cluster gives
\begin{equation}
 \frac{u\tau}{\sqrt n}\asymp\frac n\rho
 \quad\Longrightarrow\quad
 n\asymp(\rho u\tau)^{2/3},\qquad
 \left(\frac n\rho\right)^2\asymp\rho^{-2}(\rho u\tau)^{4/3}\,.\label{heuristic-scales}
\end{equation}
A similar argument arises in the study of ballistic aggregation~\cite{Carnevale,Frachebourg}. In our problem, however, the self-propulsions of a fixed group of particles need no longer be independent once we condition on the event that they form a cluster. Moreover, a particle may change clusters many times during one persistence time.

We show that the latter heuristic gives the correct exponents for all three models. More generally, we are interested in the extent to which their common autocorrelation accounts for the agreement of the rescaled distributions. To formulate this problem, we fix~$\ell,u,A,\sigma>0$ and the law of~$G$ and consider the regime
\begin{equation}\label{eq:regime}
 M=\tau^{2/3}=\gamma^{-2/3},\qquad \gamma\downarrow0,\qquad N/M\longrightarrow\infty\,.
\end{equation}
The last condition ensures that a cluster of size comparable to~$M$ contains a vanishing fraction of the particles.

The motion of the center of mass of the entire system is then negligible on the scale~$M$. Indeed, for any fixed~$b>0$,
\begin{equation}
 \E\left[\left|\frac{\bar X(b\tau)-\bar X(0)}M\right|^2\right]
 =2u^2\frac{\tau^2}{NM^2}(b-1+e^{-b})
 =2u^2\frac MN(b-1+e^{-b})\longrightarrow0\,.\label{com-variance}
\end{equation}
We emphasize that the limit in~\eqref{eq:regime} with~$t=b\tau$ differs from the long-time limit at fixed persistence time.

\subsection{Cluster-size distributions and sampling conventions}\label{sec:sampling}

Throughout the remainder of the introduction, we consider a stationary solution of~\eqref{eq:model}. By stationarity, it suffices to sample the clusters at time zero. Removing all the \emph{open} bonds, i.e., those for which~$p_i=0$, leaves the clusters as the connected components of the resulting graph~\cite[p.~4]{Dolai}. Denote their sizes by~$n_1,\ldots,n_J$, where
\begin{equation}
 J=\max\big(1,\#\{i\in\{1,\ldots,N\}:p_i=0\}\big),\qquad
 \sum_{j=1}^J n_j=N\,.
\end{equation}
In particular, a particle in contact with neither of its neighbors constitutes a cluster of size one, which we call a singleton.

There are two natural distributions associated with these sizes. We may count each cluster once across stationary observations, in which case we obtain what we call the \emph{pooled} distribution. Alternatively, we may choose a rank~$I$ uniformly at random, independently of the system, and consider the size~$C_I$ of the cluster containing particle~$I$. Conditionally on the configuration, the probability that~$I$ belongs to cluster~$j$ is~$n_j/N$. Thus, the law of~$C_I$ is the size-biased pooled distribution. Indeed,
\begin{align}
 P_{\rm pool}(n)&=\frac{\E[\#\{j:n_j=n\}]}{\E[J]},\qquad
 \sum_{n\ge1}nP_{\rm pool}(n)=\frac{\E[\sum_{j=1}^J n_j]}{\E[J]}=\frac N{\E[J]}\,,\notag\\
 \Pb(C_I=n)&=\E\left[\sum_{j=1}^J\frac{n_j}N\one_{\{n_j=n\}}\right]
 =\frac{n\,\E[J]}{N}P_{\rm pool}(n)\,.\label{eq:pool}
\end{align}
At fixed~$N$, either distribution determines the other. In the limit, however, the law obtained by sampling a particle may lose information about the small clusters. For example, if~$\E[J]$ is of order~$N/M$, then for every fixed~$k$,
\begin{equation}
 \Pb(C_I\le k)
 =\frac{\E[J]}N\sum_{n=1}^k nP_{\rm pool}(n)
 \le\frac{k\,\E[J]}N\longrightarrow0\,,
\end{equation}
even if a positive fraction of all the clusters have size at most~$k$.

There is a further distinction to be made when comparing with numerical simulations. We may first choose a stationary configuration, which we also call a frame, and then choose a cluster uniformly within that frame, as in~\cite[Eq.~(5)]{Barriuso}. The distribution and its mean are then
\begin{equation}
 \E\left[\frac{\#\{j:n_j=n\}}J\right]\qquad\text{and}\qquad
 \E\left[\frac NJ\right]\ge\frac N{\E[J]}\,,
\end{equation}
respectively, where the inequality follows from Jensen's inequality. For instance, suppose that the two lists of sizes~$(12)$ and~$(8,2,2)$ are equally likely. The probabilities of sampling a cluster of size eight under the three conventions are
\begin{equation}
 \underbrace{\frac12\frac8{12}}_{\text{uniformly chosen particle}}=\frac13,\qquad
 \underbrace{\frac{0+1}{1+3}}_{\text{pooled clusters}}=\frac14,\qquad
 \underbrace{\frac12\frac13}_{\text{cluster chosen uniformly within a frame}}=\frac16\,.
\end{equation}
The pooled mean is~$12/2=6$, while sampling a frame first gives~$(12+4)/2=8$.

\Needspace{6\baselineskip}
Writing~$J_1$ for the number of singletons, we obtain, upon omitting them, the respective means
\begin{equation}
 \frac{N-\E[J_1]}{\E[J-J_1]}\qquad\text{and}\qquad
 \E\left[\frac{N-J_1}{J-J_1}\,\middle|\,J>J_1\right],
\end{equation}
provided~$\Pb(J>J_1)>0$. In the second case, one may alternatively assign mean zero to frames with no remaining clusters. The weighting of frames in~\cite[Figs.~2--3]{Dolai} is unspecified. The exclusion of singletons on p.~6 of that work concerns the distribution of cluster velocities in Fig.~5(a).

\subsection{Main results}\label{sec:results}

We now state our main results. Throughout, we allow any sequence as in~\eqref{eq:regime} and any choice of stationary solutions. Unless otherwise indicated, the implicit constants in~$\lesssim$ and~$\asymp$ depend only on~$\ell,u,A,\sigma$ and the law of~$G$. Since the rank~$I$ is uniform, averaging the law of the solution over cyclic relabelings does not affect any of the conclusions below.

We begin with the joint law of the size of the cluster containing particle~$I$ at time zero and the displacement process of this same particle, irrespective of the clusters to which it subsequently belongs. We measure time in units of~$\tau$ and set
\begin{equation}
 Z_M(t)=\frac{X_I(\tau t)-X_I(0)}M,\qquad t\in\R\,.
\end{equation}
\begin{thm}[The tagged particle]\label{thm:displacement}
Suppose that~$G$ satisfies~\eqref{eq:moments} and at least one of the following conditions.
\begin{itemize}
 \item[(i)] $G(0)$ is bounded.
 \item[(ii)] $\E[G(0)^4]<\infty$ and the regression identity~\eqref{eq:predict} holds.
\end{itemize}
There is a law depending only on~$u,\ell$ such that, along any sequence as in~\eqref{eq:regime} and for any choice of stationary solutions,
\begin{equation}\label{jointtag}
 (C_I/M,Z_M)\ \Longrightarrow\ (D,Z)\qquad
 \text{in }(0,\infty)\times C_{\rm loc}(\R).
\end{equation}
The law of $D$ is absolutely continuous. The process $Z$ is centered and $\E[Z_M(t)^2]\to\E[Z(t)^2]$ locally uniformly in $t$, with $\E[Z(t)^2]>0$ for $t\ne0$. In particular, for each $b>0$,
\begin{equation}\label{eq:msd}
 \E[|X_I(b\tau)-X_I(0)|]\asymp_b M,\qquad
 \E[|X_I(b\tau)-X_I(0)|^2]\asymp_b M^2.
\end{equation}
All conclusions hold also after subtracting the center-of-mass displacement.
\end{thm}

In the original variables, the convergence of the second moments reads, for any fixed~$s>0$,
\begin{equation}
 \lim_{\substack{\tau\to\infty\\ N/\tau^{2/3}\to\infty}}
 \frac{\E[|X_I(s\tau)-X_I(0)|^2]}{\tau^{4/3}}
 =\E[Z(s)^2]\in(0,\infty)\,.
\end{equation}
Thus, within the class of self-propulsions under consideration, even the leading coefficient is independent of the choice of~$G$. In~\Cref{prop:uniq}, we characterize the law of~$(D,Z)$ in terms of a stationary evolution for the interparticle spacings, which we describe in~\Cref{sec:overview}.

We next consider the distribution of cluster sizes. Including singletons for the moment, let~$\mathcal P_M$ denote the pooled law of the sizes divided by~$M$. By~\eqref{eq:pool},
\begin{equation}
 \mathcal P_M=\frac{\E[\sum_{j=1}^J\delta_{n_j/M}]}{\E[J]},\qquad
 \Pb(C_I/M\in\dd x)=\frac{x\,\mathcal P_M(\dd x)}{\int y\,\mathcal P_M(\dd y)}\,.
\end{equation}
To see precisely what we can infer from~\Cref{thm:displacement}, let~$f$ be continuous with compact support in~$(0,\infty)$. Then
\begin{equation}
 \frac{\int f(x)\,\mathcal P_M(\dd x)}{\int y\,\mathcal P_M(\dd y)}
 =\E\left[\frac{f(C_I/M)}{C_I/M}\right]\longrightarrow
 \E\left[\frac{f(D)}D\right]\,.
\end{equation}
To determine the limiting mean of~$\mathcal P_M$, we would like to take~$f\equiv1$. This would require passing to the limit in
\begin{equation}
 \frac{1}{\int y\,\mathcal P_M(\dd y)}
 =\E\left[\frac M{C_I}\right]=\frac MN\E[J]\,.
\end{equation}
Convergence in law alone does not justify this passage to the limit. Indeed, conditionally on the configuration, any given cluster of size~$k$ contributes~$(k/N)(M/k)=M/N$ to the expectation, however small~$k$ may be. To state our result, we introduce the measure
\begin{equation}\label{nu}
 \nu(\dd x)=x^{-1}\Pb(D\in\dd x),\qquad m=\nu((0,\infty))=\E[1/D]\,.
\end{equation}
If singletons are omitted, we restrict both the sum and the count in the definition of~$\mathcal P_M$ to sizes at least two.
\begin{thm}[Pooled clusters]\label{thm:clusters}
Under the hypotheses of~\Cref{thm:displacement}, we have $0<m<\infty$. With or without singletons, the pooled mean size is of order $M$. The laws $\mathcal P_M$ are tight on $[0,\infty)$ and along each convergent subsequence, for some $b\ge0$ depending on the subsequence and the singleton convention,
\begin{equation}\label{eq:mean}
 \mathcal P_M\Longrightarrow\frac{\nu+b\delta_0}{m+b},\qquad
 \int x\,\mathcal P_M(\dd x)\longrightarrow\frac1{m+b}.
\end{equation}
If instead we retain only clusters larger than $d_M$ with $d_M\to\infty$ and $d_M/M\to0$, both conclusions hold on the full sequence with $b=0$.
\end{thm}

Thus, all subsequential limits agree after conditioning on~$(0,\infty)$, the common conditional law being~$\nu/m$. The mass~$b/(m+b)$ at the origin comes entirely from clusters of bounded size, in the sense that clusters of sizes tending to infinity more slowly than~$M$ contribute no additional mass (see~\eqref{tail}). In particular, omitting singletons need not suffice to remove the atom at the origin.

When singletons are included, we obtain the following characterization of the absence of this atom. For independent copies~$G^{(j)}$ of~$G$, we show in~\Cref{criterion} that
\begin{align}
 &b=0\ \text{along some convergent subsequence}\notag\\
 &\qquad\Longleftrightarrow\quad
 \Pb\left(\sum_{j=1}^k G^{(j)}(0)=0\right)=0
 \quad\text{for every }k\ge1\,.
\end{align}
Whenever the condition on the right-hand side holds, we have~$b=0$ along every convergent subsequence. This is the case, for instance, if the one-time law of~$G$ is nonatomic. For run-and-tumble particles, two independent signs sum to zero with probability~$1/2$, so the condition already fails for~$k=2$. In this case, we can compute the mass at the origin exactly.

\begin{cor}[The three models of Dolai et al.]\label{cor:three}
At common $u,\ell$, the three models have the same limit~\eqref{jointtag}. For projected active Brownian and active Ornstein--Uhlenbeck particles, the limiting pooled law is $\mathcal P_{\rm diff}=\nu/m$. For symmetric run-and-tumble particles, it is
\begin{equation}
 \mathcal P_{\rm run}=\frac45\,\mathcal P_{\rm diff}+\frac15\delta_0 .
\end{equation}
The ratio of the run-and-tumble pooled mean size to either of the other two pooled means tends to $4/5$. These conclusions hold with or without singletons.
\end{cor}

For example, by~\eqref{catalan} and~\eqref{rtp}, the limiting fraction of two-particle clusters for run-and-tumble particles is
\begin{equation}
 \lim_{M\to\infty}\frac{\E[\#\{j:n_j=2\}]}{\E[J]}
 =\frac{(m/4)(1/4)}{m+m/4}=\frac1{20}\,.
\end{equation}
Thus, pairs alone account for a quarter of the atom at the origin. For each of the three models, we also show in~\Cref{pframe} that the empirical distribution of the rescaled cluster sizes in a single stationary configuration and its mean converge in probability to the corresponding pooled limits. The convergence of the expectations of these means would require additional control of configurations with very few clusters.

Let us return to the predictions of Dolai et al. Taking~$t=s\tau$, with~$s>0$ fixed, we have~$\omega t=s/2$, so that~\Cref{thm:displacement,thm:clusters} give
\begin{equation}\label{eq:compare}
 \frac{N/\E J}{(\rho u/\omega)^{1/2}}\asymp\tau^{1/6}\longrightarrow\infty,\qquad
 \frac{\E[|X_I(s\tau)-X_I(0)|^2]}{\rho^{-2}(\rho u/\omega)^{3/2}}
 \asymp_s\tau^{-1/6}\longrightarrow0 .
\end{equation}
The first estimate also holds upon omitting singletons. If one samples a frame first, the corresponding lower bound holds with either convention by~\Cref{sec:frame}. Thus, the discrepancy with~\eqref{eq:prediction-cluster} cannot be accounted for by the choice of averaging convention. The second estimate rules out a nonzero limiting function~$\mathcal G$ in~\eqref{eq:prediction}. These conclusions concern the regime~\eqref{eq:regime}. They leave open the long-time behavior at fixed persistence time, as well as the accuracy of the proposed scaling laws over the range of parameters and with the time step used in~\cite{Dolai}.

\Needspace{4\baselineskip}
When singletons are included, the one-time law of~$G$ determines whether~$b$ vanishes. It is natural to ask to what extent it determines the \emph{value} of~$b$. In~\Cref{equal}, we construct three bounded, exponentially mixing processes having the same one-time law, all satisfying~\eqref{eq:moments} and~\eqref{eq:predict}. The first two give different limiting masses at the origin. For the third, both limits occur along different subsequences, even if we take~$N=M^2$ with~$M$ integer. The distinction persists upon omitting singletons or normalizing the sizes by their respective means. Here and below, by mixing, we mean that
\begin{equation}
 \sup_{\substack{A\in\sigma(G(t):\,t\le0)\\B\in\sigma(G(t):\,t\ge s)}}
 |\Pb(A\cap B)-\Pb(A)\Pb(B)|\longrightarrow0\qquad\text{as }s\to\infty\,.
\end{equation}

In all these examples, the joint law of the rescaled cluster size and displacement of a uniformly chosen particle still converges to the law in~\Cref{thm:displacement}. Our last main result concerns what happens if we dispense with the additional hypotheses (i) and (ii). We show that, even if we supplement~\eqref{eq:moments} by mixing and finiteness of the fourth moment, both scaling laws can fail for one and the same process.
\begin{thm}[Failure of the exponents $2/3$ and $4/3$ under exponential autocorrelation alone]\label{thm:failure}
There is a fixed mixing process satisfying~\eqref{eq:moments} with $\E[G(0)^4]<\infty$ such that along $N=\lceil M^{62/15}\rceil$, for every choice of stationary solutions and each fixed $t>0$,
\begin{equation}
 \frac{C_I}{M}\longrightarrow\infty\ \text{in probability},\qquad
 \frac N{M\E J}\longrightarrow\infty,\qquad
 \E[Z_M(t)^2]\longrightarrow0 .
\end{equation}
\end{thm}

In other words, the typical cluster containing a uniformly chosen particle is now much larger than~$\tau^{2/3}$, while the mean-square displacement of this particle is~$o(\tau^{4/3})$. The construction in~\Cref{sec:x} also gives a bounded drive for comparison. Even the covariances of the conditional expectations of future self-propulsions given the past agree for the two drives, for any two starting times and any two nonnegative prediction times (see~\eqref{prediction-state}--\eqref{prediction-covariance}).

\subsection{Further discussion of related work}\label{sec:literature}

In comparing our results with the literature, it is important to distinguish the effects of the interaction from those of the choice of self-propulsion. Indeed, even for run-and-tumble particles there are several inequivalent ways of imposing the constraint that the particles cannot pass one another.

In the persistent exclusion process of Soto and Golestanian~\cite[Sections~III.B and IV]{Soto}, the particles move on a lattice, and a jump onto an occupied site is suppressed. At fixed occupied fraction, these authors obtain the exponent~$1/2$ for the characteristic cluster size, as noted in~\cite[following Eq.~(11)]{Dolai}. For two run-and-tumble particles on a periodic lattice, the stationary law has been computed explicitly by Slowman, Evans and Blythe~\cite{Slowman,SlowmanFinite} for both instantaneous tumbles and tumbles of positive duration. For two particles on a continuous ring, Hahn, Guillin and Michel~\cite[Eqs.~(8)--(9)]{HahnPair} distinguish two cases according to whether the balance between approaching and receding particles holds for each pair of internal states or only after averaging over the internal states. They also solve the three-particle problem in~\cite{Hahn}. In the longer preprint~\cite[Eqs.~(13)--(14)]{Hahn}, they propose a form for the weights associated with the different numbers of clusters for general~$N$. In their notation, the weight of configurations with~$n_C$ clusters is proportional to~$(\omega L)^{n_C}a_{n_C}(\omega L)$. They conjecture that~$a_{n_C}$ varies only weakly with~$\omega L$, particularly away from the persistent regime.

For particles interacting through a soft repulsion, a further issue is the relation between the range of the interaction and the distance used to define a cluster. For instance, in their simulations with inertia and weak translational noise, Barriuso Guti\'errez et al.~\cite[Sections~II.B and III]{Barriuso} use a distance of~$1.3\sigma$ even when the range of the repulsion is~$2^{1/6}\sigma$. Schiltz-Rouse, Row and Mallory~\cite[Fig.~2]{Schiltz} use the same contact distance~$r_c$ as we do and average the mean cluster size over time. In the fully active case of the mixtures studied numerically by Debnath et al.~\cite[Section~III.A, Figs.~2--3]{Debnath}, the authors find the exponent~$1/2$ upon varying the persistence time at fixed speed, but also observe a decrease of the mean cluster size at sufficiently high speed.

\Needspace{7\baselineskip}
In~\cite{Schiltz,Akintunde}, the strength of the repulsion is chosen so as to approximate hard particles. In our problem, we keep the potential fixed as we let~$\tau\to\infty$. One consequence of~\Cref{lem:vp} is that even the \emph{second} neighbor of a uniformly chosen particle typically lies within the range of the potential. Indeed,
\begin{align}
 \Pb(X_{I+2}-X_I\ge r_c)
 &=\Pb(r_I+r_{I+1}\ge r_c)\notag\\
 &\le \Pb(r_I\ge r_c/2)+\Pb(r_{I+1}\ge r_c/2)
 =2\Pb(r_I\ge r_c/2)\longrightarrow0\,.
\end{align}
Thus, restricting the interaction to nearest neighbors in~\eqref{eq:model} is a substantive assumption. Our results do not apply directly to hard particles or to a system in which every pair of particles within distance~$r_c$ interacts.

Concerning the motion of a tagged particle, the classical result of Harris~\cite{Harris} for an infinite equilibrium system of Brownian particles on the line which cannot pass one another gives convergence in law of the displacement divided by~$t^{1/4}$ to a nondegenerate Gaussian as~$t\to\infty$. For impenetrable run-and-tumble particles at fixed persistence time, Banerjee, Jack and Cates~\cite[pp.~5--6, 14]{Banerjee} observe numerically the same~$t^{1/2}$ growth of the variance. They point out that a single particle moving to the left can temporarily prevent arbitrarily many particles from moving to the right. To explain the different density dependence of the prefactor in~\cite{Dolai}, they point to the difference in the dynamics of the clusters. In the model of Dolai et al., the particles interact through forces of finite range and form spatially extended clusters.

Let us also return to the harmonic chains discussed in~\Cref{sec:opening}. Caprini and Marini Bettolo Marconi~\cite[Section~II]{Caprini} use a harmonic approximation at high density for active Ornstein--Uhlenbeck particles. Singh and Kundu~\cite{Singh} study all three choices of self-propulsion in a harmonic chain, with the active Brownian particles initially aligned. By identifying the relaxation time of a harmonic chain with the typical time between collisions, Paul, Dhar and Chaudhuri~\cite[Eqs.~(32)--(33)]{Paul} recover, up to a multiplicative constant, the long-time prediction of~\cite{Dolai} for run-and-tumble particles. Our comparison~\eqref{eq:compare} concerns a different limit, in which the ratio of the observation time to the persistence time is fixed.

\begin{remark}[Extrapolating the active Brownian formulas]
Let us compare~\eqref{eq:msd} with the formula of Akintunde et al.~\cite[Eqs.~(23)--(27)]{Akintunde} for the mean-square displacement. As we shall see, the exponent obtained by extrapolating their formula to~$t=s\tau$, with~$s>0$ fixed, depends on how one treats a correction factor~$\alpha$. Fix the packing fraction~$\phi=\rho r_c\in(0,1)$ and write
\begin{equation}
 \mathrm{Pe}=\frac{\sqrt2u\tau}{\sigma},\qquad D_0=u^2\tau,\qquad
 \mathcal T_k=\frac{\E[V_I^2]}{u^2}
\end{equation}
for the P\'eclet number, free diffusivity and reduced kinetic temperature, respectively. Denoting the compressibility relative to that of a free gas by~$\mathcal X$, the relations in~\cite[Eqs.~(4)--(5), (8)]{Schiltz} and~\cite[Eqs.~(5)--(8)]{Akintunde} read
\begin{equation}
 \mathcal T_k+\frac{\alpha\phi}{1-\phi}\,\mathrm{Pe}\,\mathcal T_k^{3/2}=1,\qquad
 \mathcal X^{-1}=\frac{\mathcal T_k}{(1-\phi)^2}
 +\frac{\phi}{1-\phi}\partial_\phi\mathcal T_k\,.
\end{equation}
For constant $\alpha>0$ or $\alpha=1.1(1+\mathrm{Pe})^{-0.05}$, $\alpha\mathrm{Pe}\to\infty$, so $\mathcal T_k\to0$ and
\begin{equation}
 \mathcal T_k=\left(\frac{(1-\mathcal T_k)(1-\phi)}{\alpha\phi\,\mathrm{Pe}}\right)^{2/3}
 \asymp\tau^{-a},\qquad a=\begin{cases}2/3&\text{for constant~$\alpha$},\\
 19/30&\text{for the fit}.\end{cases}
\end{equation}
Logarithmic differentiation at fixed~$\mathrm{Pe}$ and substitution give
\begin{align}
 \left(\frac{3}{2\mathcal T_k}+\frac{1}{1-\mathcal T_k}\right)\partial_\phi\mathcal T_k
 &=-\frac1{\phi(1-\phi)},\qquad
 \phi(1-\phi)\partial_\phi\mathcal T_k
 =-\frac{2\mathcal T_k(1-\mathcal T_k)}{3-\mathcal T_k},\notag\\
 \mathcal X^{-1}
 &=\frac{\mathcal T_k}{(1-\phi)^2}
 \left(1-\frac{2(1-\mathcal T_k)}{3-\mathcal T_k}\right)
 =\frac{\mathcal T_k}{(1-\phi)^2}\frac{1+\mathcal T_k}{3-\mathcal T_k}\asymp\tau^{-a}.
\end{align}

Following Lin et al.~\cite[Eq.~(7)]{Lin}, Akintunde et al.~\cite[Eq.~(24)]{Akintunde} interpolate between the short- and long-time expressions~$S$ and~$L$ by means of~$(S^{-1}+L^{-1})^{-1}$, where~$L$ is an adaptation of Kollmann's formula~\cite{Kollmann} for passive particles. At time~$s\tau$, these expressions become
\begin{equation}
 S=2D_0\mathcal T_k\tau(s-1+e^{-s})\asymp_s\tau^{2-a},\qquad
 L=\frac2\rho\sqrt{\frac{D_0\mathcal X s\tau}{\pi}}\asymp_s\tau^{1+a/2}.
\end{equation}
Since~$\frac12\min(S,L)\le (S^{-1}+L^{-1})^{-1}\le\min(S,L)$, the exponent of~$\tau$ in the interpolation is
\begin{equation}
 \min(2-a,1+a/2)=
 \begin{cases}
  4/3,&\text{if }\alpha\text{ is constant},\\
  \min(41/30,79/60)=79/60,&\text{for the fitted }\alpha\,.
 \end{cases}
\end{equation}
For constant~$\alpha$, both the exponent~$-2/3$ for~$\mathcal T_k$ and the exponent~$4/3$ for the mean-square displacement agree with~\eqref{eq:vp} and~\eqref{eq:msd}, respectively.
\end{remark}

\subsection{Overview of the proofs}\label{sec:overview}

Let us return to the heuristic of~\Cref{sec:predictions}, in which we averaged the self-propulsions of a fixed group of particles. For a deterministic interval of~$\floor M$ consecutive ranks, the central limit theorem gives, at any fixed time,
\begin{equation}
 \frac{1}{\sqrt M}\sum_{j=1}^{\floor M}G_{i+j}(\tau t)
 \ \Longrightarrow\ \mathcal N(0,1)\,.
\end{equation}
The endpoints of a cluster, however, are themselves determined by the dynamics. Our approach is to consider the sums over \emph{all} intervals of ranks and recover the clusters from a limiting evolution for the interparticle spacings.

\emph{Spacings, velocities and pressures.} We measure time in units of~$\tau$ and rank in units of~$M$. On the cell~$((i-1)/M,i/M]$, set
\begin{equation}
 w^M(x,t)=\sqrt M V_i(\tau t),\qquad \xi^M(x,t)=\sqrt M G_i(\tau t)\,.
\end{equation}
The factor~$\sqrt M$ for the velocity is dictated by the identity
\begin{equation}
 \frac{X_i(\tau t)-X_i(0)}{M}
 =\frac{\tau}M\int_0^t V_i(\tau s)\,\dd s=\int_0^t w^M(x,s)\,\dd s\,.
\end{equation}
Let~$P^M$ be the piecewise affine interpolation of~$P^M(i/M,t)=p_i(\tau t)/\sqrt M$. To record the physical length occupied by an interval of ranks, we introduce the measure
\begin{equation}
 \mu_t^M=\frac1M\sum_{i\in\Z} r_i(\tau t)\delta_{i/M},\qquad
 \mu_t^M((i/M,j/M])=\frac{X_{j+1}(\tau t)-X_{i+1}(\tau t)}M\quad(i<j)\,.
\end{equation}
By~\eqref{eq:model}, on the interior of the~$i$-th cell,
\begin{equation}
 \partial_xP^M=\sqrt M(p_i-p_{i-1})=u\xi^M-w^M\,,
\end{equation}
where the pressures are evaluated at~$\tau t$. Since~$\tau/M=\sqrt M$ and the jumps of~$w^M$ occur at the points~$i/M$, we also have, in the sense of distributions,
\begin{equation}
 \partial_t\mu^M=\frac{\tau}M\sum_{i\in\Z}(V_{i+1}(\tau t)-V_i(\tau t))\delta_{i/M}
 =\partial_x w^M\,.
\end{equation}
The potential enters only through the relation between~$P^M$ and~$\mu^M$.

To see what becomes of this relation in the limit, let us choose the origin uniformly in a period of length~$N/M$, independently of the system, and translate all the fields accordingly. The rank~$I$ of the particle whose cell contains the origin is then uniform. For any nonnegative~$f\in C_c(\R)$, averaging over the choice of origin and using~\eqref{pressure-remainder}, we obtain
\begin{align}
 \E\left[\int_\R f(x)P^M(x,0)\,\mu_0^M(\dd x)\right]
 &=\frac MN\,\E\left[\sum_{i=1}^N\frac{p_i}{\sqrt M}\frac{r_i}M\right]\int_\R f(x)\,\dd x\notag\\
 &=\frac{\E[p_Ir_I]}{\sqrt M}\int_\R f(x)\,\dd x
 \lesssim M^{-1/26}\int_\R f(x)\,\dd x\,.
\end{align}
In~\Cref{sec:limit}, we obtain, along a subsequence and in a suitable coupling, almost sure locally uniform convergence of the pressures and vague convergence of the spacing measures at time zero. It follows by Fatou's lemma that the limiting pressure vanishes on the support of the limiting spacing measure. By stationarity, the same holds at each fixed time.

\emph{The stationary estimates.} In order to justify this passage to the limit and subsequently recover the clusters, we need, in particular, the bounds
\begin{equation}
 M\E[V_I^2]\lesssim1,\qquad \frac{\E[p_I]}{\sqrt M}\lesssim1,\qquad
 M\Pb(p_I=0)\lesssim1\,.
\end{equation}
The last estimate bounds the expected number of open bonds per unit of rescaled rank. To see the significance of this bound, observe that by~\Cref{lem:vp},~$r_I\to0$ in probability, even though~$\E[r_I]=\ell$. It follows that
\begin{equation}
 \E[r_I\one_{\{p_I>0\}}]\le\E[\min(r_I,r_c)]\longrightarrow0\,.
\end{equation}
Thus, in the limit, only the open bonds contribute to the spacing measure, which is consequently purely atomic with locally finite support (see~\eqref{inclusions}).

To explain the connection between the velocity estimate and the count of open bonds, let us sum~\eqref{eq:model} starting immediately to the right of an open bond. We obtain
\begin{equation}\label{eq:block}
 u\sum_{j=1}^n G_{i+j}
 =\sum_{j=1}^n V_{i+j}+p_{i+n}-p_i
 \ \underset{p_i=0}{\ge}\ \sum_{j=1}^n V_{i+j}\,.
\end{equation}
There is an analogous inequality to the left, with the signs of the velocities and self-propulsions reversed. Compare the criterion for splitting a cluster in~\cite[pp.~3--4]{Dolai}. If we could neglect the velocities, we would be asking two independent centered random walks to stay nonnegative for~$\floor M$ steps. By~\eqref{survive}, the probability of this event on either side is~$O(M^{-1/2})$, giving the desired upper bound of order~$M^{-1}$ for the intersection.

The sums of velocities in~\eqref{eq:block}, however, depend on the very self-propulsions which enter the random walk. Moreover, an estimate which holds with high probability at a uniformly chosen bond may fail at every open bond. We obtain the necessary control on a range of scales by replacing the velocities by short time averages. The advantage of averaging is that the difference of consecutive averages can be estimated in terms of just two spacings. In physical time,
\begin{equation}
 \frac1h\int_t^{t+h}(V_{i+1}(s)-V_i(s))\,\dd s
 =\frac{r_i(t+h)-r_i(t)}h\,.
\end{equation}
We first prove the weaker estimates~\eqref{coarse} and~\eqref{weak-count}. These suffice to control the error in the time averaging in~\Cref{app:time}, where we prove~\Cref{ptime}. With this control, we can return to the random walk argument on both sides of the bond and obtain the sharp bound in~\Cref{sharp} (see~\S\S\ref{sec:walk}--\ref{sec:velocity-count}).

The estimate for the mean pressure is particularly simple under the regression hypothesis~\eqref{eq:predict}. Indeed, the stationary work identities in~\Cref{sec:work} give
\begin{equation}
 \ell\,\frac{\E[p_I]}{\sqrt M}
 =\frac{\E[p_Ir_I]}{\sqrt M}
   +M\left(\E[V_I^2]-\frac{u^2}N\right)\,.
\end{equation}
Here, we use~\eqref{eq:predict} to compute the correlation of the present self-propulsion with the earlier position of the particle relative to the center of mass. For bounded drives without regression, we estimate this correlation after averaging the earlier time over~$[-H\tau,0]$. This allows us to work with displacements over a finite interval of rescaled time, at the expense of an error whose upper limit as~$M\to\infty$ is~$O(H^{-1/12})$ (see~\eqref{old} and~\eqref{match}). Under hypothesis~(ii) of~\Cref{thm:displacement}, one may omit \S\S\ref{sec:bounded-start}--\ref{sec:bounded-end} and Appendix~\ref{sec:bounded}. As we saw in~\Cref{sec:model}, all three models of~\Cref{cor:three} satisfy this hypothesis.

\emph{Identification of the limit.} By independence across ranks and~\eqref{eq:moments}, the limit of~$\xi^M$ is a centered Gaussian field~$\xi$, white in rank and exponentially correlated in time. More precisely, for~$f,g\in L^2(\R)$,
\begin{equation}
 \E[\xi_t(f)\xi_s(g)]=e^{-|t-s|}\int_\R f(x)g(x)\,\dd x\,.
\end{equation}
Since~$N/M\to\infty$, the limiting equations are posed on the line. We seek a joint law of~$(\xi,\mu,w,P)$, stationary in rank and time, satisfying
\begin{equation}
 \partial_t\mu=\partial_xw,\qquad w=u\xi-\partial_xP,\qquad
 \mu\ge0,\qquad P\ge0,\qquad P\mu=0\,.
\end{equation}
To see how a cluster is described by these equations, write~$\xi=\partial_x B$, where at a fixed time~$B$ is a two-sided Brownian motion in rank. We show in~\Cref{sec:geometry} that between two consecutive points~$a<b$ of the support of~$\mu$, the velocity is constant. Integrating the equation for~$w$ and using~$P(a)=P(b)=0$, we obtain
\begin{align}
 (b-a)w&=u(B(b)-B(a))\,,\notag\\
 P(x)&=u\left(B(x)-\frac{b-x}{b-a}B(a)-\frac{x-a}{b-a}B(b)\right),\qquad a<x<b\,.
\end{align}
Thus, the graph of~$B$ lies above its chord on~$[a,b]$, and the slope of the chord multiplied by~$u$ gives the velocity of the cluster. In this way, we recover the average self-propulsion over a cluster without ever conditioning on its endpoints.

We prove uniqueness in law at a prescribed asymptotic mean spacing by coupling two stationary solutions with the same noise. If~$\partial_xh=\mu_1-\mu_2$ and~$q=P_1-P_2$, then
\begin{equation}
 w_1-w_2=-\partial_xq,\qquad q\,\dd h=-P_1\mu_2-P_2\mu_1\le0\,.
\end{equation}
The equality of the asymptotic mean spacings gives~$h(x)-h(0)=o(|x|)$ as~$|x|\to\infty$. In~\Cref{sec:slope}, we use this sublinearity in a stationary identity for truncated increments of~$h$ to show that both cross terms vanish. Thus, each pressure vanishes on the support of the other spacing measure. Since~$\{P_i=0\}=\spt\mu_i$ by~\eqref{support}, it follows that~$\spt\mu_1=\spt\mu_2$. The chord formula now gives~$w_1=w_2$ almost everywhere.

It remains to show that the two measures assign the same mass to each point of their common support. Since
\begin{equation}
 \partial_t(\mu_1-\mu_2)=\partial_x(w_1-w_2)=0\,,
\end{equation}
the difference~$\sigma=\mu_1-\mu_2$ is invariant under time translations, hence independent of~$\xi$ by the ergodicity of the noise in time (see~\eqref{invariant-noise}). On the other hand, by~\Cref{sec:geometry}, the common support at time zero is contained in the random set~$\mathcal C$ of points~$x$ at which~$B(\cdot,0)$ admits a local lower bound of the form~$B(y,0)\ge B(x,0)-K|y-x|$ for some~$K<\infty$. By~\eqref{brownian-count} and a countable union,~$\Pb(x\in\mathcal C)=0$ for every deterministic~$x$. Consequently, for every~$R>0$,
\begin{equation}
 |\sigma|([-R,R])
 =\E\big[|\sigma|(\mathcal C\cap[-R,R])\mid\sigma\big]
 =\int_{[-R,R]}\Pb(x\in\mathcal C)\,|\sigma|(\dd x)=0\,.
\end{equation}

It remains to identify the asymptotic mean spacing selected by the finite systems. Indeed, vague convergence on bounded intervals allows for a loss of mass through rare large spacings. A priori, the limit
\begin{equation}
 \lambda=\lim_{R\to\infty}\frac{\mu_0([0,R])}{R}
\end{equation}
may be random, with~$\E[\lambda]\le\ell$. By scaling, the mean pressure at asymptotic mean spacing~$z>0$ is~$\pi(z)=c_u z^{-1/3}$ (see~\eqref{scales}). If~$p_*$ is a subsequential limit of~$\E[p_I]/\sqrt M$, then Fatou's lemma gives~$\E[\pi(\lambda)]\le p_*$. The crucial estimate, obtained by comparing the work identities on the torus and on the line in~\Cref{sec:mean-spacing}, is~$\ell p_*\le\E[\lambda\pi(\lambda)]$. Combining these three inequalities, we obtain
\begin{align}
 0&\le\E\big[(\lambda-\ell)(\pi(\ell)-\pi(\lambda))\big]\notag\\
 &=\pi(\ell)(\E[\lambda]-\ell)+\ell\big(\E[\pi(\lambda)]-p_*\big)
   +\ell p_*-\E[\lambda\pi(\lambda)]\le0\,.
\end{align}
Since~$\pi$ is strictly decreasing, the integrand is positive on~$\{\lambda\ne\ell\}$. Thus,~$\lambda=\ell$ almost surely and~$p_*=\pi(\ell)$.

With the uniform choice of origin made above,~$D$ is the distance between the two consecutive atoms of~$\mu_0$ bracketing zero and~$Z(t)=\int_0^t w(0,s)\,\dd s$, where we use spatial Lebesgue values of~$w$. To obtain convergence of the second moments, we also need uniform integrability. We establish it in~\eqref{kinetic-tail} by truncating short forward averages of the velocities.

\Needspace{6\baselineskip}
\emph{Small clusters.} Several open bonds can converge to the same point in the rescaled rank variable. Each intervening cluster contributes to the count even though its rescaled size tends to zero. For instance, if~$p_i=p_{i+k}=0$, then~\eqref{eq:block} gives
\begin{equation}
 u\sum_{j=1}^kG_{i+j}=\sum_{j=1}^kV_{i+j}\,.
\end{equation}
If we neglect the velocities for a moment, the last identity and~\eqref{eq:block} say that the walk of self-propulsion sums returns to zero after~$k$ steps, remaining nonnegative in the meantime. As in the counting argument, the difficulty is to control the velocities at an open bond. In~\Cref{sec:sel}, we show that, up to events of vanishing probability in a bounded interval of rescaled ranks, the openings which coalesce come from visits of the walk to the same minimum. To decide which of these visits actually give rise to open bonds, we need to compare the \emph{unscaled} pressures near the minimum (see~\Cref{sec:compare}).

For run-and-tumble particles, let~$S$ be a simple symmetric random walk started from zero. For~$r\ge1$, set~$c_r=\Pb(S_1,\ldots,S_r\ge0,\ S_r=0)$. By the reflection principle (see~\eqref{catalan}), for~$j\ge1$,
\begin{equation}
 c_{2j}=\frac1{4^j(j+1)}\binom{2j}{j},\qquad c_{2j-1}=0\,.
\end{equation}
By the result of Denker and Koch~\cite[Theorem~4.1]{DK} applied to~$-S$, the probability that the first and last visits to the minimum of~$S_0,\ldots,S_n$ are~$r$ steps apart tends to~$c_r/2$ as~$n\to\infty$. In~\Cref{sec:word}, we obtain this limit jointly with that of the rescaled self-propulsion sums (see~\eqref{delete}).

For the~$r$ intervening particles to form a cluster, both end bonds must be open. The analysis of contact in~\Cref{sec:r} gives a further factor of~$1/2$ upon averaging over the velocities on either side of the minimum (see~\eqref{half} and~\eqref{sign-count}). Thus, denoting by~$J_r$ the number of clusters of size~$r$, we obtain
\begin{equation}
 \lim_{M\to\infty}\frac MN\E[J_r]=m\,\frac{c_r}2\,\frac12=\frac m4 c_r\qquad(r\ge1)\,.
\end{equation}
Since~$\sum_{r\ge1}c_r=1$ by~\eqref{catalan} and clusters of intermediate size make no contribution by~\eqref{small-mass}, we conclude as in~\eqref{rtp} that
\begin{equation}
 b=\frac m4\sum_{r\ge1}c_r=\frac m4,\qquad
 \frac b{m+b}=\frac{m/4}{m+m/4}=\frac15\,.
\end{equation}

\emph{The counterexample.} The idea of~\Cref{sec:x} is to allow a particle with unusually large self-propulsion to push in the same direction for an unusually long time. To do so while retaining the exact autocorrelation~\eqref{eq:moments}, we take~$G=a(x)\cos\phi$, where, between successive resampling times, the parameter~$x$ is constant and the angle rotates at speed~$\omega(x)$. We choose the amplitude~$a(x)$ large when~$\omega(x)$ and the resampling rate~$\lambda(x)$ are small. The mean value formula for holomorphic functions on the disk allows us to realize the identity
\begin{equation}
 \frac2\pi\int_0^\infty e^{-t\lambda(x)}\cos(t\omega(x))\,\frac{\dd x}{1+x^2}=e^{-t}
 \qquad(t\ge0)\,.
\end{equation}
The measure in the integral is the stationary law of~$x$ multiplied by~$a(x)^2/2$. By~\eqref{amplitude-tail},~$\Pb(a>M)\asymp M^{-62/15}$, which explains the choice~$N=\ceil{M^{62/15}}$ in~\Cref{thm:failure}. The largest amplitude is then of order~$M$ in expectation. We show in~\eqref{length-goal} that the mean pressure is also of order~$M$, and that almost all the length of the torus is accounted for by spacings near particles of large amplitude. This concentration of the length allows us to bound both the number of clusters and the displacement. In particular, we obtain, for fixed~$t>0$,
\begin{align}
 &\frac{\E[J]}N\lesssim M^{-50/49},\qquad
 \Pb(C_I\le KM)\le KM\frac{\E[J]}N\longrightarrow0\quad(K>0),\notag\\
 &\E[Z_M(t)^2]\lesssim_t M^{-2/45}\,.
\end{align}
We do not know the optimal exponents in these estimates. It is worth observing that the central limit theorem with which we began this subsection holds just as well in this example. Nevertheless, on the scale~$M$ the displacement of the tagged particle now converges to zero in mean square.

\Needspace{6\baselineskip}
\subsection*{Use of artificial intelligence}
OpenAI's Astra-6.3 was used extensively for this project. I set the research agenda and directed the work through feedback on the questions to pursue, the proofs and the exposition. Astra developed and checked arguments, drafted the manuscript and revised it several times following feedback from me. My contribution to the technical execution of this project was minimal.
\section{Stationary estimates and the tagged particle}\label{sec:stationary}
The following estimates fix the scales on which we pass to the limit in the equations of motion.
\begin{prop}[Stationary estimates]\label{lem:vp}
Under~\eqref{eq:moments}, there is a stationary solution for every $N$ and $\tau>0$. Under either additional hypothesis of~\Cref{thm:displacement}, along~\eqref{eq:regime} every choice of stationary solutions satisfies, for some $\pi(\ell)>0$ depending only on $u$ and $\ell$,
\begin{equation}\label{eq:vp}
 \frac{\E[p_I]}{\sqrt M}\longrightarrow \pi(\ell),\qquad
 M\E[V_I^2]\longrightarrow\ell\pi(\ell),\qquad
 \lim_{\delta\downarrow0}\limsup\Pb(p_I\le\delta\sqrt M)=0\,.
\end{equation}
In particular, $r_I\to0$ in probability. For every sequence of nonnegative integers~$k=o(M)$,
\begin{equation}\label{eq:window}
 \Pb\left(\min_{|j|\le k}p_{I+j}>0\right)\longrightarrow 1\,.
\end{equation}
\end{prop}

We prove the existence assertion of~\Cref{lem:vp} in~\Cref{sec:work}. The assertions concerning low pressures and the convergence of $r_I$ in probability follow from estimates on short intervals of ranks in~\Cref{sec:space}, once we know that $M\E[V_I^2]$ is bounded. We prove this bound in~\Cref{sec:space} under the regression hypothesis~\eqref{eq:predict} and in~\Cref{app:time} for bounded self-propulsions.

The proof of the two moment limits in~\eqref{eq:vp} occupies the remainder of this section. In passing to the limit in the equations of motion, we have to rule out loss of kinetic energy at large velocities and loss of mean spacing at large spacings. We do the former in~\Cref{sec:pressure} by truncating time averages of the velocity. For the latter, we compare the work identities on the ring with their counterparts on the line in~\Cref{sec:slope}. This comparison identifies the limit of $\E[p_I]/\sqrt M$. We obtain the limit of $M\E[V_I^2]$ in the last subsection, together with the convergence of the displacement of the tagged particle.

\subsection{Stationary solutions and work identities}\label{sec:work}

For a vector of particle variables, we denote its arithmetic mean by an overbar. Subtracting the center of mass and the equispaced configuration, we set
\begin{equation}
 Y_i=X_i-\bar X-\ell\left(i-\frac{N+1}{2}\right),\qquad
 g_i=G_i-\bar G,\qquad \mathcal U(Y)=\sum_{i=1}^N W(\ell+Y_{i+1}-Y_i)\,.
\end{equation}
Thus,~$Y$ is periodic in the index, $\sum_iY_i=0$, and~$r_i=\ell+Y_{i+1}-Y_i$. We use the Euclidean norm on~$\R^N$. Since~$\sum_i|Y_{i+1}-Y_i|\le 2N\ell$, we have~$|Y|\le 2\ell N^{3/2}$. By~\eqref{eq:model},
\begin{align}
 (\nabla_Y\mathcal U(Y))_i&=W'(r_{i-1})-W'(r_i)=p_i-p_{i-1}\,,\notag\\
 \dot{\bar X}&=u\bar G,\qquad \dot Y=ug-\nabla_Y\mathcal U(Y)\,.\label{eq:centered}
\end{align}

\emph{Existence and integrability.} On the open set of centered configurations with positive spacings, $\nabla_Y\mathcal U$ is locally Lipschitz. Along any solution, for almost every time,
\begin{equation}\label{eq:energy-diss}
 \frac{\dd}{\dd t}\mathcal U(Y)=u\nabla_Y\mathcal U(Y)\cdot g-|\nabla_Y\mathcal U(Y)|^2
 \le \frac{u^2}{2}|g|^2-\frac12|\nabla_Y\mathcal U(Y)|^2\,.
\end{equation}
Since $\E|g(t)|^2=N-1$, Fubini's theorem gives almost sure local integrability of $|g|^2$. Consequently, on the interval of existence and for $0\le s\le t$,
\begin{equation}
 \mathcal U(Y(t))+\frac12\int_s^t|\nabla_Y\mathcal U(Y(b))|^2\,\dd b
 \le\mathcal U(Y(s))+\frac{u^2}2\int_s^t|g(b)|^2\,\dd b .
\end{equation}
A spacing tending to zero would force the left side to diverge. Together with the bound on $Y$, this proves global forward existence from every interior initial condition.

To construct a stationary solution, we start with $Y(0)=0$ and stationary drives. We first obtain a bound on the time averages of the energy for this particular choice of initial condition. We shall return to the question of integrability for an arbitrary stationary solution when we derive the work identities. By convexity,
\begin{equation}\label{eq:convex-bound}
 \mathcal U(Y)\le\mathcal U(0)+\nabla_Y\mathcal U(Y)\cdot Y
 \le \mathcal U(0)+2\ell N^{3/2}|\nabla_Y\mathcal U(Y)|.
\end{equation}
Squaring and applying the integrated bound with $s=0$ yields
\begin{align}
 \frac1T\int_0^T\E[\mathcal U(Y(t))^2]\,\dd t
 &\le 2\mathcal U(0)^2+\frac{8\ell^2N^3}T\int_0^T\E|\nabla_Y\mathcal U(Y(t))|^2\,\dd t\notag\\
 &\le 2\mathcal U(0)^2+8\ell^2N^3\big(u^2(N-1)+2\mathcal U(0)/T\big).\label{eq:time-energy}
\end{align}
For fixed~$N$, the sublevels of~$\mathcal U$ are compact in the open set~$\mathcal D$ of centered configurations with positive spacings. Since the drive may have memory, we keep its entire path when taking time averages. Denote by~$F=(G_1,\ldots,G_N)$ the vector of drives, by~$\theta_tF=F(t+\cdot)$ its translate and by~$Y^{y,F}$ the solution starting from~$y$. On~$\mathcal D\times L^2_{\rm loc}(\R;\R^N)$, consider
\begin{equation}
 S_t(y,F)=(Y^{y,F}(t),\theta_t F),\qquad
 \lambda_T=\frac1T\int_0^T\operatorname{Law}(S_t(0,F))\,\dd t\,.
\end{equation}
The maps $S_t$, $t\ge0$, form a continuous semiflow. Indeed,~\eqref{eq:energy-diss} gives global existence for any locally square integrable drive. For two solutions, put $D=Y^{y,F}-Y^{z,H}$. As $D$ is centered, subtracting the mean of $F-H$ has no effect in the scalar product below. By convexity,
\begin{align}
 \frac12\frac{\dd}{\dd t}|D|^2
 &=uD\cdot(F-H)
 -D\cdot\big(\nabla_Y\mathcal U(Y^{y,F})-\nabla_Y\mathcal U(Y^{z,H})\big)\notag\\
 &\le u|D|\,|F-H|.
\end{align}
Dividing by $(|D|^2+\varepsilon^2)^{1/2}$, integrating and sending $\varepsilon\downarrow0$, we obtain
\begin{equation}
 |Y^{y,F}(t)-Y^{z,H}(t)|\le |y-z|+u\int_0^t |F(a)-H(a)|\,\dd a .
\end{equation}
Translations are continuous in~$L^2_{\rm loc}$. By~\eqref{eq:time-energy} and stationarity of the path marginal, the~$\lambda_T$ for~$T\ge1$ are tight on this Polish space. For bounded continuous~$f$, translating the time integral by~$s\ge0$ gives
\begin{equation}
 \left|\int(f\circ S_s-f)\,\dd\lambda_T\right|\le\frac{2s}{T}\|f\|_\infty\,.
\end{equation}
By Prokhorov's theorem, a subsequence converges weakly as~$T\to\infty$. The limit~$\lambda$ is invariant by the preceding bound (cf.~\cite[proof of Theorem~6.1]{Hairer}).

\emph{The past of the drives.}
We next verify the conditional independence in the definition of a stationary solution. There is a small point concerning our choice of path space. The past of the drives through time~$s$ is defined in terms of the values of~$F$, whereas restriction of an element of $L^2_{\rm loc}$ to $(-\infty,s]$ does not distinguish its value at~$s$.

Let $\mathcal A_s=\sigma(F(r):r\le s)$. We claim that, up to completion under the law of~$F$, this is the $\sigma$-field generated by the restriction of the $L^2_{\rm loc}$ path to $(-\infty,s]$. Indeed, for each fixed $r\le s$ and $h>0$, Jensen's inequality and~\eqref{eq:moments} give
\begin{align}
 \E\left|F(r)-\frac1h\int_{r-h}^r F(b)\,\dd b\right|^2
 &\le\frac1h\int_{r-h}^r\E|F(r)-F(b)|^2\,\dd b\notag\\
 &=\frac{2N}h\int_0^h(1-e^{-b/\tau})\,\dd b
 \le\frac{Nh}{\tau}.
\end{align}
Consequently, we recover $F(r)$ from the restriction for $r=s$ and for all rational $r<s$, and hence, by right continuity, for all $r\le s$. Conversely, the integrals of $F$ over bounded intervals with rational endpoints less than~$s$ determine the restriction. They are $\mathcal A_s$-measurable by approximation by Riemann sums, since the paths of~$F$ are right-continuous with left limits.

The marginal law of~$F$ is the same under each $\lambda_T$ and under $\lambda$. For bounded measurable~$K$ and bounded continuous~$\phi$, we have
\begin{equation}
 \int \phi(y)\big(K(F)-\E[K(F)\mid\mathcal A_0]\big)\,\dd\lambda_T(y,F)=0\,.
\end{equation}
Indeed, for each $t\ge0$, $Y^{0,F}(t)$ is measurable with respect to the past of $\theta_tF$ through zero, and $\theta_tF$ has the same law as~$F$. To pass to the limit, write $D(F)=K(F)-\E[K(F)\mid\mathcal A_0]$ and choose bounded continuous $D_j$ converging to~$D$ in $L^1$ of this common law. By weak convergence,
\begin{align}
 \left|\int\phi D\,\dd\lambda\right|
 &\le \|\phi\|_\infty\E|D-D_j|+
       \limsup_{T\to\infty}\left|\int\phi D_j\,\dd\lambda_T\right|\notag\\
 &\le 2\|\phi\|_\infty\E|D-D_j|\longrightarrow0
\end{align}
along this subsequence. Replacing $K$ by its product with a bounded random variable measurable with respect to the past and using that bounded continuous functions determine measures gives
\begin{equation}
 \E_\lambda[\phi(Y(0))K(F)\mid\mathcal A_0]
 =\E_\lambda[\phi(Y(0))\mid\mathcal A_0]\,\E[K(F)\mid\mathcal A_0].
\end{equation}

For each integer $n\ge1$, start the system at time $-n$ with law $\lambda$ for $(Y(-n),\theta_{-n}F)$. Invariance gives $(S_{n-m})_\#\lambda=\lambda$ for $n\ge m$, so restriction to $[-m,\infty)$ gives the same law as starting there. These consistent laws define a stationary extension.

Let $K_{-n}(F,\dd y)$ be the conditional law of $Y(-n)$ given $\mathcal A_{-n}$. The conditional independence just proved makes it also the conditional law given $F$. Thus, for $s\ge-n$ and bounded measurable $\Psi$,
\begin{align}
 \E\big[\Psi(Y|_{[-n,s]})\mid F\big]
 &=\int\Psi\big((Y^{y,\theta_{-n}F}(r+n))_{-n\le r\le s}\big)\,K_{-n}(F,\dd y)\notag\\
 &=\E\big[\Psi(Y|_{[-n,s]})\mid\mathcal A_s\big].
\end{align}
The integral is $\mathcal A_s$-measurable since the solution through $s$ uses the drives only through $s$. The segment $\sigma$-fields increase to the entire past of $Y$ through $s$, so the identity extends by the monotone class theorem. The lifts follow by integration of $\dot{\bar X}=u\bar G$.

For an arbitrary stationary solution, we now justify taking expectations in the work identities. Apply the chain rule to~$\chi_R(\mathcal U)$, where~$0\le\chi_R'\le1$ is continuous, compactly supported on~$[0,\infty)$ and increases to one as~$R\to\infty$. The gradient of~$\mathcal U$ is bounded wherever~$\chi_R'(\mathcal U)\ne0$. Thus, we may integrate in time and take expectations. By stationarity and~\eqref{eq:energy-diss},
\begin{align}
 0&=\frac1T\E[\chi_R(\mathcal U(Y(T)))-\chi_R(\mathcal U(Y(0)))]\notag\\
 &=\E\left[\chi_R'(\mathcal U)\big(u\nabla_Y\mathcal U\cdot g-|\nabla_Y\mathcal U|^2\big)\right]
 \le\frac12\E\left[\chi_R'(\mathcal U)\big(u^2|g|^2-|\nabla_Y\mathcal U|^2\big)\right]\,.
\end{align}
Rearranging and using~$\chi_R'\le1$, we find
\begin{equation}\label{eq:energy-int}
 \E[\chi_R'(\mathcal U)|\nabla_Y\mathcal U|^2]\le u^2\E[|g|^2]\,.
\end{equation}
By monotone convergence and~\eqref{eq:centered}, both~$\nabla_Y\mathcal U$ and~$\dot Y$ are square integrable. So is each pressure at fixed~$N$. Indeed, some spacing~$r_j$ is at least~$\ell$, whence
\begin{equation}
 \max_i p_i\le -W'(\ell)+\sum_i|p_i-p_{i-1}|
 \le -W'(\ell)+\sqrt N\,|\nabla_Y\mathcal U|\,.
\end{equation}

\emph{Work and time averages.} From now on, except where specified, $t$ denotes time in units of $\tau$. We abbreviate $X_i(\tau t)$ to $X_i(t)$ and similarly for the other variables. In particular, $V_i$ is still the physical velocity. We write $\nabla$ for the forward difference in rank, so that
\begin{equation}\label{rescale}
 \partial_tY_i=\tau(V_i-u\bar G),\qquad
 \partial_t r_i=\tau\nabla V_i,\qquad \tau=M^{3/2}.
\end{equation}
For random vectors, put
\begin{equation}
 \pair{H}{Z}=\frac1N\sum_i\E[H_i Z_i],\qquad
 \|Z\|_p^p=\frac1N\sum_i\E|Z_i|^p,\qquad v^2=\|V\|_2^2 .
\end{equation}
The norm $v$ here includes the center-of-mass motion. Indeed, summing the equations of motion over the file gives $\bar V=u\bar G$ pathwise, whence
\begin{align}
 \frac1N\sum_i\E[(V_i-u\bar G)^2]
 &= v^2-2u\E[\bar G\bar V]+u^2\E[\bar G^2]
 =v^2-\frac{u^2}{N}.\label{velocity-centered}
\end{align}

An omitted time argument denotes time zero. By~\eqref{eq:convex-bound} and~\eqref{eq:energy-int}, the integrated chain rules for $\mathcal U$ and $|Y|^2/2$ have integrable terms. Since both $\nabla_Y\mathcal U=uG-V$ and $Y$ are centered, the mean velocity drops out. By stationarity, for $s>0$,
\begin{align}
 0&=\frac{\E[\mathcal U(Y(s))-\mathcal U(Y(0))]}{Ns\tau}
 =\frac1s\int_0^s\pair{uG(t)-V(t)}{V(t)-u\bar G(t)}\,\dd t
 =u\pair{G}{V}-v^2,\notag\\
 0&=\frac{\E[|Y(s)|^2-|Y(0)|^2]}{2Ns\tau}
 =\pair{Y}{V}
 =u\pair{G}{Y}-\frac1N\E\sum_i p_i(Y_i-Y_{i+1}).
\end{align}
Here, we shifted the index in $\sum_iY_ip_{i-1}=\sum_iY_{i+1}p_i$. Since $Y_i-Y_{i+1}=\ell-r_i$, we have
\begin{equation}\label{base}
 v^2=u\pair{G}{V},\qquad
 u\pair{G}{Y}=\E[p_I(\ell-r_I)] .
\end{equation}
In particular, $v^2\le u\|G\|_2v=uv$, so $v\le u$. Neither identity uses regression.
For active Brownian particles, the vanishing mean work of the interaction forces is used in~\cite[Eqs.~(2)--(3)]{Schiltz} to compute the reduced kinetic temperature. Under~\eqref{eq:predict}, the time integral of the conditional mean free velocity in physical units is $\tau uG_i$. This is the active impulse multiplied by the mobility~\cite[Eqs.~(24)--(28)]{Fily}. Compare~\cite[Eqs.~(18)--(21)]{Akintunde} for the correlation with the displacement.

\emph{Correlations with earlier positions.}
For $s>0$, set
\begin{equation}
 U_s^\pm=\frac1s\int_0^s V(\pm t)\,\dd t,\qquad
 c_s=\frac1s\int_0^s e^{-t}\,\dd t=\frac{1-e^{-s}}s .
\end{equation}
Suppose for now that~\eqref{eq:predict} holds. The equation of motion makes $V_i(t)$ measurable with respect to the joint past $\mathcal F_t$, in persistence units. By stationarity, Fubini's theorem and~\eqref{eq:regress} in these units,
\begin{align}
 u\pair{G(0)}{U_s^-}
 &=u\pair{G(s)}{U_s^+}\notag\\
 &=\frac{u}{Ns}\int_0^s\sum_i
 \E\big[\E[G_i(s)\mid\mathcal F_t] V_i(t)\big]\,\dd t\notag\\
 &=\frac1s\int_0^s e^{-(s-t)}u\pair{G}{V}\,\dd t
 =c_s v^2 .\label{past-average}
\end{align}
For $0\le t\le s$, independence across ranks gives $\E[\bar G(s)\bar G(t)]=e^{t-s}/N$. Conditioning at zero, then integrating~\eqref{rescale} and using~\eqref{past-average}, we obtain
\begin{align}
 (1-e^{-s})u\pair{G}{Y}
 &=u\pair{G(s)}{Y(s)-Y(0)}\notag\\
 &=\tau s u\pair{G(s)}{U_s^+}
   -\tau u^2\int_0^s\E[\bar G(s)\bar G(t)]\,\dd t\notag\\
 &=\tau(1-e^{-s})(v^2-u^2/N).\label{past}
\end{align}
Dividing by $1-e^{-s}$ and using~\eqref{base} gives, under~\eqref{eq:predict},
\begin{equation}
 \ell\E[p_I]=\E[r_Ip_I]+u\pair{G}{Y}
 =\E[r_Ip_I]+\tau\big(v^2-u^2/N\big).\label{pressure-virial}
\end{equation}
Here, $p_i$ measures the force across one bond in units of velocity. Its mean thus admits a virial formula. The first term on the right is the contribution of the pair forces and the second that of the propulsion, with the center-of-mass motion removed. Compare the periodic pressure formula in~\cite[Eq.~(44)]{Winkler} for active Brownian particles.

\emph{The direction of time averaging.}
Return to a general drive. For $L>0$, put $D(s)=L(v^2-\pair{V}{U_s^\pm})$. The choice of sign is immaterial, since
\begin{equation}
 \pair{V(0)}{V(-t)}=\pair{V(t)}{V(0)}
 =v^2-\tfrac12\|V(t)-V(0)\|_2^2 .
\end{equation}
Integrating and applying Jensen's inequality, we obtain
\begin{equation}\label{work}
 D(s)=\frac{L}{2s}\int_0^s\|V(t)-V(0)\|_2^2\,\dd t,\qquad
 L\|V-U_s^\pm\|_2^2\le2D(s).
\end{equation}
The choice of sign does matter when we replace the velocity at time zero by the propulsion. Indeed,
\begin{equation}
 Y_i(\pm s)-Y_i(0)=\pm\tau s(U_s^\pm)_i
 \mp\tau u\int_0^s\bar G(\pm t)\,\dd t .
\end{equation}
The last term is independent of $i$ and $\sum_i(uG_i-V_i)=0$ by~\eqref{eq:centered}. Hence, by stationarity, convexity and~\eqref{base}, in that order,
\begin{align}
 0&=\frac1N\E[\mathcal U(Y(\pm s))-\mathcal U(Y(0))]\notag\\
 &\ge \pair{uG-V}{Y(\pm s)-Y(0)}
 =\pm\tau s\pair{uG-V}{U_s^\pm}\notag\\
 &=\pm\frac{\tau s}L\left(D(s)-Lu\pair{G}{V-U_s^\pm}\right).
\end{align}
Resolving the two signs gives
\begin{equation}\label{sign}
 Lu\pair{G}{V-U_s^-}\ \le\ D(s)\ \le\ Lu\pair{G}{V-U_s^+}.
\end{equation}
Under regression,~\eqref{past-average} evaluates the left side as $L(1-c_s)v^2$. To prove that time averaging has a small error, we need the \emph{upper} bound, which involves the forward average. We shall estimate it in~\Cref{app:time}.

\subsection{Velocity and pressure on short rank intervals}\label{sec:space}
In view of~\eqref{past-average} and~\eqref{sign}, we are led to estimate $\pair{G}{U_s^\pm}$. The advantage of averaging in time is that we can estimate the variation of $U_s^\pm$ in rank using only the first moment of the spacings. Indeed, writing $U=U_s^\pm$ and integrating the second equation in~\eqref{rescale}, we obtain
\begin{equation}
 \pm s\tau\nabla U_i=r_i(\pm s)-r_i(0).
\end{equation}
Since the $r_i$ are positive and sum to $N\ell$ at every time, we have, by stationarity and Jensen's inequality,
\begin{equation}\label{rank-average}
 \|\nabla U\|_1\le\frac{\|r(\pm s)\|_1+\|r(0)\|_1}{s\tau}
 =\frac{2\ell}{s\tau},\qquad
 \|U\|_2\le v .
\end{equation}
Suppose we partition the file into deterministic intervals of at least $m$ ranks and replace $G$ on each interval by its mean. By independence, the second moment of each mean is at most $1/m$. Thus, by Cauchy--Schwarz and the second estimate in~\eqref{rank-average}, the resulting pairing is at most $v/\sqrt m$ in absolute value. To estimate the error, we successively bisect the intervals. At each bisection, the difference between the new and old means sums to zero on the original interval. We can therefore subtract from $U$ its mean on this interval and use the first estimate in~\eqref{rank-average}.

Throughout the spatial and random walk estimates, we assume $\E[G(0)^4]<\infty$, as is the case under either hypothesis of~\Cref{thm:displacement} and in the example of~\Cref{sec:x}.

We use Rosenthal's inequality~\cite[Theorem~3]{Ros} for independent centered $H_i$ with $\E H_i^2\le Ct$ and $\|H_i\|_{L^p}\le B_p$, $p>2$. The partial sums form a martingale in rank, so Doob's inequality followed by Rosenthal's inequality gives
\begin{align}
 \left\|\max_{k\le j}\left|\sum_{i=1}^kH_i\right|\right\|_{L^p}
 &\le\frac p{p-1}\left\|\sum_{i=1}^jH_i\right\|_{L^p}\notag\\
 &\le C_p\left[\left(\sum_{i=1}^j\E H_i^2\right)^{1/2}
       +\left(\sum_{i=1}^j\E|H_i|^p\right)^{1/p}\right]
 \le C'_p\big(\sqrt{jt}+j^{1/p}B_p\big).\label{mom}
\end{align}

\emph{Decomposition in rank.}
Partition a deterministic interval of length at least $m$ into blocks of lengths in $[m,2m]$. Successively bisect each block into intervals whose lengths differ by at most one, stopping at singletons. Let $\mathcal B_r(i)$ denote the block containing $i$ at depth $r$, retaining a singleton at all later depths, and put $H_{\mathcal B}=|\mathcal B|^{-1}\sum_{j\in\mathcal B}H_j$. We have the finite expansion
\begin{equation}
 H_i=H_{\mathcal B_0(i)}
       +\sum_{r\ge1}\big(H_{\mathcal B_r(i)}-H_{\mathcal B_{r-1}(i)}\big).
\end{equation}
At a depth where the nonsingleton parents have lengths comparable with $j$, both child lengths are comparable with $j$ as well. Applying~\eqref{mom} to each of the two means bounds the $L^p$ norm of their difference (child minus parent) by
\begin{equation}\label{child}
 C_p\left(\sqrt{t/j}+ B_p j^{-1+1/p}\right).
\end{equation}
There are a bounded number of levels in each dyadic length range. We shall also need the estimate when we retain only some of the original intervals, chosen after observing the drives. The point is that each parent in the bisection is then either retained or discarded in its entirety.

\begin{lemma}\label{lspatial}
Suppose the $H_i$ are independent, centered, with $\sup_i\E|H_i|^4\le C$. Let $\mathcal I$ be a fixed family of disjoint rank intervals of lengths at least $m$ and $E$ a random union of members of $\mathcal I$. Put
\begin{equation}
 d=\|Z\|_2,\qquad b=\frac1N\E\sum_{\substack{J\in\mathcal I\\J\subset E}}\ \sum_{i,i+1\in J}|\nabla Z_i|.
\end{equation}
Then
\begin{equation}\label{spatial}
 |\pair{\one_E H}{Z}|\le C(d/\sqrt m+b\sqrt m).
\end{equation}
\end{lemma}
\begin{proof}
Use the preceding partitions of all the original intervals, independently of the choice of $E$. Write $H_i^0=H_i\one_{\{|H_i|\le\sqrt m\}}-\E[H_i\one_{\{|H_i|\le\sqrt m\}}]$. Then
\begin{align}
 \E|H_i-H_i^0|^2
 &\le\E[H_i^2\one_{\{|H_i|>\sqrt m\}}]\le m^{-1}\E|H_i|^4,\notag\\
 \E|H_i^0|^8
 &\le 2^8\E[|H_i|^8\one_{\{|H_i|\le\sqrt m\}}]\le C m^2.
\end{align}
The discarded part therefore contributes at most $Cd/\sqrt m$ by Cauchy--Schwarz. For the coarsest means, independence gives $\E|H^0_{\mathcal B_0(i)}|^2\le C/|\mathcal B_0(i)|\le C/m$, so their contribution has the same bound.

Fix a depth and let $f_i$ be the difference between the child and parent means of $H^0$ at rank~$i$. On each parent $\mathcal B$, we have $\sum_{i\in\mathcal B}f_i=0$, whence
\begin{align}
 \sum_{i\in\mathcal B}\one_E(i)f_i Z_i
 &=\one_{\{\mathcal B\subset E\}}\sum_{i\in\mathcal B} f_i(Z_i-\bar Z_{\mathcal B}),\qquad
 |Z_i-\bar Z_{\mathcal B}|\le\sum_{l,l+1\in\mathcal B}|\nabla Z_l| .
\end{align}
Thus, putting $Z_i'=\one_E(i)(Z_i-\bar Z_{\mathcal B})$ on each such parent and $Z_i'=0$ elsewhere, we have $\pair{\one_E f}{Z}=\pair{f}{Z'}$. In particular, we may use~\eqref{child} for $f$ without conditioning on $\{\mathcal B\subset E\}$. For parents of length comparable with $j$, the preceding bound and orthogonal projection onto constants on each parent give
\begin{align}
 \|Z'\|_1&\le \frac1N\E\sum_{\mathcal B\subset E}|\mathcal B|
           \sum_{l,l+1\in\mathcal B}|\nabla Z_l|\le Cjb,\qquad
 \|Z'\|_2^2\le \frac1N\E\sum_{i\in E}|Z_i|^2\le d^2 .
\end{align}
By H\"older's inequality and~\eqref{child} with $B_8=Cm^{1/4}$,
\begin{align}
 |\pair{f}{Z'}|&\le\|f\|_8\|Z'\|_1^{3/4}\|Z'\|_2^{1/4}
 \le C(j^{-1/2}+m^{1/4}j^{-7/8})(jb)^{3/4}d^{1/4}\notag\\
 &= C(b\sqrt m)^{3/4}(d/\sqrt m)^{1/4}
        ((j/m)^{1/4}+j^{-1/8}).
\end{align}
Summing over dyadic $j$ from $1$ to $2m$ gives a bounded factor, since the first power increases geometrically and the second decreases geometrically. Consequently,
\begin{align}
 |\pair{\one_E H}{Z}|
 &\le C d/\sqrt m+C(b\sqrt m)^{3/4}(d/\sqrt m)^{1/4}
 \le C(d/\sqrt m+b\sqrt m).
\end{align}
This proves~\eqref{spatial}.
\end{proof}
\emph{A first estimate of the velocity.}
Taking $H=G$, $Z=U_s^\pm$, $m=\floor M$ and $E$ the whole file in~\Cref{lspatial}, we obtain from~\eqref{rank-average}, with $U=U_s^\pm$,
\begin{align}
 |\pair{G}{U}|&\le C\left(\frac v{\sqrt m}+\frac{\sqrt m}{s\tau}\right)
 \le C\left(\frac v{\sqrt M}+\frac1{sM}\right).\label{spacetime}
\end{align}
Under regression, take $s=1$ and the backward average. Equations~\eqref{past-average} and~\eqref{spacetime} give
\begin{equation}
 c_1 Mv^2=uM\pair{G}{U_1^-}\le C(\sqrt M v+1)
 \le \tfrac12 c_1 Mv^2+C,
\end{equation}
where $c_1=1-e^{-1}$. Hence, $Mv^2\le C$. Since $p(r)\le C r^{-13}$, we have $rp(r)=\big(rp(r)^{1/13}\big)p(r)^{12/13}\le C p(r)^{12/13}$. By~\eqref{base},~\eqref{past} and Jensen's inequality,
\begin{align}
 \ell\E p_I
 &=\tau(v^2-u^2/N)+\E[p_I r_I]\notag\\
 &\le C\sqrt M+C(\E p_I)^{12/13}
 \le C\sqrt M+\tfrac\ell2\E p_I+C.
\end{align}
In particular, $\E p_I\le C\sqrt M$.

Without regression, we still have convergence of $v$ to zero. Indeed, shifting the time increment to the drive and using~\eqref{eq:moments}, we obtain
\begin{align}
 |\pair{G}{V-U_s^+}|
 &=\left|\frac1s\int_0^s\pair{G(0)-G(-t)}{V(0)}\,\dd t\right|\notag\\
 &\le \frac v{s}\int_0^s \sqrt{2(1-e^{-t})}\,\dd t\le Cv\sqrt s.
\end{align}
Thus, $v^2\le C(v\sqrt s+v/\sqrt M+1/(sM))$ by~\eqref{base} and~\eqref{spacetime}. Using $v\le u$ and sending first $M\to\infty$ and then $s\downarrow0$ proves the claim. The rate needed for bounded drives will follow from the forward work inequality in~Appendix~\ref{sec:bounded}.

\subsubsection{An estimate for approximation errors}\label{sec:clip}
We shall need to estimate the error in pairing $\xi^M=\sqrt M G$ with a truncated velocity average. For instance, if $U=\sqrt M U_s^+$ and $\Pi_K$ denotes projection onto $[-K,K]$, then, provided $Mv^2\le C$,
\begin{equation}
 \|U-\Pi_K(U)\|_1\le K^{-1}\|U\|_2^2\le C/K,\qquad
 \|U-\Pi_K(U)\|_2\le C.
\end{equation}
A direct application of Cauchy--Schwarz to $\pair{\xi^M}{U-\Pi_K(U)}$ costs us a factor of $\sqrt M$, and we do not yet know that $\|U-\Pi_K(U)\|_2\to0$ as $K\to\infty$ uniformly in~$M$. Indeed, the purpose of the truncation is to prove uniform integrability of $MV_I^2$. We shall use the smallness of the first moment together with the bound on the variation in rank in~\eqref{rank-average}.

More generally, suppose $\|Z\|_2\le C$, $\|Z\|_1\le a\le b$ and $M\|\nabla Z\|_1\le b$. We truncate the drive separately. For $1\le K\le\sqrt M$, put $G^K=G\one_{\{|G|\le K\}}$. We claim that
\begin{equation}\label{clip}
 \left|\pair{\sqrt M(G^K-\E G^K)}{Z}\right|
 \le C\left(a^{1/4} b^{1/2}+(K/\sqrt M)^{1/2} b^{3/4}\right).
\end{equation}
Suppose $a>0$, the case $a=0$ being immediate. We use the decomposition in the proof of~\Cref{lspatial} with $m=\floor M$, retaining every block. For parents of length comparable with $j$, the centered truncation of the drive and the difference $Z'$ from the parent mean satisfy
\begin{align}
 B_8&\le 2(\E|G^K|^8)^{1/8}\le 2(K^4\E|G|^4)^{1/8}\le C\sqrt K,\notag\\
 \|Z'\|_2&\le\|Z\|_2\le C,\qquad
 \|Z'\|_1\le\min(2\|Z\|_1,Cj\|\nabla Z\|_1)\le C\min(a,bj/M).
\end{align}
The same bounds hold for $Z$ itself at the coarsest level, since $j\asymp M$ there and $a\le b$. By~\eqref{child} and $\|Z'\|_{8/7}\le\|Z'\|_1^{3/4}\|Z'\|_2^{1/4}$, summing over dyadic lengths $j$ gives
\begin{align}
 &\left|\pair{\sqrt M(G^K-\E G^K)}{Z}\right|
 \le C\sqrt M\sum_j\big(j^{-1/2}+\sqrt K j^{-7/8}\big)\min(a,bj/M)^{3/4}\notag\\
 &\quad\le Cb^{3/4}\sum_{j\le aM/b}(j/M)^{1/4}
 +Ca^{3/4}\sum_{j>aM/b}(M/j)^{1/2}
 +C(K/\sqrt M)^{1/2}b^{3/4}\sum_j j^{-1/8}\notag\\
 &\quad\le C\big(b^{3/4}(a/b)^{1/4}+a^{3/4}(b/a)^{1/2}+(K/\sqrt M)^{1/2}b^{3/4}\big).
\end{align}
In the first two sums, we split at $j=aM/b$, while in the last we used $\min(a,bj/M)\le bj/M$ for every $j$. Since $b^{3/4}(a/b)^{1/4}=a^{3/4}(b/a)^{1/2}=a^{1/4}b^{1/2}$, this proves~\eqref{clip}.

For $K=\delta\sqrt M$, $0<\delta<1$, Cauchy--Schwarz bounds the squared error from restoring the centered tail by
\begin{equation}\label{centered-tail}
 \|Z\|_2^2 M\E[G^2\one_{\{|G|>\delta\sqrt M\}}]
 \le C\delta^{-2}\E[G^4\one_{\{|G|>\delta\sqrt M\}}]\to0 .
\end{equation}
At fixed $b$, this gives
\begin{equation}
 \limsup_M|\pair{\xi^M}{Z}|
 \le C\big((\limsup_M a)^{1/4}b^{1/2}+\delta^{1/2}b^{3/4}\big)
 \xrightarrow{\delta\downarrow0} C(\limsup_M a)^{1/4}b^{1/2}.
 \label{clip-full}
\end{equation}
\subsubsection{A random walk estimate}\label{sec:walk}
Let $S_j$ be the sum of the first $j$ independent copies of $G(0)$ or of $-G(0)$, with the same choice of sign throughout the walk. We use only that the increments are centered, have variance one and have finite fourth moment. As we shall see in~\Cref{sec:count}, an open bond constrains the partial sums on both sides of the bond. We shall need the following estimate for each of the two walks. For $y,C_0\ge0$, $\theta>0$ and $1\le d\le n$,
\begin{equation}\label{survive}
 \Pb\left(S_j\ge-y-C_0\sqrt j(j/n)^\theta,\ 1\le j\le d\right)
 \le C_{\theta,C_0}\frac{1+y}{\sqrt d}.
\end{equation}
Compare Pemantle and Peres~\cite[Theorem~3.2(II)]{PP} for a fixed increasing boundary magnitude. Here, the boundary depends on~$n$ and we need a bound uniform in $d\le n$. In~Appendix~\ref{sec:bounded}, we shall also need to omit some of the conditions on the walk.

\emph{A recursion.}
For dyadic $m$, we either impose no condition on the block $(m,2m]$ or require the event
\begin{equation}
 E_m=\left\{\min_{m<j\le 2m} S_j\ge-b_m\sqrt m\right\}.
\end{equation}
For a deterministic choice of the blocks on which we impose a condition, let $A_m$ be the intersection of the conditions through time~$m$. To obtain the factor $d^{-1/2}$ in~\eqref{survive}, we shall estimate $\sqrt m\,\Pb(A_m)$ together with the contribution from paths for which $S_m$ is large and positive. Accordingly, put
\begin{equation}
 a_m=\E[(S_m)_+\one_{A_m}],\qquad q_m=\sqrt m\,\Pb(A_m).
\end{equation}
Suppose that we impose $E_m$ on $(m,2m]$. We claim that for $0\le b_m\le b_*$ with $b_*>0$ sufficiently small and $m$ sufficiently large,
\begin{equation}\label{recur}
 a_{2m}\le a_m+C(b_m+m^{-1/4})q_m,\qquad
 q_{2m}\le\rho_* q_m+Ca_m,\quad \rho_*<1 .
\end{equation}
To prove the first estimate, let $\widetilde S_j=(S_m\vee(-b_m\sqrt m))+S_j-S_m$ for $m\le j\le2m$. Stop this walk the first time it falls below $-b_m\sqrt m$, or at $2m$ if it has not done so earlier. Write $\zeta$ for the stopping time. On $E_m$, the raised walk survives, and on every path the amount it can overshoot is bounded by the largest absolute increment. Thus,
\begin{align}
 (S_{2m})_+\one_{E_m}&\le(\widetilde S_\zeta)_+,\qquad
 (\widetilde S_\zeta)_-\le b_m\sqrt m+\max_{1\le i\le m}|S_{m+i}-S_{m+i-1}|.
\end{align}
Optional stopping conditional on the first $m$ increments and independence of the next $m$ give
\begin{align}
 a_{2m}
 &\le \E[\one_{A_m}\widetilde S_\zeta]
     +\E[\one_{A_m}(\widetilde S_\zeta)_-]\notag\\
 &\le a_m+\Pb(A_m)\left(b_m\sqrt m+
        \left(\sum_{i=1}^m\E|S_{m+i}-S_{m+i-1}|^4\right)^{1/4}\right)\notag\\
 &\le a_m+C(b_m+m^{-1/4})q_m .
\end{align}
For the second estimate, if $S_m<b_*\sqrt m$, the endpoint condition on $E_m$ requires $S_{2m}-S_m\ge-2b_*\sqrt m$. Write $\Phi$ for the standard normal distribution function. Choose $\rho_*\in(1/\sqrt2,1)$, then $b_*>0$ so that $\Phi(2b_*)<\rho_*/\sqrt2$. By the Berry--Esseen inequality~\cite[(1)]{BE}, for all large $m$,
\begin{equation}
 \Pb(S_{2m}-S_m\ge-2b_*\sqrt m)
 \le\Phi(2b_*)+C m^{-1/2}\le\rho_*/\sqrt2 .
\end{equation}
We use left limits of distribution functions here to allow for atoms. Splitting according to the height at time $m$ therefore gives
\begin{align}
 \Pb(A_{2m})
 &\le \Pb(A_m)\Pb(S_{2m}-S_m\ge-2b_*\sqrt m)
       +\Pb(A_m,\ S_m\ge b_*\sqrt m)\notag\\
 &\le \frac{\rho_*}{\sqrt2}\Pb(A_m)+\frac{a_m}{b_*\sqrt m}.
\end{align}
Multiplying by $\sqrt{2m}$ proves~\eqref{recur}. On an omitted block, $q_{2m}=\sqrt2q_m$ and
$a_{2m}\le a_m+\Pb(A_m)\E|S_{2m}-S_m|\le a_m+q_m$.

We use one recursion for both choices of boundary below. Put $R_m=\max(a_m,\eta q_m)$ with $0<\eta\le1$ so small that $\rho_*+C\eta\le1$. On a block on which we impose $E_m$,~\eqref{recur} gives
\begin{align}
 \eta q_{2m}&\le(\rho_*+C\eta)R_m\le R_m,\qquad
 R_{2m}\le\big(1+C_\eta(b_m+m^{-1/4})\big)R_m.\label{walk-growth}
\end{align}
On an omitted block, $R_{2m}\le C_\eta R_m$ by the preceding bounds.

\emph{A moving boundary.}
To prove~\eqref{survive}, let $E$ denote the event on its left-hand side. Start at the first dyadic $m_0\ge C(1+y)^2$, with $C$ large enough that $y/\sqrt{m_0}\le b_*/2$ and~\eqref{recur} applies. For $m_0\le m$ and $2m\le d$, put
\begin{equation}
 b_m=y/\sqrt m+C_0\sqrt2(2m/n)^\theta .
\end{equation}
For $m<j\le2m$, we have $\sqrt j(j/n)^\theta\le\sqrt{2m}(2m/n)^\theta$, so $E\subseteq E_m$. We omit the final blocks for which $C_0\sqrt2(2m/n)^\theta>b_*/2$. Since $d\le n$, there are at most $C_{\theta,C_0}$ such blocks. Suppose $m_0\le d$ and let $m$ be the last dyadic endpoint at most~$d$. We have $R_{m_0}\le\sqrt{m_0}$ by Cauchy--Schwarz. Iterating~\eqref{walk-growth} and using $R_{2l}\le C_\eta R_l$ on each omitted block, we obtain
\begin{align}
 R_m&\le C_{\theta,C_0}\sqrt{m_0}
 \exp\left(C_\eta\sum_{\substack{m_0\le l<m\\ l\ {\rm dyadic}}}(b_l+l^{-1/4})\right)\notag\\
 &\le C_{\theta,C_0}\sqrt{m_0}
 \exp\left(C_{\eta,\theta}\big(y/\sqrt{m_0}+C_0(m/n)^\theta+m_0^{-1/4}\big)\right)
 \le C'_{\theta,C_0}(1+y).
\end{align}
Since $E\subseteq A_m$ and $d/2<m\le d$, it follows that
\begin{equation}
 \Pb(E)\le\Pb(A_m)=\frac{q_m}{\sqrt m}
 \le\frac{R_m}{\eta\sqrt m}\le C_{\theta,C_0}\frac{1+y}{\sqrt d}.
\end{equation}
We also obtain, by independence of $S_d-S_m$ and $A_m$,
\begin{equation}
 \E[(S_d)_+\one_E]\le a_m+\Pb(A_m)\E|S_d-S_m|
 \le a_m+\Pb(A_m)\sqrt{d-m}\le C_{\theta,C_0}(1+y).
\end{equation}
If $d<m_0$, the two estimates follow from $\Pb(E)\le1$ and $\E|S_d|\le\sqrt d$, respectively, since $\sqrt{m_0}\le C(1+y)$.

\emph{Allowing failures.}
In~Appendix~\ref{sec:bounded}, we shall reveal the drive paths in a neighborhood of each of several possible openings in order to determine which ranks are marked. This fixes an initial segment of each of the walks starting at these bonds. Suppose now that the increments are bounded, and fix the first $l$ arbitrarily subject to the same bound. Take $b_m=b$ and let $F_d$ count the dyadic $m$ with $2m\le d$ for which $E_m$ fails. For each $\epsilon>0$, sufficiently small $b>0$ and sufficiently large $q$ give
\begin{equation}\label{soft}
 \E e^{-qF_d}\le C_\epsilon(1+l)(1+d)^{-1/2+\epsilon}.
\end{equation}
Indeed, take $m_0\asymp(1+l)^2$ dyadic and sufficiently large that~\eqref{recur} applies and $1+C_\eta(b+m_0^{-1/4})\le 2^{\epsilon/2}$. We have $a_{m_0}\le Cl+\sqrt{m_0-l}$ and $q_{m_0}=\sqrt{m_0}$. For $d\ge m_0$, let $m=2^r m_0$ be the last such endpoint at most~$d$. For each dyadic $j$ with $m_0\le j<m$, omit the condition $E_j$ with probability $e^{-q}$, independently of the walk and of the other omissions. Given the walk, $A_m$ occurs if and only if we omit every condition in this range that fails. Since $F_d$ also counts failures before $m_0$,
\begin{align}
 \E e^{-qF_d}
 &\le \E_{\rm omissions}\Pb(A_m)
 \le\frac{\E_{\rm omissions}R_m}{\eta\sqrt m}\notag\\
 &\le \frac{C(1+l)}{\sqrt m}
       \big((1-e^{-q})2^{\epsilon/2}+e^{-q}C_\eta\big)^r
 \le \frac{C(1+l)}{\sqrt m}2^{r\epsilon}.
\end{align}
Here, we used~\eqref{walk-growth} conditional on the previous omissions and chose $q$ to make the factor at most $2^\epsilon$. Since $m\le d<2m$ and $2^r\le d$, this proves~\eqref{soft}. For $d<m_0$, its right side dominates one after enlarging $C_\epsilon$.
\subsubsection{Low pressures and open bonds}\label{sec:count}
Assume, in addition to the hypotheses on the law at a fixed time in~\Cref{sec:walk}, that $Lv^2\le C$, $L\to\infty$ and $N/L\to\infty$. We shall eventually take $L=M$ in the proof of~\Cref{lem:vp}, but for the moment we impose no relation between $L$ and $\tau$.

\emph{The pressure at a uniformly chosen bond.}
For an initial bond $i$, let $S_j=\sum_{l=1}^jG_{i+l}$. Summing~\eqref{eq:model}, we obtain
\begin{equation}
 uS_j=p_{i+j}-p_i+\sum_{l=1}^j V_{i+l}
 \ge-p_i-\sum_{l=1}^j|V_{i+l}|.
 \label{walk-open}
\end{equation}
In the other direction, the increments are $-G_{i-l+1},-V_{i-l+1}$ and the outer pressure is $p_{i-j}$.

Let $L^{-1/2}\le\delta\le1$ and set $h=\floor{\delta L}$. We apply~\eqref{walk-open} with $i=I$. Since $I$ is uniform and independent of the system,
\begin{equation}
 \E\sum_{l=1}^h |V_{I+l}|=h\E|V_I|\le hv\le C\delta\sqrt L,\qquad
 \big(\E S_h^2\big)^{1/2}=\sqrt h\asymp\delta^{1/2}\sqrt L .
\end{equation}
We choose $\delta^{3/4}\sqrt L$ between these two scales. If $p_I\le\delta\sqrt L$ and $\sum_{l=1}^h|V_{I+l}|\le\delta^{3/4}\sqrt L$, then $uS_j\ge-(\delta+\delta^{3/4})\sqrt L$ for every $1\le j\le h$. Consequently, by Markov's inequality and~\eqref{survive} with $C_0=0$,
\begin{align}
 \Pb(p_I\le\delta\sqrt L)
 &\le \Pb\left(\sum_{l=1}^h|V_{I+l}|>\delta^{3/4}\sqrt L\right)
    +\Pb\left(\min_{1\le j\le h}uS_j\ge-(\delta+\delta^{3/4})\sqrt L\right)\notag\\
 &\le\frac{hv}{\delta^{3/4}\sqrt L}
    +\frac{C(1+(\delta+\delta^{3/4})\sqrt L)}{\sqrt h}
 \le C'\delta^{1/4}.\label{low}
\end{align}
In applying~\eqref{survive}, we used the unconditional law of the walk. The last inequality follows from $h\asymp\delta L$ and $\delta\sqrt L\ge1$.

We deduce two estimates which we shall use in~\Cref{app:time}, namely,
\begin{align}
 \|\min(r,r_c)\|_2&\le C L^{-\gamma_0},\notag\\
 \Pb(\text{open bond within }d\text{ of }I)&\le C(d/L)^{\gamma_0},\qquad
 \gamma_0=1/64,\quad 1\le d\le L .\label{coarse}
\end{align}
Indeed, taking $\delta=L^{-1/4}$ in~\eqref{low} and using $p(r)\le Cr^{-13}$ on $\{p_I>L^{1/4}\}$, we find
\begin{equation}
 \E[\min(r_I,r_c)^2]
 \le r_c^2\Pb(p_I\le L^{1/4})+C L^{-1/26}
 \le C(L^{-1/16}+L^{-1/26}).
\end{equation}
For the second estimate, apply~\eqref{walk-open} in both directions and use Doob's inequality to obtain
\begin{align}
 \E\max_{|j|\le d}|p_{I+j}-p_I|
 &\le u\E\max_{1\le j\le d}\left|\sum_{l=1}^j G_{I+l}\right|
 +u\E\max_{1\le j\le d}\left|\sum_{l=1}^j G_{I-l+1}\right|+2dv\notag\\
 &\le C\sqrt d+2dv\le C'\sqrt d .
\end{align}
If $p_{I+j}=0$ for some $|j|\le d$, then $\max_{|j|\le d}|p_{I+j}-p_I|\ge p_I$. Thus, with $\delta=(d/L)^{1/4}$, we have
\begin{align}
 \Pb\left(\min_{|j|\le d}p_{I+j}=0\right)
 &\le\Pb(p_I\le\delta\sqrt L)
   +\frac1{\delta\sqrt L}\E\max_{|j|\le d}|p_{I+j}-p_I|\notag\\
 &\le C\left((d/L)^{1/16}+(d/L)^{1/4}\right).
\end{align}
This proves~\eqref{coarse} with the stated common exponent.

In particular, once we know that $Mv^2\le C$, we may take $L=M$ in~\eqref{low} and~\eqref{coarse}. Taking the upper limit as $M\to\infty$ in~\eqref{low} and then sending $\delta\downarrow0$ proves the last assertion of~\eqref{eq:vp}. The two estimates in~\eqref{coarse} give $r_I\to0$ in probability and~\eqref{eq:window}, respectively.

\emph{Counting possible locations of open bonds.}
We next estimate the number of open bonds. We would like to use~\eqref{walk-open} with $p_i=0$. There are two difficulties in doing so. The location of an open bond depends on the drives, and we have only a second moment bound for the velocities. We first count all the locations allowed by~\eqref{walk-open} if $\sum_{l=1}^j|V_{i+l}|$ and $\sum_{l=1}^j|V_{i-l+1}|$ are sufficiently small.

Fix $\theta>0$. We call a bond a candidate on scale $d\le L$ if, in both orientations,
\begin{equation}
 S_j\ge-\sqrt j(j/L)^\theta,\qquad 1\le j\le\floor{d/2}.
\end{equation}
Let $C_d$ be the number of candidates in a deterministic interval of $d$ bonds. We claim that $\E C_d^p\le C_{p,\theta}$ for every positive integer~$p$, uniformly in the interval and $1\le d\le L$.

Fix bonds $i_1<\cdots<i_r$ in this interval. Write $A_m^\pm$ for the events that the two respective walks satisfy the candidate condition through step~$m$. To the left of $i_1$ and to the right of $i_r$, we use all $\floor{d/2}$ steps. In a gap $j=i_{a+1}-i_a$, we use for the moment only the first $\floor{j/3}$ steps from each end. The two walks in each pair then have disjoint increments, so by~\eqref{survive},
\begin{equation}
 \Pb(A_m^-)\Pb(A_m^+)\le\frac{C}{1+m}
 \le\begin{cases} C'/d & m=\floor{d/2}\quad\text{on the exterior},\\
 C'/j & m=\floor{j/3}\quad\text{between locations} .
 \end{cases}
\end{equation}
Summing the bound $C'/j$ over $1\le j<d$ would cost us a factor of order $\log d$ for each gap. To see why we reserved the middle third, suppose $j\le d/2$. At step~$j$, the two inequalities for the partial sums from opposite ends of the gap involve the same sum with opposite signs. Together, they imply
\begin{equation}
 \left|\sum_{l=i_a+1}^{i_{a+1}}G_l\right|\le\sqrt j(j/L)^\theta .
\end{equation}
Given the outer thirds, this confines the independent sum on the middle third to an interval of length $2\sqrt j(j/L)^\theta$. For a sum of $b$ increments, the Berry--Esseen inequality gives
\begin{equation}
 \sup_y\Pb(y\le S_b\le y+h)
 \le\sup_y\left(\Phi((y+h)/\sqrt b)-\Phi(y/\sqrt b)\right)+C b^{-1/2}
 \le C(1+h)b^{-1/2}.
\end{equation}
Since $b=j-2\floor{j/3}\ge j/3$, the probability that both $A_{\floor{j/3}}^-$ and $A_{\floor{j/3}}^+$ occur and the full sum satisfies the preceding bound is at most
\begin{equation}\label{gap}
 \frac Cj\,\frac{1+2\sqrt j(j/L)^\theta}{\sqrt j}
 \le C'\left(\frac1{j^{3/2}}+\frac{j^{\theta-1}}{L^\theta}\right).
\end{equation}
For $d/2<j<d$, we keep the bound $C'/j$, since $\sum_{d/2<j<d}j^{-1}\le C$. Although the two walks from opposite ends of a gap may use some of the same increments, the conditions we have retained in distinct gaps involve disjoint increments. The same holds for the two exterior walks and the gaps once $N>3d$. Summing first over the $d$ possible values of $i_1$ and bounding the sum over each successive gap separately, we obtain for $r\ge1$,
\begin{align}
 \E\binom{C_d}{r}
 &\le d\,\frac Cd\left[
 C\sum_{j=1}^d\left(\frac{j^{\theta-1}}{L^\theta}
              +\frac1{j^{3/2}}+\frac{\one_{\{j>d/2\}}}{j}\right)
                      \right]^{r-1}
 \le C_{r,\theta}.\label{candidate-moments}
\end{align}
Here, we used $L^{-\theta}\sum_{j=1}^d j^{\theta-1}\le C_\theta(d/L)^\theta\le C_\theta$. Expanding $C_d^p$ according to the number of distinct indices proves the claim.

\emph{Counting open bonds.}
At each open bond $b$, we test, in order of increasing $j$, whether
\begin{equation}\label{vtest}
 \max\left\{\sum_{i=b+1}^{b+j}|V_i|,\ \sum_{i=b-j+1}^{b}|V_i|\right\}
 \le u\sqrt j\left(\frac jL\right)^\theta.
\end{equation}
Suppose that the first failure of~\eqref{vtest} occurs at $d/2<j\le d$, where $d$ is dyadic. Since $p_b=0$ and~\eqref{vtest} holds through step $\floor{d/2}$, it follows from~\eqref{walk-open} that $b$ is a candidate on scale~$d$.

Choose an interval of $d$ bonds uniformly and independently of the system. Let $J_d^{\rm fail}$ count the open bonds in this interval at which the first failure occurs at some $d/2<j\le d$, and put $P_d=\Pb(J_d^{\rm fail}>0)$. Each bond belongs to the interval with probability $d/N$. Consequently, by H\"older's inequality and~\eqref{candidate-moments}, for every integer $p>1$,
\begin{align}
 L\Pb\left(p_I=0,\ \text{first failure at some }d/2<j\le d\right)
 &=\frac Ld\E J_d^{\rm fail}\notag\\
 &\le\frac Ld\E\left[C_d\one_{\{J_d^{\rm fail}>0\}}\right]
 \le C_{p,\theta}\frac Ld P_d^{1-1/p}.\label{charge}
\end{align}
Here, $C_d$ counts candidates in the same interval. Its moment bound follows by conditioning on the location of the interval.

Enlarge the interval by $d$ ranks at each end and denote the resulting interval by~$B$. On $\{J_d^{\rm fail}>0\}$, we have, by~\eqref{vtest} and Cauchy--Schwarz,
\begin{equation}
 u^2 2^{-1-2\theta}d\left(\frac dL\right)^{2\theta}
 \le\left(\sum_{i\in B}|V_i|\right)^2\le 3d\sum_{i\in B}V_i^2 .
\end{equation}
By uniform placement, $\E\sum_{i\in B}V_i^2=3dv^2$. Hence,
\begin{equation}\label{first-failure-bound}
 P_d\le C\left(\frac Ld\right)^{2\theta}dv^2
 \le C\left(\frac dL\right)^{1-2\theta}.
\end{equation}
Substituting this bound into~\eqref{charge}, we obtain
\begin{equation}
 \frac Ld P_d^{1-1/p}\le C\frac Ld
 \left(\frac dL\right)^{(1-2\theta)(1-1/p)}
 =C\left(\frac Ld\right)^{2\theta+(1-2\theta)/p}.\label{count-loss}
\end{equation}
The exponent of $L/d$ can be made arbitrarily small. It remains positive, however, so that we lose a power of $L$ upon summing over dyadic $d$ down to $d=1$.

Given $0<\epsilon<1$, choose $\theta>0$ and $p$ such that $2\theta+1/p<\epsilon$. Let $d_*$ be the largest dyadic integer at most $L$. Every open bond for which~\eqref{vtest} holds through $d_*$ is a candidate on scale $d_*$. By uniform placement and~\eqref{charge},
\begin{align}
 L\Pb(p_I=0)
 &\le\frac L{d_*}\E C_{d_*}
 +C_{p,\theta}\sum_{d=1,2,4,\ldots,d_*}
   \left(\frac Ld\right)^{2\theta+(1-2\theta)/p}\notag\\
 &\le C_\epsilon(1+L^\epsilon).
\end{align}
We have proved that for every $\epsilon>0$,
\begin{equation}\label{weak-count}
 \Pb(p_I=0)\le C_\epsilon L^{-1+\epsilon}.
\end{equation}

We shall use~\eqref{weak-count} twice. For bounded self-propulsions, we use it in~\Cref{app:time} with $L=\min(M,v^{-2})$ to prove $Mv^2\le C$. In the example of~\Cref{sec:x}, we shall take $L=M^{752/735}>M$. It is for this second application that we have allowed $L$ to exceed~$M$.

\subsubsection{Velocity averages and the sharp count}\label{sec:velocity-count}
We now return to the hypotheses of~\Cref{thm:displacement}. To prove $\Pb(p_I=0)\le C/M$, it would suffice, in view of~\eqref{charge} with $L=M$, to improve the exponent $1-2\theta$ in~\eqref{first-failure-bound} to some exponent strictly larger than one. In deriving~\eqref{first-failure-bound} from $Lv^2\le C$, we used the equations of motion only at a single time. To obtain this improvement, we shall compare the velocity with its average over a short time interval.

It will be convenient to make the change of variables
\begin{equation}\label{res}
 x_i=X_i/M,\qquad w_i=\sqrt M V_i,\qquad P_i=p_i/\sqrt M,
 \qquad \xi_i^M=\sqrt M G_i.
\end{equation}
Thus, $\partial_t x_i=w_i$ and $w_i=u\xi_i^M+M(P_{i-1}-P_i)$. Denoting by $U_s^+(t)$ the forward average of $V$ starting at time~$t$, we write
\begin{equation}
 U(t,s)=\frac1s\int_t^{t+s}w(b)\,\dd b=\sqrt M\,U_s^+(t).
\end{equation}
We shall also use this average in~\Cref{sec:pressure} to prove uniform integrability of $w_I^2$. In that argument, we can first let $M\to\infty$ with $s>0$ fixed and then let $s\downarrow0$. For the count, we need to take $s$ depending on $d/M$, even for $d=1$.

\emph{Clipping a forward average.}
We record a calculation used both in~\Cref{sec:pressure} and in Appendix~\ref{sec:marks}. For the moment assume, only that $Mv^2\le C$ and $\E[G(0)^4]<\infty$. For $0<s\le1$, set $U=U(t,s)$ and $Z=\Pi_K(U)$, where $\Pi_K$ is the projection onto $[-K,K]$, $K\ge1$. Both $\Pi_K$ and $y\mapsto y-\Pi_K(y)$ are nondecreasing and $1$-Lipschitz. Consequently,
\begin{align}
 \|Z\|_2^2,\ \|U-Z\|_2^2&\le\|U\|_2^2\le Mv^2,\qquad
 \|U-Z\|_1\le K^{-1}\|U\|_2^2,\notag\\
 M\|\nabla(U-Z)\|_1&\le M\|\nabla U\|_1
 =s^{-1}\|r(t+s)-r(t)\|_1\le 2\ell/s .\label{clip-average}
\end{align}
Writing $\nabla Z_i=\alpha_i\nabla U_i$ with $0\le\alpha_i\le1$ and summing by parts at the initial time, we obtain
\begin{align}
 u\pair{\xi^M(t)}{Z}-\pair{w(t)}{Z}
 &=\frac M N\E\sum_i(P_i(t)-P_{i-1}(t))Z_i
 =-M\pair{P(t)}{\nabla Z}\notag\\
 &=\frac1s\E\big[\alpha_I P_I(t)(r_I(t)-r_I(t+s))\big]
 \le\frac1s\E[P_Ir_I].\label{tag-upper}
\end{align}
The last inequality uses $\alpha_I\ge0$, $P_I(t)\ge0$ and $r_I(t+s)>0$. It is here that we use the forward average.

In the second part of the following proposition, we allow a weight $\chi_i$ in estimating the error in replacing $w_i(t)$ by $Z_i$. Since we shall need this estimate near an open bond whose location depends on the drives, we also bound the probability that $\chi_i<1$ anywhere in a given interval.

\begin{prop}[Velocity averages]\label{ptime}
Under either hypothesis of~\Cref{thm:displacement}, we have $Mv^2\le C$ and the following estimates hold.

\smallskip\noindent\textup{(i)} For each fixed $0<s\le1$ and every deterministic $t$, with $U=U(t,s)$ and some $c>0$,
\begin{equation}\label{fixed}
 \limsup_M\left(\sup_{0\le b\le s}\|w(b)-w(0)\|_2^2
   +\left|\|w\|_2^2-u\pair{\xi^M(t)}U\right|\right)\le Cs^c .
\end{equation}

\noindent\textup{(ii)} For $1\le d\le M$, let
\begin{equation}\label{velocity-scales}
 s=\left(\frac dM\right)^{1/2000},\qquad h=\ceil{d(M/d)^{2/5}} .
\end{equation}
Choose $t$ uniformly in $[0,1]$ and an interval of $d$ ranks uniformly, independently of one another and of the system. Enlarge the interval by $2h$ ranks at each end to obtain $Q$. Independently of the location of the interval, there are weights $0\le\chi_i\le1$ and a field $Z$ equal to $U(t,s)$ or its projection onto a symmetric interval such that, for some $c,\rho_0>0$,
\begin{align}
 \E[\chi_I|\sqrt M V_I(t)-Z_I|^2]&\le C s^c ,\label{input}\\
 \Pb(\chi_i<1\text{ for some }i\in Q)&\le C(d/M)^{1+\rho_0}.\label{exc}
\end{align}

For bounded drives, one may take $\chi=1$.
\end{prop}
We defer the proof of~\Cref{ptime} to~\Cref{app:time}, where the only estimates on open bonds we use are~\eqref{coarse} and~\eqref{weak-count}. We now use part~\textup{(ii)} to improve~\eqref{weak-count} for $L=M$.

\begin{lemma}[Counting open bonds]\label{sharp}
Under either hypothesis of~\Cref{thm:displacement}, we have $\Pb(p_I=0)\le C/M$. Fix $\theta>0$ sufficiently small. For $1/M\le a_0\le1/4$, the probability that bond $I$ is open and the velocity bound~\eqref{vtest} with $L=M$ fails on at least one side for some $j\le a_0M$ is at most $Ca_0^\eta/M$ for some $\eta>0$.
\end{lemma}
\begin{proof}
We take $L=M$ in~\eqref{charge}. It suffices to show that $P_d\le C(d/M)^{1+\lambda}$ for some $\lambda>0$. Suppose that~\eqref{vtest} first fails at $d/2<j\le d$, say to the right of an open bond~$b$. Then
\begin{equation}\label{failed-prefix}
 \sum_{i=b+1}^{b+j}|V_i|>u\sqrt j\left(\frac jM\right)^\theta
 \ge u\,2^{-1/2-\theta}\sqrt d\left(\frac dM\right)^\theta .
\end{equation}
On the other hand, since $p_b=0$, we have by~\eqref{walk-open}
\begin{equation}\label{signed-prefix}
 u\sum_{i=b+1}^{b+j}G_i=p_{b+j}+\sum_{i=b+1}^{b+j}V_i .
\end{equation}
Thus, to make use of~\eqref{failed-prefix} in~\eqref{signed-prefix}, we have to contend with the possible cancellation in $\sum_{i=b+1}^{b+j}V_i$.

To this end, we use~\Cref{ptime} to replace $V_i$ by $Z_i/\sqrt M$. By stationarity, we may count the open bonds at the independent time~$t$ of the proposition. We omit the time argument in $G_i(t)$, $V_i(t)$ and $p_i(t)$. With $s$ and $h$ as in~\eqref{velocity-scales}, we enlarge the interval of $d$ bonds in the definition of~$P_d$ by $d$ ranks at either end to obtain $B$ and by $2h$ at either end to obtain $Q$. Since $h\ge d$, we have $B\subseteq Q$.

\emph{The choice of $h$.}
Let $a=(u/10)(d/M)^\theta$ with $0<\theta\le1/100$. Suppose for the moment that
\begin{equation}\label{two-errors}
 \sum_{i\in B}|V_i-Z_i/\sqrt M|\le a\sqrt d,\qquad
 \sum_{i\in Q}|V_i-Z_i/\sqrt M|\le ah/\sqrt d
\end{equation}
and
\begin{equation}\label{variation-good}
 \sum_{i,i+1\in Q}|\nabla(Z/\sqrt M)_i|\le a/\sqrt d.
\end{equation}
By~\eqref{failed-prefix} and the first inequality in~\eqref{two-errors},
\begin{align}
 \max_{b<i\le b+j}\frac{|Z_i|}{\sqrt M}
 &\ge\frac1d\left(\sum_{i=b+1}^{b+j}|V_i|-\sum_{i\in B}|V_i-Z_i/\sqrt M|\right)\notag\\
 &\ge\big(10\cdot2^{-1/2-\theta}-1\big)\frac a{\sqrt d}
 \ge\frac{4a}{\sqrt d}.
\end{align}
If the first failure occurs to the left, the same argument gives $\max_{b-j<i\le b}|Z_i|/\sqrt M\ge4a/\sqrt d$. By~\eqref{variation-good}, $Z_i$ therefore has constant sign on $Q$ and $|Z_i|/\sqrt M\ge3a/\sqrt d$ for every $i\in Q$.

We choose the direction in which to sum the equations of motion according to this sign, so that the pressure at the other endpoint enters with a favorable sign. If $Z_i>0$ on $Q$, then by the second inequality in~\eqref{two-errors},
\begin{align}
 u\sum_{i=b+1}^{b+h}G_i
 &=p_{b+h}+\sum_{i=b+1}^{b+h}V_i\notag\\
 &\ge\sum_{i=b+1}^{b+h}\frac{Z_i}{\sqrt M}-\sum_{i\in Q}|V_i-Z_i/\sqrt M|
 \ge\frac{3ah}{\sqrt d}-\frac{ah}{\sqrt d}=\frac{2ah}{\sqrt d}.
\end{align}
If $Z_i<0$ on $Q$, then
\begin{align}
 -u\sum_{i=b-h+1}^{b}G_i
 &=p_{b-h}-\sum_{i=b-h+1}^{b}V_i\notag\\
 &\ge-\sum_{i=b-h+1}^{b}\frac{Z_i}{\sqrt M}-\sum_{i\in Q}|V_i-Z_i/\sqrt M|
 \ge\frac{2ah}{\sqrt d}.
\end{align}
In either case,
\begin{equation}\label{large-signed-sum}
 \frac1{\sqrt h}\max\left\{\sum_{i=b+1}^{b+h}G_i,\,-\sum_{i=b-h+1}^{b}G_i\right\}
 \ge\frac15\left(\frac dM\right)^\theta\sqrt{\frac hd}
 \ge\frac15\left(\frac dM\right)^{\theta-1/5}.
\end{equation}
The advantage of summing over $h$ ranks is now apparent. Since $\theta<1/5$, the right-hand side tends to infinity as $d/M\downarrow0$. Had we taken $h=d$, the lower bound would have tended to zero. On the other hand, increasing $h$ makes it more difficult to control the variation in~\eqref{variation-good}. We shall see how these two considerations enter the choice of the exponent $2/5$.

\emph{The errors in replacing the velocity by its average.}
On an interval of $l$ consecutive ranks with starting rank $j$ chosen uniformly and independently, Cauchy--Schwarz and~\eqref{input} give
\begin{align}
 \E\left[\left(\sum_{i=j}^{j+l-1}\sqrt{\chi_i}|V_i-Z_i/\sqrt M|\right)^2\right]
 &\le l\,\E\sum_{i=j}^{j+l-1}\chi_i|V_i-Z_i/\sqrt M|^2\notag\\
 &=l^2\E[\chi_I|V_I-Z_I/\sqrt M|^2]\le Cl^2s^c/M .
\end{align}
By~\eqref{exc}, except on an event of probability at most $C(d/M)^{1+\rho_0}$, we have $\chi_i=1$ for all $i\in Q$. Applying the preceding estimate on $B$ and on $Q$, we obtain
\begin{align}
 \Pb\big(\text{\eqref{two-errors} fails}\big)
 &\le C\left(\frac dM\right)^{1+\rho_0}
 +\frac{Cs^c}{Ma^2}\left(\frac{(3d)^2}{d}+\frac{(d+4h)^2d}{h^2}\right)\notag\\
 &\le C\left(\frac dM\right)^{1+\rho_0}+C\frac dM\frac{s^c}{a^2}.\label{failure-errors}
\end{align}
Here, $d+4h\le5h$. This explains the use of the two intervals in~\eqref{two-errors}. Had we estimated the error on $Q$ at the smaller threshold $a\sqrt d$, we would have replaced $9d$ by $(d+4h)^2/d$, losing a factor of order $(M/d)^{4/5}$.

Since projection onto an interval is $1$-Lipschitz, we have
\begin{equation}
 |\nabla(Z/\sqrt M)_i|\le|\nabla U_s^+(t)_i|
 =\frac{|r_i(t+s)-r_i(t)|}{s\tau}.
\end{equation}
Using the uniform placement of $Q$ and $\sum_i r_i=N\ell$ at both times, we deduce
\begin{align}
 \Pb\left(\sum_{i,i+1\in Q}|\nabla(Z/\sqrt M)_i|>\frac a{\sqrt d}\right)
 &\le\frac{\sqrt d}{as\tau}\E\sum_{i\in Q}(r_i(t+s)+r_i(t))\notag\\
 &=\frac{2\ell(d+4h)\sqrt d}{as\tau}
 \le\frac{C}{as}\frac hd\left(\frac dM\right)^{3/2}.\label{failure-variation}
\end{align}

\emph{The probability of a large drive sum.}
Put $z=ah/(u\sqrt d)$. By~\eqref{large-signed-sum}, on the event $\{J_d^{\rm fail}>0\}$, either~\eqref{two-errors} or~\eqref{variation-good} fails, or there is an interval $J\subset Q$ with $|\sum_{i\in J}G_i|\ge2z$. Since the choice of $b$ depends on the drives, we take the maximum over all subintervals of $Q$. We may condition on the location of $Q$, which is independent of the drives.

Let $H_i=G_i\one_{\{|G_i|\le z\}}-\E[G_i\one_{\{|G_i|\le z\}}]$. By the fourth moment bound and $|Q|\le5h$,
\begin{align}
 \Pb\left(\max_{i\in Q}|G_i|>z\right)&\le Chz^{-4},\qquad
 |Q|\,|\E[G_i\one_{\{|G_i|>z\}}]|\le Chz^{-3},\notag\\
 \E|H_i|^8&\le 2^8\E[|G_i|^8\one_{\{|G_i|\le z\}}]\le Cz^4 .
\end{align}
If $Chz^{-4}\le1$, the centering term is at most $z$. On $\{\max_{i\in Q}|G_i|\le z\}$, it follows that $|\sum_{i\in J}H_i|\ge z$ whenever $|\sum_{i\in J}G_i|\ge2z$. Writing each sum over $J$ as a difference of two partial sums starting at the left endpoint of $Q$, we obtain by~\eqref{mom} with $p=8$,
\begin{align}
 \Pb\left(\max_{J\subset Q}\left|\sum_{i\in J}G_i\right|\ge2z\right)
 &\le Chz^{-4}+Cz^{-8}\big(h^4+hz^4\big)\notag\\
 &\le C\left(\frac h{z^4}+\frac{h^4}{z^8}\right).\label{failure-drives}
\end{align}
If $Chz^{-4}>1$, the same bound holds trivially.

\emph{Summation over the scales.}
The last bound improves as $h$ increases, since
\begin{equation}
 \frac h{z^4}=\frac{u^4}{a^4d}\left(\frac dh\right)^3,\qquad
 \frac{h^4}{z^8}=\frac{u^8}{a^8}\left(\frac dh\right)^4 .
\end{equation}
To see the restrictions on $h$, set aside for the moment the factors involving $a$ and $s$. In view of~\eqref{failure-variation} and~\eqref{failure-drives}, we would like, even for $d=1$, to have
\begin{equation}
 \frac hd\left(\frac dM\right)^{3/2}<\frac dM,\qquad
 \left(\frac dh\right)^3<\frac dM,\qquad\text{i.e.,}\qquad
 \left(\frac Md\right)^{1/3}<\frac hd<\left(\frac Md\right)^{1/2}
\end{equation}
for $d/M$ sufficiently small. This motivates the choice of $2/5$ in~\eqref{velocity-scales}. With $h=\ceil{d(M/d)^{2/5}}$, $s=(d/M)^{1/2000}$ and $a=(u/10)(d/M)^\theta$, we obtain
\begin{align}
 \frac1{as}\frac hd\left(\frac dM\right)^{3/2}
 &\le C\left(\frac dM\right)^{11/10-\theta-1/2000},\notag\\
 \frac h{z^4}+\frac{h^4}{z^8}
 &\le C\left[\frac1d\left(\frac dM\right)^{6/5-4\theta}
       +\left(\frac dM\right)^{8/5-8\theta}\right]
 \le C'\left(\frac dM\right)^{11/10},
\end{align}
where we used $\theta\le1/100$. Combining~\eqref{failure-errors},~\eqref{failure-variation} and~\eqref{failure-drives}, we conclude that
\begin{equation}
 P_d\le C\frac dM\left[
 \left(\frac dM\right)^{\rho_0}
 +\left(\frac dM\right)^{c/2000-2\theta}
 +\left(\frac dM\right)^{1/10-\theta-1/2000}
 +\left(\frac dM\right)^{1/10}\right].
\end{equation}
Since $c$ and $\rho_0$ in~\Cref{ptime} are independent of $\theta$, we may take $0<\theta<\min(1/100,c/4000)$. Thus, $P_d\le C(d/M)^{1+\lambda}$, where $\lambda>0$ is the minimum of the four exponents in brackets.

We now return to~\eqref{charge}. Taking $p>(1+\lambda)/\lambda$, we obtain, in place of the loss in~\eqref{count-loss}, the bound
\begin{equation}
 \frac Md P_d^{1-1/p}\le C\left(\frac dM\right)^{\lambda-(1+\lambda)/p}.
\end{equation}
Since $\eta=\lambda-(1+\lambda)/p>0$, summing over the dyadic integers $d\le2a_0M$ gives
\begin{align}
 M\Pb(p_I=0,\ \text{first failure by }a_0M)
 &\le C_p\sum_{d\le2a_0M}(d/M)^\eta\le C_p'a_0^\eta .
\end{align}
Take $a_0=1/4$. Every open bond at which~\eqref{vtest} holds for $j\le M/4$ is a candidate on scale $D=\floor{M/2}$. Hence, by uniform placement and~\eqref{candidate-moments},
\begin{equation}
 M\Pb(p_I=0)\le C_p'4^{-\eta}+(M/D)\E C_D\le C .\qedhere
\end{equation}
\end{proof}

We shall use the factor $a_0^\eta$ in~\Cref{sec:bias}, both to prove uniform integrability of the number of openings in a fixed rescaled interval and to estimate the number of clusters of intermediate size.

\subsection{Mean pressure and correlation with earlier positions}\label{sec:pressure}
Let $\pi_M=\E[p_I]/\sqrt M$ and $Y^M=Y/M$. By the second identity in~\eqref{base},
\begin{equation}\label{pressure-work}
 \ell\pi_M=u\pair{\xi^M}{Y^M}+\frac{\E[p_Ir_I]}{\sqrt M}.
\end{equation}
We shall use this identity in~\Cref{sec:slope} to determine the mean spacing in the limit. The difficulty in passing to the limit in the pairing is that
\begin{equation}
 |Y_i^M|=\left|\frac1{NM}\sum_j(Y_i-Y_j)\right|
 \le\frac1M\sum_j|r_j-\ell|\le\frac{2N\ell}M,
 \qquad N/M\longrightarrow\infty .
\end{equation}
We can, however, estimate the displacement of the particle over a fixed time interval. For $H\ge1$, put
\begin{equation}
 Z_H^M=\frac1H\int_0^H\int_{-b}^0 w(t)\,\dd t\,\dd b,\qquad
 \av{\xi^M}_H=\frac1H\int_0^H \xi^M(b)\,\dd b .
\end{equation}
By stationarity and~\eqref{rescale},
\begin{align}
 \pair{\xi^M}{Y^M}-\pair{\av{\xi^M}_H}{Y^M}
 &=\frac1H\int_0^H\pair{\xi^M(0)}{Y^M(0)-Y^M(-b)}\,\dd b\notag\\
 &=\frac1H\int_0^H\int_{-b}^0
 \pair{\xi^M(0)}{w(t)-u\sqrt M\,\bar G(t)}\,\dd t\,\dd b\notag\\
 &=\pair{\xi^M}{Z_H^M}
 -\frac{uM}H\int_0^H\int_{-b}^0\E[\bar G(0)\bar G(t)]\,\dd t\,\dd b .
\end{align}
By independence in rank and~\eqref{eq:moments}, the integral in the last term is
\begin{equation}
 \frac1{N^2}\sum_{i=1}^N\int_0^H\int_{-b}^0 e^t\,\dd t\,\dd b
 =\frac1N\int_0^H(1-e^{-b})\,\dd b=\frac HN(1-c_H).
\end{equation}
Thus,
\begin{equation}\label{match}
 \pair{\xi^M}{Y^M}
 =\pair{\xi^M}{Z_H^M}
 -\frac{u M}{N}(1-c_H)+\pair{\av{\xi^M}_H}{Y^M}.
\end{equation}

To estimate the first term in~\eqref{match}, we use $\|w\|_2^2=Mv^2\le C$ by~\Cref{ptime} and $M\nabla w=\partial_t r$ by~\eqref{rescale}. We have
\begin{align}
 \|Z_H^M\|_2
 &\le \frac1H\int_0^H b\,\|w\|_2\,\dd b\le CH,\notag\\
 M\|\nabla Z_H^M\|_1
 &=\left\|\frac1H\int_0^H(r(0)-r(-b))\,\dd b\right\|_1
 \le\frac1H\int_0^H 2\ell\,\dd b=2\ell .\label{time-average-grad}
\end{align}
Taking $m=\floor M$ and $E$ the whole file in~\Cref{lspatial}, we obtain
\begin{align}
 |\pair{\xi^M}{Z_H^M}|
 &\le C\sqrt M\left(\frac{\|Z_H^M\|_2}{\sqrt m}
             +\sqrt m\,\|\nabla Z_H^M\|_1\right)
 \le C'\left(H\sqrt{\frac Mm}+\sqrt{\frac mM}\right)\le C''(1+H).
 \label{past-displacement}
\end{align}

We claim that under either hypothesis of~\Cref{thm:displacement}, along any sequence as in~\eqref{eq:regime},
\begin{equation}\label{old}
 \sup_M\pi_M<\infty,\qquad
 \limsup_{M\to\infty}|\pair{\av{\xi^M}_H}{Y^M}|\le C H^{-1/12}\qquad(H\ge1).
\end{equation}
Here, the bound on $\pi_M$ is uniform on the tail of the sequence.

\emph{Under the regression hypothesis.}
We already obtained the pressure bound after~\eqref{spacetime}. Since $Y^M(0)$ is $\mathcal F_0$-measurable, we have by~\eqref{eq:regress} in persistence units and~\eqref{past},
\begin{align}
 \pair{\av{\xi^M}_H}{Y^M}
 &=\frac1H\int_0^H\pair{\E[\xi^M(t)\mid\mathcal F_0]}{Y^M(0)}\,\dd t
 =\frac{c_H}{\sqrt M}\pair{G}{Y}\notag\\
 &=\frac{c_H M}u\left(v^2-\frac{u^2}N\right).
\end{align}
Consequently, by~\eqref{velocity-centered} and~\Cref{ptime},
\begin{equation}
 0\le\pair{\av{\xi^M}_H}{Y^M}\le\frac{Mv^2}{uH}\le\frac CH .
\end{equation}

\emph{For bounded drives.}
In \S\S\ref{sec:bounded-start}--\ref{sec:bounded-end}, we shall prove that for each $H\ge1$ and all sufficiently large $M$,
\begin{equation}\label{joint}
 |\pair{\av{\xi^M}_H}{Y^M}|\le C H^{-1/12}(1+\sqrt{\pi_M}),
\end{equation}
where $C$ is independent of $H,N,M$. Let us first deduce~\eqref{old} from~\eqref{joint}. Since $rp(r)\le C p(r)^{12/13}$, Jensen's inequality gives
\begin{equation}\label{pressure-product}
 \frac{\E[p_Ir_I]}{\sqrt M}
 \le\frac C{\sqrt M}\big(\E[p_I]\big)^{12/13}
 = C M^{-1/26}\pi_M^{12/13}.
\end{equation}
Taking $H=1$ in~\eqref{match} and using~\eqref{pressure-work},~\eqref{past-displacement} and~\eqref{joint}, we obtain
\begin{align}
 \ell\pi_M
 &\le u|\pair{\xi^M}{Z_1^M}|+u|\pair{\av{\xi^M}_1}{Y^M}|
       +CM^{-1/26}\pi_M^{12/13}\notag\\
 &\le C\big(1+\sqrt{\pi_M}+M^{-1/26}\pi_M^{12/13}\big)
 \le C_\ell+\tfrac\ell2\pi_M .
\end{align}
Thus, $\pi_M\le 2C_\ell/\ell$. Substituting in~\eqref{joint} for arbitrary fixed $H\ge1$ proves~\eqref{old}.

Under either hypothesis, we now have, by~\eqref{pressure-work} and~\eqref{pressure-product},
\begin{equation}
 0\le \ell\pi_M-u\pair{\xi^M}{Y^M}
 =\E[p_Ir_I]/\sqrt M\le C M^{-1/26}.
 \label{pressure-remainder}
\end{equation}
In particular, by~\eqref{match} and~\eqref{old},
\begin{align}
 \limsup_{M\to\infty}\left|\ell\pi_M-u\pair{\xi^M}{Z_H^M}\right|
 &\le\limsup_{M\to\infty}\left(CM^{-1/26}+\frac{u^2 M}N
             +u|\pair{\av{\xi^M}_H}{Y^M}|\right)\notag\\
 &\le C H^{-1/12}.
\end{align}
At fixed $H$, we shall also average in rank. For a periodic field $f$ and a positive integer $n$, let
\begin{equation}\label{triangular-average}
 (A_n f)_i=\sum_{k\in\Z}b_n(k)f_{i+k},\qquad b_n(k)=\frac{(n-|k|)_+}{n^2}.
\end{equation}
Combining the preceding estimate with~\eqref{smooth-match} below gives, for $n/M\to a\in(0,1]$,
\begin{equation}
 \limsup_{M\to\infty}\left|\ell\pi_M-u\pair{\xi^M}{A_n Z_H^M}\right|
 \le C H^{-1/12}+C_Ha^{1/4}.\label{pressure-smoothed}
\end{equation}
In~\Cref{sec:slope}, we first pass to the limit in the pairing, then let $a\downarrow0$ and finally $H\to\infty$.

It remains to prove~\eqref{joint}. Under~\eqref{eq:predict}, the reader may proceed directly to~\Cref{sec:absorption}.

\subsubsection{A bound for a stationary primitive}\label{sec:bounded-start}
Suppose through the end of~\Cref{sec:bounded-end} that $G$ is bounded. Summation by parts in rank will lead us to estimate pairings of the form $\pair{F_n}{A_n r}$. Since
\begin{equation}
 (A_n r)_i\ge0,\qquad
 \frac1N\sum_i(A_n r)_i=\sum_k b_n(k)\frac1N\sum_i r_{i+k}=\ell,
\end{equation}
a one-sided bound suffices for each sign. Averaging pairings involving a time derivative over $[0,1]$, we have
\begin{equation}
 \pm F_{n,i}\le K+C_{n,i}'
 \quad\Longrightarrow\quad
 \pm\pair{F_n}{A_n r}\le K\ell+\pair{C_n'}{A_n r}.
\end{equation}
We can then integrate by parts in time and use $\partial_t r=\tau\nabla V$. We first construct the primitive one coordinate at a time.

Let $F=\sum_i F_i$ be a finite sum of independent centered stationary processes. Suppose that
\begin{equation}
 |F_i|\le b,\qquad
 \left\|\frac1d\int_0^d F(z)\,\dd z\right\|_{L^2}
 \le\Gamma(1+d)^{-1/12}\qquad(d>0).
\end{equation}
For $K>0$ with $K\ge256b$, let
\begin{equation}\label{primitive-definition}
 C_F(t)=\sup_{h\ge0}\int_{t-h}^t (F(z)-K)\,\dd z .
\end{equation}
We claim that $C_F$ is stationary with locally Lipschitz paths and that
\begin{equation}\label{run}
 F\le K+C_F'\quad\text{a.e.},\qquad
 \|C_F(0)\|_{L^4}\le C\Gamma^{16}K^{-15}.
\end{equation}

In the following sums, $d$ ranges over $2^\Z$. Put $Z_d=d^{-1}\sup_{0\le h\le2d}|\int_{-h}^0 F(z)\,\dd z|$. Since
\begin{equation}
 \sup_{d\le h\le2d}\int_{-h}^0(F(z)-K)\,\dd z
 \le dZ_d-dK,
\end{equation}
we have
\begin{equation}\label{primitive-series}
 \|C_F(0)\|_{L^4}
 \le\left\|\sup_{d\in2^\Z}d(Z_d-K)_+\right\|_{L^4}
 \le\sum_{d\in 2^\Z}d\,\|(Z_d-K)_+\|_{L^4}.
\end{equation}

Let $\mathcal D_j$ be the partition of $[-2d,0]$ into $2^j$ equal intervals. If $h/(2d)$ is dyadic, then $[-h,0]$ is a union of intervals with disjoint interiors, at most one from each $\mathcal D_j$. Thus, by continuity in $h$,
\begin{equation}
 d Z_d\le\sum_{j\ge0}\max_{I\in\mathcal D_j}\left|\int_I F(z)\,\dd z\right|
 \le\sum_{j\ge0}\left(\sum_{I\in\mathcal D_j}\left|\int_I F(z)\,\dd z\right|^2\right)^{1/2}.
\end{equation}
By Minkowski's inequality and our hypothesis on the time averages,
\begin{align}
 \|Z_d\|_{L^2}
 &\le\frac1d\sum_{j\ge0}
 \left(\sum_{I\in\mathcal D_j}\E\left|\int_I F(z)\,\dd z\right|^2\right)^{1/2}\notag\\
 &\le\frac{\Gamma}d\sum_{j\ge0}2^{j/2}(2^{1-j}d)(1+2^{1-j}d)^{-1/12}\notag\\
 &\le 2\Gamma(1+d)^{-1/12}\sum_{j\ge0}2^{-5j/12}
 \le C\Gamma(1+d)^{-1/12}.\label{primitive-max}
\end{align}
Here, we used $1+2^{1-j}d\ge2^{-j}(1+d)$.

To improve the tail estimate for $Z_d$, put
\begin{equation}
 X_i(h)=\frac1d\int_{-h}^0 F_i(z)\,\dd z\quad(0\le h\le2d),\qquad
 U_*=\max_j\left\|\sum_{i\le j}X_i\right\|_\infty .
\end{equation}
The $X_i$ are independent centered random variables in $C([0,2d])$ with $\|X_i\|_\infty\le2b$. By the Hoffmann--J{\o}rgensen inequality~\cite[Proposition~6.7]{LT}, recalled in~\cite[Theorem~1]{KR},
\begin{equation}
 \Pb(U_*>3t+2b)\le\Pb(U_*>t)^2+\Pb\big(\max_i\|X_i\|_\infty>2b\big)
 =\Pb(U_*>t)^2.
\end{equation}
Since $\|\sum_{i\le j}X_i\|_\infty^2$ is a submartingale with terminal value $Z_d^2$, Doob's inequality gives
\begin{equation}
 \Pb(U_*>t)\le t^{-2}\E Z_d^2\le C\Gamma^2 t^{-2}(1+d)^{-1/6}.
\end{equation}

To determine how many times to iterate, suppose that for $z\ge K$ we have
\begin{equation}
 \Pb(Z_d>z)\le\left(\frac{C\Gamma(1+d)^{-1/12}}z\right)^p,\qquad p>4.
\end{equation}
Then
\begin{align}
 \E[(Z_d-K)_+^4]
 &=4\int_K^\infty(z-K)^3\Pb(Z_d>z)\,\dd z\notag\\
 &\le C_p\Gamma^p(1+d)^{-p/12}\int_K^\infty z^{3-p}\,\dd z
 \le C'_p\Gamma^p(1+d)^{-p/12}K^{4-p}.
\end{align}
The series in~\eqref{primitive-series} therefore satisfies
\begin{equation}
 \sum_{d\in2^\Z}d\,\|(Z_d-K)_+\|_{L^4}
 \le C_p\Gamma^{p/4}K^{1-p/4}
 \left(\sum_{d<1}d+\sum_{d\ge1}d^{1-p/48}\right).
\end{equation}
We need $p>48$. Since $2\cdot2^4=32<48<64=2\cdot2^5$, we iterate five times. For $z\ge K\ge256b$, write
\begin{equation}
 z=3^5t_0+2b\sum_{j=0}^4 3^j=243t_0+242b,\qquad
 t_0=\frac{z-242b}{243}\ge\frac{14z}{256\cdot243}.
\end{equation}
It follows that
\begin{align}
 \Pb(Z_d>z)&\le\Pb(U_*>z)\le\Pb(U_*>t_0)^{32}
 \le\left(\frac{C\Gamma(1+d)^{-1/12}}z\right)^{64},\notag\\
 \|C_F(0)\|_{L^4}
 &\le C\Gamma^{16}K^{-15}\left(\sum_{d<1}d+\sum_{d\ge1}d^{-1/3}\right)
 \le C'\Gamma^{16}K^{-15}.
\end{align}

Finally, splitting the supremum in~\eqref{primitive-definition} according as $t-h\le s$ or $t-h\ge s$, we have for $s<t$,
\begin{equation}
 C_F(t)=\max\left\{C_F(s)+\int_s^t(F(z)-K)\,\dd z,\
                \sup_{s\le a\le t}\int_a^t(F(z)-K)\,\dd z\right\}.
\end{equation}
Since $0\le C_F(0)<\infty$ almost surely, this identity gives finiteness for every $t$ and
\begin{equation}
 \int_s^t(F(z)-K)\,\dd z\le C_F(t)-C_F(s)
 \le (t-s)\|F-K\|_\infty .
\end{equation}
Thus, $C_F$ is Lipschitz and $C_F'\ge F-K$ almost everywhere. Stationarity follows from~\eqref{primitive-definition}.

\subsubsection{Decomposition in rank and estimates on the time derivatives}
Let $S$ be the periodic mean-zero primitive defined by $S_i-S_{i-1}=-(G_i-\bar G)$. For $n$, a power of two, we wish to put $A_n$ on the spacings by summation by parts. To this end, observe that
\begin{align}
 b_{2n}(k)
 &=\frac1{4n^2}\sum_{e,f\in\{0,1\}}\ \sum_{a,b=0}^{n-1}
       \one_{\{a+en-b-fn=k\}}\notag\\
 &=\tfrac14 b_n(k-n)+\tfrac12 b_n(k)+\tfrac14 b_n(k+n).
 \label{kernel-doubling}
\end{align}
Let $n_*$ be the largest power of two at most $N/2$. Hereafter, $n$ ranges over $1,2,4,\ldots,n_*$. Put
\begin{equation}
 H_{n,i}=\tfrac14(2S_i-S_{i-n}-S_{i+n})\quad(n<n_*),\qquad H_{n_*}=S .
\end{equation}
By~\eqref{kernel-doubling}, $A_n H_n=(A_n-A_{2n})S$ for $n<n_*$. Consequently,
\begin{equation}
 \sum_{n\le n_*}A_nH_n=\sum_{n<n_*}(A_n-A_{2n})S+A_{n_*}S=S .
\end{equation}

We shall need the coefficients of the individual drives in $H_{n,i}$. For $n<n_*$,
\begin{align}
 H_{n,i}
 &=\tfrac14\left(\sum_{a=1}^n(G_{i+a}-\bar G)-\sum_{a=0}^{n-1}(G_{i-a}-\bar G)\right)\notag\\
 &=\tfrac14\left(\sum_{a=1}^n G_{i+a}-\sum_{a=0}^{n-1}G_{i-a}\right).
 \label{primitive-kernel}
\end{align}
At $n=n_*$, we use $\sum_i S_i=0$ to write
\begin{align}
 S_i&=\frac1N\sum_{l=0}^{N-1}(S_i-S_{i-l})
 =-\frac1N\sum_{l=0}^{N-1}\sum_{a=0}^{l-1}(G_{i-a}-\bar G)\notag\\
 &=\frac{N-1}2\bar G-\frac1N\sum_{a=0}^{N-1}(N-1-a)G_{i-a}
 =\sum_{a=0}^{N-1}\frac{2a+1-N}{2N}G_{i-a}.\label{terminal-primitive}
\end{align}
Writing $H_{n,i}=\sum_{k=1}^N a_{n,i,k}G_k$, we thus have, since $N<4n_*$,
\begin{equation}\label{rank-weights}
 \max_k |a_{n,i,k}|\le\tfrac12,\qquad
 \#\{k:a_{n,i,k}\ne0\}\le4n,\qquad
 \sum_{k=1}^N a_{n,i,k}^2\le n.
\end{equation}

Set
\begin{equation}
 F_n(t)=\frac1H\int_t^{t+H}H_n(s)\,\dd s,\qquad
 \av S_H(t)=\frac1H\int_t^{t+H} S(s)\,\dd s=\sum_n A_n F_n(t).
\end{equation}
Since $\sum_iY_i=\sum_iS_i=0$ and $Y_{i+1}-Y_i=r_i-\ell$, summation by parts gives
\begin{align}
 \pair{\av{\xi^M}_H}{Y^M}
 &=-\frac1{N\sqrt M}\E\sum_i\big((\av S_H)_i-(\av S_H)_{i-1}\big)Y_i\notag\\
 &=\frac1{N\sqrt M}\E\sum_i(\av S_H)_i(r_i-\ell)\notag\\
 &=\frac1{\sqrt M}\sum_n\pair{A_nF_n}{r}
 =\frac1{\sqrt M}\sum_n\pair{F_n}{A_n r}.\label{decomp}
\end{align}
In the last equality, we used $b_n(-k)=b_n(k)$.

\emph{Integration by parts in time.}
Let $C_n$ be jointly stationary with the spacings and drives, with $\|C_n\|_4<\infty$ and Lipschitz paths with deterministic Lipschitz constant at fixed file size. By stationarity and~\eqref{rescale},
\begin{align}
 0&=\frac1N\E\sum_i\big[C_{n,i}(t)(A_nr(t))_i\big]_{t=0}^{t=1}\notag\\
 &=\int_0^1\pair{C_n'(t)}{A_n r(t)}\,\dd t+
    \tau\int_0^1\pair{C_n(t)}{\nabla A_n V(t)}\,\dd t\notag\\
 &=\pair{C_n'}{A_n r}+\tau\pair{C_n}{\nabla A_n V}.\label{product-primitive}
\end{align}
In the last line, we have averaged the pairing involving $C_n'$ over $[0,1]$. All terms are integrable since $r_i\le N\ell$ and $\|V\|_2<\infty$.

Whenever~\eqref{run} applies to the coordinates of $\pm F_n$, we obtain, for either sign,
\begin{align}
 \pm\pair{F_n}{A_n r}
 &\le K\ell+\pair{C_{\pm F_n}'}{A_n r}
 =K\ell-\tau\pair{C_{\pm F_n}}{\nabla A_n V}.\label{one-sided-time}
\end{align}
To bound the last pairing, observe that for any $f$,
\begin{align}
 (\nabla A_n f)_i
 &=\sum_k\big(b_n(k-1)-b_n(k)\big)f_{i+k}\notag\\
 &=\frac1{n^2}\left(\sum_{k=1}^n f_{i+k}-\sum_{k=0}^{n-1}f_{i-k}\right).
 \label{gradient-kernel}
\end{align}
Thus, $\|\nabla A_n V\|_2\le 2nv/n^2=2v/n$. By~\eqref{product-primitive} and~\Cref{ptime},
\begin{align}
 \frac{|\pair{C_n'}{A_n r}|}{\sqrt M}
 &\le M\|C_n\|_2\|\nabla A_n V\|_2
 \le \frac{2Mv}n\|C_n\|_2\le C\frac{\sqrt M}n\|C_n\|_2.\label{short-derivative}
\end{align}

For $n\ge M$, we can improve the dependence on $n$. Write $\Delta f_i=f_{i+1}+f_{i-1}-2f_i$. By the equation of motion and~\eqref{gradient-kernel},
\begin{equation}
 \nabla A_nV=u\nabla A_nG-\Delta A_np,\qquad
 (\Delta A_n p)_i=\frac{p_{i+n}-2p_i+p_{i-n}}{n^2}.
\end{equation}
Since $2n\le N$, the drives in~\eqref{gradient-kernel} are independent. Hence,
\begin{equation}
 \|\nabla A_n G\|_2^2
 =\frac1{N n^4}\sum_{i=1}^N\sum_{k=1-n}^n\E G_{i+k}^2
 =\frac{2n}{n^4}=\frac2{n^3}.
\end{equation}
Using $p_i\ge0$ for the first estimate and the equation of motion for the second, we obtain
\begin{align}
 \|\Delta A_n p\|_1&\le\frac4{n^2}\E p_I=\frac{4\sqrt M\,\pi_M}{n^2},\notag\\
 \|\Delta A_n p\|_2&\le u\|\nabla A_nG\|_2+\|\nabla A_nV\|_2
                 \le\frac{\sqrt2u}{n^{3/2}}+\frac{2v}n\le\frac C{n\sqrt M}.
\end{align}
Interpolating gives
\begin{align}
 \|\Delta A_n p\|_{4/3}
 &\le \|\Delta A_np\|_1^{1/2}\|\Delta A_np\|_2^{1/2}
 \le C\left(\frac{\sqrt M\,\pi_M}{n^2}\frac1{n\sqrt M}\right)^{1/2}
 =C\sqrt{\pi_M}\,n^{-3/2}.
\end{align}
Adding back the drive and applying H\"older's inequality in~\eqref{product-primitive} gives
\begin{align}
 \|\nabla A_n V\|_{4/3}
 &\le u\|\nabla A_nG\|_2+\|\Delta A_n p\|_{4/3}
 \le C n^{-3/2}(1+\sqrt{\pi_M}),\notag\\
 \frac{|\pair{C_n'}{A_n r}|}{\sqrt M}
 &\le M\|C_n\|_4\|\nabla A_n V\|_{4/3}
 \le C\frac{M\|C_n\|_4}{n^{3/2}}(1+\sqrt{\pi_M}).\label{long-derivative}
\end{align}

\emph{Scales below $M$.}
Let $m$ be the smallest power of two greater than or equal to $M$. By~\eqref{eq:regime}, $M\le m<2M<N/4<n_*$ for all sufficiently large $M$. For $n<m$, we apply~\eqref{run} to $\pm F_{n,i}$.

For any probability density $\varphi$ on $\R$, we have by~\eqref{eq:moments},
\begin{align}
 \E\left(\int G_k(t)\varphi(t)\,\dd t\right)^2
 &=\iint e^{-|t-s|}\varphi(t)\varphi(s)\,\dd t\,\dd s\notag\\
 &\le \|\varphi\|_\infty\int\varphi(s)\left(\int e^{-|t-s|}\,\dd t\right)\dd s
 =2\|\varphi\|_\infty .\label{time-kernel}
\end{align}
The density for the time average of $F_n$ over $[0,d]$ is
\begin{equation}
 \varphi(t)=\frac1{Hd}\int_0^d\one_{[0,H]}(t-s)\,\dd s
 \le\frac{\min(H,d)}{Hd}=\frac1{\max(H,d)} .
\end{equation}
By independence in rank,~\eqref{time-kernel} and~\eqref{rank-weights},
\begin{align}
 \left\|\frac1d\int_0^d F_{n,i}(s)\,\dd s\right\|_{L^2}^2
 &=\sum_{k=1}^N a_{n,i,k}^2\,\E\left(\int G_k(t)\varphi(t)\,\dd t\right)^2\notag\\
 &\le\frac{2n}{\max(H,d)}
 \le C nH^{-1/6}(1+d)^{-1/6}.
\end{align}
Here, $H(1+d)\le2\max(H,d)^2$ and $H\ge1$. Moreover, by~\eqref{primitive-kernel},
\begin{equation}
 \left|\frac{a_{n,i,k}}H\int_t^{t+H}G_k(s)\,\dd s\right|\le\tfrac14\|G\|_\infty.
\end{equation}
Thus, we may take $\Gamma=C\sqrt n\,H^{-1/12}$ and $b=\|G\|_\infty/4$ in~\eqref{run}.

To choose $K$, we combine~\eqref{one-sided-time},~\eqref{short-derivative} and~\eqref{run}. For either sign, we find
\begin{align}
 \frac{\pm\pair{F_n}{A_n r}}{\sqrt M}
 &\le\frac{\ell K}{\sqrt M}+C\frac{\sqrt M}n\|C_{\pm F_n}\|_4\notag\\
 &\le\frac{\ell K}{\sqrt M}+C\frac{\sqrt M}n
       \frac{(\sqrt n\,H^{-1/12})^{16}}{K^{15}}\notag\\
 &=\frac{\ell K}{\sqrt M}+C H^{-4/3}
       \left(\frac nM\right)^7\left(\frac{\sqrt M}K\right)^{15}.
\end{align}
To obtain positive powers of $n/M$ in both terms, take
\begin{equation}
 K=\sqrt M\left(\frac nM\right)^{1/3}H^{-1/12}
 \ge M^{1/6}H^{-1/12}\ge256b
\end{equation}
for all sufficiently large $M$ at fixed $H$. With this choice,
\begin{equation}
 H^{-4/3}\left(\frac nM\right)^7\left(\frac{\sqrt M}K\right)^{15}
 =H^{-4/3+15/12}\left(\frac nM\right)^{7-15/3}
 =H^{-1/12}\left(\frac nM\right)^2.
\end{equation}
Summing over $n<m$, we conclude that
\begin{align}
 \frac1{\sqrt M}\sum_{n<m}|\pair{F_n}{A_n r}|
 &\le C H^{-1/12}\sum_{n<m}\left[\left(\frac nM\right)^{1/3}
 +\left(\frac nM\right)^2\right]\notag\\
 &\le C H^{-1/12}\sum_{j\ge0}(2^{-j/3}+2^{-2j})\le C'H^{-1/12}.
 \label{pressure-small-scales}
\end{align}

\emph{Scales at least $M$.}
For $n\ge m$, the preceding bound grows with $n/M$. We average $F_n$ over a further time interval of length $T_n$, to be chosen. Put
\begin{equation}
 U_n(t)=\frac1{T_n}\int_0^{T_n} F_n(t-b)\,\dd b,\qquad
 C_n(t)=\frac1{T_n}\int_0^{T_n}\int_{t-b}^t F_n(y)\,\dd y\,\dd b .
\end{equation}
By differentiation and Fubini's theorem, respectively,
\begin{align}
 C_n'(t)&=\frac1{T_n}\int_0^{T_n}\big(F_n(t)-F_n(t-b)\big)\,\dd b=F_n(t)-U_n(t),\notag\\
 \frac{2C_n(t)}{T_n}&=\int_0^{T_n}\frac{2(T_n-b)}{T_n^2}F_n(t-b)\,\dd b .
\end{align}

Substituting the definition of $F_n$ and interchanging the integrals, we obtain
\begin{equation}
 U_n(t)=\int H_n(t+s)\varphi_n(s)\,\dd s,\qquad
 \frac{2C_n(t)}{T_n}=\int H_n(t+s)\psi_n(s)\,\dd s ,
\end{equation}
where, with $D=\max(H,T_n)$,
\begin{align}
 \varphi_n(s)&=\frac1H\int_0^{T_n}\one_{[0,H]}(s+b)\,\frac{\dd b}{T_n}
 \le\frac{\min(H,T_n)}{HT_n}=\frac1D,\notag\\
 \psi_n(s)&=\frac1H\int_0^{T_n}\one_{[0,H]}(s+b)\frac{2(T_n-b)}{T_n^2}\,\dd b
 \le2\varphi_n(s)\le\frac2D.
\end{align}
By~\eqref{time-kernel} and boundedness of the drives,
\begin{align}
 \E\left(\int G_k(s)\varphi_n(s)\,\dd s\right)^2&\le 2/D,\qquad
 \E\left(\int G_k(s)\psi_n(s)\,\dd s\right)^2\le 4/D,\notag\\
 \E\left(\int G_k(s)\psi_n(s)\,\dd s\right)^4
 &\le\|G\|_\infty^2\,\E\left(\int G_k(s)\psi_n(s)\,\dd s\right)^2
 \le\frac{4\|G\|_\infty^2}D.
\end{align}
Using independence for the first bound and~\eqref{mom} with $p=4$ for the second, we obtain from~\eqref{rank-weights},
\begin{align}
 \|U_{n,i}\|_{L^2}^2
 &\le\frac2D\sum_{k=1}^N a_{n,i,k}^2\le\frac{2n}D,\notag\\
 \frac2{T_n}\|C_{n,i}\|_{L^4}
 &\le C\left[\left(\frac1D\sum_{k=1}^N a_{n,i,k}^2\right)^{1/2}
      +\left(\frac1D\sum_{k=1}^N a_{n,i,k}^4\right)^{1/4}\right]\notag\\
 &\le C'\big((n/D)^{1/2}+(n/D)^{1/4}\big).\label{pressure-time-moments}
\end{align}

To choose $T_n$, we compare the contributions of the second moments in~\eqref{pressure-time-moments} to $\|U_n\|_2/\sqrt M$ and $M\|C_n\|_4/n^{3/2}$ in~\eqref{long-derivative}. Since $D\ge T_n$,
\begin{equation}
 \frac1{\sqrt M}\sqrt{\frac nD}\le\sqrt{\frac n{M T_n}},
 \qquad
 \frac M{n^{3/2}}T_n\sqrt{\frac nD}\le\frac Mn\sqrt{T_n}.
\end{equation}
Equating the two upper bounds gives
\begin{equation}
 T_n=\left(\frac nM\right)^{3/2},\qquad
 \sqrt{\frac n{M T_n}}=\frac Mn\sqrt{T_n}=\left(\frac Mn\right)^{1/4}.
\end{equation}
To retain the decay in $H$, we return to~\eqref{pressure-time-moments} with $D=\max(H,T_n)$. Thus,
\begin{align}
 \frac{M\|C_n\|_4}{n^{3/2}}
 &=\frac{\|C_n\|_4}{\sqrt M T_n}
 \le C\left[\left(\frac n{MD}\right)^{1/2}
        +M^{-1/4}\left(\frac n{MD}\right)^{1/4}\right].
\end{align}
For $A\ge1$ and $\alpha>0$, splitting the dyadic sum at $n/M=A^{2/3}$ gives
\begin{align}
 \sum_{n\ge m}\left(\frac{n/M}{\max(A,T_n)}\right)^\alpha
 &\le\sum_{n/M\le A^{2/3}}\left(\frac n{MA}\right)^\alpha
  +\sum_{n/M>A^{2/3}}\left(\frac Mn\right)^{\alpha/2}\notag\\
 &\le A^{-\alpha/3}\sum_{j\ge0}\big(2^{-j\alpha}+2^{-j\alpha/2}\big)
 \le C_\alpha A^{-\alpha/3}.\label{power}
\end{align}
Applying~\eqref{long-derivative} and then~\eqref{power} with $A=H$ and $\alpha=1/2,1/4$, we find
\begin{align}
 \frac1{\sqrt M}\sum_{n\ge m}|\pair{C_n'}{A_nr}|
 &\le C(1+\sqrt{\pi_M})\sum_{n\ge m}\frac{M\|C_n\|_4}{n^{3/2}}\notag\\
 &\le C'(1+\sqrt{\pi_M})(H^{-1/6}+M^{-1/4}H^{-1/12}).
 \label{pressure-large-scales}
\end{align}

\subsubsection{The remaining time averages}\label{sec:bounded-end}
If we applied~\eqref{one-sided-time} separately to the $U_n$, then even with the same cutoff at every scale we would have to estimate
\begin{equation}
 \frac1{\sqrt M}\sum_{n\ge m}\ell K
 =\frac{\ell K}{\sqrt M}\left(1+\log_2\frac{n_*}m\right).
\end{equation}
With $b=\|G\|_\infty/2$ from~\eqref{rank-weights}, we need $K\ge256b$, whereas~\eqref{eq:regime} allows $\log(N/M)/\sqrt M\to\infty$. We shall therefore sum over $n$ before applying~\eqref{run}.

For $n=jm$, let $(B_j f)_i=\sum_{q\in\Z}b_j(q)f_{i+qm}$. Dividing each of the two indices in the average defining $A_n$ by $m$ with remainder gives
\begin{align}
 (A_{jm}f)_i
 &=\frac1{(jm)^2}\sum_{a,b=0}^{jm-1} f_{i+a-b}\notag\\
 &=\frac1{j^2}\sum_{q,r=0}^{j-1}\frac1{m^2}\sum_{a,b=0}^{m-1}
 f_{i+(q-r)m+a-b}=(B_j A_m f)_i .
\end{align}
Since $B_j$ is self-adjoint,
\begin{equation}\label{pooled-averages}
 \sum_{n\ge m}\pair{U_n}{A_n r}=\pair{Z}{A_m r},\qquad
 Z=\sum_{n\ge m} B_{n/m}U_n .
\end{equation}

\emph{Contribution of a single rank.}
Let $\widetilde a_{n,i,k}$ be the coefficient of $G_k$ in $(B_{n/m}H_n)_i$. Thus,
\begin{equation}
 \widetilde a_{n,i,k}=\sum_q b_{n/m}(q)a_{n,i+qm,k},\qquad
 Z_i(t)=\sum_{k=1}^N\sum_{n\ge m}\widetilde a_{n,i,k}
          \int G_k(t+s)\varphi_n(s)\,\dd s .
\end{equation}
The time averages depend on $n$. To bound the contribution of $G_k$ uniformly in the number of scales, we shall prove
\begin{equation}\label{rank-sum}
 \sum_{n\ge m}|\widetilde a_{n,i,k}|\le 1\qquad(1\le i,k\le N).
\end{equation}

Work first on the lifted line. For $n=jm<n_*$, we have by~\eqref{primitive-kernel},
\begin{equation}
 (B_jH_n)_i=\frac14\sum_q b_j(q)
 \left(\sum_{a=qm+1}^{(q+j)m}G_{i+a}
       -\sum_{a=(q-j)m+1}^{qm}G_{i+a}\right).
\end{equation}
For $(h-1)m<a\le hm$, we have
\begin{align}
 qm<a\le(q+j)m&\quad\Longleftrightarrow\quad h-j\le q\le h-1,\notag\\
 (q-j)m<a\le qm&\quad\Longleftrightarrow\quad h\le q\le h+j-1.
\end{align}
Thus, the coefficient of $G_{i+a}$ is
\begin{align}
 d_j(h)&=\frac14\left(\sum_{q=h-j}^{h-1}b_j(q)-\sum_{q=h}^{h+j-1}b_j(q)\right)\notag\\
 &=\frac14\sum_{l=1}^j\big(b_j(h-l)-b_j(h+l-1)\big).\label{rank-coefficient}
\end{align}
Since $(h+l-1)^2-(h-l)^2=(2h-1)(2l-1)$ and $b_j(q)=(j-|q|)_+/j^2$,
\begin{align}
 h\ge1&\quad\Longrightarrow\quad b_j(h-l)\ge b_j(h+l-1)
             \quad\Longrightarrow\quad d_j(h)\ge0,\notag\\
 h\le0&\quad\Longrightarrow\quad b_j(h-l)\le b_j(h+l-1)
             \quad\Longrightarrow\quad d_j(h)\le0 .
\end{align}
On the other hand, summing~\eqref{kernel-doubling} gives
\begin{align}
 \sum_{q<h}\big(b_j(q)-b_{2j}(q)\big)
 &=\frac14\sum_{q<h}\big(2b_j(q)-b_j(q-j)-b_j(q+j)\big)\notag\\
 &=\frac14\left(\sum_{q=h-j}^{h-1}b_j(q)-\sum_{q=h}^{h+j-1}b_j(q)\right)
 =d_j(h).
\end{align}
We may therefore telescope for each $h$, even after taking absolute values. By symmetry of $b_{n_*/m}$,
\begin{align}
 \sum_{\substack{j\ {\rm dyadic}\\1\le j<n_*/m}} |d_j(h)|
 &=\left|\sum_{\substack{j\ {\rm dyadic}\\1\le j<n_*/m}}d_j(h)\right|
 =\left|\sum_{q<h}\big(b_1(q)-b_{n_*/m}(q)\big)\right|\notag\\
 &=\begin{cases}
 \displaystyle\sum_{q\ge h} b_{n_*/m}(q)& h\ge1,\\[2pt]
 \displaystyle\sum_{q< h} b_{n_*/m}(q)& h\le0
 \end{cases}\notag\\
 &\le\sum_{q\ge1}b_{n_*/m}(q)=\frac12\left(1-\frac m{n_*}\right)\le\frac12 .
 \label{rank-telescope}
\end{align}

To return to the periodic file, observe that $b_j(q)\ne0$ implies $|q|<j$. Thus, for $n=jm<n_*$,
\begin{equation}
 \bigcup_{q:\,b_j(q)\ne0}\big(i+(q-j)m,i+(q+j)m\big]
 \subset (i-2n,i+2n]\subset(i-n_*,i+n_*].
\end{equation}
Since $2n_*\le N$, for each $k$ there is at most one integer $a\in(-n_*,n_*]$ with $i+a\equiv k\pmod N$. Hence, for $jm<n_*$,
\begin{equation}
 \widetilde a_{jm,i,k}=
 \begin{cases}
 d_j(\ceil{a/m})&\text{if such an $a$ exists},\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
By~\eqref{rank-telescope} and~\eqref{terminal-primitive}, respectively,
\begin{align}
 \sum_{m\le n<n_*}|\widetilde a_{n,i,k}|&\le\tfrac12,\notag\\
 |\widetilde a_{n_*,i,k}|
 &\le\sum_q b_{n_*/m}(q)|a_{n_*,i+qm,k}|
 \le\frac{N-1}{2N}\sum_q b_{n_*/m}(q)\le\tfrac12 .
\end{align}
This proves~\eqref{rank-sum}. In particular, the summands indexed by $k$ in $Z_i$ are independent centered stationary processes satisfying
\begin{equation}
 \left|\sum_{n\ge m}\widetilde a_{n,i,k}\int G_k(t+s)\varphi_n(s)\,\dd s\right|
 \le\|G\|_\infty\sum_{n\ge m}|\widetilde a_{n,i,k}|\le\|G\|_\infty .
\end{equation}

\emph{Time averages of $Z_i$.}
For each $n=jm$, Jensen's inequality and~\eqref{rank-weights} give
\begin{align}
 \sum_{k=1}^N\widetilde a_{n,i,k}^2
 &=\sum_{k=1}^N\left(\sum_q b_j(q)a_{n,i+qm,k}\right)^2\notag\\
 &\le\sum_q b_j(q)\sum_{k=1}^N a_{n,i+qm,k}^2\le n .
\end{align}
Averaging over $[0,d]$ replaces $\varphi_n$ by the probability density
\begin{equation}
 \frac1d\int_0^d\varphi_n(s-t)\,\dd t
 \le\min\left\{\frac1d,\|\varphi_n\|_\infty\right\}
 \le\frac1{\max(H,d,T_n)}.
\end{equation}
By independence in rank and~\eqref{time-kernel},
\begin{align}
 \left\|\frac1d\int_0^d (B_j U_n)_i(t)\,\dd t\right\|_{L^2}^2
 &\le\frac2{\max(H,d,T_n)}\sum_{k=1}^N\widetilde a_{n,i,k}^2
 \le\frac{2n}{\max(H,d,T_n)} .
\end{align}
We sum over $n$ by Minkowski's inequality and apply~\eqref{power} with $A=\max(H,d)$ and $\alpha=1/2$. This gives
\begin{align}
 \left\|\frac1d\int_0^d Z_i(t)\,\dd t\right\|_{L^2}
 &\le \sqrt{2M}\sum_{n\ge m}\left(\frac{n/M}{\max(H,d,T_n)}\right)^{1/2}\notag\\
 &\le C\sqrt M\max(H,d)^{-1/6}
 \le C'\sqrt M H^{-1/12}(1+d)^{-1/12},
\end{align}
where we used $H(1+d)\le2\max(H,d)^2$.

We may now apply~\eqref{run} to $\pm Z_i$ with $b=\|G\|_\infty$, $\Gamma=C\sqrt M H^{-1/12}$ and $K=\sqrt M H^{-1/12}\ge256b$ for all sufficiently large $M$ at fixed $H$. Thus,
\begin{equation}
 \|C_{\pm Z}\|_4\le C\frac{(\sqrt M H^{-1/12})^{16}}{(\sqrt M H^{-1/12})^{15}}
 = C\sqrt M H^{-1/12}.
\end{equation}
Arguing as in~\eqref{one-sided-time} and using~\eqref{short-derivative} with $n=m$, we obtain
\begin{align}
 \frac{\pm\pair{Z}{A_m r}}{\sqrt M}
 &\le \frac{\ell K}{\sqrt M}+C\frac{\sqrt M}m\|C_{\pm Z}\|_2
 \le \left(\ell+C'\frac Mm\right)H^{-1/12}\le C''H^{-1/12}.
\end{align}
Recalling that $F_n=U_n+C_n'$ for $n\ge m$, we conclude from~\eqref{decomp},~\eqref{pressure-small-scales},~\eqref{pressure-large-scales} and~\eqref{pooled-averages} that
\begin{align}
 |\pair{\av{\xi^M}_H}{Y^M}|
 &\le\frac1{\sqrt M}\left(\sum_{n<m}|\pair{F_n}{A_n r}|
        +\sum_{n\ge m}|\pair{C_n'}{A_n r}|+|\pair{Z}{A_m r}|\right)\notag\\
 &\le C H^{-1/12}+C(H^{-1/6}+M^{-1/4}H^{-1/12})(1+\sqrt{\pi_M}),
\end{align}
which proves~\eqref{joint}.

\subsubsection{Uniform integrability of the squared velocities}\label{sec:absorption}
We return to either hypothesis of~\Cref{thm:displacement}. By~\Cref{ptime}, we have $Mv^2\le C$. We now use~\eqref{pressure-remainder} to prove that $w_I^2=MV_I^2$ is uniformly integrable.

Fix $0<s\le1$ and $K\ge1$. For $U=U(0,s)$ and $Z=\Pi_K(U)$, we have by~\eqref{clip-average},
\begin{equation}
 \|U-Z\|_1\le\frac{\|U\|_2^2}K\le\frac CK,\qquad
 M\|\nabla(U-Z)\|_1\le\frac{2\ell}s .
\end{equation}
Since $\|U-Z\|_2\le\|U\|_2\le\|w\|_2\le C$, it follows from~\eqref{clip-full} that
\begin{equation}
 \limsup_{M\to\infty}|\pair{\xi^M(0)}{U-Z}|
 \le C K^{-1/4}s^{-1/2}.
\end{equation}
On $\{|w_I(0)|>2K\}$, we have $|w_I(0)-Z_I|\ge |w_I(0)|-K\ge |w_I(0)|/2$. Using $\|Z\|_2\le\|w\|_2$ and then~\eqref{tag-upper} gives
\begin{align}
 \tfrac14\E[w_I(0)^2\one_{\{|w_I(0)|>2K\}}]
 &\le\|w(0)-Z\|_2^2
 \le 2\big(\|w\|_2^2-\pair{w(0)}{Z}\big)\notag\\
 &\le 2\big(\|w\|_2^2-u\pair{\xi^M(0)}{U}\big)
    +2u\pair{\xi^M(0)}{U-Z}+\frac2s\E[P_Ir_I] .
\end{align}
By~\eqref{pressure-remainder}, $s^{-1}\E[P_Ir_I]\le Cs^{-1}M^{-1/26}\to0$ at fixed $s$. Thus, by~\eqref{fixed},
\begin{equation}\label{kinetic-tail}
 \limsup_{M\to\infty} \E[w_I(0)^2\one_{\{|w_I(0)|>2K\}}]
 \le C\big(s^c+K^{-1/4}s^{-1/2}\big).
\end{equation}
Letting $K\to\infty$ at fixed $s$ and then $s\downarrow0$ proves the assertion. By stationarity, the bound is independent of the observation time.

\subsection{The stationary limiting evolution}\label{sec:limit}
The space variable~$x$ denotes rank divided by~$M$. Let $B(x,t)$ be a two-sided Brownian motion in~$x$, pinned at zero, such that $\xi=\partial_xB$ is centered Gaussian with
\begin{equation}
 \E[\xi_t(f)\xi_s(g)]=e^{-|t-s|}\int_\R f g\qquad (f,g\in L^2(\R))\,.\label{line-covariance}
\end{equation}
Consider a nonnegative measure~$\mu_t$ of spacings, a velocity~$w$ and a continuous-in-space pressure~$P$ in a jointly stationary law under space and time translations of $(\xi,\mu,w,P)$. We require
\begin{equation}\label{evolution}
 \partial_t\mu=\partial_xw\,,\qquad w=u\xi-\partial_xP\,,\qquad
 P\ge0\,,\qquad P\mu=0\,.
\end{equation}
The derivatives are distributional. We take measurable fields, $\mu$ weakly continuous against smooth compactly supported test functions, the spatial relations at each fixed time almost surely, and $w$ as a locally square-integrable field. At a fixed time, the support of~$\mu$ is locally finite, and
\begin{equation}\label{eq:slope}
 \E\left[P(0)+\int_0^1 w^2\,\dd x+\mu([0,1])\right]<\infty\,,\qquad
 \lim_{R\to\infty}\frac{\mu([0,R])}{R}
 =\lim_{R\to\infty}\frac{\mu([-R,0])}{R}=\ell\quad\text{a.s.}
\end{equation}
For comparison, let $X$ be a nondecreasing map in $L^2(0,1)$. A function $f\in L^2(0,1)$ belongs to the normal cone at $X$ of the set of such maps precisely when $F(x)=\int_0^x f$ satisfies~\cite[Proposition~3.8 and Theorem~3.9]{NS}, \cite[Lemma~2.3]{BGSW}
\begin{equation}
 F\ge0,\qquad F(0)=F(1)=0,\qquad F\,\dd X=0.
\end{equation}
Here, the corresponding conditions on the rank line are $P\ge0$ and $P\mu=0$.

We call the common limit in~\eqref{eq:slope} the \emph{slope}. In passing to the limit on bounded rank intervals, we may a priori lose part of the mean spacing. We shall therefore allow the slope to be random at first.

\begin{prop}\label{prop:uniq}
For each $\ell>0$, there exists exactly one such joint law. The solution is measurable in the entire noise, as space-time fields and at each prescribed countable collection of times. The variable $D$ in~\Cref{thm:displacement} is the distance between consecutive points of $\spt\mu_0$ bracketing the origin, and $Z(t)=\int_0^t w(0,s)\,\dd s$, using spatial Lebesgue values.
\end{prop}

We construct the limiting evolution and identify the zeros of its pressure in this subsection. In~\Cref{sec:slope}, we prove uniqueness at fixed slope and show that the slope of the limit is~$\ell$. We then identify the joint law of the cluster size and displacement of the tagged particle.

\subsubsection{Compactness}
Consider a sequence as in~\eqref{eq:regime} under either hypothesis of~\Cref{thm:displacement}. The equation for the pressure determines only its increments. To recover the additive constant, we shall use that the pressure vanishes on the support of the limiting spacing measure, once we know that this support is nonempty.

An open bond with spacing~$o(M)$ contributes vanishing mass to the rescaled spacing measure. To locate the ends of the cluster containing the tagged particle, we therefore also keep track of the counting measure of the open bonds.

\emph{The fields on the line.}
Independently of the file, take~$\theta$ uniform on~$[0,N/M)$ and put~$y_i=i/M-\theta$ for~$i\in\Z$. Extending the particle variables periodically in rank, we set
\begin{align}
 (w^M,\xi^M)(x,t)&=\sqrt M\big(V_i(t),G_i(t)\big)\qquad(y_{i-1}<x\le y_i),\notag\\
 B^M(x,t)&=\int_0^x\xi^M(z,t)\,\dd z,\qquad
 P^M(y_i,t)=\frac{p_i(t)}{\sqrt M}\,,\notag\\
 \mu_t^M&=\frac1M\sum_{i\in\Z}r_i(t)\delta_{y_i},\qquad
 \mathcal O_t^M=\sum_{i\in\Z}\one_{\{p_i(t)=0\}}\delta_{y_i}\,.\label{rank-fields}
\end{align}
We interpolate~$P^M$ linearly. The rank~$I$ of the cell containing zero is uniform modulo~$N$. The joint law is stationary under spatial translations, with~$B^M$ normalized to vanish at zero after translation.

The two differential identities in~\eqref{evolution} already hold at finite~$M$. Indeed, on~$(y_{i-1},y_i)$,
\begin{equation}
 \partial_xP^M=\sqrt M(p_i-p_{i-1})=u\xi^M-w^M\,.
\end{equation}
Since~$\tau/M=\sqrt M$, for~$\phi\in C_c^\infty(\R)$ we have
\begin{align}
 \frac{\dd}{\dd t}\mu_t^M(\phi)
 &=\frac\tau M\sum_i(V_{i+1}-V_i)\phi(y_i)\notag\\
 &=-\sum_i w_i\big(\phi(y_i)-\phi(y_{i-1})\big)
 =-\int_\R w^M(x,t)\phi'(x)\,\dd x\,.\label{finite-weak}
\end{align}

\emph{Tightness at a fixed time.}
Fix a compact interval~$K$ containing zero. Since~$N/M\to\infty$, for all sufficiently large~$M$ the cells meeting~$K$ have distinct ranks modulo~$N$. For~$[a,b]\subset K$, let~$l_i=|[a,b]\cap(y_{i-1},y_i]|$. By independence and centering, conditionally on~$\theta$,
\begin{align}
 \E\left[\left|B^M(b,t)-B^M(a,t)\right|^4\cnd\theta\right]
 &=M^2\E\left[\left|\sum_i l_iG_i(t)\right|^4\cnd\theta\right]\notag\\
 &=M^2\left(\E[G(0)^4]\sum_i l_i^4+6\sum_{i<j}l_i^2l_j^2\right)\notag\\
 &\le C\left(M\sum_i l_i^2\right)^2\le C|b-a|^2\,.\label{rank-B-fourth}
\end{align}
For two intervals~$[a,b],[\widetilde a,\widetilde b]\subset K$, the conditional covariance of the increments at times~$s,t$ is
\begin{equation}
 e^{-|t-s|} M\sum_i l_i\widetilde l_i\,.
\end{equation}
On each cell containing none of the four endpoints, $Ml_i\widetilde l_i$ equals the length of the common intersection in that cell. On each of the at most four remaining cells, both quantities lie in~$[0,1/M]$. Hence,
\begin{equation}
 \left|M\sum_i l_i\widetilde l_i-\big|[a,b]\cap[\widetilde a,\widetilde b]\big|\right|\le\frac4M\,.
\end{equation}

For any fixed linear combination of increments on finitely many intervals at times~$t_j$, write~$X_i=\sqrt M\sum_j a_jl_{ij}G_i(t_j)$ for the contribution of rank~$i$. By the triangle inequality in~$L^4$,
\begin{align}
 \sum_i\E[|X_i|^4\mid\theta]
 &\le M^2\E|G(0)|^4\sum_i\Big(\sum_j|a_j|l_{ij}\Big)^4\notag\\
 &\le M^2\E|G(0)|^4(M|K|+2)\left(\frac{\sum_j|a_j|}{M}\right)^4
 =O(M^{-1})\,.
\end{align}
When the limiting variance is positive, Lyapunov's condition follows. Otherwise, the sum tends to zero in~$L^2$. The estimates are uniform in~$\theta$. Thus, the finite-dimensional distributions converge to those of~$B$, and~\eqref{rank-B-fourth} gives tightness locally uniformly in rank at each fixed time.

By~\Cref{ptime} and spatial stationarity,
\begin{equation}
 \E\int_K|w^M(x,t)|^2\,\dd x=|K|Mv^2\le C|K|\,.\label{local-w-bound}
\end{equation}
For~$x,y\in K$ and fixed~$t$, suppressing the time argument, we have
\begin{align}
 \E P^M(0)&=\frac1{N\sqrt M}\sum_{i=1}^N\E\frac{p_i+p_{i-1}}2=\pi_M\,,\notag\\
 P^M(y)-P^M(x)&=u\big(B^M(y)-B^M(x)\big)-\int_x^y w^M(z)\,\dd z\,.\label{finite-P-increments}
\end{align}
Writing~$\omega_K(f,\delta)=\sup_{x,y\in K,\,|x-y|\le\delta}|f(y)-f(x)|$, we obtain by Cauchy--Schwarz,
\begin{equation}
 \omega_K(P^M,\delta)\le u\,\omega_K(B^M,\delta)+\sqrt\delta\,\|w^M\|_{L^2(K)}\,.
\end{equation}
Since~$P^M\ge0$, the bound on~$\pi_M$ in~\eqref{old}, together with~\eqref{local-w-bound}, gives tightness of the pressures locally uniformly in rank.

For any nonnegative periodic weights~$H_i$ of period~$N$ independent of~$\theta$ and bounded Borel~$f\ge0$ of compact support, averaging in~$\theta$ gives
\begin{align}
 \E\sum_{i\in\Z}H_i f(y_i)
 &=\frac MN\sum_{i=1}^N \E H_i\sum_{k\in\Z}
 \int_0^{N/M}f\left(\frac{i+kN}M-s\right)\dd s\notag\\
 &=M\E H_I\int_\R f(x)\,\dd x\,.
\end{align}
Taking successively~$H_i=r_i/M$, $\one_{\{p_i=0\}}$ and~$\min(r_i,r_c)/M$, we find by~\Cref{sharp} and~\eqref{coarse} with~$L=M$ that
\begin{align}
 \E\mu_t^M(K)&=|K|\E r_I=\ell |K|\,,\notag\\
 \E\mathcal O_t^M(K)&=M|K|\Pb(p_I=0)\le C|K|\,,\notag\\
 \E\sum_{y_i\in K}\frac{\min(r_i,r_c)}M
 &=|K|\E\min(r_I,r_c)\le |K|\|\min(r,r_c)\|_2\le C|K|M^{-1/64}\,.\label{measures-mean}
\end{align}
The first two bounds give tightness in the vague topology by exhaustion of~$\R$ by compact intervals. The third measure converges vaguely to zero in probability.

\emph{Compactness of the velocities.}
We also need strong local~$L^1$ convergence of the velocities. For fixed~$0<s\le1$, we have by~\eqref{finite-weak},
\begin{equation}
 U^M(t,s)=\frac1s\int_t^{t+s}w^M(\cdot,b)\,\dd b,\qquad
 \partial_x U^M(t,s)=\frac{\mu_{t+s}^M-\mu_t^M}{s}\,.
\end{equation}
Thus,~\eqref{local-w-bound} and~\eqref{measures-mean} give
\begin{align}
 \E\big[\|U^M(t,s)\|_{L^1(K)}+|\partial_x U^M(t,s)|(K)\big]
 &\le |K|^{1/2}\left(\E\int_K |w^M(x,t)|^2\,\dd x\right)^{1/2}
       +\frac{2\ell |K|}s\notag\\
 &\le C|K|+\frac{2\ell |K|}s\,.
\end{align}
By compactness for functions of bounded variation, the laws of~$U^M(t,s)$ are tight in~$L^1(K)$. On the other hand, stationarity and~\eqref{fixed} give
\begin{align}
 \limsup_M\E\|w^M(\cdot,t)-U^M(t,s)\|_{L^1(K)}
 &\le |K|\limsup_M\sup_{0\le b\le s}\E|w_I(b)-w_I(0)|\notag\\
 &\le C|K|s^{c/2}\,.\label{bv-error}
\end{align}

Fix~$\varepsilon>0$. For~$j\ge1$, put~$\delta=2^{-j}$. First, choose~$s$ small in~\eqref{bv-error}, then take a finite~$\delta/2$-net~$F_j$ of a compact set carrying probability at least~$1-\varepsilon\delta/2$ for each~$U^M=U^M(t,s)$. For all sufficiently large~$M$, with distances in~$L^1(K)$,
\begin{align}
 \Pb\big(\dist(w^M(t),F_j)>\delta\big)
 &\le\frac2\delta\E\|w^M(t)-U^M\|_{L^1(K)}
        +\Pb\big(\dist(U^M,F_j)>\delta/2\big)
 \le\varepsilon\delta\,.
\end{align}
Enlarging~$F_j$ for the finitely many remaining indices, we obtain
\begin{align}
 \mathcal K_\varepsilon
 &=\bigcap_{j\ge1}\{f\in L^1(K):\dist(f,F_j)\le2^{-j}\}\,,\notag\\
 \sup_M\Pb(w^M(t)\notin\mathcal K_\varepsilon)
 &\le\sum_{j\ge1}\sup_M\Pb\big(\dist(w^M(t),F_j)>2^{-j}\big)
 \le\varepsilon\sum_{j\ge1}2^{-j}=\varepsilon\,.
\end{align}
The set~$\mathcal K_\varepsilon$ is compact since it is closed and totally bounded in~$L^1(K)$.

\Needspace{7\baselineskip}
\emph{Passage to a subsequence at rational times.}
The preceding estimates give tightness on the countable product over rational times. Passing to a subsequence and applying the Skorokhod representation theorem, we have almost surely for every~$t\in\mathbb Q$,
\begin{align}
 (B^M,P^M)(\cdot,t)&\longrightarrow(B,P)(\cdot,t)\quad\text{locally uniformly},\notag\\
 w^M(\cdot,t)&\longrightarrow w(\cdot,t)\quad\text{in }L^1_{\rm loc}(\R),\notag\\
 \left(\mu_t^M,\mathcal O_t^M,\frac1M\sum_i\min(r_i(t),r_c)\delta_{y_i}\right)
 &\longrightarrow(\mu_t,\mathcal O_t,0)\quad\text{vaguely}\,.\label{extraction-ranks}
\end{align}
On any bounded interval whose endpoints have zero~$\mathcal O_t$-mass, the integer counts converge and hence stabilize. Ordering the points and passing to a subsequence on the closure of the interval gives a sum of unit masses, possibly with repetitions. Such intervals exhaust~$\R$.

For~$K=[-R,R]$, we have
\begin{equation}
 \sup_{x\in K}\left|\int_0^x(w^M-w)(y,t)\,\dd y\right|
 \le\|w^M(\cdot,t)-w(\cdot,t)\|_{L^1(K)}\longrightarrow0\,.
\end{equation}
It follows from~\eqref{finite-P-increments} that
\begin{equation}\label{limit-P-increments}
 P(x,t)-P(0,t)=uB(x,t)-\int_0^x w(y,t)\,\dd y\,.
\end{equation}

\emph{Extension in time.}
For a compact rank interval~$K$, write~$\|f\|_{2,K}^2=\E\int_K|f|^2\,\dd x$ on the coupled space. We first improve the convergence at rational~$t$ to convergence in this norm. For~$A>0$,
\begin{align}
 \|\Pi_A(w^M(t))-\Pi_A(w(t))\|_{2,K}^2
 &\le 2A\,\E\min\big\{\|w^M(t)-w(t)\|_{L^1(K)},2A|K|\big\}\longrightarrow0,\notag\\
 \|w^M(t)-\Pi_A(w^M(t))\|_{2,K}^2
 &\le |K|\E[w_I(0)^2\one_{\{|w_I(0)|>A\}}].
\end{align}
By lower semicontinuity under~$L^1(K)$ convergence and Fatou's lemma,
\begin{align}
 \|w(t)-\Pi_A(w(t))\|_{2,K}^2
 &=\E\int_K(|w(x,t)|-A)_+^2\,\dd x\notag\\
 &\le\liminf_M\|w^M(t)-\Pi_A(w^M(t))\|_{2,K}^2\,.
\end{align}
Indeed, on each path, we can take a subsequence realizing the lower limit of the integrals and a further subsequence converging a.e.\ on~$K$. By the triangle inequality and~\eqref{kinetic-tail},
\begin{align}
 \limsup_M\|w^M(t)-w(t)\|_{2,K}
 &\le 2\limsup_M\|w^M(t)-\Pi_A(w^M(t))\|_{2,K}\notag\\
 &\le 2|K|^{1/2}\Big(\limsup_M\E[w_I(0)^2\one_{\{|w_I(0)|>A\}}]\Big)^{1/2}
 \xrightarrow[A\to\infty]{}0\,.
\end{align}
Thus, for rational~$s,t$ with~$|t-s|\le1$, we have by~\eqref{fixed},
\begin{equation}\label{w-modulus}
 \|w(t)-w(s)\|_{2,K}^2=\lim_M\|w^M(t)-w^M(s)\|_{2,K}^2
 \le C|K|\,|t-s|^c .
\end{equation}
Put~$q_j(t)=2^{-j}\floor{2^jt}$. For every~$t\in\R$, by~\eqref{w-modulus},
\begin{align}
 \E\sum_{j\ge1}\|w(q_{j+1}(t))-w(q_j(t))\|_{L^2(K)}
 &\le\sum_{j\ge1}\sup_b\|w(q_{j+1}(b))-w(q_j(b))\|_{2,K}\notag\\
 &\le C_K\sum_{j\ge1}2^{-jc/2}<\infty\,.
\end{align}
Consequently, the limit
\begin{equation}
 w(t)=\lim_{j\to\infty}w(q_j(t))\qquad\text{in }L^2(K)
\end{equation}
exists almost surely for each~$t$ and, by integration on bounded time intervals, for a.e.~$(\omega,t)$. By~\eqref{w-modulus}, this measurable version agrees with the rational slices and satisfies the same estimate for real~$s,t$ with~$|t-s|\le1$.

For~$x,y\in K$, the Gaussian covariance gives
\begin{align}
 \E|B(x,t)-B(y,s)|^2
 &\le2|x-y|+4|y|(1-e^{-|t-s|}),\notag\\
 \E|B(x,t)-B(y,s)|^6
 &\le C_K(|x-y|+|t-s|)^3 .
\end{align}
Since $3>2$, the continuity criterion in two parameters gives a continuous version.

The rational slices determine the paths of~$w^M$ and~$B^M$ by right continuity. For~$|t|\le T$, choose~$q$ in a finite rational grid~$\mathcal D$ such that~$0\le t-q\le\eta\le1$. By stationarity of the finite file and~\eqref{w-modulus},
\begin{align}
 \sup_{|t|\le T}\|w^M(t)-w(t)\|_{2,K}
 &\le\sup_{0\le b\le\eta}\|w^M(b)-w^M(0)\|_{2,K}\notag\\
 &\quad+\max_{q\in\mathcal D}\|w^M(q)-w(q)\|_{2,K}+C_K\eta^{c/2}\,.
\end{align}
By~\eqref{fixed}, taking~$M\to\infty$ with~$\mathcal D$ fixed and then~$\eta\downarrow0$ gives
\begin{equation}\label{coupled-velocity}
 \limsup_M\sup_{|t|\le T}\|w^M(t)-w(t)\|_{2,K}
 \le C_K\eta^{c/2}\xrightarrow[\eta\downarrow0]{}0\,.
\end{equation}

We now construct the spacing measures at all times together. By~\eqref{coupled-velocity},
\begin{equation}
 \E\int_{-T}^T\|(w^M-w)(\cdot,b)\|_{L^2(K)}\,\dd b
 \le 2T\sup_{|b|\le T}\|w^M(b)-w(b)\|_{2,K}\longrightarrow0\,.
\end{equation}
Along a further subsequence, the integral tends to zero almost surely for all $K=[-n,n]$ and $T,n\in\mathbb N$. On this event, intersected with that of vague convergence at all rational times, put
\begin{equation}
 m_t(\phi)=\mu_0(\phi)-\int_0^t\int w(x,b)\phi'(x)\,\dd x\,\dd b\,.
\end{equation}
For every $\phi\in C_c^\infty(\R)$ supported in $K$,~\eqref{finite-weak} gives
\begin{align}
 \sup_{|t|\le T}|\mu_t^M(\phi)-m_t(\phi)|
 &\le|\mu_0^M(\phi)-\mu_0(\phi)|
  +\|\phi'\|_2\int_{-T}^T\|(w^M-w)(\cdot,b)\|_{L^2(K)}\,\dd b\longrightarrow0\,.
\end{align}
In particular, taking a smooth compactly supported $\chi_n\ge\one_K$ gives $C_{n,T}=\sup_{M,|t|\le T}\mu_t^M(\chi_n)<\infty$. For $f\in C_c((-n,n))$ and $\phi\in C_c^\infty((-n,n))$,
\begin{equation}
 \limsup_{M,M'\to\infty}\sup_{|t|\le T}|\mu_t^M(f)-\mu_t^{M'}(f)|
 \le 2 C_{n,T}\|f-\phi\|_\infty\,.
\end{equation}
Taking the infimum over~$\phi$ gives uniform convergence on~$[-T,T]$. The limit at each time is a positive linear functional on~$C_c(\R)$, hence a Radon measure~$\mu_t$. It agrees with the measure in~\eqref{extraction-ranks} at rational times.

Since~$t\mapsto\mu_t^M(f)$ is continuous, $t\mapsto\mu_t$ is vaguely continuous. Subtracting the identities~$\mu_t(\phi)=m_t(\phi)$ at two times gives
\begin{equation}\label{weak}
 \mu_t(\phi)-\mu_s(\phi)=-\int_s^t\int w(x,b)\phi'(x)\,\dd x\,\dd b .
\end{equation}

\emph{Stationarity.}
Fix~$t\in\R$ and~$K=[-R,R]$. At rational~$q$, the almost sure convergence in~\eqref{extraction-ranks} and the fourth moment bound~\eqref{rank-B-fourth} give~$B^M(x,q)\to B(x,q)$ in~$L^2(\Pb)$. For~$x\in K$ and~$M$ sufficiently large, taking~$l_i$ for the interval with endpoints~$0,x$, we have
\begin{align}
 \E\big[|B^M(x,t)-B^M(x,q)|^2\mid\theta\big]
 &=2(1-e^{-|t-q|})M\sum_i l_i^2\notag\\
 &\le 2|x|(1-e^{-|t-q|})\,.
\end{align}
The corresponding second moment for~$B$ equals the last expression. Consequently,
\begin{equation}
 \limsup_M\|B^M(x,t)-B(x,t)\|_{L^2(\Pb)}
 \le 2\sqrt{2|x|(1-e^{-|t-q|})}\xrightarrow[q\to t]{}0\,.
\end{equation}
For a finite~$\delta$-net~$F_\delta\subset K$, suppressing~$t$, we obtain
\begin{align}
 \|B^M-B\|_{L^\infty(K)}
 &\le \max_{x\in F_\delta}|B^M(x)-B(x)|
       +\omega_K(B^M,\delta)+\omega_K(B,\delta)\,,\notag\\
 \Pb\left(\max_{x\in F_\delta}|B^M(x)-B(x)|>\varepsilon\right)
 &\le\frac1{\varepsilon^2}\sum_{x\in F_\delta}\E|B^M(x)-B(x)|^2\xrightarrow[M\to\infty]{}0\,.
\end{align}
By~\eqref{rank-B-fourth} and continuity of~$B$,
\begin{equation}
 \lim_{\delta\downarrow0}\limsup_M
 \Pb\big(\omega_K(B^M,\delta)+\omega_K(B,\delta)>\varepsilon\big)=0\,.
\end{equation}
Thus,~$B^M(\cdot,t)\to B(\cdot,t)$ locally uniformly in probability.

Write~$X^M=(B^M,\mu^M,w^M)$ and~$X=(B,\mu,w)$. Together with~\eqref{coupled-velocity} and the vague convergence of~$\mu_t^M$, this gives~$(X^M(t_i))_i\to(X(t_i))_i$ in probability for every finite list of times. For~$h\in\R$ and bounded continuous~$f$, stationarity gives
\begin{align}
 \E f\big((X(t_i+h))_i\big)
 &=\lim_M\E f\big((X^M(t_i+h))_i\big)\notag\\
 &=\lim_M\E f\big((X^M(t_i))_i\big)
 =\E f\big((X(t_i))_i\big)\,.\label{stationary-slices}
\end{align}
The same argument applies to translations in rank, replacing~$B(x,t)$ by~$B(x+a,t)-B(a,t)$ for a translation by~$a$.

We will condition the law of~$X$ on the slope. We therefore verify stationarity on the space of paths, with local uniform convergence for~$B$, locally uniform vague convergence in time for~$\mu$ and~$L^2_{\rm loc}(\R^2)$ convergence for~$w$. By~\eqref{w-modulus},
\begin{align}
 \E\int_{-T}^T\!\!\int_K |w(x,q_j(t)+h)-w(x,t+h)|^2\,\dd x\,\dd t
 &\le C|K|\int_{-T}^T |q_j(t)-t|^c\,\dd t\notag\\
 &\le 2CT|K|\,2^{-jc}\,.
\end{align}
For~$\phi\in C_c(\R)$, continuity on compact sets gives almost surely
\begin{equation}
 \sup_{|t|\le T}\Big(\|B(\cdot,q_j(t)+h)-B(\cdot,t+h)\|_{L^\infty(K)}
       +|\mu_{q_j(t)+h}(\phi)-\mu_{t+h}(\phi)|\Big)\longrightarrow0\,.
\end{equation}
Taking a countable family of test functions determining vague convergence, we may pass to the limit in the laws of the step functions. Indeed, on~$[-T,T]$ the range of~$q_j$ is finite, so
\begin{align}
 X(q_j(\cdot)+h)&\ \overset{\rm law}=\ X(q_j(\cdot)) &&\text{by~\eqref{stationary-slices}},\notag\\
 X(\cdot+h)&\ \overset{\rm law}=\ X(\cdot) &&\text{letting } j\to\infty\,.
\end{align}
Here, for the first two components, we may take the uniform closure on~$[-T,T]$ of the dyadic step functions with values in the respective metric spaces. Applying the same approximations after a translation in rank gives joint stationarity.

\emph{The support of the spacing measure.}
To retain the pressures and the numbers of open bonds at any prescribed finite list of additional times, we include these times in~\eqref{extraction-ranks}. Fix one of these times and suppress it from the notation. Since~$r_i>r_c$ implies~$p_i=0$,
\begin{equation}
 \mu^M=\sum_i\frac{\min(r_i,r_c)}M\delta_{y_i}
            +\sum_{i:p_i=0}\frac{(r_i-r_c)_+}M\delta_{y_i}.
\end{equation}
Let~$I$ be a compact interval and~$0\le\phi\in C_c(I^\circ)$. By vague convergence and the fact that~$\mathcal O^M(I)$ is integer valued,
\begin{align}
 \mathcal O(I)=0
 &\ \Longrightarrow\ \limsup_M\mathcal O^M(I)\le0
 \ \Longrightarrow\ \mathcal O^M(I)=0\ \text{eventually}\notag\\
 &\ \Longrightarrow\ \mu(\phi)
 =\lim_M\frac1M\sum_i\min(r_i,r_c)\phi(y_i)=0\,.
\end{align}
On the other hand, by local uniform convergence of the pressures,
\begin{align}
 \inf_I P>0
 &\ \Longrightarrow\ \inf_I P^M\ge\tfrac12\inf_I P>0\ \text{eventually}\notag\\
 &\ \Longrightarrow\ \mathcal O(I^\circ)\le\liminf_M\mathcal O^M(I^\circ)=0\,.
\end{align}
Finally, by Fatou's lemma, for~$0\le\phi\in C_c(\R)$,
\begin{equation}
 \E\mu(\phi)\le\liminf_M\E\mu^M(\phi)=\ell\int_\R\phi(x)\,\dd x\,.
\end{equation}
Taking intervals with rational endpoints, we conclude that
\begin{equation}\label{inclusions}
 \spt\mu\subseteq\spt\mathcal O\subseteq\{P=0\},\qquad P\ge0,\qquad
 \E\mu(\dd x)\le\ell\dd x .
\end{equation}
In particular,~$\spt\mu$ is locally finite. The multiplicities of the points of~$\mathcal O$ may depend on the choice of subsequence.

\subsubsection{The slope and the conditional laws}
We first record a consequence of~\eqref{weak} and stationarity which we shall use both to exclude zero slope and to determine the velocity between consecutive points of~$\spt\mu_t$.

Let~$(\mu,w)$ be any stationary pair as above satisfying~\eqref{weak}. For~$0\le\phi\in C_c^\infty(\R)$, the function~$t\mapsto\mu_t(\phi)$ is nonnegative and locally absolutely continuous. At every zero at which it is differentiable, its derivative vanishes. Thus, for each fixed~$t_0$, by stationarity and Tonelli's theorem,
\begin{align}
 &\E\left[\one_{\{\mu_{t_0}(\phi)=0\}}\left|\int w(x,t_0)\phi'(x)\,\dd x\right|\right]\notag\\
 &\qquad=\E\int_0^1\one_{\{\mu_t(\phi)=0\}}\left|\int w(x,t)\phi'(x)\,\dd x\right|\dd t
 =\E\int_0^1\one_{\{\mu_t(\phi)=0\}}\left|\frac{\dd}{\dd t}\mu_t(\phi)\right|\dd t=0\,.
\end{align}

Suppress~$t_0$. For every bounded open interval~$I$ with rational endpoints, take a countable~$C^1$-dense family of nonnegative smooth test functions compactly supported in~$I$. Almost surely, simultaneously for all these test functions,
\begin{equation}
 \one_{\{\mu(\phi)=0\}}\int w(x)\phi'(x)\,\dd x=0\,.
\end{equation}
If~$\mu(I)=0$, the identity extends to every nonnegative~$\phi\in C_c^\infty(I)$ since
\begin{equation}
 \left|\int_I w(\phi'-\psi')\right|\le \|w\|_{L^1(I)}\|\phi'-\psi'\|_\infty .
\end{equation}
For a signed test function $\psi$, take $0\le\chi\in C_c^\infty(I)$ equal to one on its support. Since $\psi+\|\psi\|_\infty\chi\ge0$,
\begin{equation}
 \int_I w\psi'=\int_I w(\psi+\|\psi\|_\infty\chi)'-\|\psi\|_\infty\int_I w\chi'=0 .
\end{equation}
By~\cite[Lemma~8.1]{Brezis}, we conclude that almost surely for every such~$I$,
\begin{equation}\label{empty-velocity}
 \mu(I)=0\quad\Longrightarrow\quad
 \partial_x w=0\ \text{in }\mathcal D'(I)
 \quad\Longrightarrow\quad w\ \text{is constant a.e.\ on }I\,.
\end{equation}

\emph{Existence of the slope.}
Fix~$t$. By~\eqref{inclusions} and stationarity, $\E\mu_t([0,1))\le\ell$ and the integers have zero~$\mu_t$-mass almost surely. The unit spatial shift and its inverse have the same invariant~$\sigma$-field~$\mathcal I$. Applying the ergodic theorem~\cite[Theorem~6.2.1]{Durrett} in both directions, we obtain almost surely
\begin{align}
 \frac{\mu_t([0,n))}n
 &=\frac1n\sum_{j=0}^{n-1}\mu_t([j,j+1))\longrightarrow
 \E[\mu_t([0,1))\mid\mathcal I]=:\lambda_t\,,\notag\\
 \frac{\mu_t([-n,0))}n
 &=\frac1n\sum_{j=1}^n\mu_t([-j,1-j))\longrightarrow\lambda_t\,.
\end{align}
For~$R\ge1$ and~$n=\floor R$,
\begin{align}
 \frac{\mu_t([0,n))}{n+1}
 &\le\frac{\mu_t([0,R])}R\le\frac{\mu_t([0,n+1))}n\,,\notag\\
 \frac{\mu_t((-n,0])}{n+1}
 &\le\frac{\mu_t([-R,0])}R\le\frac{\mu_t((-n-1,0])}n\,.
\end{align}
In particular,
\begin{equation}
 \lim_{R\to\infty}\frac{\mu_t([0,R])}R
 =\lim_{R\to\infty}\frac{\mu_t([-R,0])}R
 =\lambda_t,\qquad \E\lambda_t\le\ell\,.\label{limit-slope-mean}
\end{equation}
The limits are invariant under spatial translation. Indeed, for~$R>d=|a|$,
\begin{equation}
 \mu_t([0,R-d])-\mu_t([-d,d])
 \le\mu_t([a,a+R])
 \le\mu_t([0,R+d])+\mu_t([-d,d])\,.
\end{equation}
Dividing by~$R$ and letting~$R\to\infty$ gives the assertion on the right. Applying the same bounds to the reflected measure gives it on the left.

Choose a smooth cutoff $\phi_R$ equal to one on $[0,R]$, with values in $[0,1]$, supported in $[-1,R+1]$ and with $\|\phi_R'\|_1=2$. By~\eqref{weak} and~\eqref{inclusions},
\begin{align}
 \frac1R\E|\mu_t([0,R])-\mu_s([0,R])|
 &\le \frac{4\ell}R+
 \frac1R\int_s^t\int_\R \E|w(x,b)|\,|\phi_R'(x)|\,\dd x\,\dd b
 \le\frac{C(1+|t-s|)}R
\end{align}
for~$s\le t$. In the last inequality, we used spatial stationarity and~\eqref{local-w-bound}. By Fatou's lemma,
\begin{equation}
 \E|\lambda_t-\lambda_s|
 \le\liminf_{R\to\infty}\frac1R\E|\mu_t([0,R])-\mu_s([0,R])|=0\,.
\end{equation}
Write~$\lambda=\lambda_0$. Then~$\lambda_t=\lambda$ almost surely for each~$t$ and simultaneously at all rational times.

\emph{Independence of the noise.}
We will use twice that a random element $X$ jointly stationary with $\xi$ and invariant under the unit time shift $\theta_1$ is independent of $\xi$. For finite linear combinations $U=\sum_i a_i\xi_{s_i}(f_i)$ and $V=\sum_j b_j\xi_{t_j}(g_j)$,
\begin{align}
 \E[U(V\circ\theta_n)]&=\sum_{i,j}a_ib_j e^{-|s_i-t_j-n|}\int f_i g_j\longrightarrow0,\notag\\
 \E e^{\mathrm i(U+V\circ\theta_n)}
 &=\E e^{\mathrm iU}\,\E e^{\mathrm iV}\exp\big(-\E[U(V\circ\theta_n)]\big)
 \longrightarrow\E e^{\mathrm iU}\,\E e^{\mathrm iV}.
\end{align}
Thus, correlations factor in the limit for bounded continuous cylinder functions. For $H\in L^2(\sigma(\xi))$ and such a function $H_j$, the approximation error is uniform in $n$,
\begin{equation}
 |\E[H(H\circ\theta_n)-H_j(H_j\circ\theta_n)]|
 \le(\|H\|_{L^2}+\|H_j\|_{L^2})\|H-H_j\|_{L^2}.
\end{equation}
Taking $H_j\to H$ in $L^2$ gives the same factorization for $H$. In particular, for bounded real $f$ and $H=\E[f(X)\mid\xi]$, stationarity and invariance give
\begin{align}
 H\circ\theta_n&=\E[f(X\circ\theta_n)\mid\xi]=H,\notag\\
 \E H^2&=\E[H(H\circ\theta_n)]\longrightarrow(\E H)^2 .\label{invariant-noise}
\end{align}
Thus, $H=\E f(X)$ almost surely. This applies in particular to $\lambda$.

\emph{Positivity of the slope.}
Since~$\lambda$ is~$\mathcal I$-measurable, for each~$j\in\Z$,
\begin{align}
 \E\big[\one_{\{\lambda=0\}}\mu_0([j,j+1))\big]
 &=\E\big[\one_{\{\lambda=0\}}\E[\mu_0([j,j+1))\mid\mathcal I]\big]\notag\\
 &=\E\big[\one_{\{\lambda=0\}}\lambda\big]=0\,.
\end{align}
Hence,~$\mu_0=0$ on~$\{\lambda=0\}$. Applying~\eqref{empty-velocity} to~$(-n,n)$ for every~$n\ge1$, we see that~$w(\cdot,0)$ is constant a.e.\ on~$\R$ on this event. Adding~\eqref{limit-P-increments} at~$x$ and~$-x$ eliminates this constant. For~$x\ge0$,
\begin{align}
 0\le P(x,0)+P(-x,0)
 &=2P(0,0)+u\big(B(x,0)+B(-x,0)\big)\notag\\
 &\quad+\int_{-x}^0 w(y,0)\,\dd y-\int_0^x w(y,0)\,\dd y\notag\\
 &=2P(0,0)+u\big(B(x,0)+B(-x,0)\big)\,.
\end{align}
The two halves of~$B(\cdot,0)$ are independent Brownian motions. By reflection~\cite[(7.4.4)]{Durrett}, for each integer~$A\ge1$,
\begin{equation}
 \Pb\left(\inf_{0\le x\le R}\frac{B(x,0)+B(-x,0)}{\sqrt2}\ge-A\right)
 =2\Phi(A/\sqrt R)-1\xrightarrow[R\to\infty]{}0\,.
\end{equation}
Since~$P(0,0)<\infty$ almost surely, it follows that
\begin{equation}
 \Pb(\lambda=0)
 \le\sum_{A\ge1}\Pb\left(\inf_{x\ge0}\frac{B(x,0)+B(-x,0)}{\sqrt2}\ge-A\right)=0\,.
\end{equation}

\emph{Recovery of the pressure.}
At any fixed time at which we have~\eqref{extraction-ranks}, positivity of the slope implies that~$\spt\mu_t$ is unbounded in both directions. For~$z\in\spt\mu_t$, we have by~\eqref{limit-P-increments} and~\eqref{inclusions},
\begin{align}
 F(x,t)&:=uB(x,t)-\int_0^x w(y,t)\,\dd y\notag\\
 &=P(x,t)-P(0,t)\ge-P(0,t)=F(z,t)\,.
\end{align}
Thus, by continuity,
\begin{equation}\label{pressure-recovery}
 \inf_{q\in\mathbb Q}F(q,t)=-P(0,t),\qquad
 P(x,t)=F(x,t)-\inf_{q\in\mathbb Q}F(q,t)\,.
\end{equation}
In particular,~$P$ is measurable in~$B,w$ at the same time. The same formula holds for any stationary solution of~\eqref{evolution} of positive slope since~$P\mu=0$ and continuity imply~$P=0$ on~$\spt\mu$.

\emph{Conditioning on the slope.}
Denote by~$\Pb_l$ the conditional law of~$(B,\mu,w)$ given~$\lambda=l$. For each space-time translation~$\theta$, with~$B$ normalized after translation to vanish at rank zero, we have~$\lambda\circ\theta=\lambda$ almost surely. Thus, for bounded continuous~$f$ on the path space and bounded Borel~$g$,
\begin{align}
 \int g(l)\E_l[f\circ\theta]\,\operatorname{Law}(\lambda)(\dd l)
 &=\E[(g(\lambda) f)\circ\theta]=\E[g(\lambda)f]\notag\\
 &=\int g(l)\E_l[f]\,\operatorname{Law}(\lambda)(\dd l)\,.
\end{align}
Varying~$g$ gives~$\E_l[f\circ\theta]=\E_l[f]$ for almost every~$l$, simultaneously for rational translations and a countable determining family of test functions. For such~$l$, if~$\theta_n$ are rational translations converging to~$\theta$, continuity of translations and bounded convergence give
\begin{equation}
 \E_l[f\circ\theta]=\lim_{n\to\infty}\E_l[f\circ\theta_n]=\E_l[f]\,.
\end{equation}
The conditional laws are therefore stationary. By~\eqref{invariant-noise}, the Gaussian marginal is unchanged. The identity~\eqref{weak} holds under almost every conditional law, since we can impose it first for rational~$s,t$ and a countable dense family of test functions and then use continuity.

We next recover the velocity at a prescribed time from its equivalence class in~$L^2_{\rm loc}(\R^2)$. For~$K=[-n,n]$, consider the limit in~$L^2(K)$,
\begin{equation}
 w(\cdot,t)=\lim_{j\to\infty}2^j\int_{t-2^{-j}}^t w(\cdot,b)\,\dd b .
 \label{left-recovery}
\end{equation}
For any stationary law on this space, if~$A_t$ is the event that the limit fails to exist, stationarity and Lebesgue differentiation give
\begin{equation}
 \Pb(A_t)=\int_0^1\Pb(A_s)\,\dd s=\E\int_0^1\one_{A_s}\,\dd s=0 .
\end{equation}
In the original law, the limit agrees with the velocity previously constructed, since by~\eqref{w-modulus},
\begin{equation}
 \left\|2^j\int_{t-2^{-j}}^t w(\cdot,b)\,\dd b-w(\cdot,t)\right\|_{2,K}^2
 \le2^j\int_{t-2^{-j}}^t C|K|(t-b)^c\,\dd b\le C|K|2^{-jc}.
\end{equation}

On these slices, define~$P$ by~\eqref{pressure-recovery}, setting it to zero if the infimum is~$-\infty$. Let~$E$ be the event that at time zero the infimum is finite, $P\ge0$, $P\mu=0$, $\spt\mu$ is locally finite and the two limits in~\eqref{eq:slope} exist and agree. By~\eqref{inclusions} and Fatou's lemma applied to~\eqref{local-w-bound} and~\eqref{finite-P-increments},
\begin{align}
 \int\Pb_l(E^c)\,\operatorname{Law}(\lambda)(\dd l)&=0\,,\notag\\
 \int\E_l\left[P(0,0)+\mu_0([0,1])+\int_0^1 |w(x,0)|^2\,\dd x\right]\operatorname{Law}(\lambda)(\dd l)
 &\le\liminf_M\pi_M+\ell+C<\infty\,.
\end{align}
Moreover,
\begin{equation}
 \int\Pb_l\left(\lim_{R\to\infty}\frac{\mu_0([0,R])}{R}\ne l\right)\operatorname{Law}(\lambda)(\dd l)
 =\Pb\left(\lim_{R\to\infty}\frac{\mu_0([0,R])}{R}\ne\lambda\right)=0\,.
\end{equation}
Thus, for almost every~$l$, the conditional law satisfies~\eqref{evolution} and~\eqref{eq:slope} with slope~$l$. By stationarity, the spatial relations hold almost surely at each prescribed time, hence simultaneously on any prescribed countable set of times. We retain~$\mathcal O$ only at the times in~\eqref{extraction-ranks}.

\emph{Continuity of the velocity in mean square.}
For each such~$l$, stationarity gives
\begin{align}
 \E_l\int_K|w(x,h)-w(x,0)|^2\,\dd x
 &=\E_l\int_0^1\!\!\int_K|w(x,t+h)-w(x,t)|^2\,\dd x\,\dd t\,.
\end{align}
The integral on the right tends to zero pathwise as~$h\to0$ by continuity of translations in~$L^2_{\rm loc}$. For~$|h|\le1$,
\begin{align}
 \int_0^1\!\!\int_K |w(x,t+h)-w(x,t)|^2\,\dd x\,\dd t
 &\le 2\left(\int_h^{1+h}+\int_0^1\right)\int_K |w(x,t)|^2\,\dd x\,\dd t\notag\\
 &\le4\int_{-1}^2\int_K |w(x,t)|^2\,\dd x\,\dd t\,.
\end{align}
The last expression has finite expectation by stationarity and the moment bound. Thus, by dominated convergence,
\begin{equation}
 \lim_{h\to0}\E_l\int_K|w(x,h)-w(x,0)|^2\,\dd x=0\,.
\end{equation}
The same argument applies to any competing stationary solution. At a prescribed rank~$x$ and time~$t$, spatial stationarity and Lebesgue differentiation give, almost surely,
\begin{equation}
 \lim_{a\downarrow0}\frac1{2a}\int_{x-a}^{x+a}|w(y,t)-w(x,t)|\,\dd y=0
\end{equation}
when we take the spatial Lebesgue representative.

\subsubsection{Zeros of the pressure}\label{sec:geometry}
Fix a stationary solution of positive slope and suppress the observation time. We have seen that~$P=0$ on~$\spt\mu$. We now show that almost surely there are no other zeros.

Let~$(a,b)$ be a gap of~$\spt\mu$. Positivity of the slope implies that both endpoints are finite. Every compact subinterval of~$(a,b)$ is contained in an open interval~$I$ with rational endpoints and~$I\subset(a,b)$. By~\eqref{empty-velocity}, $w$ is therefore constant a.e.\ on~$(a,b)$. Since~$P(a)=P(b)=0$, integrating~\eqref{evolution} gives
\begin{equation}
 0=P(b)-P(a)=u(B(b)-B(a))-(b-a)w .
\end{equation}
Integrating also up to $x$ gives
\begin{equation}\label{chord}
 w=u\frac{B(b)-B(a)}{b-a},\qquad P(x)=u(B(x)-B(a))-(x-a)w,\quad a<x<b .
\end{equation}
Thus, the graph of $B$ stays above its chord on each gap. In ballistic aggregation, Frachebourg, Martin, and Piasecki~\cite[Eqs.~(57)--(60)]{Frachebourg} constrain cumulative initial momenta by parabolas to determine which particles have merged. Here,~\eqref{chord} holds at one observation time and the group can subsequently split.

If $P(z)=0$, choose $L_0>0$ smaller than the distances from $z$ to the closest support points strictly to its left and right. Write $w_\pm$ for the constant velocities on the two sides. For $0<h\le L_0$,
\begin{equation}
 u\big(B(z\pm h)-B(z)\big)=P(z\pm h)\pm hw_\pm\ge-h|w_\pm| .
\end{equation}
Choose~$K,L_0^{-1}\in\mathbb N$ with~$K\ge\max(|w_-|,|w_+|)/u$, decreasing~$L_0$ if necessary. Then~$z$ belongs to the set~$\mathcal C$ of \emph{candidate minima} for~$K,L_0$, defined by
\begin{equation}\label{candidate-minima}
 z\in\mathcal C\quad\Longleftrightarrow\quad
 B(z+s)-B(z)\ge-K|s|\quad\text{for every } |s|\le L_0\,.
\end{equation}
The parameters may depend on the zero. We first work with fixed~$K,L_0$.

\emph{Counting candidate minima.}
Consider a deterministic interval~$J=[x,x+h]$ with~$0<h<L_0/2$. Set
\begin{equation}
 a_0=\osc_J B+Kh,\qquad \mathcal G_J=\sigma\big(B(v)-B(x):v\in J\big)\,.
\end{equation}
If~$z\in J\cap\mathcal C$ and~$0\le r\le L_0/2$, both~$x-r$ and~$x+h+r$ are within~$r+h<L_0$ of~$z$. By~\eqref{candidate-minima},
\begin{align}
 B(x-r)-B(x)+Kr
 &\ge B(z)-B(x)-K(z-x)\ge-a_0\,,\notag\\
 B(x+h+r)-B(x+h)+Kr
 &\ge B(z)-B(x+h)-K(x+h-z)\ge-a_0\,.\label{two-exterior}
\end{align}
The Brownian motions in~\eqref{two-exterior} are independent of one another and of~$\mathcal G_J$. Hence, for a standard Brownian motion~$W$ and~$T=L_0/2$,
\begin{equation}\label{exterior-square}
 \Pb(J\cap\mathcal C\ne\varnothing\mid\mathcal G_J)
 \le\left.\Pb\left(\inf_{0\le r\le T}(W(r)+Kr)\ge-v\right)^2\right|_{v=a_0}\,.
\end{equation}

To estimate the probability on the right, fix~$v\ge0$ and~$0<T\le L_0$. By Brownian scaling, with~$a=v/\sqrt T$ and~$b=K\sqrt T$,
\begin{equation}
 \Pb\left(\inf_{0\le r\le T}(W(r)+Kr)\ge-v\right)
 =\Pb\left(\inf_{0\le r\le1}(a+W(r)+br)\ge0\right)\,.
\end{equation}
On a partition~$0=t_0<\cdots<t_m=1$, write~$v_i$ for the successive positions with~$v_0=a$. The likelihood ratio for adding drift~$b$ is
\begin{align}
 \prod_{i=1}^m
 \exp\left(\frac{(\Delta v_i)^2-(\Delta v_i-b\Delta t_i)^2}{2\Delta t_i}\right)
 &=\exp\left(b\sum_i\Delta v_i-\frac{b^2}2\sum_i\Delta t_i\right)
 =e^{b(v_m-a)-b^2/2}\,.
\end{align}
Along the dyadic partitions, the events of nonnegativity decrease to survival on~$[0,1]$ by continuity. The likelihood ratio is the same integrable function of the endpoint on each partition. By reflection at zero~\cite[Exercise~7.4.3(a), (7.4.8)]{Durrett},
\begin{align}
 &\Pb\left(\inf_{0\le r\le1}(a+W(r)+br)\ge0\right)\notag\\
 &\qquad=\int_0^\infty e^{b(y-a)-b^2/2}
 \frac{e^{-(y-a)^2/2}-e^{-(y+a)^2/2}}{\sqrt{2\pi}}\,\dd y\notag\\
 &\qquad=\Phi(a+b)-e^{-2ab}\Phi(b-a)\,,
\end{align}
where we used
\begin{align}
 b(y-a)-b^2/2-(y-a)^2/2&=-(y-a-b)^2/2\,,\notag\\
 b(y-a)-b^2/2-(y+a)^2/2&=-(y+a-b)^2/2-2ab\,.
\end{align}
Consequently,
\begin{align}
 &\Pb\left(\inf_{0\le r\le T}(W(r)+Kr)\ge-v\right)\notag\\
 &\qquad=\int_{b-a}^{b+a}\frac{e^{-y^2/2}}{\sqrt{2\pi}}\,\dd y
   +(1-e^{-2ab})\Phi(b-a)\notag\\
 &\qquad\le\frac{2a}{\sqrt{2\pi}}+2ab\le C_{K,L_0}\frac v{\sqrt T}\,.\label{drift-reflection}
\end{align}

Using~\eqref{drift-reflection} with~$T=L_0/2$ in~\eqref{exterior-square}, we deduce
\begin{equation}\label{candidate-conditional}
 \Pb(J\cap\mathcal C\ne\varnothing\mid\mathcal G_J)\le C_{K,L_0}a_0^2\,.
\end{equation}
For~$p=2,4$, Brownian scaling and reflection give
\begin{align}
 \E a_0^p
 &\le 2^{p-1}\big(h^{p/2}\E[(\osc_{[0,1]}W)^p]+K^ph^p\big)
 \le C_{p,K,L_0}h^{p/2}\,.\label{cell-oscillation-moments}
\end{align}
Let~$N_h$ count the cells~$[jh,(j+1)h]$, $j\in\Z$, meeting a bounded interval~$I$ and containing a candidate minimum. Thus,
\begin{equation}
 \E N_h\le (|I|/h+2)C_{K,L_0}\E a_0^2\le C'_{K,L_0}(|I|+2h)\,.
\end{equation}
Any finite subset of~$\mathcal C\cap I$ eventually has mutual distances greater than~$2^{-m}$. By Fatou's lemma,
\begin{align}
 \E\#(\mathcal C\cap I)
 &\le\E\liminf_{m\to\infty}N_{2^{-m}}
 \le\liminf_{m\to\infty}\E N_{2^{-m}}
 \le C_{K,L_0}|I|\,.\label{brownian-count}
\end{align}
In particular, for fixed~$K,L_0$ the set of candidate minima is almost surely locally finite and its mean counting measure is absolutely continuous.

\emph{Strict minimality.}
We claim that almost surely, for every candidate minimum~$z$,
\begin{equation}\label{strict-B-minimum}
 B(z+s)-B(z)>|s|\qquad\text{for all sufficiently small }0<|s| .
\end{equation}
The size of the neighborhood may depend on~$z$. Since~$z$ itself may depend on the entire path, we return to the deterministic cells used in the proof of~\eqref{brownian-count}.

Fix~$K,L_0$ and a bounded interval~$I$. Let $h=2^{-m}<\min(1,L_0/8)$ and suppose that $[x,x+h]$ contains a candidate~$z$ for which $B(y)-B(z)\le2h$ at some $y\in[z+h,z+2h]$. On $J=[x,x+3h]$, consider the minima of $B-B(x+h)$ to the left and right of $x+h$, respectively,
\begin{equation}
 m_1=\min_{x\le v\le x+h}\big(B(v)-B(x+h)\big),\qquad
 m_2=\min_{x+h\le v\le x+3h}\big(B(v)-B(x+h)\big).
\end{equation}
Writing $b=B(z)-B(x+h)$, we have
\begin{equation}
 b-Kh\le m_1\le b,\qquad b-3Kh\le m_2\le b+2h .
\end{equation}
Indeed, for~$v\in[x,x+3h]$,
\begin{equation}
 B(v)-B(x+h)\ge b-K|v-z|\,,
 \qquad |v-z|\le
 \begin{cases}
 h &\text{if }x\le v\le x+h\,,\\
 3h &\text{if }x+h\le v\le x+3h\,.
 \end{cases}
\end{equation}
The upper bounds follow by testing at~$z$ and~$y$, respectively. Thus,~$|m_1-m_2|\le(3K+2)h$. The two minima are independent since they depend on increments on opposite sides of~$x+h$. By reflection, $-m_2$ has the law of~$\sqrt{2h}\,|W(1)|$. Hence,
\begin{align}
 \Pb\big(|m_1-m_2|\le(3K+2)h\mid m_1\big)
 &=\int_{-\infty}^0\one_{\{|m_1-v|\le(3K+2)h\}}
       \frac{e^{-v^2/(4h)}}{\sqrt{\pi h}}\,\dd v\notag\\
 &\le\frac{2(3K+2)h}{\sqrt{\pi h}}\le C_K\sqrt h\,.
\end{align}

Denote by~$F_x$ the event that such a pair~$z,y$ exists with~$z\in[x,x+h]$. Since~$3h<L_0/2$, we can apply~\eqref{candidate-conditional} on~$J=[x,x+3h]$ with~$a_0=\osc_J B+3Kh$. The two minima are~$\mathcal G_J$-measurable, so
\begin{align}
 \Pb(F_x\mid\mathcal G_J)
 &\le\one_{\{|m_1-m_2|\le(3K+2)h\}}
       \Pb(J\cap\mathcal C\ne\varnothing\mid\mathcal G_J)\notag\\
 &\le C_{K,L_0}a_0^2\one_{\{|m_1-m_2|\le(3K+2)h\}}\,.
\end{align}
By Cauchy--Schwarz and~\eqref{cell-oscillation-moments} with~$p=4$,
\begin{align}
 \Pb(F_x)
 &\le C_{K,L_0}(\E a_0^4)^{1/2}\Pb\big(|m_1-m_2|\le(3K+2)h\big)^{1/2}\notag\\
 &\le C'_{K,L_0}h\,h^{1/4}=C'_{K,L_0}h^{5/4}\,.
\end{align}
Reflection in rank gives the same estimate for~$y\in[z-2h,z-h]$. With~$h=2^{-m}$, put
\begin{equation}
 E_m=\{\exists z\in I\cap\mathcal C,\ \exists s,\ h\le|s|\le2h,\ B(z+s)-B(z)\le2h\}\,.
\end{equation}
Summing over the cells meeting~$I$, we obtain for~$m_0$ sufficiently large,
\begin{align}
 \sum_{m\ge m_0}\Pb(E_m)
 &\le 2C_{K,L_0}\sum_{m\ge m_0}(|I|2^m+2)\,2^{-5m/4}\notag\\
 &\le C_{K,L_0,I}\sum_{m\ge m_0}2^{-m/4}<\infty\,.
\end{align}
By Borel--Cantelli, almost surely for all sufficiently large~$m$,
\begin{equation}
 z\in I\cap\mathcal C,\qquad 2^{-m}\le|s|\le2^{1-m}
 \quad\Longrightarrow\quad B(z+s)-B(z)>2^{1-m}\ge|s|\,.
\end{equation}
Taking the countable intersection over~$I=[-n,n]$ and~$K,L_0^{-1},n\in\mathbb N$ proves~\eqref{strict-B-minimum}.

For the related problem in which~\eqref{candidate-minima} is required for every~$s\in\R$, the points~$z$ form the contact set of~$B$ with its greatest~$K$-Lipschitz minorant. For this global problem, we refer to Abramson and Evans~\cite{AE}. Their result on one-sided Dini derivatives~\cite[Definition~4.1, Remarks~4.2--4.3 and Theorem~4.6]{AE}, deduced from a theorem of Vigon~\cite[Theorem~2.6]{Vigon}, also gives an alternative proof of~\eqref{strict-B-minimum}.

\emph{Heights and slopes at the minima.}
Fix two or three closed intervals~$[a_j,b_j]$ with rational endpoints and~$b_j<a_{j+1}$. Let~$\mathcal G$ be the~$\sigma$-field generated by the increments inside these intervals. The leftmost minimizer~$x_j$ in each interval is~$\mathcal G$-measurable, and
\begin{equation}
 B(x_{j+1})-B(x_j)=B(b_j)-B(x_j)
 +\underbrace{B(a_{j+1})-B(b_j)}_{Z_j}+B(x_{j+1})-B(a_{j+1})\,.
\end{equation}
The~$Z_j$ are independent centered Gaussian random variables, independent of~$\mathcal G$. Writing~$x=x_1$ and~$y=x_2$, we obtain
\begin{equation}
 \Var\big(B(y)-B(x)\mid\mathcal G\big)=\Var(Z_1)=a_2-b_1>0\,.
\end{equation}
For three intervals, write~$z=x_3$. Collinearity requires
\begin{equation}
 (z-y)(B(y)-B(x))-(y-x)(B(z)-B(y))=0 .
\end{equation}
The conditional variance of the left-hand side is
\begin{align}
 &\Var\big((z-y)(B(y)-B(x))-(y-x)(B(z)-B(y))\mid\mathcal G\big)\notag\\
 &\qquad=\Var\big((z-y)Z_1-(y-x)Z_2\mid\mathcal G\big)\notag\\
 &\qquad=(z-y)^2(a_2-b_1)+(y-x)^2(a_3-b_2)>0\,.
\end{align}
Since both conditional Gaussian laws are nondegenerate, the two events have conditional probability zero. Every pair or triple of distinct strict local minima can be isolated by one of these countably many choices of intervals. Thus, almost surely no two have equal heights and no three are collinear.

In particular, by~\eqref{chord} we have~$w\ne0$ on each gap~$(a,b)$. An interior zero~$P(y)=0$ would give three collinear minima~$a,y,b$, since
\begin{equation}
 \frac{B(y)-B(a)}{y-a}=\frac wu=\frac{B(b)-B(y)}{b-y}\,.
\end{equation}
Thus,~$\spt\mu=\{P=0\}$ for any stationary solution of positive slope. For the subsequential limiting law, by~\eqref{inclusions},
\begin{equation}
 \label{support}\spt\mu=\spt\mathcal O=\{P=0\},\qquad
 \Pb(w_\pm(z)\ne0\text{ at every support point }z)=1 .
\end{equation}
Here,~$w_-,w_+$ denote the velocities on the intervals immediately to the left and right of~$z$.

\emph{The distance between the two points bracketing zero.}
For fixed~$K,L_0$, by~\eqref{brownian-count},
\begin{equation}
 \Pb(0\in\mathcal C)\le\E\#(\mathcal C\cap[-h,h])
 \le 2C_{K,L_0}h\xrightarrow[h\downarrow0]{}0\,.
\end{equation}
Taking the union over~$K,L_0^{-1}\in\mathbb N$, we see that almost surely~$0\notin\spt\mu$. Since the support is locally finite and unbounded in both directions, the two consecutive points bracketing zero are well defined.

Fix two disjoint closed rational intervals~$J_1,J_2$, with~$J_1$ to the left of~$J_2$. For fixed~$K,L_0$, put
\begin{equation}
 \mathcal C_i=\{z\in\mathcal C:[z-L_0,z+L_0]\subset J_i\},\qquad
 \zeta_i(A)=\E\#(\mathcal C_i\cap A)\qquad(i=1,2)\,.
\end{equation}
The counting measures depend only on the increments in their respective intervals and hence are independent. By~\eqref{brownian-count}, $\zeta_i\ll\dd x$. For any prescribed Lebesgue null set~$E$,
\begin{align}
 \E\sum_{x\in\mathcal C_1}\sum_{y\in\mathcal C_2}\one_{\{y-x\in E\}}
 &=\iint\one_{\{y-x\in E\}}\,\zeta_1(\dd x)\zeta_2(\dd y)\notag\\
 &=\int\zeta_2(x+E)\,\zeta_1(\dd x)=0\,.
\end{align}
Every pair of distinct support points is covered by such a choice of intervals and parameters, increasing~$K$ and decreasing~$L_0$ if necessary. Thus, the distance~$D$ at time zero satisfies
\begin{equation}
 \Pb(D\in E)\le
 \sum_{K,L_0^{-1}\in\mathbb N}\ \sum_{J_1,J_2}
 \E\sum_{x\in\mathcal C_1}\sum_{y\in\mathcal C_2}\one_{\{y-x\in E\}}=0\,,
\end{equation}
where the second sum is over the ordered pairs of intervals above. This proves that~$D$ has a density.

\subsection{Fixed slope and conservation of mean spacing}\label{sec:slope}
We now prove uniqueness in~\Cref{prop:uniq} and identify the slope of the subsequential limits constructed in~\Cref{sec:limit}. Both arguments use the same consequence of stationarity in time. We test the equation for the velocity against a function of the increments of a primitive of the spacing measure. Since we have only a first moment bound for the mass of a bounded interval, we first truncate the increments.

\subsubsection{Uniqueness at fixed slope}
Let~$h$ be a right-continuous primitive of~$\mu$ in rank and let~$W=w$. We shall also use the identity below with~$\dd h=\mu-l\,\dd x$ for a constant~$l$, or with~$\dd h=\mu_1-\mu_2$ and~$W=w_1-w_2$ for two jointly stationary solutions. For~$a>0$, we set
\begin{equation}
 J_af(x)=\frac1a\int_0^a f(x+r)\,\dd r\,,\qquad
 Z_a(y)=J_ah(y)-J_ah(0)\,.
\end{equation}
For~$y\in\R$, with the usual orientation of the integral when~$y<0$, let
\begin{equation}
 \phi(z)=\frac1a\int_0^y\one_{(s,s+a]}(z)\,\dd s\,,\qquad
 \phi'=\frac{\one_{(0,a)}-\one_{(y,y+a)}}a\quad\text{a.e.}
\end{equation}
By Fubini's theorem and translation invariance of the mean total variation measure,
\begin{align}
 \int\phi\,\dd h
 &=\frac1a\int_0^y\big(h(s+a)-h(s)\big)\,\dd s
 =\frac1a\int_0^a\big(h(y+r)-h(r)\big)\,\dd r=Z_a(y)\,,\notag\\
 \E|Z_a(y)|&\le\frac1a\int_0^a\E|h(y+r)-h(r)|\,\dd r
 \le |y|\E|\dd h|([0,1))\,.
\end{align}

To use~$\phi$ in~\eqref{weak}, let~$\phi_\varepsilon=\rho_\varepsilon*\phi$, where~$\rho_\varepsilon$ is a smooth approximate identity supported in~$[-\varepsilon,\varepsilon]$. Take a compact interval~$K$ containing the supports for~$0<\varepsilon\le1$. For~$t\ge0$,
\begin{align}
 |(\mu_t-\mu_0)(\phi_\varepsilon-\phi)|
 &\le\big(\mu_t(K)+\mu_0(K)\big)\|\phi_\varepsilon-\phi\|_\infty\longrightarrow0\,,\notag\\
 \left|\int_0^t\!\!\int_K w(x,s)(\phi_\varepsilon'-\phi')(x)\,\dd x\,\dd s\right|
 &\le\sqrt t\,\|w\|_{L^2(K\times[0,t])}\|\phi_\varepsilon'-\phi'\|_{L^2(\R)}\longrightarrow0\,.
\end{align}
Since~$-\int W\phi'=J_aW(y)-J_aW(0)$ and the contribution of~$l\,\dd x$ is independent of time, we obtain in all three cases
\begin{equation}\label{increments}
 Z_a(y,t)-Z_a(y,0)=\int_0^t\big(J_aW(y,s)-J_aW(0,s)\big)\,\dd s\,.
\end{equation}

Let~$g_A$ be a smooth odd function equal to the identity on~$[-A,A]$, with~$|g_A|\le2A$ and~$0\le g_A'\le1$. For~$G_A(z)=\int_0^z g_A(r)\,\dd r$, we have
\begin{align}
 \E|G_A(Z_a(y))|&\le2A\E|Z_a(y)|<\infty\,,\notag\\
 \int_0^1\E\big|g_A(Z_a(y,t))(J_aW(y,t)-J_aW(0,t))\big|\,\dd t
 &\le4A\E\int_0^1|W(x,0)|\,\dd x<\infty\,.
\end{align}
Hence, by stationarity in time, the chain rule in~\eqref{increments} and Fubini's theorem,
\begin{align}
 0&=\E\big[G_A(Z_a(y,1))-G_A(Z_a(y,0))\big]\notag\\
 &=\int_0^1\E\big[g_A(Z_a(y,t))(J_aW(y,t)-J_aW(0,t))\big]\,\dd t\notag\\
 &=\E\big[g_A(Z_a(y))(J_aW(y)-J_aW(0))\big]\,.
\end{align}
Translating by~$-y$ and using the oddness of~$g_A$, we obtain
\begin{align}
 \E[g_A(Z_a(y))J_aW(y)]
 &=\E[g_A(Z_a(y))J_aW(0)]\notag\\
 &=\E[g_A(J_ah(0)-J_ah(-y))J_aW(-y)]\notag\\
 &=-\E[g_A(Z_a(-y))J_aW(-y)]\,.
\end{align}
Integration in~$y$ therefore gives, for every~$R>0$,
\begin{equation}\label{station}
 \E\int_{-R}^R g_A(Z_a(y))J_aW(y)\,\dd y=0\,.
\end{equation}

We claim that~\eqref{station} also holds with~$J_0W=W$ and~$Z_0(y)=h(y)-h(0)$. Indeed, on~$I=[-R,R]$, by continuity of translations in~$L^1_{\rm loc}$,
\begin{align}
 \int_I|J_aW-W|
 &\le\frac1a\int_0^a\!\!\int_I|W(y+r)-W(y)|\,\dd y\,\dd r
 \xrightarrow[a\downarrow0]{}0\quad\text{a.s.}\,,\notag\\
 \int_I|J_aW-W|&\le2\int_{-R}^{R+1}|W|\qquad(0<a\le1)\,.
\end{align}
By right continuity,~$Z_a(y)\to Z_0(y)$. Since~$\E\int_{-R}^{R+1}|W|<\infty$, dominated convergence gives
\begin{align}
 &\E\int_I|g_A(Z_a)J_aW-g_A(Z_0)W|\notag\\
 &\qquad\le2A\E\int_I|J_aW-W|
 +\E\int_I|g_A(Z_a)-g_A(Z_0)|\,|W|\xrightarrow[a\downarrow0]{}0\,.
\end{align}

\emph{Equality of the supports.}
Consider two solutions of the same slope~$l>0$. Denote by~$\nu$ the law of~$\xi$ and by~$K_i(\xi,\dd X_i)$ the regular conditional law of~$X_i=(\mu_i,w_i)$ given~$\xi$ on the path spaces of~\Cref{sec:limit} (see~\cite[Theorems~4.1.17--4.1.18]{Durrett}). We recover~$P_i$ by~\eqref{pressure-recovery}.

For each space-time translation~$\theta$, stationarity and uniqueness of the conditional law give
\begin{equation}
 K_i(\theta\xi,\cdot)=\theta_\# K_i(\xi,\cdot)\qquad\text{for }\nu\text{-a.e. }\xi\,.
\end{equation}
Consequently, the coupling obtained by taking the two solutions conditionally independent given~$\xi$ is stationary. Indeed,
\begin{align}
 &\theta_\#\big(\nu(\dd\xi)K_1(\xi,\dd X_1)K_2(\xi,\dd X_2)\big)\notag\\
 &\qquad=(\theta_\#\nu)(\dd\xi)K_1(\xi,\dd X_1)K_2(\xi,\dd X_2)
 =\nu(\dd\xi)K_1(\xi,\dd X_1)K_2(\xi,\dd X_2)\,.
\end{align}

Take a right-continuous~$h$ with~$\dd h=\mu_1-\mu_2$. Since the noise is the same for the two solutions,
\begin{equation}
 q=P_1-P_2\,,\qquad W=w_1-w_2=-\partial_x q\,.
\end{equation}
In particular,~$q$ is locally absolutely continuous in rank. By complementarity and equality of the slopes,
\begin{align}
 q\,\dd h&=(P_1-P_2)(\mu_1-\mu_2)=-P_1\mu_2-P_2\mu_1\le0\,,\notag\\
 h(y)-h(0)&=o(|y|)\qquad\text{as }|y|\to\infty\,.\label{cross-complement}
\end{align}
For~$z\in\spt\mu_1\cup\spt\mu_2$ and~$x\in\R$, set
\begin{equation}
 H_A(z,x)=-q(z)\big(g_A(h(z)-h(x))-g_A(h(z-)-h(x))\big)\ge0\,.
\end{equation}
Indeed,~$-q(z)\Delta h(z)\ge0$ by~\eqref{cross-complement}, where~$\Delta h(z)=h(z)-h(z-)$, and~$g_A$ is nondecreasing. The supports are locally finite and, by stationarity in rank, almost surely neither endpoint of~$[-R,R]$ is an atom. Integrating by parts gives
\begin{align}
 \int_{-R}^R g_A(h(y)-h(0))W(y)\,\dd y
 &=-\big[q(y)g_A(h(y)-h(0))\big]_{-R}^R
   -\sum_{z\in[-R,R]}H_A(z,0)\,.
\end{align}
Both the integral and the boundary term are integrable. Taking expectations and using~\eqref{station} with~$a=0$, we obtain
\begin{equation}\label{jump-estimate}
 0\le\E\sum_{z\in[-R,R]}H_A(z,0)
 \le 2A\E[|q(-R)|+|q(R)|]=4A\E|q(0)|\,.
\end{equation}

To use the sublinearity in~\eqref{cross-complement}, we first translate so as to sum over a fixed interval. By Tonelli's theorem and stationarity in rank,
\begin{align}
 \E\sum_{z\in[0,1]}\int_{z-R}^{z+R}H_A(z,x)\,\dd x
 &=\int_\R\E\sum_{z\in[0,1]}\one_{\{|z-x|\le R\}}H_A(z,x)\,\dd x\notag\\
 &=\E\sum_{y\in[-R,R]}H_A(y,0)\int_\R\one_{\{y+x\in[0,1]\}}\,\dd x\notag\\
 &=\E\sum_{y\in[-R,R]}H_A(y,0)\,.\label{jump-translate}
\end{align}
We record a consequence of sublinearity which we shall use again below. Given~$\varepsilon>0$, take~$R_\varepsilon$ such that~$|h(x)-h(0)|\le\varepsilon|x|$ for~$|x|\ge R_\varepsilon$. For each fixed~$b\ge0$,
\begin{align}
 \frac1R\sup_{|x|\le R+b}|h(x)-h(0)|
 &\le\frac1R\sup_{|x|\le R_\varepsilon}|h(x)-h(0)|+\varepsilon\left(1+\frac bR\right)\,,\notag\\
 \limsup_{R\to\infty}\frac1R\sup_{|x|\le R+b}|h(x)-h(0)|&\le\varepsilon\,.\label{uniform-sublinear}
\end{align}
Let~$\varepsilon\downarrow0$. Fix~$\delta>0$ and set~$A=\delta R$. Almost surely, for all sufficiently large~$R$,
\begin{equation}
 \sup_{\substack{z\in[0,1]\\|x-z|\le R}}\max\{|h(z)-h(x)|,|h(z-)-h(x)|\}
 \le2\sup_{|v|\le R+1}|h(v)-h(0)|\le\delta R\,.
\end{equation}
Hence, for such~$R$,
\begin{equation}
 \frac1{2R}\sum_{z\in[0,1]}\int_{z-R}^{z+R}H_{\delta R}(z,x)\,\dd x
 =\sum_{z\in[0,1]}-q(z)\Delta h(z)\,.
\end{equation}
Applying Fatou's lemma to the left-hand side and then using~\eqref{jump-translate} and~\eqref{jump-estimate}, we obtain
\begin{align}
 0\le \E[(P_1\mu_2+P_2\mu_1)([0,1])]
 &=\E\sum_{z\in[0,1]}-q(z)\Delta h(z)\notag\\
 &\le\liminf_{R\to\infty}\frac1{2R}\E\sum_{y\in[-R,R]}H_{\delta R}(y,0)
 \le 2\delta\E|q(0)|\,.
\end{align}
Letting~$\delta\downarrow0$ and translating by all integers, we deduce that~$P_1\mu_2=P_2\mu_1=0$ almost surely. In particular,
\begin{equation}
 z\in\spt\mu_2\quad\Longrightarrow\quad
 0=P_1(z)\mu_2(\{z\})\quad\Longrightarrow\quad
 z\in\{P_1=0\}=\spt\mu_1\,,
\end{equation}
where we used~\eqref{support}. Interchanging the indices gives equality of the supports.

\emph{Equality of the masses.}
Let~$a<b$ be successive points of the common support. On~$(a,b)$,~\eqref{chord} yields for~$i=1,2$
\begin{align}
 w_i&=u\frac{B(b)-B(a)}{b-a},\notag\\
 P_i(x)&=u\left(B(x)-\frac{b-x}{b-a}B(a)-\frac{x-a}{b-a}B(b)\right).
\end{align}
Thus,~$P_1=P_2$ everywhere and~$w_1=w_2$ almost everywhere in rank at each fixed time. In particular, for integers~$n\ge1$,
\begin{equation}
 \E\int_{-n}^n\int_{-n}^n |w_1-w_2|^2(x,t)\,\dd x\,\dd t
 =\int_{-n}^n\E\|w_1(\cdot,t)-w_2(\cdot,t)\|_{L^2(-n,n)}^2\,\dd t=0\,.
\end{equation}
Subtracting~\eqref{weak} on a countable determining family now gives almost surely for all times
\begin{align}
 (\mu_{1,t}-\mu_{2,t})(\phi)-(\mu_{1,0}-\mu_{2,0})(\phi)
 &=-\int_0^t\int (w_1-w_2)(x,b)\phi'(x)\,\dd x\,\dd b=0\,.
\end{align}
Thus,~$\sigma=\mu_{1,0}-\mu_{2,0}$ is invariant under time translations, hence independent of~$\xi$ by~\eqref{invariant-noise}. For the set~$\mathcal C$ of~\Cref{sec:geometry} at fixed~$K,L_0$, we have~$\Pb(x\in\mathcal C)=0$ at every deterministic~$x$ by~\eqref{brownian-count}. By independence,
\begin{equation}
 \E\left[|\sigma|(\mathcal C\cap[-n,n])\mid\sigma\right]
 =\int_{[-n,n]}\Pb(x\in\mathcal C)\,|\sigma|(\dd x)=0\,.
\end{equation}
The union over~$K,L_0^{-1},n\in\mathbb N$ of these sets carries~$|\sigma|$. Thus,~$\sigma=0$ almost surely, proving uniqueness.

For two conditionally independent copies~$X_1,X_2$ of the same solution, write~$p_A=\Pb(X_1\in A\mid\xi)$. For every~$A$ in a countable separating algebra of the path space,
\begin{equation}
 \E[p_A(1-p_A)]=\Pb(X_1\in A,X_2\notin A)=0,\qquad
 \E[(\one_{\{X_1\in A\}}-p_A)^2]=\E[p_A(1-p_A)]=0\,.
\end{equation}
Thus, the indicators generating~$\sigma(X_1)$ are measurable in~$\xi$ up to null sets. The same holds at any prescribed countable collection of times by~\eqref{left-recovery} and~\eqref{pressure-recovery}.

\subsubsection{Regression and change of slope}
We next show that the noise in the limiting evolution satisfies the regression identity with respect to the joint past, even when the microscopic self-propulsions do not satisfy~\eqref{eq:predict}. By uniqueness, it suffices to construct a solution with this property at each slope. We first do so at one slope using stationary Ornstein--Uhlenbeck self-propulsions.

\emph{Regression at one slope.}
Let~$\mathcal F_s$ denote the joint past through time~$s$. Fix a rational~$h\ge0$,~$f\in C_c^\infty(\R)$ and a bounded continuous cylinder function~$\Psi$ of~$(B,\mu,w)$ at rational times through zero. Denote by~$\Psi^M$ the corresponding function of the fields on the finite file. Including the independent shift~$\theta$ in~$\mathcal F_0^M$, we have by~\eqref{eq:predict}
\begin{align}
 \E[\Psi^M\xi_h^M(f)]
 &=\E\left[\Psi^M\sum_i\sqrt M\int_{y_{i-1}}^{y_i} f(x)\,\dd x\,
       \E[G_i(h)\mid\mathcal F_0^M]\right]
 =e^{-h}\E[\Psi^M\xi_0^M(f)]\,.
\end{align}
For large~$M$, the cells meeting~$\spt f$ have distinct ranks modulo~$N$. Thus,
\begin{align}
 \E[|\xi_h^M(f)|^2\mid\theta]
 &=M\sum_i\left(\int_{y_{i-1}}^{y_i}f\right)^2
 \le M\sum_i\frac1M\int_{y_{i-1}}^{y_i} f^2=\|f\|_{L^2}^2\,.\label{noise-test-bound}
\end{align}
The same estimate holds for compactly supported~$f\in L^2(\R)$.

By~\eqref{extraction-ranks} and the fourth moment estimate~\eqref{rank-B-fourth}, we have~$B^M(x,h)\to B(x,h)$ in~$L^2(\Pb)$ for each~$x$. Applying~\eqref{noise-test-bound} to the indicator of the interval with endpoints~$0,x$, we obtain, for~$x\in\spt f$ and all sufficiently large~$M$,
\begin{equation}
 \|B^M(x,h)-B(x,h)\|_{L^2(\Pb)}\le2\sqrt{|x|}\,.
\end{equation}
Consequently, by integration by parts and dominated convergence,
\begin{align}
 \|\xi_h^M(f)-\xi_h(f)\|_{L^2(\Pb)}
 &\le\int_\R |f'(x)|\,\|B^M(x,h)-B(x,h)\|_{L^2(\Pb)}\,\dd x\longrightarrow0\,.
\end{align}
Since~$\Psi^M\to\Psi$ almost surely by~\eqref{extraction-ranks}, we find
\begin{align}
 |\E[\Psi^M\xi_h^M(f)]-\E[\Psi\xi_h(f)]|
 &\le \|\Psi^M-\Psi\|_{L^2(\Pb)}\|f\|_{L^2}\notag\\
 &\quad+\|\Psi\|_\infty\|\xi_h^M(f)-\xi_h(f)\|_{L^2(\Pb)}\longrightarrow0\,.
\end{align}
Applying this estimate at~$h$ and at zero gives~$\E[\Psi(\xi_h(f)-e^{-h}\xi_0(f))]=0$.

Since~$\lambda$ is determined by~$\mu_0$, the monotone class theorem applied to bounded continuous cylinder functions of~$\mu_0$ allows us to multiply~$\Psi$ by~$g(\lambda)$ for any bounded Borel~$g$. Thus,
\begin{equation}
 0=\E[g(\lambda)\Psi(\xi_h(f)-e^{-h}\xi_0(f))]
 =\int g(l)\E_l[\Psi(\xi_h(f)-e^{-h}\xi_0(f))]\,\operatorname{Law}(\lambda)(\dd l).
\end{equation}
Varying~$g$ gives, for almost every slope~$l$,
\begin{equation}
 \E_l[\Psi(\xi_h(f)-e^{-h}\xi_0(f))]=0\,.
\end{equation}
We take the intersection over a countable determining algebra of cylinder functions, rational~$h\ge0$ and a countable family in~$C_c^\infty(\R)$ dense in~$L^2(\R)$. Fix a positive slope~$l$ in this set of full measure for which the conclusions of~\Cref{sec:limit} hold under~$\Pb_l$.

By continuity, the rational past determines the past of~$B,\mu$. For~$w$, let~$q_j(t)=2^{-j}\floor{2^jt}$ for~$t\le0$. By stationarity and continuity in mean square, for every compact interval~$K$ and~$T>0$,
\begin{align}
 &\E_l\|w(q_j(t))-w(t)\|_{L^2(K)}^2+
 \int_{-T}^0\E_l\|w(q_j(s))-w(s)\|_{L^2(K)}^2\,\dd s\notag\\
 &\qquad\le(1+T)\sup_{|h|\le2^{-j}}\E_l\|w(h)-w(0)\|_{L^2(K)}^2\longrightarrow0\,.
\end{align}
Thus, the rational past recovers both the fixed slices and the space-time field of~$w$, and hence~$P$ by~\eqref{pressure-recovery}. The monotone class theorem now gives the identity for all bounded~$\mathcal F_0$-measurable~$\Psi$. Since the Gaussian marginal is unchanged,
\begin{align}
 \E_l|\xi_h(f)-\xi_{h'}(g)|^2
 &\le 2\E_l|\xi_h(f-g)|^2+2\E_l|\xi_h(g)-\xi_{h'}(g)|^2\notag\\
 &=2\|f-g\|_{L^2}^2+4(1-e^{-|h-h'|})\|g\|_{L^2}^2\,.
\end{align}
By approximation, we conclude that
\begin{equation}
 \E_l[\xi_h(f)\mid\mathcal F_0]=e^{-h}\xi_0(f)\qquad(h\ge0,\ f\in L^2(\R))\,.
\end{equation}

\emph{Change of slope.}
For~$c>0$, keeping time fixed, set
\begin{equation}\label{rank-dilation}
 B_c(x)=\sqrt c\, B(x/c)\,,\quad w_c(x)=\frac{w(x/c)}{\sqrt c}\,,\quad
 P_c(x)=\sqrt c\, P(x/c)\,,\quad \mu_c(E)=\frac{\mu(E/c)}{\sqrt c}\,.
\end{equation}
The rescaled fields are jointly stationary since translation in rank by~$r$ corresponds to translation by~$r/c$ before rescaling. The field~$\xi_c=\partial_x B_c$ is centered Gaussian with
\begin{align}
 \xi_{c,t}(f)&=\sqrt c\,\xi_t(f(c\,\cdot))\,,\notag\\
 \E_l[\xi_{c,t}(f)\xi_{c,s}(g)]
 &=ce^{-|t-s|}\int_\R f(cy)g(cy)\,\dd y=e^{-|t-s|}\int_\R fg\,.
\end{align}
For~$\phi\in C_c^\infty(\R)$, we have
\begin{align}
 \partial_t\mu_c(\phi)
 &=c^{-1/2}\partial_t\mu(\phi(c\,\cdot))
 =-\sqrt c\int w(y)\phi'(cy)\,\dd y\notag\\
 &=-\int c^{-1/2}w(x/c)\phi'(x)\,\dd x
 =-\int w_c(x)\phi'(x)\,\dd x\,,\notag\\
 uB_c(x)-P_c(x)+P_c(0)
 &=\sqrt c\int_0^{x/c} w(y)\,\dd y=\int_0^x w_c(y)\,\dd y\,.
\end{align}
Moreover, for bounded Borel sets~$E$,
\begin{align}
 \int_E P_c\,\dd\mu_c
 &=\int_{E/c}\sqrt c\,P(y)c^{-1/2}\,\mu(\dd y)=0\,,\notag\\
 \E_l\mu_c([0,1])&=c^{-1/2}\E_l\mu([0,1/c])=c^{-3/2}\E_l\mu([0,1])\,,\notag\\
 \E_l\int_0^1 w_c^2\,\dd x&=\E_l\int_0^{1/c}w^2\,\dd x=\frac1c\E_l\int_0^1w^2\,\dd x\,.
\end{align}
Writing~$\pi(l)=\E_l P(0)$, we obtain
\begin{align}
 \lim_{R\to\infty}\frac{\mu_c([0,R])}{R}
 &=c^{-3/2}\lim_{R\to\infty}\frac{\mu([0,R/c])}{R/c}=c^{-3/2}l\,,\notag\\
 \lim_{R\to\infty}\frac{\mu_c([-R,0])}{R}
 &=c^{-3/2}\lim_{R\to\infty}\frac{\mu([-R/c,0])}{R/c}=c^{-3/2}l\,,\qquad
 \E_l P_c(0)=\sqrt c\,\pi(l)\,.
\end{align}
The inverse dilation has factor~$1/c$ and also preserves time. Thus, the joint past~$\mathcal F_0^c$ of the rescaled fields coincides with~$\mathcal F_0$, whence
\begin{equation}
 \E_l[\xi_{c,h}(f)\mid\mathcal F_0^c]
 =\sqrt c\,\E_l[\xi_h(f(c\,\cdot))\mid\mathcal F_0]=e^{-h}\xi_{c,0}(f)\,.
\end{equation}

Given~$z>0$, take~$c=(l/z)^{2/3}$. We have constructed a stationary solution of slope~$z$. By uniqueness, for every~$z>0$,
\begin{align}
 \E_z[\xi_h(f)\mid\mathcal F_0]&=e^{-h}\xi_0(f)\qquad(h\ge0,\ f\in L^2(\R))\,,\notag\\
 \pi(z)=\E_z P(0)&=\sqrt c\,\pi(l)=c_u z^{-1/3}\,,\qquad c_u=l^{1/3}\pi(l)>0\,.\label{scales}
\end{align}
Indeed, by~\eqref{support} and stationarity,
\begin{equation}
 \Pb_l(P(0)=0)=\E_l\int_0^1\one_{\{x\in\spt\mu\}}\,\dd x=0\,,
\end{equation}
since~$\spt\mu$ is locally finite. In particular,~\eqref{scales} holds for the conditional laws of any subsequential limit in~\Cref{sec:limit}.

\subsubsection{Conservation of mean spacing}\label{sec:mean-spacing}
Let~$p_*$ be a subsequential limit of~$\pi_M$ and consider a corresponding subsequential limit as in~\Cref{sec:limit}. To prove that~$\lambda=\ell$ almost surely, the main estimate we need is
\begin{equation}\label{compare-mean-spacing}
 \ell p_*\le\E[\lambda\pi(\lambda)]\,.
\end{equation}
We shall obtain it by comparing the work identity on the ring with an identity for spatial averages of the limiting fields. For~$a>0$, write
\begin{equation}
 f_a=J_af\,,\qquad \mu_a(y)=\frac{\mu((y,y+a])}a\,,\qquad
 \xi_a(y)=\frac{B(y+a)-B(y)}a\,.
\end{equation}
Here, the subscript~$a$ denotes the length of the averaging interval. Thus,~$\xi_a(y,t)=\xi_t(a^{-1}\one_{(y,y+a]})$ and~$\E_l|\xi_a(y,t)|^2=1/a$.

\emph{The work identity on the line.}
We claim that for every~$l,a>0$,
\begin{equation}\label{averaged-work}
 u\E_l[\xi_a(0)w_a(0)]+\E_l[P_a(0)\mu_a(0)]=l\pi(l)\,.
\end{equation}
Although~$P\mu=0$, the averages~$P_a$ and~$\mu_a$ can both be positive on the same interval. In particular, the integrability of their product requires proof.

Take~$\dd h=\mu-l\,\dd x$ and~$W=w$ in~\eqref{increments}. With~$Z=Z_a$, we have by~\eqref{evolution} and~\eqref{station}
\begin{equation}
 \partial_y Z=\mu_a-l\,,\qquad P'_a=u\xi_a-w_a\,,\qquad
 \E_l\int_{-R}^R w_a(y)g_A(Z(y))\,\dd y=0\,.
\end{equation}
Integrating by parts, we obtain
\begin{align}
 \int_{-R}^R P'_a g_A(Z)\,\dd y
 &=\big[P_ag_A(Z)\big]_{-R}^R-\int_{-R}^R P_a\mu_a g_A'(Z)\,\dd y
 +l\int_{-R}^R P_ag_A'(Z)\,\dd y\,.\label{averaged-parts}
\end{align}
By stationarity and the bounds on~$g_A,g_A'$,
\begin{align}
 \E_l\left|\big[P_ag_A(Z)\big]_{-R}^R\right|
 &\le2A\E_l[P_a(R)+P_a(-R)]=4A\pi(l)\,,\notag\\
 0\le l\E_l\int_{-R}^R P_ag_A'(Z)\,\dd y
 &\le l\int_{-R}^R\E_l P_a(y)\,\dd y=2Rl\pi(l)\,.
\end{align}
It follows from~\eqref{averaged-parts} that
\begin{align}
 0\le\E_l\int_{-R}^R P_a\mu_a g_A'(Z)\,\dd y
 &\le(4A+2Rl)\pi(l)+2A\E_l\int_{-R}^R|P_a'|\,\dd y\notag\\
 &\le(4A+2Rl)\pi(l)+4AR\left(\frac u{\sqrt a}+\|w_a(0)\|_{L^2(\Pb_l)}\right)<\infty\,.
\end{align}
We may therefore take expectations in~\eqref{averaged-parts}. Using~\eqref{station} to eliminate the integral involving~$w_a$, we find
\begin{align}
 &\frac u{2R}\int_{-R}^R\E_l[\xi_a(y)g_A(Z(y))]\,\dd y
 +\frac1{2R}\int_{-R}^R\E_l[P_a\mu_a g_A'(Z)]\,\dd y\notag\\
 &\qquad=\frac1{2R}\E_l\big[P_ag_A(Z)\big]_{-R}^R
 +\frac l{2R}\int_{-R}^R\E_l[P_ag_A'(Z)]\,\dd y
 \le\left(\frac{2A}R+l\right)\pi(l)\,.\label{line}
\end{align}

\emph{The term involving the noise.}
To evaluate the first integral in~\eqref{line}, we use regression and the time evolution of~$Z$. By~\eqref{scales} with~$f=a^{-1}\one_{(y,y+a]}$, for~$0\le s\le t$,
\begin{equation}
 \E_l[\xi_a(y,t)\mid\mathcal F_s]=e^{s-t}\xi_a(y,s)\,.
\end{equation}
By Cauchy--Schwarz and stationarity,
\begin{align}
 &\int_0^t\E_l\big[|\xi_a(y,t)g_A'(Z(y,s))(w_a(y,s)-w_a(0,s))|\big]\,\dd s\notag\\
 &\qquad\le\frac{2t}{\sqrt a}\|w_a(0)\|_{L^2(\Pb_l)}<\infty\,.
\end{align}
Thus, for~$t>0$, by stationarity in time, regression at zero and the chain rule in~\eqref{increments},
\begin{align}
 &(1-e^{-t})\E_l[\xi_a(y,0)g_A(Z(y,0))]\notag\\
 &\quad=\E_l\big[\xi_a(y,t)\big(g_A(Z(y,t))-g_A(Z(y,0))\big)\big]\notag\\
 &\quad=\int_0^t\E_l\big[\E_l[\xi_a(y,t)\mid\mathcal F_s]\,g_A'(Z(y,s))
 (w_a(y,s)-w_a(0,s))\big]\,\dd s\notag\\
 &\quad=\int_0^t e^{s-t}\E_l\big[\xi_a(y,s)g_A'(Z(y,s))(w_a(y,s)-w_a(0,s))\big]\,\dd s\notag\\
 &\quad=(1-e^{-t})\E_l\big[\xi_a(y)g_A'(Z(y))(w_a(y)-w_a(0))\big]\,.\label{increment-regression}
\end{align}
Dividing by~$1-e^{-t}$, we obtain
\begin{equation}\label{line-regress}
 \E_l[\xi_a(y)g_A(Z(y))]
 =\E_l[\xi_a(y)g_A'(Z(y))(w_a(y)-w_a(0))]\,.
\end{equation}

Fix~$\delta>0$ and take~$A=\delta R$. Since~$h(y)-h(0)=o(|y|)$ under~$\Pb_l$, the calculation in~\eqref{uniform-sublinear} with~$b=a$ gives almost surely
\begin{align}
 \frac1R\sup_{|y|\le R}|Z(y)|
 &\le\frac1{aR}\sup_{|y|\le R}\int_0^a|h(y+r)-h(r)|\,\dd r
 \le\frac2R\sup_{|x|\le R+a}|h(x)-h(0)|\longrightarrow0\,.
\end{align}
Consequently, with~$E_R=\{\sup_{|y|\le R}|Z(y)|>\delta R\}$,
\begin{equation}
 0\le1-g_A'(Z(y))\le\one_{E_R}\quad(|y|\le R)\,,\qquad
 \Pb_l(E_R)\xrightarrow[R\to\infty]{}0\,.
\end{equation}
For~$z=0,y$, H\"older's inequality and the Gaussian fourth moment give
\begin{equation}
 \E_l[\one_{E_R}|\xi_a(y)w_a(z)|]
 \le\Pb_l(E_R)^{1/4}(3/a^2)^{1/4}\|w_a(0)\|_{L^2(\Pb_l)}\,.
\end{equation}
Since~$\xi$ is white in rank, Young's convolution inequality gives
\begin{equation}
 \E_l\left|\frac1{2R}\int_{-R}^R\xi_a(y)\,\dd y\right|^2
 =\left\|\frac{\one_{[-R,R]}}{2R}*\frac{\one_{[0,a]}}a\right\|_{L^2}^2
 \le\frac1{2R}\,.
\end{equation}
Averaging~\eqref{line-regress} and using stationarity in rank, we therefore obtain
\begin{align}
 &\left|u\E_l[\xi_a(0)w_a(0)]-\frac u{2R}\int_{-R}^R\E_l[\xi_a(y)g_A(Z(y))]\,\dd y\right|\notag\\
 &\quad\le u\left|\E_l\left[w_a(0)\frac1{2R}\int_{-R}^R\xi_a(y)\,\dd y\right]\right|
 +\frac u{2R}\int_{-R}^R\E_l[\one_{E_R}|\xi_a(y)|\,|w_a(y)-w_a(0)|]\,\dd y\notag\\
 &\quad\le u\|w_a(0)\|_{L^2(\Pb_l)}
 \left(\frac1{\sqrt{2R}}+\frac{2\cdot3^{1/4}}{\sqrt a}\Pb_l(E_R)^{1/4}\right)\xrightarrow[R\to\infty]{}0\,.\label{work-noise-limit}
\end{align}

\emph{The product of the averages.}
To remove~$g_A'(Z)$ in the second integral in~\eqref{line}, fix~$m>0$. For~$|y|\le R$, we have
\begin{equation}
 \min\{P_a(y)\mu_a(y),m\}\le P_a(y)\mu_a(y)g_A'(Z(y))+m\one_{E_R}\,.
\end{equation}
Averaging in~$y$, taking expectations and using~\eqref{line} gives
\begin{align}
 \E_l\min\{P_a(0)\mu_a(0),m\}
 &\le(l+2\delta)\pi(l)+m\Pb_l(E_R)\notag\\
 &\quad-\frac u{2R}\int_{-R}^R\E_l[\xi_a(y)g_A(Z(y))]\,\dd y\,.
\end{align}
Sending first~$R\to\infty$ by~\eqref{work-noise-limit} and then~$m\to\infty$ by monotone convergence, we find
\begin{equation}
 \E_l[P_a(0)\mu_a(0)]\le(l+2\delta)\pi(l)-u\E_l[\xi_a(0)w_a(0)]<\infty\,.
\end{equation}
Thus, for either~$F=P_a\mu_a$ or~$F=P_a$, we have
\begin{align}
 0&\le\E_l F(0)-\frac1{2R}\int_{-R}^R\E_l[F(y)g_A'(Z(y))]\,\dd y\notag\\
 &\le\frac1{2R}\int_{-R}^R\E_l[F(y)\one_{E_R}]\,\dd y
 \le m\Pb_l(E_R)+\E_l[(F(0)-m)_+]\,.
\end{align}
The last expression tends to zero as first~$R\to\infty$ and then~$m\to\infty$. Returning to the equality in~\eqref{line} and using~\eqref{work-noise-limit}, we conclude that
\begin{align}
 &\left|u\E_l[\xi_a(0)w_a(0)]+\E_l[P_a(0)\mu_a(0)]-l\pi(l)\right|\notag\\
 &\qquad\le\limsup_{R\to\infty}\frac1{2R}\E_l\left|\big[P_ag_{\delta R}(Z)\big]_{-R}^R\right|
 \le2\delta\pi(l)\,.
\end{align}
Letting~$\delta\downarrow0$ proves~\eqref{averaged-work}.

Since~$\E[\lambda\pi(\lambda)]=c_u\E[\lambda^{2/3}]<\infty$ and~$\E|\xi_a(0)w_a(0)|\le a^{-1/2}\|w_a(0)\|_{L^2(\Pb)}$, integrating~\eqref{averaged-work} in~$l$ gives, for every~$a>0$,
\begin{align}
 W_a:=u\E[\xi_a(0)w_a(0)]
 &=\E[\lambda\pi(\lambda)]-\E[P_a(0)\mu_a(0)]
 \le\E[\lambda\pi(\lambda)]\,.\label{line-final}
\end{align}

\emph{Comparison with the finite file.}
Fix~$H\ge1$ and~$0<a\le1$. To apply~\eqref{pressure-smoothed}, we first estimate the error in replacing~$Z_H^M$ by~$A_n Z_H^M$. For~$j\ge1$,
\begin{equation}
 f_{i+j}-f_i=\sum_{r=0}^{j-1}\nabla f_{i+r}\,,\qquad
 \|f_{\cdot-j}-f\|_1=\|f_{\cdot+j}-f\|_1\le j\|\nabla f\|_1\,.
\end{equation}
Consequently, by~\eqref{triangular-average} and~\eqref{time-average-grad},
\begin{align}
 \|(1-A_n)Z_H^M\|_1
 &\le\frac2{n^2}\sum_{j=1}^{n-1}j(n-j)\|\nabla Z_H^M\|_1
 \le\frac{2\ell}M\frac{n^2-1}{3n}\,,\notag\\
 M\|\nabla(1-A_n)Z_H^M\|_1&\le2M\|\nabla Z_H^M\|_1\le4\ell\,,\notag\\
 \|(1-A_n)Z_H^M\|_2&\le2\|Z_H^M\|_2\le CH\,.
\end{align}
Applying~\eqref{clip-full} at fixed~$H$ gives, whenever~$n/M\to a\in(0,1]$,
\begin{equation}\label{smooth-match}
 \limsup_{M\to\infty}u\left|\pair{\xi^M}{(1-A_n)Z_H^M}\right|
 \le C_H(2\ell a)^{1/4}(4\ell)^{1/2}\le C'_H a^{1/4}\,.
\end{equation}

Take~$n=\floor{aM}$ and set~$(J_n^M f)_i=n^{-1}\sum_{j=0}^{n-1}f_{i+j}$. Since
\begin{equation}
 ((J_n^M)^*J_n^M f)_i
 =\frac1{n^2}\sum_{r,s=0}^{n-1}f_{i+s-r}
 =\sum_{|j|<n}\frac{n-|j|}{n^2}f_{i+j}=(A_nf)_i\,,
\end{equation}
we have
\begin{equation}
 \pair{\xi^M}{A_n Z_H^M}=\E[(J_n^M\xi^M)_I(J_n^M Z_H^M)_I]\,.
\end{equation}
We first replace both averages by integrals over~$[0,a]$. For~$f=\xi^M$ or~$Z_H^M$, put~$f(x)=f_i$ on~$(y_{i-1},y_i]$. With~$a_M=n/M$ and~$\alpha=-My_{I-1}\in[0,1]$, we have
\begin{align}
 \frac1{a_M}\int_0^{a_M} f(x)\,\dd x
 &=\frac1n\left((1-\alpha)f_I+\sum_{j=1}^{n-1}f_{I+j}+\alpha f_{I+n}\right)\notag\\
 &=(J_n^M f)_I+\frac\alpha n(f_{I+n}-f_I)\,.
\end{align}
By stationarity,~$\|f(x)\|_{L^2(\Pb)}=\|f_I\|_{L^2(\Pb)}=\|f\|_2$. Since~$0\le a-a_M<1/M$,
\begin{align}
 \left\|(J_n^M f)_I-\frac1a\int_0^a f(x)\,\dd x\right\|_{L^2(\Pb)}
 &\le\left(\frac2n+\left|\frac1{a_M}-\frac1a\right|a_M+\frac{a-a_M}a\right)\|f\|_2\notag\\
 &\le\frac4n\|f\|_2\,.
\end{align}
Using~$\|\xi^M\|_2=\sqrt M$ and~\eqref{noise-test-bound} with~$f=a^{-1}\one_{[0,a]}$, we obtain by Cauchy--Schwarz
\begin{align}
 &\left|\pair{\xi^M}{A_n Z_H^M}-\E[(\xi^M)_a(0)(Z_H^M)_a(0)]\right|\notag\\
 &\qquad\le\frac{4\sqrt M}n\|Z_H^M\|_2+\frac4{n\sqrt a}\|Z_H^M\|_2
 \xrightarrow[M\to\infty]{}0\,.
\end{align}

Put~$Z_H(x)=H^{-1}\int_0^H\int_{-b}^0 w(x,t)\,\dd t\,\dd b$. On the coupled space, by~\eqref{extraction-ranks}, \eqref{rank-B-fourth} and~\eqref{coupled-velocity},
\begin{align}
 (\xi^M)_a(0)&=\frac{B^M(a,0)}a\xrightarrow[M\to\infty]{L^2(\Pb)}\frac{B(a,0)}a=\xi_a(0,0)\,,\notag\\
 \|(Z_H^M)_a(0)-(Z_H)_a(0)\|_{L^2(\Pb)}
 &\le\frac1{\sqrt a}\|Z_H^M-Z_H\|_{2,[0,a]}\notag\\
 &\le\frac H{2\sqrt a}\sup_{-H\le t\le0}\|w^M(t)-w(t)\|_{2,[0,a]}\longrightarrow0\,.
\end{align}
In particular,
\begin{align}
 &\left|\E[(\xi^M)_a(0)(Z_H^M)_a(0)]-\E[\xi_a(0,0)(Z_H)_a(0)]\right|\notag\\
 &\quad\le CH\|(\xi^M)_a(0)-\xi_a(0,0)\|_{L^2(\Pb)}
 +\frac1{\sqrt a}\|(Z_H^M)_a(0)-(Z_H)_a(0)\|_{L^2(\Pb)}
 \longrightarrow0\,.
\end{align}

The slope may still be random. For~$t\ge0$ and~$s=0,-t$,
\begin{equation}
 \E|\xi_a(0,s)w_a(0,-t)|\le a^{-1/2}\|w_a(0,0)\|_{L^2(\Pb)}<\infty\,.
\end{equation}
For almost every~$l$,~$w_a(0,-t)\in L^2(\mathcal F_{-t},\Pb_l)$. Thus, disintegrating with respect to~$\lambda$ and applying~\eqref{scales} at time~$-t$, we have
\begin{align}
 u\E[\xi_a(0,0)w_a(0,-t)]
 &=u\int\E_l\!\left[\E_l[\xi_a(0,0)\mid\mathcal F_{-t}]\,w_a(0,-t)\right]\,\operatorname{Law}(\lambda)(\dd l)\notag\\
 &=ue^{-t}\int\E_l[\xi_a(0,-t)w_a(0,-t)]\,\operatorname{Law}(\lambda)(\dd l)\notag\\
 &=ue^{-t}\E[\xi_a(0,0)w_a(0,0)]=e^{-t}W_a\,.
\end{align}
Using the definition of~$Z_H$, we conclude
\begin{align}
 \lim_M u\pair{\xi^M}{A_n Z_H^M}
 &=u\E[\xi_a(0,0)(Z_H)_a(0)]\notag\\
 &=\frac uH\int_0^H\int_0^b
 \E[\xi_a(0,0)w_a(0,-t)]\,\dd t\,\dd b\notag\\
 &=\frac{W_a}H\int_0^H(1-e^{-b})\,\dd b=(1-c_H)W_a\,.
\end{align}
Applying~\eqref{pressure-smoothed}, whose proof is now complete by~\eqref{smooth-match}, we obtain
\begin{align}
 |\ell p_*-(1-c_H)W_a|
 &=\lim_{M\to\infty}\left|\ell\pi_M-u\pair{\xi^M}{A_n Z_H^M}\right|
 \le CH^{-1/12}+C_H a^{1/4}\,.\label{compare-work}
\end{align}
Since~$0<c_H=(1-e^{-H})/H<1$, it follows from~\eqref{line-final} that
\begin{align}
 \ell p_*&\le(1-c_H)W_a+CH^{-1/12}+C_Ha^{1/4}\notag\\
 &\le(1-c_H)\E[\lambda\pi(\lambda)]+CH^{-1/12}+C_Ha^{1/4}\,.
\end{align}
Sending first~$a\downarrow0$ and then~$H\to\infty$ proves~\eqref{compare-mean-spacing}.

\emph{Identification of the slope.}
By~\eqref{finite-P-increments}, \eqref{extraction-ranks} and Fatou's lemma,
\begin{equation}
 \E[\pi(\lambda)]=\E P(0,0)\le\liminf_{M\to\infty}\E P^M(0,0)=p_*\,.
\end{equation}
Since~$\E\lambda\le\ell$ by~\eqref{limit-slope-mean} and~$\pi$ is strictly decreasing by~\eqref{scales}, we deduce from~\eqref{compare-mean-spacing} that
\begin{align}
 0&\le\E\big[(\lambda-\ell)(\pi(\ell)-\pi(\lambda))\big]\notag\\
 &=\pi(\ell)(\E\lambda-\ell)+\ell\big(\E[\pi(\lambda)]-p_*\big)
   +\ell p_*-\E[\lambda\pi(\lambda)]\le0\,.
\end{align}
The integrand is strictly positive on~$\{\lambda\ne\ell\}$. Consequently,
\begin{equation}
 \lambda=\ell\quad\text{a.s.}\,,\qquad
 \pi(\ell)=\E[\pi(\lambda)]\le p_*\le\frac1\ell\E[\lambda\pi(\lambda)]=\pi(\ell)\,.
\end{equation}
Since~$\pi_M$ is bounded by~\eqref{old}, this proves~$\pi_M\to\pi(\ell)$. By uniqueness at slope~$\ell$, all subsequential limits of~$(B^M,\mu^M,w^M,P^M)$ have the same law.

We can now let~$a\downarrow0$ in the work identity on the line. Indeed, by~\eqref{averaged-work} and~\eqref{compare-work},
\begin{align}
 0\le(1-c_H)\E_\ell[P_a(0)\mu_a(0)]
 &=(1-c_H)(\ell\pi(\ell)-W_a)\notag\\
 &=\ell\pi(\ell)-(1-c_H)W_a-c_H\ell\pi(\ell)\notag\\
 &\le CH^{-1/12}+C_Ha^{1/4}\,.
\end{align}
Taking the upper limit as~$a\downarrow0$ and then letting~$H\to\infty$ gives
\begin{equation}
 P_a(0)\mu_a(0)\xrightarrow[a\downarrow0]{L^1(\Pb_\ell)}0\,,\qquad
 \lim_{a\downarrow0}W_a=\ell\pi(\ell)\,.
\end{equation}
We next identify the law of~$(D,Z)$ in~\Cref{prop:uniq}, leaving the multiplicities in~$\mathcal O$ to~\Cref{sec:clusters}.

\subsection{The tagged particle and the second moment}\label{sec:tag}

\begin{proof}[Proof of~\Cref{thm:displacement}]
In proving the joint convergence~\eqref{jointtag}, we shall also obtain convergence of the velocity autocorrelations. Evaluating these at zero will give the remaining limit in~\eqref{eq:vp}. Integrating them in time as in Taylor's formula~\eqref{eq:taylor} will give the convergence of the mean-square displacements.

\emph{Joint convergence.}
In this subsection, we write~$X_i$ as a function of physical time, as in the introduction. For the other variables, we continue to measure time in units of~$\tau$. Since~$\tau=M^{3/2}$,
\begin{align}
 Z_M(t)&=\frac{X_I(\tau t)-X_I(0)}M
 =\frac{\tau}M\int_0^t V_I(s)\,\dd s\notag\\
 &=\int_0^t\sqrt M\,V_I(s)\,\dd s=\int_0^t w_I(s)\,\dd s\,.
\end{align}
For~$y_{i-1}<x\le y_i$, let~$D^M(x)=C_i/M$, where~$C_i$ is the size of the cluster containing particle~$i$ at time zero. For each fixed~$x\in\R$ and~$1\le i\le N$, the uniform shift~$\theta$ in~\eqref{rank-fields} gives
\begin{equation}
 \Pb\left(x\in(y_{i-1},y_i]+\tfrac NM\Z\cnd (r_j,G_j)_{j=1}^N\right)
 =\frac{1/M}{N/M}=\frac1N\,.
\end{equation}
The same shift is used at all times. Thus, if~$\mathsf{x}$ is uniform on~$[0,1]$ and independent of the fields on the coupled space of~\Cref{sec:limit}, then
\begin{equation}\label{tag-finite-law}
 \big(C_I/M,w_I(\cdot),Z_M(\cdot)\big)
 \ \overset{\rm law}=\;
 \left(D^M(\mathsf{x}),w^M(\mathsf{x},\cdot),\int_0^\cdot w^M(\mathsf{x},s)\,\dd s\right).
\end{equation}

To identify the limit of~$D^M$, recall from~\eqref{extraction-ranks} and~\eqref{support} that almost surely
\begin{equation}
 \mathcal O_0^M\longrightarrow\mathcal O_0\quad\text{vaguely}\,,\qquad
 \spt\mathcal O_0=\spt\mu_0\,.
\end{equation}
Fix a gap~$(a,b)$ of~$\spt\mu_0$ and~$x\in(a,b)$. Set~$D(x)=b-a$. By local finiteness, for every sufficiently small~$\delta>0$,
\begin{equation}
 a+\delta<x<b-\delta\,,\qquad
 [a-\delta,b+\delta]\cap\spt\mu_0=\{a,b\}\,.
\end{equation}
Consequently,
\begin{align}
 \mathcal O_0^M((a-\delta,a+\delta))&\longrightarrow\mathcal O_0(\{a\})\ge1\,,\notag\\
 \mathcal O_0^M([a+\delta,b-\delta])&\longrightarrow0\,,\notag\\
 \mathcal O_0^M((b-\delta,b+\delta))&\longrightarrow\mathcal O_0(\{b\})\ge1\,.
\end{align}
Since the counts are integers, for all sufficiently large~$M$ the first and third are positive and the second is zero. Here, it is important that we kept track of~$\mathcal O_0^M$. An open bond with~$r_i(0)=o(M)$ contributes only~$r_i(0)/M=o(1)$ to~$\mu_0^M$.

Denoting by~$a_M,b_M$ the two consecutive points of~$\spt\mathcal O_0^M$ bracketing~$x$, we obtain
\begin{align}
 a-\delta<a_M<a+\delta\,,\qquad &b-\delta<b_M<b+\delta\,,\notag\\
 D^M(x)=\frac1M\#\{i\in\Z:a_M<y_i\le b_M\}&=b_M-a_M\,,\notag\\
 |D^M(x)-D(x)|&\le|b_M-b|+|a_M-a|<2\delta\,.\label{bracket-tag}
\end{align}
Letting~$\delta\downarrow0$ gives~$D^M(x)\to D(x)$ for every~$x\notin\spt\mu_0$. In particular, this holds at~$x=0$ almost surely by~\Cref{sec:geometry}, and at~$\mathsf{x}$ since
\begin{equation}
 \Pb(\mathsf{x}\in\spt\mu_0\mid\mu_0)=\int_0^1\one_{\{x\in\spt\mu_0\}}\,\dd x=0\,.
\end{equation}

For the velocity, choosing~$\mathsf{x}$ uniformly on~$[0,1]$ allows us to use~\eqref{coupled-velocity} directly. Indeed, for each~$t\in\R$,
\begin{equation}
 \E|w^M(\mathsf{x},t)-w(\mathsf{x},t)|^2
 =\E\int_0^1|w^M(x,t)-w(x,t)|^2\,\dd x
 =\|w^M(t)-w(t)\|_{2,[0,1]}^2\,.
\end{equation}
Fix~$T>0$ and set~$e_M=\sup_{|t|\le T}\|w^M(t)-w(t)\|_{2,[0,1]}$. By Cauchy--Schwarz,
\begin{align}
 \E\sup_{|t|\le T}\left|\int_0^t(w^M-w)(\mathsf{x},s)\,\dd s\right|^2
 &\le T\int_{-T}^T\|w^M(s)-w(s)\|_{2,[0,1]}^2\,\dd s\notag\\
 &\le 2T^2e_M^2\longrightarrow0\,.
\end{align}
By stationarity in rank, taking spatial Lebesgue values of~$w$, we have
\begin{equation}\label{tag-limit-law}
 \left(D(\mathsf{x}),w(\mathsf{x},\cdot),\int_0^\cdot w(\mathsf{x},s)\,\dd s\right)
 \ \overset{\rm law}=\ (D,w(0,\cdot),Z(\cdot))\,.
\end{equation}
In~\eqref{tag-finite-law} and~\eqref{tag-limit-law}, we consider the velocities at any finite collection of times~$t_1,\ldots,t_k\in[-T,T]$. Coupling the two triples by evaluating both at~$\mathsf{x}$, we obtain
\begin{equation}\label{tag-coupling}
 \sum_{j=1}^k\E|w_I(t_j)-w(0,t_j)|^2+\E\sup_{|t|\le T}|Z_M(t)-Z(t)|^2
 \le(k+2T^2)e_M^2\longrightarrow0\,.
\end{equation}
Together with~\eqref{bracket-tag}, this gives joint convergence in probability on the coupled space, with the topology of locally uniform convergence for the displacement. By~\Cref{sec:slope}, every subsequence admits a further subsequence with the same limiting law. This proves~\eqref{jointtag} and completes the identification in~\Cref{prop:uniq}. We proved the absolute continuity of the law of~$D$ at the end of~\Cref{sec:geometry}.

\emph{The second moments.}
By~\eqref{eq:model}, periodicity and~\eqref{tag-coupling}, for~$|t|\le T$,
\begin{align}
 \E w_I(t)&=\frac{\sqrt M}N\sum_{i=1}^N\E[uG_i(t)+p_{i-1}(t)-p_i(t)]
 =u\sqrt M\,\E\bar G(t)=0\,,\notag\\
 |\E w(0,t)|&\le\|w(0,t)-w_I(t)\|_{L^2(\Pb)}\le e_M\longrightarrow0\,.
\end{align}
Thus,~$\E Z_M(t)=\E Z(t)=0$. For~$|s|,|t|\le T$, we have
\begin{align}
 &\left|\E[w_I(s)w_I(t)]-\E[w(0,s)w(0,t)]\right|\notag\\
 &\quad\le\left|\E[(w_I(s)-w(0,s))w_I(t)]\right|
       +\left|\E[w(0,s)(w_I(t)-w(0,t))]\right|\notag\\
 &\quad\le\big(\sqrt M\,v+\|w(0,0)\|_{L^2(\Pb)}\big)e_M\le Ce_M\,,\label{tag-covariance}
\end{align}
where we used stationarity in time and~\Cref{ptime}. Taking~$s=t=0$, we obtain
\begin{equation}
 \big|Mv^2-\E[w(0,0)^2]\big|=\big|\E[w_I(0)^2]-\E[w(0,0)^2]\big|\le Ce_M\,.
\end{equation}

By uniqueness, the limit is the same for both classes of drives in~\Cref{thm:displacement}. We may therefore compute it using stationary Ornstein--Uhlenbeck drives. Indeed, dividing~\eqref{pressure-virial} by~$\sqrt M$ and using~\eqref{pressure-remainder}, we find
\begin{align}
 \ell\pi_M&=\frac{\E[r_Ip_I]}{\sqrt M}+M\left(v^2-\frac{u^2}N\right)\,,\notag\\
 |Mv^2-\ell\pi(\ell)|&\le\ell|\pi_M-\pi(\ell)|+CM^{-1/26}+\frac{u^2M}N\longrightarrow0\,.
\end{align}
Consequently,
\begin{equation}\label{tag-kinetic}
 \lim_{M\to\infty}M\E[V_I^2]=\E[w(0,0)^2]=\ell\pi(\ell)>0\,,
\end{equation}
which completes the proof of~\Cref{lem:vp}.

Returning to either class of drives, we obtain from~\eqref{eq:taylor} and~\eqref{tag-covariance}, for~$|t|\le T$,
\begin{align}
 &\big|\E[Z_M(t)^2]-\E[Z(t)^2]\big|\notag\\
 &\quad=2\left|\int_0^{|t|}(|t|-s)
 \big(\E[w_I(0)w_I(s)]-\E[w(0,0)w(0,s)]\big)\,\dd s\right|\notag\\
 &\quad\le 2Ce_M\int_0^{|t|}(|t|-s)\,\dd s=Ce_Mt^2\,.\label{tag-msd-error}
\end{align}
For the first absolute moments, we similarly have
\begin{align}
 \big|\E|Z_M(t)|-\E|Z(t)|\big|
 &\le\|Z_M(t)-Z(t)\|_{L^2(\Pb)}\notag\\
 &\le\int_{\min(0,t)}^{\max(0,t)}
 \|w_I(s)-w(0,s)\|_{L^2(\Pb)}\,\dd s\le |t|e_M\,.
\end{align}
Both estimates hold along a further subsequence of any given subsequence. Thus, the first absolute and second moments converge locally uniformly in time along the full sequence.

Let us return to the original file and subtract the displacement of the center of mass. By~\eqref{eq:centered}, \eqref{eq:moments} and independence of the drives,
\begin{align}
 \Delta_M(t)&\coloneqq\frac{\bar X(\tau t)-\bar X(0)}M
 =u\sqrt M\int_0^t\bar G(s)\,\dd s\,,\notag\\
 \E\sup_{|t|\le T}|\Delta_M(t)|^2
 &\le Tu^2M\int_{-T}^T\E[\bar G(s)^2]\,\dd s
 =2T^2u^2\frac MN\longrightarrow0\,.\label{eq:com}
\end{align}
In particular,~\eqref{jointtag} holds with~$Z_M-\Delta_M$ in place of~$Z_M$. For the second moment, we can compute the correction exactly. Indeed, since~$I$ is uniform and independent of the system,
\begin{align}
 \E\big[Z_M(t)\mid(V_i(\cdot))_{i=1}^N\big]
 &=\frac1{NM}\sum_{i=1}^N\big(X_i(\tau t)-X_i(0)\big)=\Delta_M(t)\,,\notag\\
 \E[Z_M(t)\Delta_M(t)]&=\E[\Delta_M(t)^2]\,.
\end{align}
Hence, by~\eqref{com-variance} and stationarity of the velocities,
\begin{align}
 \E[Z_M(t)^2]-\E[(Z_M(t)-\Delta_M(t))^2]
 &=2\E[Z_M(t)\Delta_M(t)]-\E[\Delta_M(t)^2]\notag\\
 &=\E[\Delta_M(t)^2]=2u^2\frac MN\big(|t|-1+e^{-|t|}\big)\notag\\
 &\le u^2\frac MN t^2\,,\label{tag-com-error}
\end{align}
where we used~$\int_0^{|t|}(1-e^{-s})\,\dd s\le\int_0^{|t|}s\,\dd s=t^2/2$. Also,
\begin{equation}
 \big|\E|Z_M(t)-\Delta_M(t)|-\E|Z_M(t)|\big|
 \le\E|\Delta_M(t)|\le\|\Delta_M(t)\|_{L^2(\Pb)}\le u|t|\sqrt{M/N}\,.
\end{equation}

\emph{Nondegeneracy at every time.}
Fix~$T>0$. Although~$\E[w(0,0)^2]>0$, we still have to rule out cancellation in the integral of~$w(0,\cdot)$ over~$[0,T]$. To this end, we average in rank. By spatial stationarity and~\eqref{limit-P-increments}, for any~$R>0$,
\begin{align}
 \E|Z(T)|
 &=\frac1R\int_0^R\E\left|\int_0^T w(x,t)\,\dd t\right|\,\dd x\notag\\
 &\ge\frac1R\E\left|\int_0^R\int_0^T w(x,t)\,\dd t\,\dd x\right|\notag\\
 &=\frac1R\E\left|\int_0^T\big(uB(R,t)-P(R,t)+P(0,t)\big)\,\dd t\right|\notag\\
 &\ge\frac uR\E\left|\int_0^T B(R,t)\,\dd t\right|-\frac{2T\pi(\ell)}R\,.\label{tag-average}
\end{align}
Since~$B(R,t)=\xi_t(\one_{[0,R]})$, we have by~\eqref{line-covariance}
\begin{equation}
 \E[B(R,t)B(R,s)]=e^{-|t-s|}\int_\R\one_{[0,R]}^2\,\dd x=Re^{-|t-s|}\,.
\end{equation}
As a limit in mean square of Riemann sums, $\int_0^T B(R,t)\,\dd t$ is centered Gaussian, with
\begin{align}
 \Var\left(\int_0^T B(R,t)\,\dd t\right)
 &=R\int_0^T\int_0^T e^{-|t-s|}\,\dd s\,\dd t\notag\\
 &=2R\int_0^T(1-e^{-t})\,\dd t=2R(T-1+e^{-T})\,.
\end{align}
It follows that
\begin{align}
 \E\left|\int_0^T B(R,t)\,\dd t\right|
 &=\sqrt{2R(T-1+e^{-T})}\sqrt{\frac2\pi}\int_0^\infty x e^{-x^2/2}\,\dd x\notag\\
 &=2\sqrt{\frac{R(T-1+e^{-T})}\pi}\,.
\end{align}
Substituting into~\eqref{tag-average}, we obtain
\begin{align}
 \E|Z(T)|&\ge 2u\sqrt{\frac{T-1+e^{-T}}{\pi R}}-\frac{2T\pi(\ell)}R\notag\\
 &=\frac{u^2(T-1+e^{-T})}{2\pi T\pi(\ell)}>0
 \qquad\text{for}\quad R=\frac{4\pi T^2\pi(\ell)^2}{u^2(T-1+e^{-T})}\,.\label{tag-positive}
\end{align}
By stationarity in time,
\begin{equation}
 Z(-T)=-\int_{-T}^0 w(0,s)\,\dd s\ \overset{\rm law}=\ -\int_0^T w(0,s)\,\dd s=-Z(T)\,.
\end{equation}
Since~$\E[Z(T)^2]\ge(\E|Z(T)|)^2$, we conclude that for~$p=1,2$,
\begin{equation}
 \frac{\E[|X_I(T\tau)-X_I(0)|^p]}{M^p}
 =\E|Z_M(T)|^p\longrightarrow\E|Z(T)|^p\in(0,\infty)\,.
\end{equation}
This proves~\eqref{eq:msd}, also with the center-of-mass displacement subtracted.

\emph{Dependence on speed and density.}
Let us finally return to the dependence on~$u$ and~$\rho=1/\ell$ in~\eqref{heuristic-scales}. Denote by a subscript~$1$ the fields and observables for~$u=\ell=1$. Keeping the same noise, we have by~\eqref{evolution}
\begin{equation}
 \partial_t(u\mu_1)=\partial_x(uw_1)\,,\qquad
 uw_1=u\xi_1-\partial_x(uP_1)\,,\qquad (uP_1)(u\mu_1)=0\,.
\end{equation}
The slope of~$u\mu_1$ is~$u$. Applying the dilation~\eqref{rank-dilation} with~$c=(u/\ell)^{2/3}$ gives
\begin{align}
 B(x,t)&=\sqrt c\,B_1(x/c,t)\,,&
 \mu_t(E)&=uc^{-1/2}\mu_{1,t}(E/c)\,,\notag\\
 w(x,t)&=uc^{-1/2}w_1(x/c,t)\,,&
 P(x,t)&=u\sqrt c\,P_1(x/c,t)\,.
\end{align}
The slope is now~$\ell$. Indeed, with the same computation on the negative half-line,
\begin{equation}
 \lim_{R\to\infty}\frac{\mu_0([0,R])}R
 =uc^{-3/2}\lim_{R\to\infty}\frac{\mu_{1,0}([0,R/c])}{R/c}=uc^{-3/2}=\ell\,.
\end{equation}
Since~$\spt\mu_0=c\,\spt\mu_{1,0}$ and~$\int_0^t w(0,s)\,\dd s=uc^{-1/2}Z_1(t)$, uniqueness and~\eqref{nu} give
\begin{align}
 (D,Z)&\ \overset{\rm law}=\ (cD_1,uc^{-1/2}Z_1)\,,\notag\\
 m&=\E[(cD_1)^{-1}]=c^{-1}m_1\,,\qquad
 \pi(\ell)=u\sqrt c\,\E P_1(0,0)=u^{4/3}\ell^{-1/3}\E P_1(0,0)\,.
\end{align}
Thus, the units of cluster size and displacement, respectively, are
\begin{equation}
 cM=(\rho u\tau)^{2/3}\,,\qquad
 uc^{-1/2}M=\ell cM=\rho^{-1}(\rho u\tau)^{2/3}\,.
\end{equation}
In particular, for every~$T>0$,
\begin{equation}
 \lim_{M\to\infty}\frac{\E[|X_I(T\tau)-X_I(0)|^2]}{\rho^{-2}(\rho u\tau)^{4/3}}
 =\frac{c}{u^2}\E[Z(T)^2]=\E[Z_1(T)^2]\,.
\end{equation}
As in~\eqref{eq:regime}, we keep~$u$ and~$\rho$ fixed in taking the limit.
\end{proof}

\begin{remark}[Observation times shorter than the persistence time]\label{rem:tag-short}
The estimate~\eqref{tag-msd-error} also determines the mean-square displacement in times~$o(\tau)$. Indeed, under the assumptions of~\Cref{thm:displacement}, for any sequence of physical times~$s_M>0$ such that~$s_M/\tau\to0$, we have
\begin{equation}\label{tag-short-time}
 \E\big[|X_I(s_M)-X_I(0)|^2\big]\sim\ell\pi(\ell)\frac{s_M^2}M\,.
\end{equation}
In particular, we may keep the observation time fixed.

To see this, fix~$T>0$. Retaining the factor~$t^2$ in~\eqref{tag-msd-error} gives
\begin{equation}\label{tag-uniform-msd}
 \sup_{0<|t|\le T}\left|\frac{\E[Z_M(t)^2]}{t^2}-\frac{\E[Z(t)^2]}{t^2}\right|
 \longrightarrow0\,.
\end{equation}
To compute the limit of the second quotient as~$t\to0$, we use~\eqref{eq:taylor}, \eqref{tag-kinetic} and stationarity. For~$0<|t|\le1$,
\begin{align}
 \ell\pi(\ell)-\frac{\E[Z(t)^2]}{t^2}
 &=2\int_0^1(1-s)\big(\E[w(0,0)^2]-\E[w(0,0)w(0,st)]\big)\,\dd s\notag\\
 &=\int_0^1(1-s)\E|w(0,st)-w(0,0)|^2\,\dd s\notag\\
 &=\int_0^1(1-s)\E\int_0^1|w(x,st)-w(x,0)|^2\,\dd x\,\dd s\notag\\
 &\le C|t|^c\int_0^1(1-s)s^c\,\dd s=\frac{C|t|^c}{(1+c)(2+c)}\,,
\end{align}
where~$c>0$ is the exponent in~\eqref{w-modulus}. Taking~$t=s_M/\tau$ in~\eqref{tag-uniform-msd} and recalling~$\tau^2=M^3$, we obtain
\begin{equation}
 \frac M{s_M^2}\E\big[|X_I(s_M)-X_I(0)|^2\big]
 =\frac{\E[Z_M(s_M/\tau)^2]}{(s_M/\tau)^2}\longrightarrow\ell\pi(\ell)\,.
\end{equation}

We can also estimate the relative error uniformly down to time zero. Indeed, for~$s<t$,
\begin{equation}
 \|Z(t)-Z(s)\|_{L^2(\Pb)}
 \le\int_s^t\|w(0,b)\|_{L^2(\Pb)}\,\dd b=(t-s)\sqrt{\ell\pi(\ell)}\,.
\end{equation}
Thus,~$t\mapsto\E[Z(t)^2]/t^2$ is continuous away from zero and extends continuously to zero with value~$\ell\pi(\ell)$. By~\eqref{tag-positive}, its minimum on~$[-T,T]$ is positive. Hence,
\begin{equation}
 \sup_{0<|t|\le T}\left|\frac{\E[Z_M(t)^2]}{\E[Z(t)^2]}-1\right|
 \le\frac{\displaystyle\sup_{0<|t|\le T}t^{-2}\big|\E[Z_M(t)^2]-\E[Z(t)^2]\big|}
 {\displaystyle\inf_{0<|t|\le T}t^{-2}\E[Z(t)^2]}\longrightarrow0\,.
\end{equation}
All these conclusions hold also after subtracting the center-of-mass displacement, since by~\eqref{tag-com-error}
\begin{equation}
 \sup_{0<|t|\le T}\frac{\big|\E[(Z_M(t)-\Delta_M(t))^2]-\E[Z_M(t)^2]\big|}{t^2}
 \le u^2\frac MN\longrightarrow0\,.
\end{equation}
\end{remark}

\section{Cluster-size distributions}\label{sec:clusters}
\subsection{From a uniformly chosen particle to a uniformly chosen cluster}\label{sec:bias}
We prove~\Cref{thm:clusters}, retaining the random counts for~\Cref{sec:frame}. Write $\mathcal F$ for the observed frame in its original labeling. Initially, include singletons and put $\widehat\nu_M=(M/N)\sum_{j=1}^J\delta_{n_j/M}$ and $\nu_M=\E\widehat\nu_M$. For bounded Borel $f$,
\begin{equation}\label{size-weight}
 \E[f(C_I/M)\mid\mathcal F]
 =\sum_{j=1}^J\frac{n_j}N f(n_j/M)
 =\int x f(x)\,\widehat\nu_M(\dd x).
\end{equation}
Thus, for $f\in C_c((0,\infty))$,
\begin{equation}
 \int f\,\dd\nu_M=\E\frac{f(C_I/M)}{C_I/M}
 \longrightarrow \E\frac{f(D)}D=\int f\,\dd\nu .
\end{equation}
The masses are bounded, since $J\le1+\#\{i:p_i=0\}$ and~\Cref{sharp} give
\begin{equation}
 \nu_M([0,\infty))=\frac MN\E J\le M/N+M\Pb(p_I=0)\le C .
\end{equation}
Monotone approximation on $(0,\infty)$ gives $m=\E[1/D]\le C$, with $m>0$ since $D$ is finite and positive. Also, $\nu_M((R,\infty))\le1/R$ by~\eqref{size-weight}. Thus, the sequence is tight on $[0,\infty)$ and every subsequential limit there equals $\nu+b\delta_0$ for some $b\ge0$. Although weak convergence alone need not preserve the first moment, here
\begin{equation}
 \int x\,\nu_M(\dd x)=1=\int x\,\nu(\dd x).
\end{equation}
Deleting singletons removes a measure supported at $1/M$ with first moment $\E J_1/N\le C/M$. This leaves the same restriction to $(0,\infty)$ in the limit.

In either convention, dividing by the total mass gives~\eqref{eq:mean},
\begin{align}
 \mathcal P_M&=\frac{\nu_M}{\nu_M([0,\infty))}
       \ \Longrightarrow\ \frac{\nu+b\delta_0}{m+b},&
 \int x\,\mathcal P_M(\dd x)&=\frac{1+o(1)}{\nu_M([0,\infty))}\longrightarrow\frac1{m+b}.
\end{align}
Conversely, the limiting probability assigns mass $m/(m+b)$ to $(0,\infty)$. As $m>0$, this determines $b$ along every further subsequence for which the limit exists. Since $m\le m+b\le C$, the unscaled pooled mean has order $M$.

\emph{Excluding intermediate sizes.}
Fix $0<a<1/4$. In a fixed rescaled window, let $F$ be the number of open bonds at which~\eqref{vtest} fails for some $j\le aM$, and let $G$ be the number of remaining open bonds. Cover the window by $l\le C/a$ intervals of length $\floor{aM}$. Denoting by $C^{(i)}$ the number of candidate bonds in the $i$th interval, we obtain from~\eqref{candidate-moments} and~\Cref{sharp}
\begin{align}
 \E G^2&\le l\sum_{i=1}^l\E[(C^{(i)})^2]\le C/a^2,\notag\\
 \E[(F+G-K)_+]&\le \E F+K^{-1}\E G^2\le Ca^\eta+C/(Ka^2).\label{open-ui}
\end{align}
Taking the upper limit in $M$, then letting $K\to\infty$ and $a\downarrow0$, proves uniform integrability.

Let $J_j$ denote the number of clusters of size $j$. We claim that for $1\le k<\delta M$ and $0<\delta<a/2$,
\begin{equation}\label{tail}
 \frac MN\E\sum_{k<j\le\delta M}J_j
 \le C a^\eta+\frac C a\big(\delta^\theta+k^{-1/2}\big).
\end{equation}
Assume $M$ large at fixed $a$. Each open bond at which~\eqref{vtest} fails for some $j\le aM$ bounds at most two clusters. By~\Cref{sharp}, their contribution to the left-hand side of~\eqref{tail} is at most
\begin{equation}
2M\Pb\big(p_I=0,\ \text{\eqref{vtest} fails at } I\text{ for some }j\le aM\big)\le Ca^\eta.
\end{equation}
Fix the left bond $i$ and the size $j$ of a remaining cluster. By~\eqref{walk-open} and~\eqref{vtest}, the partial sums of each exterior walk satisfy
\begin{equation}
S_l\ge-\sqrt l(l/M)^\theta,\qquad 1\le l\le\floor{aM}.
\end{equation}
Since $j\le\delta M<aM/2$, the same inequalities hold for the two inward walks through step $j$. Retaining only these conditions gives
\begin{align}
 &\Pb(\text{a cluster of size }j\text{ starts at }i,\ \text{\eqref{vtest} holds at both ends through }aM)\notag\\
 &\qquad\le\left(\frac C{\sqrt{aM}}\right)^2
      \frac Cj\left((j/M)^\theta+j^{-1/2}\right).
\end{align}
Indeed, the two exterior walks and the intervening stretch use disjoint increments. The factors are~\eqref{survive} for each exterior walk and~\eqref{gap} with the endpoint constraint on the stretch. Summing over placements and lengths gives
\begin{align}
 \frac MN\,N\frac C{aM}\sum_{k<j\le\delta M}
 \big(M^{-\theta}j^{\theta-1}+j^{-3/2}\big)
 \le\frac{C'}a(\delta^\theta+k^{-1/2}).
\end{align}
This proves~\eqref{tail}. The case of a closed ring contributes nothing in this size range.

Fix integers $d_M\to\infty$, $d_M/M\to0$, and let $\widehat\nu_M^>$ retain only $n_j>d_M$. Write $A_{M,r}=(M/N)J_r\one_{\{r\le d_M\}}$ and $B_M=\sum_r A_{M,r}$. Substituting $k=d_M$ and $\delta=d_M/M$ in separate applications of~\eqref{tail} gives
\begin{align}
 \limsup_M\E\widehat\nu_M^>((0,\delta])
 &\le Ca^\eta+C\delta^\theta/a ,\label{cut}\\
 \limsup_M\E\sum_{r>k} A_{M,r}
 &\le Ca^\eta+C k^{-1/2}/a .\label{smallcut}
\end{align}
The first bound vanishes as $\delta\downarrow0$ and then $a\downarrow0$. Thus, $\E\widehat\nu_M^>\Rightarrow\nu$ on $[0,\infty)$, since it has the same limit as $\nu_M$ away from zero. Also,
\begin{equation}\label{removed-first}
 0\le1-\E\int x\,\widehat\nu_M^>(\dd x)
 =\frac1N\E\sum_{r\le d_M}r J_r\le\frac{d_M}M\frac MN\E J=o(1).
\end{equation}
This proves the cutoff assertion after division by the limiting mass $m$.

Set $A_{M,1}=0$ when omitting singletons and use the corresponding $\widehat\nu_M,\nu_M,B_M$. On a pooled subsequence with coefficient $b$, extract $a_r=\lim_M\E A_{M,r}$ for each $r$ by diagonalization. Subtracting total masses and using~\eqref{smallcut} gives
\begin{align}
 \E B_M&=\int\dd\nu_M-\E\int\dd\widehat\nu_M^>\longrightarrow(m+b)-m=b,\notag\\
 0\le b-\sum_{r\le k}a_r&=\lim_M\E\sum_{r>k}A_{M,r}
 \le Ca^\eta+Ck^{-1/2}/a .\label{small-mass}
\end{align}
Sending $k\to\infty$ and then $a\downarrow0$ gives $b=\sum_{r\ge1}a_r$.

\emph{How to count the limiting openings.}
Let $\mathcal A=\spt\mu_0$. Write $z^+$ for the next point to the right of $z\in\mathcal A$. Distribute one unit of mass from $z$ uniformly over $(z,z^+)$. Let $T(i,j)$ be the mass sent from $[i,i+1)$ to $[j,j+1)$. By stationarity and Tonelli's theorem,
\begin{align}
 \E\#(\mathcal A\cap[0,1))
 &=\sum_{j\in\Z}\E T(0,j)=\sum_{j\in\Z}\E T(-j,0)
 =\E\int_0^1\frac{\dd x}{D(x)}=m .
\end{align}
On the other hand, the expected number of microscopic open bonds in this interval is $M\Pb(p_I=0)$, differing from $(M/N)\E J$ by at most $M/N$. Uniform integrability and~\eqref{support} therefore give, with singletons included,
\begin{equation}
 b=\E\sum_{z\in\mathcal A\cap[0,1)}(\mathcal O(\{z\})-1).
 \label{excess-count}
\end{equation}
There are no atoms at the two deterministic endpoints almost surely by spatial stationarity.

Write $w_-(z),w_+(z)$ for the two incident velocities at $z\in\mathcal A$, and $m_-,m_+$ for the intensities with $w_-<0$ and $w_+>0$, respectively. Let $\sigma(z)=\one_{\{w_+(z)>0\}}$, and $z^-$ be the previous point. Then
\begin{equation}\label{telescope}
 \one_{\{w_+(z)>0\}}+\one_{\{w_-(z)<0\}}=1+\sigma(z)-\sigma(z^-).
\end{equation}
Indeed, $w_-(z)=w_+(z^-)\ne0$ by~\eqref{support}. The differences on the right telescope on any interval, leaving at most one in absolute value, so
\begin{equation}
 |R(m_++m_--m)|\le1 .
\end{equation}
Let $R\to\infty$. Reflection preserves the limiting equations, taking $w(x)$ to $-w(-x)$, $P(x)$ to $P(-x)$, $\mu(E)$ to $\mu(-E)$ and $B(x)$ to $B(-x)$. It exchanges the two intensities. By uniqueness,
\begin{equation}\label{half}
 m_+=m_-=m/2 .
\end{equation}
The difference between the numbers of outward and inward sign changes is
\begin{equation}
 \sum_{z\in\mathcal A\cap[0,R)}\left(\one_{\{w_-<0<w_+\}}-\one_{\{w_+<0<w_-\}}\right)
 =\sum_{z\in\mathcal A\cap[0,R)}(\sigma(z)-\sigma(z^-)).
\end{equation}
The sum has modulus at most one. Dividing its expectation by $R$ and sending $R\to\infty$ gives equality of the intensities. If the outward intensity $m_{\rm out}$ vanished, the expected number of changes on $[-n,n)$ would be $4nm_{\rm out}=0$ for every $n$. Almost surely, all velocities would have one sign. For positive velocities,
\begin{equation}
 uB(x)=P(x)-P(0)+\int_0^x w(y)\,\dd y\ge-P(0)\qquad(x\ge0).
\end{equation}
If they were negative, we would have the same bound for $x\le0$, since $\int_0^x w=-\int_x^0 w\ge0$ there. Brownian motion is almost surely unbounded below on each ray. Thus, $m_{\rm out}>0$.

\subsection{Exact returns and contact}\label{sec:sel}
At a point $z$ of $\mathcal A$, a number of distinct open bonds may coalesce on rescaling. We study the small clusters between them using the walk $S_j$ of independent copies of $G(0)$, started from zero. Set
\begin{equation}
 c_0=1,\qquad c_j=\Pb(S_1,\ldots,S_j\ge0,\ S_j=0),\qquad C_*=\sum_{j\ge0}c_j .
\end{equation}
\begin{thm}[Returns to zero]\label{criterion}
Let $b$ and $b_{\rm del}$ be the coefficients in~\Cref{thm:clusters} for all clusters and for clusters of size at least two, respectively, along a common convergent subsequence. With $\alpha=\Pb(G(0)=0)$, we have
\begin{equation}\label{bcrit}
 m_{\rm out}(1-C_*^{-1})\le b\le m(C_*-1),\qquad
 b_{\rm del}\ge m_{\rm out}\left(1-\frac1{(1-\alpha)C_*}\right).
\end{equation}
In particular, $b=0$ on even one subsequence if and only if $\Pb(S_j=0)=0$ for every $j\ge1$. In this case, the pooled laws converge on the full sequence.
\end{thm}
The lower bound with singletons removed is positive whenever some return of positive probability involves a nonzero increment. When only strings of zeros can return, the time dependence matters, as we will see in~\Cref{sec:e}.

\subsubsection{The increments between minima}\label{sec:word}

Consider the full cells of a deterministic bounded interval with rational endpoints in rescaled rank. Given the independent shift, these form a walk of $n$ steps. Let $k$ be the distance between its first and last minimizing bonds. Call the ordered list of the $k$ increments between them the \emph{word}. The walks directed away from the first and last minimizing bonds (reversing order and sign on the left) are strictly positive up to their respective endpoints.

For the simple symmetric walk, Denker and Koch~\cite[Theorems~3.1 and~4.1]{DK} compute the law of the distance between the first and last maxima, hence by sign reversal the law of $k$. For general increments, we need the limiting law of the intervening drive paths jointly with the rescaled propulsion sums.

For a drive with auxiliary variables, let $\Lambda(g,\dd a)$ be their conditional law given the path $g$. The path and mark spaces below are standard Borel. Given the file, draw these variables independently with laws $\Lambda(G_i,\cdot)$. The marginal of the file is unchanged. For bounded measurable $f_i$, independence of the drives gives
\begin{equation}
 \E\prod_i f_i(G_i,a_i)
 =\E\prod_i\int f_i(G_i,a)\Lambda(G_i,\dd a)
 =\prod_i\iint f_i(g,a)\Lambda(g,\dd a)\Pb_G(\dd g),
\end{equation}
where $\Pb_G$ is the law of a single self-propulsion path.

\emph{Deletion of the word.}
Put $l=\floor{j/3}$. A nonnegative bridge survives on its first $l$ steps and on its last $l$ read backwards with signs reversed. These stretches are independent and prescribe the middle sum. By~\eqref{survive} and the concentration estimate in the proof of~\eqref{gap},
\begin{equation}
 c_j\le \frac{C}{\sqrt{1+l}\sqrt{1+l}\sqrt{1+j-2l}}
 \le \frac{C'}{(1+j)^{3/2}} .\label{bridge-tail}
\end{equation}

Given the shift, let~$S_0,\ldots,S_n$ be the heights of the walk at time zero. Fix~$0\le j\le n$ and~$0\le a\le n-j$. We have
\begin{align}
 &\{\text{first and last minimizing bonds at }a\text{ and }a+j\}\notag\\
 &\quad=\{S_i-S_a>0\text{ for }0\le i<a\}\notag\\
 &\qquad\cap\Big\{\min_{0\le i\le j}(S_{a+i}-S_a)=0=S_{a+j}-S_a\Big\}\notag\\
 &\qquad\cap\{S_i-S_{a+j}>0\text{ for }a+j<i\le n\}.
\end{align}
The three events on the right depend on disjoint sets of increments. The middle event has probability~$c_j$ and allows intermediate returns to~$S_a$. Let~$\mathcal X$ be the array of~$n-j$ paths left after deleting the middle~$j$ paths. For fixed~$a$, these paths are independent before any restriction. The intersection of the two exterior events is precisely the event~$U_a$ that~$a$ is the unique minimizing bond of this shorter walk.

Suppose~$c_j>0$. Let~$\mathcal W$ have the law of the middle paths conditional on the bridge event, independently of~$\mathcal X$. Write~$\mathcal X\oplus_a\mathcal W$ for the array obtained by inserting~$\mathcal W$ at~$a$. For bounded test functions~$f_M$ of the word and~$\Phi$ of the full array, integration over the middle paths with the exterior paths fixed gives the contribution
\begin{equation}
 c_j\one_{U_a}\int f_M(w)\Phi(\mathcal X\oplus_a w)\,\Pb_{\mathcal W}(\dd w).
\end{equation}
Taking expectation over the exterior paths and summing over~$a$, we obtain
\begin{equation}\label{insert-word}
 \E[\one_{\{k=j\}}f_M(\mathrm{word})\Phi]
 =c_j\sum_{a=0}^{n-j}\E[\one_{U_a} f_M(\mathcal W)\Phi(\mathcal X\oplus_a\mathcal W)] .
\end{equation}
In this insertion, the hidden marks travel with their paths. For $c_j=0$, each placement is null. Taking both functions equal to one gives, by disjointness of the $U_a$ and with $U=\bigcup_a U_a$,
\begin{equation}
 \Pb(k=j)=c_j\Pb(U)\le c_j,\qquad
 \sup_n\Pb(k>K)\le\sum_{j>K}c_j\le C(1+K)^{-1/2}.
\end{equation}

Fix $j$ with $c_j>0$. Extend $\mathcal X$ by $j$ fresh independent paths to $\mathcal X^+$. A prefix of length $q$ contains $h=\min(j,(q-a)_+)$ inserted paths. Cancelling its first $q-h$ original entries gives
\begin{equation}
 \sum_{i=1}^q\big((\mathcal X\oplus_a\mathcal W)_i-\mathcal X_i^+\big)(t)
 =\sum_{i=1}^h\mathcal W_i(t)-\sum_{i=q-h+1}^q\mathcal X_i^+(t).
\end{equation}
Interpolation preserves the maximum and pinning costs a factor of two. For a bounded Lipschitz test function $\Phi$ of finitely many values of $B^M$ at times in $F$,
\begin{align}
 \E\max_a|\Phi(\mathcal X\oplus_a\mathcal W)-\Phi(\mathcal X^+)|
 &\le\frac{C_\Phi}{\sqrt M}\sum_{t\in F}
 \left(j\E\max_{i\le n}|\mathcal X_i^+(t)|
       +\sum_{i=1}^j\E|\mathcal W_i(t)|\right)\notag\\
 &\le C_{\Phi,j}\frac{n^{1/4}+1}{\sqrt M}=o(1).\label{insertion-error}
\end{align}
Indeed,~$\E\max_i|\mathcal X_i^+(t)|^4\le n\E|G(0)|^4$ and~$\E|\mathcal W_i(t)|\le\E|G(0)|/c_j$, while~$n\asymp M$. Uniqueness can change only if a new bond~$q>n-j$ minimizes the extended walk. At such a bond,
\begin{equation}
 \sum_{i=q-r+1}^q\mathcal X_i^+(0)=S_q-S_{q-r}\le0
 \qquad(1\le r\le q)\,.
\end{equation}
Reversal preserves the law of the increments. Applying~\eqref{survive} to their negatives with~$y=C_0=0$ gives
\begin{equation}\label{changed-minimum}
 \Pb\big(U\mathbin{\triangle}\{k(\mathcal X^+)=0\}\big)
 \le\sum_{q=n-j+1}^n\Pb(S_1,\ldots,S_q\le0)
 \le\frac{Cj}{\sqrt{1+n-j}}=o(1)\,.
\end{equation}
Since~$\sum_a\one_{U_a}=\one_U$, at most one summand in~\eqref{insert-word} contributes on any realization. Using the independence of~$\mathcal W$ and~$\mathcal X^+$, we obtain
\begin{align}
 &\left|\E[\one_{\{k=j\}}f_M(\mathrm{word})\Phi]
 -c_j\E[f_M(\mathcal W)]\,\E[\one_{\{k(\mathcal X^+)=0\}}\Phi(\mathcal X^+)]\right|\notag\\
 &\quad\le c_j\|f_M\|_\infty\E\sum_a\one_{U_a}
 \left|\Phi(\mathcal X\oplus_a\mathcal W)-\Phi(\mathcal X^+)\right|\notag\\
 &\qquad+c_j\|f_M\|_\infty\|\Phi\|_\infty\Pb\big(U\mathbin\triangle\{k(\mathcal X^+)=0\}\big)
 =o(1)\,.
\end{align}
Here, the sum is bounded by the maximum in~\eqref{insertion-error}. Together with~\eqref{changed-minimum}, this gives uniformity in the shift for fixed~$j$ and uniformly bounded~$f_M$. Averaging over the shift and using the law of~$\mathcal X^+$ gives
\begin{equation}\label{marked-delete}
 \E[\one_{\{k=j\}}f_M(\mathrm{word})\Phi]
 =c_j\E[f_M(\mathcal W)]\,\E[\one_{\{k=0\}}\Phi]+o(1).
\end{equation}
For $f_M=1$, the absolute error is at most
$\|\Phi\|_\infty(\Pb(k=j)+c_j\Pb(k=0))\le2\|\Phi\|_\infty c_j$.
This bound also covers lengths larger than the window. As $C_*<\infty$, dominated convergence gives
\begin{align}
 \big|\E\Phi-C_*\E[\one_{\{k=0\}}\Phi]\big|
 &\le\sum_{j\ge0}\big|\E[\one_{\{k=j\}}\Phi]-c_j\E[\one_{\{k=0\}}\Phi]\big|
 \longrightarrow0 .
\end{align}
Substitution in~\eqref{marked-delete} gives
\begin{equation}
 \E[\one_{\{k=j\}} f_M(\mathrm{word})\Phi]
 =\frac{c_j}{C_*}\E[f_M(\mathcal W)]\,\E\Phi+o(1).\label{delete}
\end{equation}
\emph{Joint convergence and selection of a window.}
When passing to a subsequence in~\Cref{sec:limit}, we also include the words at zero on all bounded rational windows, using the empty word until a window is shorter than a period. Let $\mathcal V_{\rm at}$ be the countable set of atoms of the law of $G(0)$. With $G_1,\ldots,G_j$ independent copies at zero, for each $i\le j$,
\begin{equation}
 \Pb\Big(\sum_{h=1}^jG_h=0,\ G_i\notin\mathcal V_{\rm at}\,\Big|\, (G_h)_{h\ne i}\Big)
 =\operatorname{Law}(G(0))\Big(\Big\{-\sum_{h\ne i}G_h\Big\}\setminus\mathcal V_{\rm at}\Big)=0 .
\end{equation}
Thus, the word lies in the countable discrete space $\bigcup_{j\ge0}\mathcal V_{\rm at}^j$. For a finite $\mathcal V_0\subset\mathcal V_{\rm at}$,~\eqref{insert-word} and~\eqref{bridge-tail} give
\begin{align}
 \Pb\Big(\text{word}\notin\bigcup_{j=0}^J\mathcal V_0^j\Big)
 &\le\sum_{j>J}c_j+\sum_{j=1}^J\sum_{i=1}^j\Pb(G_i\in\mathcal V_{\rm at}\setminus\mathcal V_0)\notag\\
 &\le C(1+J)^{-1/2}+\tfrac12 J(J+1)\Pb(G(0)\in\mathcal V_{\rm at}\setminus\mathcal V_0).
\end{align}
First, take $J$ large and then exhaust $\mathcal V_{\rm at}$ at fixed $J$. In~\Cref{sec:e,sec:r}, we also retain the exponent ordering or the choice of side and the independent coin toss used to break ties, with finitely many possibilities at each length. For window $l$, let $D_l$ be a finite set of marked words of probability at least $1-\varepsilon 2^{-l}$ uniformly in $M$. The product $\prod_l D_l$ is compact and the probability of its complement is at most $\sum_l\varepsilon 2^{-l}=\varepsilon$. The common almost sure representation therefore gives eventual agreement of the discrete coordinates on every fixed finite list of windows.

On a deterministic window $l$, denote the word by $W_l^M$, its limit by $W_l$ and their lengths by $k_l^M,k_l$. For a set $\mathcal D$ of words of length $j$ with $c_j>0$, let $\mathcal W$ denote the increments of a length-$j$ bridge. For any bounded Lipschitz cylinder function $\Phi$ of rational evaluations, eventual agreement and~\eqref{delete} give
\begin{align}
 \E[\Phi(B)\one_{\{W_l\in\mathcal D\}}]
 &=\lim_M\E[\Phi(B^M)\one_{\{k_l^M=j\}}\one_{\{W_l^M\in\mathcal D\}}]\notag\\
 &=\E[\Phi(B)]\frac{c_j}{C_*}\Pb(\mathcal W\in\mathcal D).
\end{align}
These cylinder functions determine finite measures and the rational evaluations of the continuous primitive determine $\xi$. Taking all words of length $j$ gives the first identity below, also valid for $c_j=0$ by~\eqref{insert-word}. Thus,
\begin{equation}
 \Pb(k_l=j\mid\xi)=c_j/C_*,
 \qquad
 \Pb(W_l\in\mathcal D\mid\xi)
 =\frac{c_j}{C_*}\Pb(\mathcal W\in\mathcal D)\,.
 \label{window-law}
\end{equation}
The same calculation applies to a mark of the word whenever its conditional law under the bridge converges.

List the points of $\mathcal A\cap[0,1)$ from left to right. For each $z$, take the first closed rational window in a fixed enumeration with $z$ in its interior and $z$ the unique minimizer of $B(\cdot,0)$. Denote its index by $\mathcal J$ and the window by $I_z$. This choice is possible by strict local minimality and measurable in $\xi$ by~\Cref{prop:uniq}. Let $z_M$ be a nearest grid point to $z$. For small $\rho>0$, local uniform convergence gives
\begin{align}
 \liminf_M\inf_{\substack{x\in I_z\\ |x-z|\ge\rho}}
 \big(B^M(x,0)-B^M(z_M,0)\big)
 &\ge\inf_{\substack{x\in I_z\\ |x-z|\ge\rho}}\big(B(x,0)-B(z,0)\big)>0 .
\end{align} Hence, both minimizing bonds converge to $z$. On the event that the point exists,
\begin{equation}
 \Pb(k_{\mathcal J}=j\mid\xi)
 =\sum_l\one_{\{\mathcal J=l\}}\Pb(k_l=j\mid\xi)=c_j/C_* .
 \label{selected-law}
\end{equation}
This also transfers the other conditional identities. Neither the selection nor these identities require independence of marks on overlapping windows.

\emph{Restrictions.}
Enumerate the possible words, including the empty one. At $z$, let $\iota(z)$ be the index of the word, $k(z)$ its length and $\mathcal J(z)$ the index of $I_z$. Put
\begin{align}
 d(z)&=\min\big\{z,1-z,\dist(z,\partial I_z),z-z^-,z^+-z\big\},\notag\\
 \mathcal E_n&=\big\{\#(\mathcal A\cap[0,1))\le n\big\}\notag\\
 &\quad\cap\bigcap_{z\in\mathcal A\cap[0,1)}
 \left\{\mathcal J(z),\iota(z),k(z)\le n,\ d(z)\ge n^{-1},\ 
 \mu_0(\{z\}),|w_-(z)|,|w_+(z)|\in[n^{-1},n]\right\}.
\end{align}
Almost surely, the index set $\mathcal A\cap[0,1)$ is finite, possibly empty. The support avoids $0,1$ and each $z$ lies in the interior of $I_z$, so $d(z)>0$. Each isolated support point has positive mass and both velocities are finite and nonzero by~\eqref{support}. Thus, every constraint holds eventually, and
\begin{equation}
 \lim_{n\to\infty}\Pb(\mathcal E_n^c)=\Pb\left(\bigcap_{n\ge1}\mathcal E_n^c\right)=0 .
\end{equation}
Given $\varepsilon>0$, fix $n$ with $\Pb(\mathcal E_n^c)<\varepsilon$.

On $\mathcal E_n$, group the outcomes according to the ordered list of pairs $(\mathcal J(z),\iota(z))$. There are at most $\sum_{j=0}^n n^{2j}$ lists. We call each resulting event a selection. If $a_M(z),b_M(z)$ are the two minimizing bond locations in rescaled rank, then on $\mathcal E_n$
\begin{equation}
 \max_{z\in\mathcal A\cap[0,1)}
 \max\{|a_M(z)-z|,|b_M(z)-z|\}\longrightarrow0
 \quad\text{almost surely},
\end{equation}
with empty maximum zero. Once this maximum is below $1/(4n)$, the number of full steps in each exterior walk is at least
\begin{equation}
 M\big(\dist(z,\partial I_z)-1/(4n)\big)-1\ge 3M/(4n)-1\ge M/(2n)
 \qquad(M\ge4n).
\end{equation}
On this finite list, the words also agree with their limits eventually.

For a failure $F_l$ on deterministic window $l$ and a selected point $z$, we use
\begin{equation}
 \Pb(\mathcal E_n,\ z\text{ exists},\ F_{\mathcal J(z)})
 =\sum_{l=1}^n\Pb(\mathcal E_n,\ z\text{ exists},\ \mathcal J(z)=l,\ F_l)
 \le\sum_{l=1}^n\Pb(F_l),
\end{equation}
where $z$ is specified by its place in the ordering. In particular, no conditional probability given a selection enters the estimate.

Call a bond good up to $d$ if~\eqref{vtest} holds on both sides through $d$, with $L=M$. Use outward coordinates from a minimizing bond and let $S_i$ denote the resulting partial sums. If the bond at distance $i$ is open and good through $i$, summation of the velocity equation from the minimum to this bond gives
\begin{equation}
 uS_i\le uS_i+p_{\rm min}=\sum_{l=1}^i V_l
 \le\sum_{l=1}^i|V_l|\le u\sqrt i(i/M)^\theta ,
 \label{good-at-min}
\end{equation}
where $p_{\rm min}$ is the pressure at the minimizing bond, which need not itself be open.

\subsubsection{Exterior estimates and time shifts}\label{sec:osc}
Fix $\epsilon=10^{-5}$, $T=M^{-1/200}$, $d=\floor{\delta M}$ for a small fixed $\delta$. In both exterior orientations, impose
\begin{equation}\label{barrier}
 u S_i(0)\ge c\sqrt i\left(i^{-\epsilon}+(i/M)^{\theta/2}\right)
 \quad(1\le i\le d).
\end{equation}
Fix a selection $E$ and one of its words. As in~\Cref{sec:word}, restrict $E$ to agreement of this word and at least $b_*M$ exterior steps on each side, with $b_*=1/(2n)>4\delta$. Denote this event by $\mathrm{sel}$.

Let~$j$ be the prescribed word length. In the corresponding deterministic window, fix the shift and a possible pair~$a,a+j$ of minimizing bonds with at least~$b_*M$ steps on either side. Write~$S_i^{\rm L},S_i^{\rm R}$ for the sums at time zero directed outwards from~$a,a+j$, respectively. For~$1\le h\le d$ and~$y>0$, put
\begin{equation}
 \zeta=\inf\{i\in[h,2h]\cap\Z:0<S_i^{\rm R}\le y\}.
\end{equation}
If these are the first and last minimizing bonds and~$\zeta<\infty$, then
\begin{equation}
 \min_{1\le i\le b_*M}S_i^{\rm L}>0,\qquad
 \min_{1\le i\le h}S_i^{\rm R}>0,\qquad
 \min_{1\le i\le b_*M/2}(S_{\zeta+i}^{\rm R}-S_\zeta^{\rm R})>-S_\zeta^{\rm R}\ge-y,
\end{equation}
since~$\zeta\le2h\le2\delta M<b_*M/2$.

We retain only these conditions and~$\zeta<\infty$, dropping the selection and the bridge condition. On~$\{\zeta<\infty\}$, independence of the increments after the stopping time~$\zeta$ and~\eqref{survive} give
\begin{align}
 &\Pb\Big(\min_{1\le i\le b_*M/2}(S_{\zeta+i}^{\rm R}-S_\zeta^{\rm R})>-S_\zeta^{\rm R}
       \,\Big|\,\zeta,(S_i^{\rm R})_{0\le i\le\zeta}\Big)\notag\\
 &\quad\le\Pb\Big(\min_{1\le i\le b_*M/2}S_i^{\rm R}\ge-y\Big)
 \le\frac{C(1+y)}{\sqrt M}.
\end{align}
The two exterior walks from the fixed bonds are independent. Applying~\eqref{survive} on the left through step~$\floor{b_*M}$ and on the right through step~$h$, then summing over the~$O(M)$ possible values of~$a$, we obtain
\begin{align}
 \Pb\big(\mathrm{sel},\ \exists i\in[h,2h]:0<S_i(0)\le y\big)
 &\le \sum_a\frac C{\sqrt M}\,\frac C{\sqrt h}\,\frac{C(1+y)}{\sqrt M}
 \le\frac{C'(1+y)}{\sqrt h}\,.\label{visit}
\end{align}
For dyadic $h\le d$, failure of~\eqref{barrier} on $[h,2h]$ requires such a visit with $y=y_h=C_uc\sqrt h(h^{-\epsilon}+(h/M)^{\theta/2})$. Summing over $h\ge h_*$, we bound the probability of such a visit by
\begin{equation}
 C\sum_{h_*\le h\le d}\frac{1+y_h}{\sqrt h}
 \le C'\big(h_*^{-1/2}+c h_*^{-\epsilon}+c\delta^{\theta/2}\big).
\end{equation}
Choose $h_*$ large with $c\le1$. For fixed $h<h_*$ and $i\in[h,2h]$, the opposite survival and that following step $i$ give, after summation over locations,
$CM\,M^{-1/2}\Pb(0<S_i\le y_h)(1+y_h)M^{-1/2}\to0$ as $c\downarrow0$. The strict inequality at zero is essential for atomic laws. Reflection gives the left estimate.

\emph{Openings at time zero.} Decrease $\delta$ until $u\delta^{\theta/2}<c/2$. At an exterior open bond at distance $i\le d$ satisfying~\eqref{vtest} through step $i$,~\eqref{barrier} and~\eqref{good-at-min} would give $c\le u(i/M)^{\theta/2}<c/2$. By~\Cref{sharp}, the expected number of open bonds in the fixed window at which~\eqref{vtest} fails for some $j\le d$ is $O(\delta^\eta)$. Write $\varepsilon(c)\to0$ for the upper bound on the probability that~\eqref{barrier} fails on $\mathrm{sel}$ as $c\downarrow0$. Since $\Pb(E\setminus\mathrm{sel})=o(1)$, we obtain
\begin{equation}\label{exterior-zero}
 \limsup_M\Pb\big(E\cap\{\text{an exterior bond at distance }1\le i\le d\text{ is open at zero}\}\big)
 \le\varepsilon(c)+C\delta^\eta .
\end{equation}
At a strictly positive height on a fixed word, the right side of~\eqref{good-at-min} tends to zero while the left side is fixed. Thus, if such a bond is open,~\eqref{vtest} must fail there for some $j\le d$.

Thus, outside an event of arbitrarily small probability, each open bond approaching the selected point is at the initial minimum or at a return within the word. If the word has length $j$, the joint probability for a nonnegative bridge of length $j$ and a return at $a\in\{1,\ldots,j\}$ is $c_a c_{j-a}$, by cutting at that return. Hence, the expected number of returns conditional on the limiting noise is
\begin{align}
 \sum_{j:\,c_j>0}\frac{c_j}{C_*}\sum_{a=1}^j\frac{c_a c_{j-a}}{c_j}
 &=\frac1{C_*}\sum_{a\ge1}c_a\sum_{l\ge0}c_l=C_*-1 .
\end{align}
Let $R(z)$ count these returns, excluding the starting bond. On $\mathcal E_n$, take $\delta<1/(8n)$. The intervals $I=(z-\delta/2,z+\delta/2)$ are disjoint with endpoints off $\mathcal A$. Almost surely, $\mathcal O_0^M(I)\to\mathcal O(\{z\})$, with eventual equality since the counts are integers. Once the minimizing bonds are within $\delta/4$ of $z$, every opening in $I$ is on the word or within $d$ exterior ranks. Thus, by~\eqref{exterior-zero} and the bound on the number of open bonds at which~\eqref{vtest} fails,
\begin{align}
 \Pb\big(\exists z\in\mathcal A\cap[0,1):\mathcal O(\{z\})>1+R(z)\big)
 &\le\Pb(\mathcal E_n^c)+C_n\big(\varepsilon(c)+\delta^\eta\big).
\end{align}
Letting $\delta\downarrow0$, then $c\downarrow0$ and finally $n\to\infty$ gives zero. By~\eqref{excess-count} and conditioning on $\xi$,
\begin{equation}\label{upperb}
 b\le\E\sum_{z\in\mathcal A\cap[0,1)}(C_*-1)=m(C_*-1).
\end{equation}
A lower bound requires proving that some of the possible openings actually occur. We estimate how much the drive sums can change in a short time after the selection.

\emph{Changing the observation time.}
Choose a time grid with spacing $\Delta=2^{-m_0}\in[M^{-101},M^{-100}]$. Hats denote values at the left grid point and are used only for comparison. For each rank and deterministic $s$,
\begin{align}
 \E|G_i(s)-\widehat G_i(s)|
 &\le \left(2(1-e^{-(s-\Delta\floor{s/\Delta})})\right)^{1/2}
 \le \sqrt{2\Delta}.
\end{align}
On a fixed rescaled window of $O(M)$ ranks, this implies
\begin{align}
 \sup_{s\in[0,T]}\E\sum_i|G_i(s)-\widehat G_i(s)|
 +\E\frac1T\int_0^T\sum_i|G_i(s)-\widehat G_i(s)|\,\dd s
 \le C M^{-49}.\label{grid-error}
\end{align}
The supremum in the first term is outside the expectation. For the grid processes, let $B(a,h)$ be the maximum over both sides and $1\le i\le d$ of
$\sup_{a\le t\le a+h}|\widehat S_i(t)-\widehat S_i(a)|/\sqrt i$, including single word entries with denominator one. Recall that on $\mathrm{sel}$ each exterior walk has at least $b_*M$ steps. We have
\begin{equation}\label{osc}
 \E[\one_{\rm sel} B(a,h)]\le C\sqrt h\,(\log M)^2
 \quad(M^{-2}\le h\le T,\ 0\le a\le T-h).
\end{equation}
\emph{The effect of selecting the minimum.}
Consider a dyadic block of exterior ranks $[l,2l-1]$ and any nonnegative statistic $Z$ of the paths on this block. Since $2l-1<2d<b_*M$, we may include the last block in its entirety. We claim
\begin{equation}
 \E[\one_{\rm sel}Z]\le C\,\E\left[Z\left(1+\frac{|S_{\rm block}(0)|}{\sqrt l}\right)\right],
 \label{block-weight}
\end{equation}
where the law on the right is the unconditioned product law on $l$ paths. Fix a location and let $A=\{S_i(0)>0\text{ for }1\le i<l\}$ on this side. Given the first $2l-1$ increments, the probability that the walk stays strictly positive over the remaining steps is at most $C(1+S_{l-1}+|S_{\rm block}|)/\sqrt M$ on $A$, with all sums evaluated at zero. The probability that the opposite exterior walk stays strictly positive is at most $C/\sqrt M$. Retaining only these conditions, independence and the first moment estimate after~\eqref{survive} give
\begin{align}
 \E[\one_{\rm sel,\ location}Z]
 &\le \frac C M\left(\E[\one_A(1+S_{l-1})]\E Z
 +\Pb(A)\E[Z|S_{\rm block}|]\right)\notag\\
 &\le\frac{C'}M\left(\E Z+l^{-1/2}\E[Z|S_{\rm block}|]\right).
\end{align}
Summing over locations proves~\eqref{block-weight}. Suppose now that $Z\ge0$ depends only on the paths and marks of a word of fixed length. We retain only the requirements that the left and right exterior walks stay strictly positive. By independence, we obtain
\begin{equation}
 \E[\one_{\rm sel}Z]\le C M\,M^{-1/2}M^{-1/2}\E Z=C\E Z
 \label{word-weight}
\end{equation}
with the product law on the right. Constants may depend on the length bound.

\emph{A maximal estimate on the grid.}
For deterministic $r\le t$, define
\begin{equation}
 A_{r,t}=\max_{l\le j<2l}\left|\sum_{i=l}^j(G_i(t)-G_i(r))\right|.
\end{equation}
By Doob's inequality in rank, independence and the covariance,
\begin{align}
 \E A_{r,t}^2
 &\le4\sum_{i=l}^{2l-1}\E|G_i(t)-G_i(r)|^2
 =8l(1-e^{-(t-r)})\le8l(t-r).
\end{align}
Starting at the grid point preceding $a$, let $2^r\Delta$ be the shortest such length reaching $a+h$. It is at most $4h$ since $h\ge M^{-2}$, and $r+1\le C\log M$. Write $\mathcal D_j$ for its $2^j$ equal subintervals. Every prefix ending at a grid point uses at most one interval of each generation. Thus, by Cauchy--Schwarz,
\begin{align}
 Z_l&=\max_{l\le j<2l}\sup_{a\le t\le a+h}
 \left|\sum_{i=l}^j(\widehat G_i(t)-\widehat G_i(a))\right|,\notag\\
 \E Z_l^2&\le (r+1)\sum_{j=0}^r\sum_{[s,t]\in\mathcal D_j}\E A_{s,t}^2
 \le 8l(r+1)^2 2^r\Delta\le C lh(\log M)^2 .
\end{align}
The weight in~\eqref{block-weight} has $L^2$ norm at most two. Decomposing an exterior prefix at dyadic ranks and applying Cauchy--Schwarz yields
\begin{align}
 \E\left[\one_{\rm sel}\max_{i\le d}\sup_{a\le t\le a+h}
 \frac{|\widehat S_i(t)-\widehat S_i(a)|}{\sqrt i}\right]
 &\le\sum_{l\le d}\frac{\E[\one_{\rm sel} Z_l]}{\sqrt l}
 \le C\sum_{l\le d}\frac{\sqrt{\E Z_l^2}}{\sqrt l}
 \le C\sqrt h(\log M)^2 .
\end{align}
Both sums are dyadic. For a word of fixed length $k>0$, let $Z^{(i)}$ be the oscillation $\sup_{a\le t\le a+h}|\widehat G_i(t)-\widehat G_i(a)|$ of its $i$th entry. Under the product law, each $Z^{(i)}$ has the law of $Z_1$. Thus, by~\eqref{word-weight},
\begin{equation}
 \E\big[\one_{\rm sel}\max_{1\le i\le k}Z^{(i)}\big]
 \le C_k\sum_{i=1}^k\E Z^{(i)}\le C_k k\|Z_1\|_2\le C'_k\sqrt h\log M\,.
\end{equation}
This proves~\eqref{osc}. At time zero, Doob's inequality gives $\E\max_{l\le j<2l}|\sum_{i=l}^jG_i(0)|^2\le4l$, so the same dyadic decomposition gives
\begin{equation}
\E\left[\one_{\rm sel}\max_{1\le i\le d}\frac{|S_i(0)|}{\sqrt i}\right]
\le C\sum_{\substack{l\le d\\l\ {\rm dyadic}}}1\le C'\log M.
\end{equation}

Since $\sqrt T=M^{-1/400}$, Markov's inequality gives
\begin{align}
 \Pb(\text{selection},\ B(0,T)>M^{-1/500})
 &\le C M^{-1/2000}(\log M)^2=o(1).\label{grid-loss}
\end{align}
Similarly, by Markov's inequality,
\begin{equation}
\Pb\left(\mathrm{sel},\ \max_{1\le i\le d}\frac{|S_i(0)|}{\sqrt i}>M^\epsilon\right)
\le C'M^{-\epsilon}\log M=o(1).
\end{equation}
Outside these two exceptional events, on $\mathrm{sel}$, we have $B(a,h)\le2B(0,T)\le1$ for all $[a,a+h]\subset[0,T]$.

\emph{Exterior openings at the observation.}
Since zero is a grid point, on~\eqref{barrier} with $B(0,T)\le M^{-1/500}$ we have for $1\le i\le d$ and $0\le s\le T$
\begin{align}
 u\widehat S_i(s)&\ge u S_i(0)-u\sqrt i\,M^{-1/500}
 \ge \tfrac c2\sqrt i\big(i^{-\epsilon}+(i/M)^{\theta/2}\big),\label{grid-barrier}
\end{align}
as $i^{-\epsilon}\ge M^{-\epsilon}$ and $\epsilon<1/500$. For $t$ chosen uniformly on $[T/2,T]$, independently of the paths and the selection,~\eqref{grid-error} gives
\begin{equation}
 \Pb\left(\sum_{\rm window}|G_j(t)-\widehat G_j(t)|>M^{-48}\right)
 \le \frac{2M^{48}}T\E\int_{T/2}^T\sum_{\rm window}|G_j(s)-\widehat G_j(s)|\,\dd s
 \le CM^{-1}.
\end{equation}
Outside this event, by~\eqref{grid-barrier} and $i^{1/2-\epsilon}\ge1$,
\begin{equation}
 uS_i(t)\ge u\widehat S_i(t)-uM^{-48}
 \ge \tfrac c4\sqrt i\big(i^{-\epsilon}+(i/M)^{\theta/2}\big).
\end{equation}
If bond $i$ is open and good through $d$ at $t$, then $p_i(t)=0$. At the minimum chosen at zero, we still have $p_0(t)\ge0$. By~\eqref{eq:model} and~\eqref{vtest},
\begin{align}
 \tfrac c4\sqrt i(i/M)^{\theta/2}\le uS_i(t)
 &=\sum_{j=1}^i V_j(t)-p_0(t)+p_i(t)
 \le\sum_{j=1}^i|V_j(t)|\le u\sqrt i(i/M)^\theta .
\end{align}
This contradicts $u\delta^{\theta/2}<c/4$. By stationarity, the expected number of open bonds in the deterministic window at which~\eqref{vtest} fails for some $j\le d$ is the same at $t$ as at zero. Hence, in either orientation,
\begin{equation}\label{exterior-exclusion}
 \limsup_M\Pb\big(E\cap\{\text{an exterior bond at distance }1\le i\le d\text{ is open at }t\}\big)
 \le\varepsilon(c)+C\delta^\eta .
\end{equation}

\emph{The word at the observation.}
A return to zero requires exact cancellation. Small mean-square increments alone do not imply that a letter at an atom retains its value.

For each retained atom $v$ and $a>0$, stationarity and the covariance give
\begin{align}
 \sup_{0\le s\le T}\Pb(G(0)=v,\ G(s)\ne v)
 &=\sup_{0\le s\le T}\Pb(G(s)=v,\ G(0)\ne v)\notag\\
 &\le\Pb(0<|G(0)-v|\le a)+2T/a^2 .
\end{align}
For fixed word length $k$, let $\mathcal V$ be the retained finite set of atoms. On $\mathrm{sel}$,~\eqref{word-weight} and the union bound give
\begin{align}
 \frac1T\E\!\left[\one_{\rm sel}\int_0^T
 \one_{\{\exists j\text{ in the word}:\ G_j(s)\ne G_j(0)\}}\,\dd s\right]
 &\le C_k\sum_{v\in\mathcal V}\left(\Pb(0<|G(0)-v|\le a)+2T/a^2\right).\label{letter-loss}
\end{align}
This tends to zero as $M\to\infty$ and then $a\downarrow0$, also with $s$ replaced by its left grid point.

\emph{The support after the time shift.}
On the common space of~\Cref{sec:word}, restore the microscopic paths, their auxiliary variables and the uniformly chosen origin by their joint conditional law given the unshifted data at that $M$. This preserves their original joint law. Only then do we choose $t$ uniformly on $[T/2,T]$, independently of these data, using the same $t$ for all windows. For a restriction $E$ fixed before the draw and a failure event $F(s)$ determined by the coupled data at a specified $s$,
\begin{equation}\label{random-observation}
 \Pb(E\cap F(t))=\frac2T\E\int_{T/2}^T\one_E\one_{F(s)}\,\dd s .
\end{equation}
We claim that for every fixed bounded interval $I$ with rational endpoints, on this same space,
\begin{equation}\label{shifted-support}
 \Pb\big(\{\mathcal O_t^M(I)>0\}\mathbin{\triangle}
              \{\mathcal A\cap I\ne\varnothing\}\big)\longrightarrow0 .
\end{equation}
For a smooth compactly supported test function $\phi$,~\eqref{finite-weak} and $Mv^2\le C$ give
\begin{align}
 \E|\mu_t^M(\phi)-\mu_0^M(\phi)|
 &\le\int_0^T\int\E|w^M(x,b)|\,|\phi'(x)|\,\dd x\,\dd b
 \le CT\|\phi'\|_1 .
\end{align}
Take smooth $0\le\phi_-\le\one_I\le\phi_+$ of compact support with $\int(\phi_+-\phi_-)\le\gamma$. Since $\mu_t^M(\phi_\pm)\to\mu_0(\phi_\pm)$ in probability, for any $a>0$ we have
\begin{align}
 \limsup_M\Pb(|\mu_t^M(I)-\mu_0(I)|>a)
 &\le\Pb\big(\mu_0(\phi_+-\phi_-)>a/2\big)\le 2\ell\gamma/a .
\end{align}
Let $\gamma\downarrow0$. If there is no opening in $I$, all spacings there are capped at $r_c$. Thus, by stationarity and~\eqref{coarse},
\begin{align}
 \Pb\big(\mu_0(I)>0,\ \mathcal O_t^M(I)=0\big)
 &\le\Pb(0<\mu_0(I)\le2a)+\Pb(|\mu_t^M(I)-\mu_0(I)|>a)\notag\\
 &\quad+\frac1{aM}\E\sum_{y_i\in I}\min(r_i(t),r_c)
 \le\Pb(0<\mu_0(I)\le2a)+o(1)+\frac{C(I)}{a}M^{-1/64}.
\end{align}
Let $M\to\infty$ and then $a\downarrow0$. Conversely, by stationarity, convergence of the integer counts at zero and~\eqref{support},
\begin{equation}
 \Pb(\mathcal O_t^M(I)>0)=\Pb(\mathcal O_0^M(I)>0)
 \longrightarrow\Pb(\mathcal O(I)>0)=\Pb(\mu_0(I)>0).
\end{equation}
For $A=\{\mu_0(I)>0\}$ and $D_M=\{\mathcal O_t^M(I)>0\}$, this gives
\begin{equation}
 \Pb(A\mathbin\triangle D_M)=2\Pb(A\setminus D_M)+\Pb(D_M)-\Pb(A)\longrightarrow0 .
\end{equation}
This proves~\eqref{shifted-support} without identifying the multiplicities.

Take $\delta$ less than a quarter of the separation in~\Cref{sec:word} and a finite rational partition $\mathcal P$ of $[0,1)$ of mesh less than $\delta/4$. By~\eqref{shifted-support},
\begin{equation}
 \Pb\big(\exists I\in\mathcal P:\one_{\{\mathcal O_t^M(I)>0\}}
 \ne\one_{\{I\cap\mathcal A\ne\varnothing\}}\big)
 \le\sum_{I\in\mathcal P}\Pb\big(\{\mathcal O_t^M(I)>0\}\mathbin{\triangle}\{\mu_0(I)>0\}\big)=o(1).
\end{equation}
On the restrictions, each occupied interval thus contains a unique $z$ up to this error. Almost surely, no $z$ lies on a partition boundary. Since both minimizing bonds tend to $z$, the entire word eventually lies in the same interval. An opening there is at most $M\delta/4$ ranks from the word.

\emph{Counts at the uniformly chosen origin.}
For fixed $r<N$, let $Y_{M,r}$ count the left openings in $[0,1)$ of clusters of size $r$ at $t$. Given the frame $\mathcal F$ at $t$ with its original labeling, the origin remains uniform. Each such cluster has one left opening, and the set of origins placing it in $[0,1)$ has length one on the circle of length $N/M$. Thus,
\begin{equation}\label{fixed-count}
 \E[Y_{M,r}\mid\mathcal F]=\frac MN J_r,\qquad
 0\le Y_{M,r}\le\mathcal O_t^M([0,1)).
\end{equation}
The bound is uniformly integrable by stationarity and~\eqref{open-ui}.

\begin{lemma}[Counting clusters of a fixed size]\label{count-lemma}
For each $z\in\mathcal A\cap[0,1)$ in the coupling of~\Cref{sec:word}, let $\Omega(z)$ be a nonempty subset of the $k(z)+1$ bonds of its word, measurable in the limiting fields and marks. Number the bonds from the first minimum. Fix a selection $E$. On $E$, let $F^{\rm word}(s)$ occur if for some $z$ with $k(z)>0$ the open bonds of its word at $s$ differ from $\Omega(z)$. Suppose that for each fixed selection
\begin{equation}\label{test-loss}
 \Pb\big(E\cap F^{\rm word}(t)\big)\longrightarrow0\,.
\end{equation}
Let $L_r(z)$ count pairs of successive bonds of $\Omega(z)$ at distance $r$. Then, for each fixed $r\ge1$,
\begin{equation}\label{count-rule}
 Y_{M,r}\xrightarrow{\ \Pb\ }Y_r=\sum_{z\in\mathcal A\cap[0,1)}L_r(z),
 \qquad \frac MN\E J_r\longrightarrow\E Y_r .
\end{equation}
The convergence holds jointly with the unshifted fields and marks for any finite list of sizes.
\end{lemma}
\begin{proof}
Fix $r_0\ge1$ and $\varepsilon>0$. Take the selections $E_1,\ldots,E_q$ of~\Cref{sec:word} covering $\mathcal E_n$ with $\Pb(\mathcal E_n^c)\le\varepsilon$. Let $F_l^{\rm ext}(t)$ denote an opening within the first $\floor{\delta M}$ exterior steps on either side of any word on $E_l$. By~\eqref{exterior-exclusion}, we may choose $c$ small and then a common $\delta<1/(8n)$ so that
\begin{equation}
 \sum_{l=1}^q\limsup_M\Pb(E_l\cap F_l^{\rm ext}(t))
 \le C_n\big(\varepsilon(c)+\delta^\eta\big)\le\varepsilon\,.
\end{equation}
On $E_l$, up to probability $o(1)$, the words and discrete marks agree with their limits. By the partition argument following~\eqref{shifted-support}, the occupied intervals of $[0,1)$ are precisely those containing a word. Off $F_l^{\rm ext}(t)$, every opening in such an interval lies on that word. Thus, the unique bond of an empty word is open.

Exclude also the word disagreements $F_l^{\rm word}(t)$ on $E_l$. Each word now has the open bonds $b_1<\cdots<b_p$ of $\Omega(z)$. For $M$ large enough that $r_0<\floor{\delta M}$, the $r_0$ bonds after $b_p$ belong to the closed remainder of the word or its closed exterior. For $j<p$, the cluster starting at $b_j$ has size $b_{j+1}-b_j$. Thus, on this one event, simultaneously for $1\le r\le r_0$,
\begin{equation}
 Y_{M,r}=\sum_{z\in\mathcal A\cap[0,1)}\sum_{j=1}^{p(z)-1}\one_{\{b_{j+1}(z)-b_j(z)=r\}}=Y_r ,
\end{equation}
with an empty sum for a word of length zero. The union bound and~\eqref{test-loss} give
\begin{equation}
 \limsup_M\Pb\big(\exists r\le r_0:\ Y_{M,r}\ne Y_r\big)
 \le\varepsilon+\sum_{l=1}^q\limsup_M
 \Pb\big(E_l\cap(F_l^{\rm ext}(t)\cup F_l^{\rm word}(t))\big)\le2\varepsilon\,.
 \label{common-loss}
\end{equation}
Let $\varepsilon\downarrow0$. The fields and discrete marks already converge almost surely on this space. By~\eqref{fixed-count} and uniform integrability, $(M/N)\E J_r=\E Y_{M,r}\to\E Y_r$.
\end{proof}

In both applications, we impose $\mathcal R_M$ before drawing the common time $t$. By~\eqref{random-observation},
\begin{align}
 \Pb(E\cap F^{\rm word}(t))
 &\le\Pb(E\cap\mathcal R_M^c)+\Pb(E\cap\mathcal R_M\cap F^{\rm word}(t))\notag\\
 &=\Pb(E\cap\mathcal R_M^c)+\frac2T\E\!\left[\one_{E\cap\mathcal R_M}\int_{T/2}^T\one_{F^{\rm word}(s)}\,\dd s\right]\,.\label{word-test}
\end{align}
We may choose $\delta$ afresh since $F^{\rm word}$ involves no exterior radius. For each $\kappa>0$, we fix the parameters so the first term has upper limit at most $\kappa$ and the second tends to zero. Letting $\kappa\downarrow0$ gives~\eqref{test-loss}.

\subsubsection{Deciding contact}
Place the $k\ge1$ particles of the word between bonds $-k$ and $0$. On the right, $S_i-S_{i-1}=G_i$ with $S_0=0$. Reflection reverses the order and negates drives and velocities. Let $Y_1,\ldots,Y_d$ be the outward positions immediately beyond either end, $U$ their mean.

Fix a selection as in~\Cref{sec:word} and one of its nonempty words. On the event~$\mathrm{sel}$ of~\Cref{sec:osc}, we impose~\eqref{barrier} on both sides, exclude exterior openings at distances $1,\ldots,d$ at time zero and require
\begin{equation}
 B(0,T)\le M^{-1/500},\qquad
 \max_{1\le i\le d}\frac{|S_i(0)|}{\sqrt i}\le M^\epsilon
 \quad\text{on either side}.
\end{equation}
The probabilities of the excluded events are estimated in~\Cref{sec:osc}. We use~$E$ for the event so obtained or any further restriction of it made before drawing~$t$. By $R_M=o_{\Pb}(a_M)$ on~$E$, we mean that $\Pb(E\cap\{|R_M|>\eta a_M\})\to0$ for every $\eta>0$. We keep the restriction parameters fixed in this limit and remove the restrictions afterwards.

\begin{prop}[Exterior motion and contact]\label{contact}
Let~$E$ be as above and let~$t$ be uniform on~$[T/2,T]$, independent of the paths, limiting fields and marks. All the following assertions are on~$E$, for sufficiently small~$\delta$.
\begin{enumerate}
\item For every fixed $A>0$ and $\delta$ sufficiently small depending also on~$A$, we have, with $h_0=M^{-.014}$, on either side
\begin{equation}\label{envelope}
 U(s)\ge Y_1(s)\ge
 \inf_{0\le r\le s}\{U(r)+AM(s-r)\}-o_{\Pb}(Mh_0),\quad 0\le s\le T .
\end{equation}
On either side, $Y_d(0)-Y_1(0)=o_{\Pb}(M)$. In a common lift, the exterior particles $X_{-k},X_1$ satisfy
\begin{equation}\label{separation}
 \sup_{0\le s\le T}\left(
 \frac{|X_1(s)-X_1(0)|+|X_{-k}(s)-X_{-k}(0)|}M
 +\left|\frac{X_1(s)-X_{-k}(s)}M-\mu_0(\{z\})\right|\right)=o_{\Pb}(1)\,.
\end{equation}

\item If $w_-(z)<0<w_+(z)$ on $E$, then
\begin{equation}
 \Pb\big(E\cap\{\min(r_{-k}(t),r_0(t))<r_c\}\big)\longrightarrow0 .
\end{equation}
\item Suppose $w_*=w_+(z)<0$ on~$E$. Assume that, except on a subset of~$E$ of probability tending to zero, the left end stays open throughout $[T/4,T]$ and all the grid partial sums on the word starting at bond~$-k$ are nonnegative throughout this interval. For this part only, write $X_1,\ldots,X_k$ for the positions of the particles of the word in increasing order. Suppose also that
\begin{equation}\label{following}
 X_j(s)=x_*+Mw_*s+o_{\Pb}(MT),\qquad 1\le j\le k,
\end{equation}
uniformly for $T/4\le s\le T$, for a common possibly random~$x_*$. Then
\begin{equation}
 \Pb\big(E\cap\{\exists\,i\in(-k,0]\colon p_i(t)=0\}\big)\longrightarrow0 .
\end{equation}
\end{enumerate}
\end{prop}
The proof is given in~\Cref{sec:compare}. Convergence of pressure after division by $\sqrt M$ cannot decide whether a particular spacing attains $r_c$. We compare the unscaled pressures all the way down to a single bond. For outward motion, the spacing equation then gives a strict inequality forcing opening. For inward motion, we recover a strictly positive pressure from the displacement of the attached group.

\begin{proof}[Proof of~\Cref{criterion}]
It remains after~\eqref{upperb} to prove the lower bounds. Of the $\mathcal N_0=\#(\mathcal A\cap[0,1))$ points, let $\mathcal N$ count those with $w_-<0<w_+$ and a nonempty word. For $K\ge2$, let $\mathcal N_K$ count those among them whose word has length at most $K$ and a nonzero letter.

Fix $\varepsilon>0$ and take $n$ as in~\Cref{sec:word}, so that $\Pb(\mathcal E_n^c)<\varepsilon$. On $\mathcal E_n$ and agreement in the partition following~\eqref{shifted-support}, each point supplies at least one opening in its own interval. At a point counted by $\mathcal N$, the ends of the word are distinct and supply two openings if both are open. At a point counted by $\mathcal N_K$, let $v\ne0$ be the letter of particle $i$. If its cluster were a singleton with the letter unchanged, then at an adjacent open bond satisfying~\eqref{vtest} for $j=1$
\begin{equation}
 p_{i-1}(t)=p_i(t)=0,\qquad
 0<u|v|=|uv+p_{i-1}(t)-p_i(t)|=|V_i(t)|\le u M^{-\theta}
\end{equation}
by~\eqref{eq:model} and~\eqref{vtest}. This is impossible for large $M$ on the finite list of letters. Since the two ends are open, the cluster is contained in the word and has size between $2$ and $K$.

The left opening of this cluster lies in the same interval. Denote by $F_M$ the failure of at least one of the bounds
\begin{equation}\label{extra-open}
 \mathcal O_t^M([0,1))\ge\mathcal N_0+\mathcal N,\qquad
 \sum_{j=2}^K Y_{M,j}\ge\mathcal N_K .
\end{equation}
Let $\mathcal R_M$ denote the restrictions for~\Cref{contact} on the retained windows. Restricting attention to these windows, we obtain
\begin{align}
 \Pb(F_M)&\le \Pb(\mathcal E_n^c)+\Pb(\mathcal E_n\cap\mathcal R_M^c)
          +\Pb(\mathcal E_n,\ \text{\eqref{vtest} fails at an open bond at }t\text{ for some }j\le d)\notag\\
 &\quad+\Pb(\mathcal E_n,\ \text{partition or word disagreement})
       +\Pb(\mathcal E_n,\ \text{a retained letter differs at }0\text{ and }t)\notag\\
 &\quad+\Pb(\mathcal E_n\cap\mathcal R_M,\ \text{an end is closed at }t
                  \text{ at a point counted by }\mathcal N).
\end{align}
The second line is $o(1)$ by~\eqref{shifted-support}, eventual word agreement and~\eqref{letter-loss}--\eqref{random-observation}. The last line is $o(1)$ by~\Cref{contact}(2). For the first line, we sum the bounds for failure of~\eqref{barrier} and the estimates~\eqref{exterior-zero} and~\eqref{grid-loss} over the finite list and use~\Cref{sharp} at $t$ by stationarity. Thus,
\begin{equation}
 \limsup_M\Pb(F_M)\le\varepsilon+C_n\big(\varepsilon(c)+\delta^\eta\big)\le2\varepsilon
\end{equation}
for $c$ small and then $\delta$ sufficiently small. Since $\mathcal N_K\le\mathcal N\le\mathcal N_0$, the deficit in each inequality in~\eqref{extra-open} is at most $2\mathcal N_0\one_{F_M}$. Splitting at $\mathcal N_0=R$ gives
\begin{equation}
 \limsup_M\E[2\mathcal N_0\one_{F_M}]
 \le4R\varepsilon+2\E[\mathcal N_0\one_{\{\mathcal N_0>R\}}].
\end{equation}
On a further subsequence defining the $a_j$,~\eqref{excess-count}, stationarity and~\eqref{fixed-count} give, after letting $\varepsilon\downarrow0$ and then $R\to\infty$,
\begin{align}
 m+b&=\lim_M\E\mathcal O_t^M([0,1))\ge\E[\mathcal N_0+\mathcal N]=m+\E\mathcal N,\notag\\
 \sum_{j=2}^K a_j&=\lim_M\sum_{j=2}^K\E Y_{M,j}\ge\E\mathcal N_K .
\end{align}
The incident velocities are measurable in $\xi$, and the all-zero bridge of length $j$ has weight $\alpha^j$. By~\eqref{window-law}--\eqref{selected-law},
\begin{align}
 b&\ge\E\mathcal N
 =\E\sum_{z\in\mathcal A\cap[0,1)}\one_{\{w_-(z)<0<w_+(z)\}}\Pb(k(z)\ge1\mid\xi)
 =m_{\rm out}(1-C_*^{-1}),\notag\\
 \sum_{j=2}^K a_j&\ge\E\mathcal N_K
 =\frac{m_{\rm out}}{C_*}\sum_{j=1}^K(c_j-\alpha^j).\label{deleted}
\end{align}
Since $c_0=1$ and $\alpha<1$, letting $K\to\infty$ in~\eqref{deleted} gives by~\eqref{small-mass}
\begin{equation}
 b_{\rm del}=\sum_{j=2}^\infty a_j
 \ge\frac{m_{\rm out}}{C_*}\left(C_*-1-\frac{\alpha}{1-\alpha}\right)
 =m_{\rm out}\left(1-\frac1{(1-\alpha)C_*}\right).
\end{equation}

If $S_j=0$, cyclically shifting the increments just after a minimum yields a nonnegative bridge. Since all $j$ cyclic shifts have the same law,
\begin{equation}
 c_j\le\Pb(S_j=0)\le j c_j .
\end{equation}
As $m_{\rm out}>0$, the upper and lower bounds together show that $b=0$ on even one subsequence exactly when $C_*=1$, equivalently when there are no returns of positive probability. In this case, every subsequential limit is the same.
\end{proof}

In~\Cref{sec:e,sec:r} and~\Cref{sec:compare}, we minimize over the length of a group of particles to control the pressure at its far end.

\begin{lemma}[Minimal prefix means]\label{prefix-lemma}
Let $Y_1<\cdots<Y_d$ be successive positions in either orientation, with free velocities $v_i$ in that orientation. Write $p_0$ for the pressure before $Y_1$ and $p_i$ for that after $Y_i$. For constants $0<\beta_i\le r_c$ and an absolutely continuous $D\ge0$, put
\begin{align}
 \bar Y_b&=\frac1b\sum_{i=1}^bY_i,\qquad E_b=\frac1b\sum_{i=1}^{b-1}(b-i)\beta_i,\notag\\
 F_D(s)&=\min_{1\le b\le d}\{\bar Y_b(s)-E_b+D(s)/b\}\,.\label{env}
\end{align}
Call $b$ active if it realizes the minimum. For an active $b<d$, we have $Y_{b+1}-Y_b\ge\beta_b$. Every active $b$ satisfies $Y_b\le F_D+\sum_{i<b}\beta_i$. In persistence time, almost everywhere and for every active $b$,
\begin{equation}\label{prefix-rate}
 F_D'=\frac{\tau}{b}\bigg(\sum_{i=1}^b v_i+p_0-p_b\bigg)+\frac{D'}b\,.
\end{equation}
\end{lemma}
\begin{proof}
Put $H_0=D$ and $H_b=b(\bar Y_b-E_b-F_D)+D$ for $1\le b\le d$. All $H_b$ are nonnegative, with equality at an active $b$. At such a $b$,
\begin{align}
 0&\ge H_b-H_{b-1}=Y_b-\sum_{i<b}\beta_i-F_D,\notag\\
 0&\le H_{b+1}-2H_b+H_{b-1}=Y_{b+1}-Y_b-\beta_b\qquad(b<d)\,.
\end{align}
The finite minimum is absolutely continuous. At interior times of differentiability, $H_b'=0$ for every active $b$ since $H_b$ attains its minimum there. Thus, by~\eqref{eq:model},
\begin{equation}
 bF_D'-D'=\sum_{i=1}^bY_i'=\tau\sum_{i=1}^b(v_i+p_{i-1}-p_i)
 =\tau\bigg(\sum_{i=1}^b v_i+p_0-p_b\bigg)\,.\qedhere
\end{equation}
\end{proof}

For the exterior particles, take $\beta_i=\min(r_c,Ci^{-1/40})$ and $U=\bar Y_d$. In outward coordinates, $\sum_{i=1}^b v_i=u S_b$. At an active $b<d$, $p_b\le p(\beta_b)$ and $p_0\ge0$, so
\begin{equation}\label{envder}
 F_D'\ge\frac{\tau}{b}\big(u S_b-p(\beta_b)\big)+\frac{D'}b\,.
\end{equation}
When the whole group is active, we know $F_D=U-E_d+D/d$ instead. Suppose $F_D'\ge AM-e$ almost everywhere while $d$ is inactive, with $e\ge0$ integrable on $[a,s]$. Take $r$ to be the last time in $[a,s]$ at which $d$ is active, or $a$ if there is none. The set of active times is closed, so
\begin{align}
 F_D(s)&=F_D(r)+\int_r^s F_D'(v)\,\dd v\notag\\
 &\ge U(r)+AM(s-r)-\max\{E_d,U(a)-F_D(a)\}-\int_a^s e(v)\,\dd v .\label{last-active}
\end{align}

\Needspace{7\baselineskip}
\subsubsection{Motion near a stationary observation}\label{sec:max}
For the two examples below, we need the velocity averaged over intervals of varying lengths. For a fixed compact rank window $K$, put
$D(s,t)=\int_K |w^M(x,s)-w^M(x,t)|\dd x$.
For $H=H_M\downarrow0$ and any deterministic time $t$ or independently drawn time $t$,
\begin{equation}\label{max}
 \sup_{0<b\le H}\frac1b\int_0^b D(t\pm s,t)\dd s
 \longrightarrow0\qquad\text{in probability}.
\end{equation}
By stationarity, it suffices to average the probability at time $t$ over $[0,H]$. Put $f(s)=D(s,0)\one_{[-H,2H]}(s)$ and let $\mathcal M f$ be its centered Hardy--Littlewood maximal function. For $0\le t\le H$ and $b\le H$, the triangle inequality gives
\begin{equation}
 \frac1b\int_0^b D(t\pm s,t)\,\dd s
 \le f(t)+\frac1b\int_{t-b}^{t+b}f(s)\,\dd s
 \le f(t)+2\mathcal M f(t) .
\end{equation}
Every compact $D\subset\{\mathcal M f>a\}$ has a finite cover by intervals of average above $a$. Retain intervals in decreasing order of length, discarding each that intersects an earlier retained interval. Such a discarded interval lies in the concentric triple of the interval it meets. For the disjoint retained family $\mathcal I$,
\begin{equation}
 a|D|\le 3a\sum_{I\in\mathcal I}|I|
 \le3\sum_{I\in\mathcal I}\int_I f\le3\|f\|_1 .
\end{equation}
Taking the supremum over $D$ and using stationarity, for either sign the probability in~\eqref{max} of exceeding $\eta$ is bounded by
\begin{equation}
 \frac1H\E\big[|\{f>\eta/2\}|+|\{\mathcal M f>\eta/4\}|\big]
 \le\frac{14}{H\eta}\E\|f\|_1
 \le\frac{14|K|}{H\eta}\int_{-H}^{2H}\|w^M(b)-w^M(0)\|_2\,\dd b .
\end{equation}
Indeed, by stationarity and~\eqref{fixed}, for each fixed $s>0$
\begin{equation}
 \limsup_M\sup_{|b|\le2H}\|w^M(b)-w^M(0)\|_2
 \le\limsup_M\sup_{0\le b\le s}\|w^M(b)-w^M(0)\|_2
 \le Cs^{c/2}.
\end{equation}
Sending $s\downarrow0$ proves~\eqref{max} and gives $\E D(t,0)=o(1)$ at the independent observation $t\in[T/2,T]$. Thus, an exterior mean $U$ of $\floor{\delta M}$ positions satisfies
\begin{equation}
 U(r)=U(t)+M w_*(r-t)+o_{\Pb}(1)M|r-t|
\end{equation}
uniformly for $0<|r-t|\le H$, when its initial scaled mean velocity converges to $w_*$ on the selected event, with $t=0$ or the independent observation. Indeed, for the selected group $J$ of $d=\floor{\delta M}$ fixed ranks,
\begin{align}
 \left|\frac{U(r)-U(t)}{M(r-t)}-w_*\right|
 &\le\left|\frac1d\sum_{i\in J}w_i(0)-w_*\right|+\frac M d D(t,0)\notag\\
 &\quad+\frac M d\sup_{0<b\le H}\frac1b\int_0^b D(t\pm s,t)\,\dd s ,\label{group-error}
\end{align}
where the sign is that of $r-t$ and $K$ contains the group. Let $I_M$ be the interval of its cells and $I$ the limiting interval of length $\delta$. If $w(\cdot,0)=w_*$ on $I$, then on $E$
\begin{align}
 \left|\frac1d\sum_{i\in J}w_i(0)-w_*\right|
 &\le\frac Md\left(\|w^M(0)-w(0)\|_{L^1(K)}
       +\int_{I_M\setminus I}|w(x,0)-w_*|\,\dd x\right)\longrightarrow0 .
\end{align}
Indeed, $M/d\to1/\delta$ and $|I_M\setminus I|\to0$. The remaining terms in~\eqref{group-error} tend to zero by~\eqref{max} and the bound on $\E D(t,0)$. No independence of the group is used. The time is deterministic or independent of the paths.

\subsection{Equal one-time laws and different cluster laws}\label{sec:e}
We next show that even the one-time law together with the regression identity does not determine the coefficient at zero.
\begin{thm}\label{equal}
There exist three bounded, exponentially mixing processes with the same one-time law, satisfying~\eqref{eq:moments} and~\eqref{eq:predict}, with the following properties. For some common $\alpha=\Pb(G(0)=0)>0$, the first two have pooled limits with coefficients in~\Cref{thm:clusters} given by
\begin{equation}\label{etable}
\renewcommand{\arraystretch}{1.18}\begin{array}{c|cc}
 & b/m & b_{\rm del}/m\\ \hline
 1 & -\tfrac12\log(1-\alpha) &\tfrac12(-\log(1-\alpha)-\alpha)\\
 2 & \alpha/(2(1-\alpha)) &0 .
\end{array}
\end{equation}
For the third process, both rows occur on different subsequences, even along $N=M^2$ with integer $M$.
\end{thm}
Only zeros can form a returning word in this example. At an observation of zero, the propulsion shortly before the observation consists of positive pulses. For the first process, these impulses are eventually ordered by the exponents of the pulses. For the second, the ordering changes with the length of the interval. This determines which of the particles separate.

\subsubsection{Construction of the drives}
Choose a nonnegative smooth function $\psi$ supported in $[0,1]$, positive inside and bounded by one. Put $\delta_j=1/(10j^2)$ and let $\psi_j$ be the one-periodic extension from $[0,1]$ of $\psi(\cdot/\delta_j)$. For $x\ge1$ and an angle $\Theta$ uniform on $[0,2\pi]$, set
\begin{equation}
 a(x)=70+\sin(\Theta+\varphi(\log x)),\qquad D(x)=x a(x).
\end{equation}
Use the natural logarithm in the angle. Take $\varphi(s)=0$ for the first process and $\varphi(s)=20s$ for the second. For the third, take $\varphi(0)=0$ and use continuous piecewise linear interpolation with alternating slopes $0,20$ on $[n^2,(n+1)^2]$, $n\ge0$. In all cases,
\begin{equation}\label{derivpower}
 69\le a\le71,\qquad 49\le D'\le91\quad\text{almost everywhere}.
\end{equation}

Use stationary rate-one Poisson refresh times. We first describe one possible choice of path on a refresh interval, called the varying path. At each fresh start, use a new independent angle and independent sequences $\Phi_j,A_j$, uniform on $[0,1]$ and $[1,2]$, respectively. At age $v$, follow
\begin{equation}
 f(v)=\sum_{j\ge1}2^{-D(j)}A_j\psi_j(\Phi_j+2^j v).
\end{equation}
The series and its derivative converge uniformly. Indeed, $\|\psi_j'\|_\infty\le10j^2\|\psi'\|_\infty$ and
\begin{equation}
 \sum_{j\ge1}2^{-D(j)}A_j\big(\|\psi_j\|_\infty+2^j\|\psi_j'\|_\infty\big)
 \le C\sum_{j\ge1}(1+j^2 2^j)2^{-69j}<\infty .
\end{equation}
Until refresh, allow one further jump of rate $\kappa(v)=|f'(v)|/\E U$, with $U$ uniform on $[1,2]$. At that jump, draw $U$ independently and retain the value $f(v)-\operatorname{sgn}(f'(v))U$ until refresh. Given the angle, phases, amplitudes and survival to age $b$, put $H(v)=\exp(-\int_b^v\kappa(r)\,\dd r)$. In the absence of a refresh through age $t\ge b$, the conditional mean equals
\begin{align}
 &H(t)f(t)+\int_b^t H(v)\kappa(v)
 \big(f(v)-\operatorname{sgn}(f'(v))\E U\big)\,\dd v\notag\\
 &=H(t)f(t)-\int_b^t\big(H'(v)f(v)+H(v)f'(v)\big)\,\dd v=f(b),\label{mean-no-refresh}
\end{align}
since $H'=-\kappa H$ and $\kappa\operatorname{sgn}(f')\E U=f'$. After the jump, the path is constant up to refresh.

For type $i$, the observation of a varying path at an independent exponentially distributed age of mean one has law $\alpha_i\delta_0+\rho_i$, where $0<\alpha_i<1$ and $\rho_i$ is diffuse. To verify this, fix the age $v$ before weighting by survival. The shifted phases remain independent uniformly distributed random variables, and
\begin{equation}
 \Pb(f(v)=0)=\prod_{j\ge1}(1-\delta_j)>0
\end{equation}
since $\sum_j\delta_j<\infty$ and the pulses are nonnegative. Write $H_0(v)=\exp(-\int_0^v\kappa)$ for survival to age $v$. On $\{f(v)>0\}$, condition on the angle, phases and all amplitudes except that of the first active pulse $j$. Then $f(v)=c+d A_j$ with $d>0$ fixed. For each $x$,
\begin{equation}
 \int_1^2 H_0(v)\one_{\{c+d a=x\}}\,\dd a
 \le\int_1^2\one_{\{a=(x-c)/d\}}\,\dd a=0,
\end{equation}
where $H_0$ on the left is evaluated at $A_j=a$. After a jump, the independent uniform draw likewise gives zero mass to $x$. Thus,
\begin{equation}
 0<\alpha_i=\int_0^\infty e^{-v}\E[H_0(v)\one_{\{f(v)=0\}}]\,\dd v
 \le\prod_{j\ge1}(1-\delta_j)<1 ,
\end{equation}
using $H_0(v)>0$ for every finite $v$.

We match the laws exactly. Choose $\alpha>0$ small enough that
\begin{equation}
 \rho=\alpha\delta_0+\sum_{i=1}^3(\alpha/\alpha_i)\rho_i
\end{equation}
has mass less than one. Put $q=1-\rho(\R)$ and let $\mathsf U$ be the uniform law on the interval of length one centered at $-q^{-1}\int x\,\rho(\dd x)$. Then $\lambda=\rho+q\mathsf U$ has mean zero. For type $i$, choose the varying path with probability $\alpha/\alpha_i$, and otherwise use a constant path up to refresh with distribution
\begin{equation}
 \frac{\lambda-(\alpha/\alpha_i)(\alpha_i\delta_0+\rho_i)}
 {1-\alpha/\alpha_i}.
\end{equation}
Indeed, $\alpha/\alpha_i\le\rho(\R)<1$ and
\begin{equation}
 \lambda-(\alpha/\alpha_i)(\alpha_i\delta_0+\rho_i)
 =q\mathsf U+\sum_{h\ne i}(\alpha/\alpha_h)\rho_h ,
\end{equation}
a positive diffuse measure of mass $1-\alpha/\alpha_i$. At a stationary observation, the age has the exponential distribution with mean one and is independent of the marks at the preceding refresh, so the mixture has law $\lambda$. Let $m_i(v)$ be the mean at age $v$ without refresh. By~\eqref{mean-no-refresh},
\begin{equation}
 m_i(v)=m_i(0)=\int_0^\infty m_i(s)e^{-s}\,\dd s=\int x\,\lambda(\dd x)=0 .
\end{equation}
For a process begun at a refresh, conditioning on the refresh times fixes the current age and gives this same zero mean. Normalize by the common standard deviation of $\lambda$. For the past $\mathcal H_t^*$ including hidden states but no future refresh or jump draws, conditioning on the first refresh after $t$ gives
\begin{align}
 \E[G(t+h)\mid\mathcal H_t^*]
 &=e^{-h}G(t)+\int_0^h e^{-r}\E_{\rm fresh}[G(h-r)]\,\dd r
 =e^{-h}G(t).
\end{align}
For the observed past $\mathcal H_t\subset\mathcal H_t^*$, this gives
\begin{equation}
 \E[G(t+h)\mid\mathcal H_t]=e^{-h}G(t),\qquad
 \E[G(t+h)G(t)]=e^{-h}\E[G(t)^2]=e^{-h}.
\end{equation}
Use independent marks on the intervals of a two-sided Poisson process. A stationary copy with independent past through zero shares the future refresh times and the marks from the first refresh $\sigma$ onward. For a past event $A$ and an event $D$ from time $h$ onward, let $D'$ be its copy. Then $D'$ is independent of $A$ and
\begin{equation}
 |\Pb(A\cap D)-\Pb(A)\Pb(D)|
 =\left|\E[\one_A(\one_D-\one_{D'})]\right|
 \le\Pb(\sigma>h)=e^{-h}.
\end{equation}
The values, rates and derivatives between jumps are uniformly bounded.

For the alternating law, put $s_n=(n^2+(n+1)^2)/2$ and let $M_n$ be the nearest integer to $2^{\exp(s_n)}$. Then $\log\log_2 M_n=s_n+o(1)$. For $1/\tau\le h\le T$ and $x=\log_2(1/h)$,
\begin{equation}
 \log x-\log\log_2 M\in[\log(.005),\log(1.5)] .
\end{equation}
Since $s_n$ is at distance $n+1/2$ from both endpoints, all these arguments lie in a single linear piece for large $n$ at $M=M_n$.

Conditioning a varying path on a zero observation multiplies the angle density by a bounded factor, since the conditioning event has fixed positive probability. Thus, the angles of a fixed number of independent zero paths have a bounded joint density. For every common rotation $\vartheta$,
\begin{align}
 &\Pb\big(|\sin(\Theta_i+\vartheta)-\sin(\Theta_j+\vartheta)|\le\gamma
                   \mid G_i(0)=G_j(0)=0\big)\notag\\
 &\qquad\le C\int_{[0,2\pi]^2}\one_{\{|\sin a-\sin b|\le\gamma\}}\,\dd a\,\dd b
 \longrightarrow0\qquad(\gamma\downarrow0).
\end{align}
The right side is independent of $\vartheta$ by translation on the circle and tends to zero by Fubini's theorem. At slope zero, this excludes ties. Given $k$ zeros at a deterministic placement, the angles are independent with the same law. Thus, the exponents are exchangeable for every common rotation, and each of the $k!$ strict orderings has probability $1/k!$. At slope twenty, the same density bound gives probability $O(\gamma)$ for two angles to be within $\gamma$ modulo $2\pi$.

\subsubsection{Impulses preceding a zero}

At a zero observation $t$, the path is varying before a compensating jump, and with conditional probability tending to one has age greater than $T$. With $v_i=uG_i$, one has simultaneously for $1/\tau\le h\le T$, with $x=\log_2(1/h)$,
\begin{equation}\label{imp}
 \int_{t-h}^t v_i\le h\,2^{-D_i(x)+o(x)},\qquad
 \int_I v_i\ge h\,2^{-D_i(x)-o(x)}
 \quad(I\subset[t-h,t],\ |I|=h/8).
\end{equation}
Write $v$ for the age at $t$ and put $n=\floor x$, $n_0=\floor{\log_2(1/T)}$. Since the age has the exponential law,
\begin{equation}
 \Pb(v<T\mid G(t)=0)\le \frac{\Pb(v<T)}{\alpha}
 =\frac{1-e^{-T}}{\alpha}.
\end{equation}
On a surviving varying path, each pulse is inactive at the zero observation. In the preceding $2^{-n}$, the phase at scale $j$ travels $2^{j-n}$. Thus, a visit to the support requires the terminal phase to lie in the arc of this length immediately following the support. Dropping the survival weight and summing over $j\le n-\sqrt n$ gives the conditional failure bound
\begin{equation}
 \frac C\alpha\sum_{n\ge n_0}\sum_{j\le n-\sqrt n}2^{j-n}
 \le\frac{2C}\alpha\sum_{n\ge n_0}2^{-\sqrt n}=o(1).
\end{equation}
On the complement, by~\eqref{derivpower} and the geometric decay beyond the first remaining index,
\begin{align}
 \int_{t-h}^t v_i(s)\,\dd s
 &\le Ch\sum_{j>n-\sqrt n}2^{-D_i(j)}
 \le Ch\,2^{-D_i(x)+91(1+\sqrt n)}.
\end{align}
For a lower bound on any $I$ of length $h/8$, take $j=\ceil x+5$. Since $2^{-j}\le h/32$, the interval contains a full period. Integrating this pulse alone gives
\begin{align}
 \int_I v_i(s)\,\dd s
 &\ge c\,2^{-D_i(j)}2^{-j}\delta_j\int_0^1\psi(b)\,\dd b
 \ge c' h\,2^{-D_i(x)}(1+x)^{-2}.\label{full-period}
\end{align}
The latter estimate holds on any segment of a varying path containing such a period, regardless of the terminal phase. These estimates prove~\eqref{imp} with deterministic errors uniform over the indicated $h$.

All nonzero values are diffuse, so only zeros can form a bridge. Thus, $c_j=\alpha^j$ and~\eqref{delete} gives $\Pb(k=j\mid\xi)=(1-\alpha)\alpha^j$. Since the rates are bounded, for fixed $k$,~\eqref{word-weight} gives
\begin{equation}
\Pb\big(\mathrm{sel},\ \text{a refresh or compensating jump occurs on the word by time }T\big)\le C_k T.
\end{equation}
By~\eqref{letter-loss} and~\eqref{random-observation}, all entries are zero at the independent observation $t$ with vanishing error.

For the selected word, let $Z(t)$ be the event of $k$ zeros at $t$ and $F(t)$ failure of~\eqref{imp} at some entry. By~\eqref{word-weight} and stationarity,
\begin{equation}\label{impulse-loss}
 \Pb(\text{selection},Z(t),F(t))
 \le C_k\Pb(Z(0),F(0))=C_k\alpha^k\Pb(F(0)\mid Z(0))=o(1)\,.
\end{equation}
Here, we first fix $t$ and use the product law at a deterministic placement on the right. In the absence of jumps, the angles persist through $t$. At slope zero, let $\pi$ be the exponent ordering. Applying~\eqref{delete} with the ordering just computed gives, for any permutation $\pi_0$ on $k$ letters and window $l$,
\begin{equation}
 \Pb(k_l=k,\ \pi_l=\pi_0\mid\xi)
 =\frac{c_k}{C_*}\frac1{k!}=\frac{(1-\alpha)\alpha^k}{k!}.
\end{equation}
Summing over the window index as in~\eqref{selected-law} gives the same identity at the selected point.

Number the word particles from $1$ to $k$, write $L,R$ for the positions immediately to their left and right, and set $w_*=w_+(z)$. Work first with the two exterior velocities bounded and bounded away from zero and with a fixed positive lower bound on the limiting jump of the position at $z$. We claim that
\begin{align}
 R(s)&=R(0)+M w_*s+o_{\Pb}(MT)\quad(0\le s\le T),\notag\\
 R(s)&=R(t)+M w_*(s-t)+o_{\Pb}(Mh)
 \quad(t-h\le s\le t,\ M^{-.014}\le h\le M^{-.009}).\label{short}
\end{align}
Let $U$ be the exterior mean and let $a=0$ or $t$. By~\eqref{group-error} with $H=T$, the error in replacing $U(r)$ by $U(a)+Mw_*(r-a)$ is at most $\varepsilon_M M|r-a|$ uniformly in $r\in[0,T]$, with $\varepsilon_M=o_{\Pb}(1)$. For $r\le s$, use $|r-a|\le|s-a|+s-r$ to obtain
\begin{align}
 U(r)+AM(s-r)&\ge U(a)+Mw_*(s-a)-\varepsilon_M M|s-a|\notag\\
 &\quad+M(A-w_*-\varepsilon_M)(s-r).\label{mean-envelope}
\end{align}
Choose $A>1+\sup|w_*|$ on the restrictions and take $\delta$ as in~\Cref{contact}, so the last term is nonnegative with probability tending to one. By~\eqref{envelope} and $R(s)\le U(s)$,
\begin{equation}
 |R(s)-U(a)-Mw_*(s-a)|\le\varepsilon_M M|s-a|+o_{\Pb}(Mh_0).
\end{equation}
At $s=a$, we may thus replace $U(a)$ by $R(a)$. Since $h_0\le h\le T$, both bounds in~\eqref{short} follow. Reflection gives the left estimate with velocity $w_-(z)$ in the original coordinates. By~\eqref{separation}, $R(s)-L(s)=M\big(\mu_0(\{z\})+o_{\Pb}(1)\big)$ uniformly on $[0,T]$.

Until the end of the comparison, we exclude refreshes and compensating jumps on the word through $T$, so all its drives are nonnegative. On the suffix $X_i,\ldots,X_k$ of length $n=k+1-i$, take $D=0$ and $\beta_l=r_c$ in~\Cref{prefix-lemma}. Since $E_b=(b-1)r_c/2$, ordering and the choice $b=1$ give
\begin{equation}
 H=\min_{1\le b\le n}
 \left(\frac1b\sum_{l=i}^{i+b-1}X_l-\frac{b-1}{2}r_c\right),\qquad
 X_i-\tfrac{n-1}{2}r_c\le H\le X_i\,.
\end{equation}
On $\{H<R-nr_c\}$, the pressure after each active group vanishes. Indeed, by~\Cref{prefix-lemma},
\begin{equation}\label{neighbor-prefix}
 \begin{cases}
 X_{i+b}-X_{i+b-1}\ge r_c & b<n,\\
 X_k\le H+(n-1)r_c<R-r_c & b=n .
 \end{cases}
\end{equation}
As $p_{i-1}\ge0$,~\eqref{prefix-rate} gives almost everywhere
\begin{equation}\label{suffix-rate}
 H'=\frac{\tau}{b}\left(\sum_{l=i}^{i+b-1}v_l+p_{i-1}\right)\ge\frac{\tau}{n}v_i
 \qquad\text{on }\{H<R-nr_c\}\,.
\end{equation}
In particular, on any interval $[a,b]$ on which $R-nr_c\ge q$ for a constant $q$, we have
\begin{equation}\label{suffix-min}
 H(b)\ge\min\left\{q,H(a)+\frac{\tau}{n}\int_a^b v_i(s)\,\dd s\right\}.
\end{equation}
Indeed, $\frac{\dd}{\dd s}(q-H)_+=-\one_{\{H<q\}}H'\le0$ almost everywhere. If $H(b)<q$, then $H<q$ throughout $[a,b]$ and $H(b)-H(a)=\int_a^b H'\ge(\tau/n)\int_a^b v_i$.

For the prefix through $j$, take the same minimum $\widetilde H$ on $-X_j,\ldots,-X_1$. At an active length $b'<j$,~\Cref{prefix-lemma} gives $X_{j-b'+1}-X_{j-b'}\ge r_c$, so $p_{j-b'}=0$. For $b'=j$, we need the left end open. On any interval $[a,b]$ of opening on the left, the reflected free velocities are $-v_j,\ldots,-v_1$ and the pressure before $-X_j$ is $p_j$. Hence, by~\eqref{prefix-rate},
\begin{align}
 \widetilde H'&=\frac{\tau}{b'}\left(p_j-\sum_{l=j-b'+1}^j v_l\right)
 \ge-\tau\sum_{l=1}^j v_l,\notag\\
 X_j(b)&\le-\widetilde H(b)\le-\widetilde H(a)+\tau\int_a^b\sum_{l=1}^j v_l
 \le X_j(a)+C_k+\tau\int_a^b\sum_{l=1}^j v_l .\label{stop}
\end{align}
Taking a full pulse period in $[0,T/8]$ as in~\eqref{full-period} and using $D_1(x)\le71x$ gives
\begin{equation}
 \frac{\tau}{k}\int_0^{T/8} v_1(s)\,\dd s
 \ge \frac{c\tau T^{72}}{k(1+|\log T|)^2}
 =\frac{cM^{1.14}}{k(1+|\log T|)^2}\gg M .
\end{equation}
For the whole word, $H(0)\ge L(0)-(k-1)r_c/2$. If $H<R-kr_c$ throughout $[0,T/8]$, integrating~\eqref{suffix-rate} and using~\eqref{short} gives
\begin{align}
 \frac{cM^{1.14}}{k(1+|\log T|)^2}
 &\le H(T/8)-H(0)\le R(T/8)-kr_c-H(0)\notag\\
 &\le R(0)-L(0)+\sup_{0\le s\le T}|R(s)-R(0)|=O_{\Pb}(M).
\end{align}
The probability of this event tends to zero. Hence, with probability tending to one, there is an $s_0\le T/8$ with $H(s_0)\ge R(s_0)-kr_c$. Taking $q=\min_{[s_0,s]}R-kr_c$ in~\eqref{suffix-min} gives
\begin{equation}
 \min_{[s_0,s]}R-kr_c\le H(s)\le X_1(s)\le\cdots\le X_k(s)\le R(s)
 \qquad (s_0\le s\le T).
\end{equation}
Consequently, by~\eqref{short} and the separation of the exterior particles,
\begin{align}
 \inf_{T/4\le s\le T}(X_1(s)-L(s))
 &\ge\inf_{0\le s\le T}(R(s)-L(s))
       -\Big(\max_{[0,T]}R-\min_{[0,T]}R\Big)-kr_c\notag\\
 &\ge cM-O_{\Pb}(MT)-kr_c .
\end{align}
This exceeds $r_c$ with probability tending to one, so the left end stays open. If $w_*<0$, the linear function in~\eqref{short} is decreasing, whence
\begin{equation}
 0\le R(s)-\min_{[s_0,s]}R
 \le 2\sup_{0\le r\le T}|R(r)-R(0)-Mw_*r|=o_{\Pb}(MT).
\end{equation}
This verifies~\eqref{following} with $x_*=R(0)$. In the absence of refreshes and compensating jumps through~$T$, each letter is nonnegative at every grid point in~$[0,T]$. This restriction and the lower bound on the left spacing throughout~$[T/4,T]$ are independent of the choice of observation time. Thus,~\Cref{contact}(3) shows that only the left end is open at~$t$, up to probability~$o(1)$ on the retained event.

Suppose next that $w_*>0$. For $h$ in~\eqref{short}, $t-h\ge T/4$ for large $M$. Uniformly in this range~\eqref{imp} gives
\begin{equation}\label{prefix-small}
 \frac{\tau}{Mh}\int_{t-h}^t\sum_{l=1}^k v_l(s)\,\dd s
 \le C_k M^{1/2}h^{69-o(1)}
 \le C_k M^{1/2-.009(69-o(1))}=o(1).
\end{equation}
Using $R(t-h)\ge X_k(t-h)$ and~\eqref{stop} with $j=k$, we get
\begin{equation}
 R(t)-X_k(t)\ge R(t)-R(t-h)-C_k-\tau\int_{t-h}^t\sum_{l=1}^k v_l
 =Mw_*h-o_{\Pb}(Mh).
\end{equation}
Thus, the right end is open.

Fix $1\le j<k$. To determine whether the bond after particle $j$ is open, suppose that at some such length, with $x=\log_2(1/h)$,
\begin{equation}
 a_{j+1}(x)+\gamma\le\min_{1\le l\le j}a_l(x)
\end{equation}
for a fixed $\gamma>0$. Choose a minimum time $s_*$ of $R$ on $[t-h,t]$. The uniform estimate~\eqref{short} gives, with probability tending to one,
\begin{equation}
 s_*\le t-3h/4,\qquad \inf_{[t-h/2,t]} R\ge R(s_*)+cMh .
\end{equation}
Indeed, throughout $[t-3h/4,t]$, the linear function exceeds its value at $t-h$ by at least $Mw_*h/4$. For the suffix starting at $j+1$, of length $n=k-j$,~\eqref{suffix-min} on $[s_*,t-h/2]$ gives
\begin{align}
 H(t-h/2)&\ge\min\{R(s_*)-nr_c,H(s_*)\}\notag\\
 &\ge\min\{X_{j+1}(s_*)-nr_c,X_{j+1}(s_*)-(n-1)r_c/2\}\notag\\
 &=X_{j+1}(s_*)-nr_c .
\end{align}
On $[t-h/2,t]$, the barrier is higher by at least $cMh$. Applying~\eqref{suffix-min} there gives
\begin{align}
 X_{j+1}(t)&\ge\min\left\{R(s_*)+cMh-nr_c,H(t-h/2)+
 \frac{\tau}{n}\int_{t-h/2}^t v_{j+1}(s)\,\dd s\right\}\notag\\
 &\ge X_{j+1}(s_*)-nr_c+
 \min\left\{cMh,\frac{\tau}{k}\int_{t-h/2}^t v_{j+1}(s)\,\dd s\right\}.
\end{align}
Write $I=\int_{t-h/2}^t v_{j+1}$ and $J=\int_{s_*}^t\sum_{l=1}^j v_l$. Since $\tau I=o(Mh)$ by~\eqref{prefix-small}, the minimum equals $\tau I/k$. By~\eqref{imp} and the exponent separation,
\begin{align}
 \tau I&\ge c\tau h^{1+a_{j+1}(x)+o(1)}\ge c M^{1.5-.014(72+o(1))}\longrightarrow\infty,\notag\\
 \frac JI&\le C_k\frac{h^{1+a_{j+1}(x)+\gamma-o(1)}}{h^{1+a_{j+1}(x)+o(1)}}
 =o(1).
\end{align}
Subtracting~\eqref{stop} and using the order at $s_*$ yields
\begin{equation}
 X_{j+1}(t)-X_j(t)\ge\tau I\left(\frac1k-\frac JI\right)-2C_k\longrightarrow\infty .
\end{equation}

At slope twenty, the common angle varies by $20\log(.014/.009)>2\pi$. For each $j$, take $h$ so that $\Theta_{j+1}+\varphi(\log x)=-\pi/2$ modulo $2\pi$. If the angular distances are at least $\rho\in(0,\pi)$, then
\begin{equation}
 a_l(x)-a_{j+1}(x)=1-\cos(\Theta_l-\Theta_{j+1})\ge1-\cos\rho>0
 \qquad (l\le j).
\end{equation}
We can thus use $\gamma=1-\cos\rho$ for every $j$. The bounds are uniform in $h$, so every internal bond opens. At slope zero, this proves opening at each new strict minimum of the exponents. We next consider the intervening bonds.

\subsubsection{Strict contact at the other bonds}
On a piece of slope zero, suppose the smallest exponent through $j+1$ occurs at $i\le j$. Put $n=j+1-i$ and use physical time for the next argument. Index the deficits by $y_l=r_c-r_{i+l-1}$ for $1\le l\le n$ and put $P(y)=p(r_c-y)$ for $y<r_c$, in particular $P(y)=0$ for $y\le0$. Here and below, a drive in physical time is evaluated at the corresponding persistence time. Subtracting the two position equations at each bond gives
\begin{align}
 \dot y_l&=v_{i+l-1}-v_{i+l}+p_{i+l-2}-2p_{i+l-1}+p_{i+l},\notag\\
 \dot y&=\Delta P(y)+v_i e_1+f+p_{i-1}e_1+p_{j+1}e_n ,
\end{align}
where $\Delta g_l=g_{l-1}-2g_l+g_{l+1}$ with $g_0=g_{n+1}=0$, and
\begin{equation}
 f_l=\one_{\{l>1\}}v_{i+l-1}-v_{i+l},
 \qquad \sum_{l=1}^n |f_l|\le 2\sum_{l=i+1}^{j+1}v_l .
\end{equation}
Both exterior pressures enter with a plus sign, including when $n=1$.

\emph{Propagation of contact.}
On a translated physical time interval $[0,B]$, put
\begin{equation}
 D=\sum_l(y_l(0))_-,\quad F=\int_0^B\|f\|_1,\quad
 Q_0(s)=\int_0^s v_i,\quad Q_l(s)=\int_0^s P(y_l)\quad (1\le l\le n).
\end{equation}
A sufficiently large impulse $A=Q_0(B/2)$ makes every bond reach contact by time $B$. Indeed, $P(y)\ge cy$ for $y<r_c$, since $P(y)/y$ is continuous and positive on $(0,r_c)$ with positive limit at zero and diverges at $r_c$. Integrating the equation for $y_l$ and dropping the right pressure and the exterior pressures, all nonnegative, gives
\begin{equation}
 Q_l'=P(y_l)\ge cy_l\ge c(Q_{l-1}-2Q_l-D-F).
\end{equation}
For $B\ge2n$, put $s_l=B/2+l$ and $\beta=c\int_0^1e^{-2cs}\,\dd s=(1-e^{-2c})/2<1/2$. Since $Q_{l-1}$ is nondecreasing and $Q_l\ge0$, integration on $[s_{l-1},s_l]$ gives
\begin{align}
 Q_l(s_l)&\ge e^{-2c}Q_l(s_{l-1})
     +c\int_{s_{l-1}}^{s_l}e^{-2c(s_l-s)}(Q_{l-1}(s)-D-F)\,\dd s\notag\\
 &\ge\beta\big(Q_{l-1}(s_{l-1})-D-F\big)\notag\\
 &\ge\beta^l A-(D+F)\sum_{j=1}^l\beta^j\ge\beta^l A-D-F\,,\label{propagate-contact}
\end{align}
where we iterated from $Q_0(s_0)=A$.
If $D+F\le\beta^n A/2$ and $A>0$, every $Q_l(B)$ is positive, so each $y_l$ is positive at some time. On $\{y_l<0\}$, its own pressure vanishes and $\dot y_l\ge-|f_l|$. Integration from the last zero for each $l$ with $y_l(B)<0$ gives
\begin{equation}
 \sum_l(y_l(B))_-\le\sum_l\int_0^B|f_l|=F .
 \label{residual-contact}
\end{equation}

\emph{Successive intervals.}
Write $H_m=2^{-m}\tau T/4$ for the remaining physical time, stopping at $m_*=\min\{m:H_m<4n\}$. Then $H_*=H_{m_*}\in[2n,4n)$. For $H=H_m$, take $B=H/2$ except at $H_*$, where $B=H_*$. Denote the corresponding quantities by $D_H,F_H,A_H$. In persistence units, the interval starts at $t-h$, $h=H/\tau$. Its first half contains $[t-h,t-3h/4]$. Since $a_l\ge a_i+\gamma$ for $i<l\le j+1$,~\eqref{imp} gives on one event for all these $h$, with $\varepsilon_M\downarrow0$,
\begin{align}
 A_H&\ge\tau\int_{t-h}^{t-3h/4}v_i(s)\,\dd s\ge c\tau h^{1+a_i+\varepsilon_M},\notag\\
 F_H&\le2\tau\int_{t-h}^t\sum_{l=i+1}^{j+1}v_l(s)\,\dd s
 \le C_k\tau h^{1+a_i+\gamma-\varepsilon_M}.\label{step-input}
\end{align}
Initially, $D_H\le X_{j+1}-X_i\le R-L\le CM$, whereas $A_H\ge cM^{1.5-.005(72+\varepsilon_M)}\gg M$. For $2\varepsilon_M\le\gamma/2$,
\begin{equation}
 \max_H\frac{F_H}{A_H}\le C_k\sup_{2n/\tau\le h\le T/4}h^{\gamma-2\varepsilon_M}
 \le C_k(T/4)^{\gamma/2}=o(1).
\end{equation}
If $D_H+F_H\le\beta^n A_H/2$ and $H\ge4n$, the next interval starts at $t-h/2$, exactly where~\eqref{residual-contact} bounds the deficits. In the translated physical time, this gives
\begin{equation}
 D_{H/2}=\sum_{l=1}^n(y_l(H/2))_-\le F_H,\qquad
 \frac{D_{H/2}}{A_{H/2}}\le
 \frac{F_H}{c\tau(h/2)^{1+a_i+\varepsilon_M}}
 \le C'_k h^{\gamma-2\varepsilon_M}=o(1).
\end{equation}
For large $M$, both ratios are therefore at most $\beta^n/4$ at each new interval, proving $D_H+F_H\le\beta^n A_H/2$ by induction through $H_*$.

\emph{Strict contact at the observation.}
On the final interval,~\eqref{propagate-contact} gives
\begin{equation}
 \max_{0\le s\le H_*}P(y_l(s))\ge\frac{Q_l(H_*)}{H_*}
 \ge\frac{\beta^n A_{H_*}}{8n},\qquad
 A_{H_*}\le C\tau(H_*/\tau)^{1+a_i-\varepsilon_M}=o(1)
\end{equation}
by~\eqref{imp} and $H_*<4n$. Take a maximizing time $s_l'$. Fix $0<\eta<r_c$ with $P(y)\le Cy$ on $[0,\eta]$ and put $z_l=\min(\eta,(y_l)_+)$. The neighboring pressures and $v_i$ are nonnegative. Thus, almost everywhere
\begin{equation}
 \dot z_l=\one_{\{0<y_l<\eta\}}\dot y_l
 \ge\one_{\{0<y_l<\eta\}}(-2P(y_l)-|f_l|)
 \ge-2Cz_l-|f_l|.
\end{equation}
Integrating after multiplication by $e^{2Cs}$ gives
\begin{align}
 z_l(s_l')&\ge\min\left(\eta,\frac{\beta^n A_{H_*}}{8n C}\right)=\frac{\beta^n A_{H_*}}{8n C},\notag\\
 z_l(H_*)&\ge e^{-2C(H_*-s_l')}z_l(s_l')-\int_{s_l'}^{H_*}|f_l|
 \ge A_{H_*}\left(\frac{e^{-8Cn}\beta^n}{8n C}-\frac{F_{H_*}}{A_{H_*}}\right)>0
\end{align}
for large $M$ by~\eqref{step-input}. Taking $l=n$ shows that bond $j$ is strictly in contact at $t$.

\emph{Fixed sizes.}
Number the bonds $0,\ldots,k$ from the left end. At slope zero and $k>0$, write $1=i_1<\cdots<i_p$ for the descending record indices of the exponents and put $i_{p+1}=k+1$. The preceding criteria for a bond to be open give the following sets in~\Cref{count-lemma},
\begin{equation}
 \Omega(z)=
 \begin{cases}
 \{0\} & k=0\text{ or } w_+(z)<0,\\
 \{i_h-1:1\le h\le p+1\} & k>0,\ w_+(z)>0,\ \text{slope zero},\\
 \{0,\ldots,k\} & k>0,\ w_+(z)>0,\ \text{slope twenty}.
 \end{cases}
\end{equation}
Fix a selection $E$. For~\eqref{word-test}, let $\mathcal R_M$ require the restrictions of~\Cref{contact}, no refresh or compensating jump on the words through $T$, and separation by $\rho$ of the exponents at slope zero or of the angles modulo $2\pi$ at slope twenty. Let $\omega(\rho)$ be the supremum over common rotations of the conditional probability of failure of separation for a pair of zero letters. By the density bound, $\omega(\rho)\to0$. By~\eqref{word-weight},~\eqref{exterior-zero} and~\eqref{grid-loss},
\begin{align}
 \Pb(E\cap\mathcal R_M^c)
 &\le\sum_{\rm words}C_k\left(\binom k2\omega(\rho)+kT\right)
      +C_E\big(\varepsilon(c)+\delta^\eta\big)+o(1)\,.
\end{align}
Taking $\rho$, then $c$ and finally $\delta$ small makes the upper limit at most $\kappa$. For these choices, the preceding motion and contact estimates apply whenever the zeros are retained and the impulse estimates hold, up to probability $o(1)$. For each nonempty word, let $Z,F$ be as in~\eqref{impulse-loss}. By this estimate and~\eqref{letter-loss}--\eqref{random-observation},
\begin{align}
 &\Pb(E\cap\mathcal R_M\cap F^{\rm word}(t))\notag\\
 &\qquad\le\sum_{\text{nonempty words}}\big(\Pb(E\cap Z(t)^c)+\Pb(E\cap Z(t)\cap F(t))\big)+o(1)=o(1)\,.
\end{align}
This proves~\eqref{test-loss}. Counting consecutive pairs gives, with the sum zero when $k=0$,
\begin{equation}\label{pulse-count}
 L_r(z)=\one_{\{w_+(z)>0\}}
 \begin{cases}
 \sum_{h=1}^p\one_{\{i_{h+1}-i_h=r\}} & \text{at slope zero},\\
 k\one_{\{r=1\}} & \text{at slope twenty}.
 \end{cases}
\end{equation}
For $k\ge r$, a segment from $i$ to the next record $i+r$ requires the smallest two exponents through $i+r$ to occur at $i+r,i$, in that order. The last segment has length $r$ precisely when the overall minimum is at $k-r+1$. Uniformity of the permutation gives
\begin{align}
 \E\left[\sum_{h=1}^p\one_{\{i_{h+1}-i_h=r\}}\ \middle|\ \xi,k\right]
 &=\sum_{i=1}^{k-r}\frac1{i+r}\frac1{i+r-1}+\frac1k\notag\\
 &=\sum_{i=1}^{k-r}\left(\frac1{i+r-1}-\frac1{i+r}\right)+\frac1k
 =\frac1r .\label{record}
\end{align}

Under the conditional law $(1-\alpha)\alpha^k$, the two respective expected numbers of segments of size $r$ at a point with $w_*>0$ are
\begin{align}
 \sum_{k=r}^\infty (1-\alpha)\alpha^k\frac1r&=\frac{\alpha^r}{r},\notag\\
 \one_{\{r=1\}}\sum_{k=1}^\infty(1-\alpha)\alpha^k k
 &=\one_{\{r=1\}}\frac{\alpha}{1-\alpha}.
\end{align}
Both expectations depend only on the sign of the incident velocity and the specified slope. Summing over $w_+>0$ in~\eqref{count-rule} and using~\eqref{half} gives, respectively,
\begin{equation}\label{fixedE}
 \lim_M\frac MN\E J_r=\E Y_r=
 \frac{m\alpha^r}{2r}\qquad\text{or}\qquad
 \one_{\{r=1\}}\frac{m\alpha}{2(1-\alpha)} .
\end{equation}
By~\eqref{small-mass}, in the first case
\begin{equation}
 b=\frac m2\sum_{r=1}^\infty\frac{\alpha^r}r=-\frac m2\log(1-\alpha),
 \qquad b_{\rm del}=b-\frac{m\alpha}2 .
\end{equation}
In the second case, $b=m\alpha/(2(1-\alpha))$ and all of it is removed on deletion. This proves~\eqref{etable}, including both subsequential limits along the chosen integers for $N=M^2$. They are distinct since $1/r<1$ for $r\ge2$. Rescaling by the respective pooled means preserves this distinction, since positive dilations preserve the mass at zero.

\subsection{Run-and-tumble propulsion}\label{sec:r}
We finish the proof of~\Cref{cor:three}. For independent signs flipping at rate $1/2$, the bridge weights in~\eqref{delete} are the Catalan factors in the unmarked walk calculation of~\cite[Theorem~4.1]{DK}. Reflection up to the first visit to $-1$ gives a bijection between bridges visiting $-1$ and walks ending at $2$. This leaves
\begin{equation}
 \binom{2j}{j}-\binom{2j}{j+1}=\frac1{j+1}\binom{2j}j
\end{equation}
nonnegative bridges of length $2j$. Hence,
\begin{equation}\label{catalan}
 c_{2j}=\frac1{4^j(j+1)}\binom{2j}{j},\qquad c_{2j+1}=0,\qquad C_*=2 .
\end{equation}
For $j\ge1$, splitting at the first return $2i$ and removing the initial up step and returning down step leaves two nonnegative bridges, the first shifted down one level. Since $C_*<\infty$ by~\eqref{bridge-tail},
\begin{equation}
 c_{2j}=\frac14\sum_{i=1}^j c_{2i-2}c_{2j-2i},\qquad
 C_*-1=\frac14\sum_{a,b\ge0}c_{2a}c_{2b}=\frac{C_*^2}4,
 \qquad (C_*-2)^2=0 .
\end{equation}

Fix $k>0$. We look backward until one exterior sum becomes sufficiently negative. This side has pushed the word to the opposite end, where the incident velocity decides whether it detaches again. We need the probability of each choice of side \emph{conditionally} on the limiting fields.

\subsubsection{Contact inside the word}
We first show that the candidate sets at fixed times $t_1\ne t_2$ are disjoint almost surely. Write $B_j=B(\cdot,t_j)$. By Gaussianity,
\begin{equation}
 B_2=\rho B_1+\sqrt{1-\rho^2}\,W,\qquad \rho=e^{-|t_1-t_2|},
\end{equation}
where $W$ is a two-sided Brownian motion independent of $B_1$.

Fix a bounded window and cone parameters $K,L_0$. Let $E_{h,A}$ be the event that some candidate $z$ of $B_1$ there satisfies $B_1(z+h)-B_1(z)>A\sqrt h$. Cover the window by cells $[a,a+h]$ of length $h<L_0/8$. If $z$ lies in this cell, then the oscillation $D_h$ on $[a,e]$, $e=a+2h$, exceeds $A\sqrt h$. For $0\le s\le L_0/2$, the cone inequality gives
\begin{align}
 B_1(e+s)-B_1(e)+Ks&\ge B_1(z)-B_1(e)-K(e-z)\ge-D_h-2Kh,\notag\\
 B_1(a-s)-B_1(a)+Ks&\ge B_1(z)-B_1(a)-K(z-a)\ge-D_h-2Kh .
\end{align}
Given the increments on $[a,e]$, the exterior motions are independent. By~\eqref{drift-reflection}, the two inequalities thus hold together with conditional probability at most $C(D_h+2Kh)^2$. Summing over cells and using Brownian scaling gives
\begin{align}
 \Pb(E_{h,A})&\le Ch^{-1}\E[(D_h+2Kh)^2\one_{\{D_h>A\sqrt h\}}]\notag\\
 &\le C\E[(D_1+2K)^2\one_{\{D_1>A\}}]\xrightarrow[A\to\infty]{}0
\end{align}
uniformly for small $h$, since the oscillation $D_1$ on $[0,2]$ has finite second moment. By Fatou's lemma, $\Pb(\bigcap_{A\in\mathbb N}\liminf_n E_{2^{-n},A})=0$. Thus, almost surely some $A$ and infinitely many dyadic $h\downarrow0$ give $B_1(z+h)-B_1(z)\le A\sqrt h$ simultaneously at all these candidates.

Condition on $B_1$. The candidates form a finite set by~\eqref{brownian-count} and are measurable as unique minima on rational intervals. For each of them and each of these $h$,
\begin{equation}
 \Pb\big(B_2(z+h)-B_2(z)<-\sqrt h\mid B_1\big)
 \ge\Phi\left(-\frac{1+\rho A}{\sqrt{1-\rho^2}}\right)>0 .
\end{equation}
Choose a sequence of these dyadic $h_j\downarrow0$ and denote the corresponding events by $D_j$. Given $B_1$, the sequence and $z$ are fixed. Hence,
\begin{equation}
 \Pb(\limsup_j D_j\mid B_1)
 =\lim_{m\to\infty}\Pb\Big(\bigcup_{j\ge m} D_j\,\Big|\,B_1\Big)
 \ge\Phi\left(-\frac{1+\rho A}{\sqrt{1-\rho^2}}\right)>0 .
\end{equation}
By continuity, $W(z+h_j)-W(z)=\sum_{i\ge j}(W(z+h_i)-W(z+h_{i+1}))$. Thus, the limsup is in the tail of independent increments. Kolmogorov's zero-one law gives conditional probability one. Along these occurrences, the difference quotient for $B_2$ is at most $-1/\sqrt{h_j}\to-\infty$, excluding $z$ from every candidate set of $B_2$. A countable union over integer windows and cone parameters proves disjointness.

Pass to a common subsequence in~\eqref{extraction-ranks} at zero and at $-s_1$ for a sequence of positive rational $s_1\downarrow0$. Each pressure zero is a candidate, so disjointness gives $P(z,-s_1)>0$ at every selected minimum $z$ at zero. The rescaled ranks of the internal bonds tend to $z$. By local uniform convergence,
\begin{equation}
 \min_{1\le j<k}\frac{p_j(-s_1)}{\sqrt M}\longrightarrow P(z,-s_1)>0
\end{equation}
in the coupling, using local numbering of the word. In particular, all the corresponding spacings tend to zero.

The time-zero signs fix the word on a deterministic window. By reversibility and independence of the clocks, the probability of a flip on this word in $[-s_1,T]$ is
\begin{equation}\label{word-flip}
 1-e^{-k(s_1+T)/2}\le k(s_1+T)/2 .
\end{equation}
We bound this probability before imposing restrictions on the limiting fields. In the absence of flips, write $h_j=\sum_{l=1}^jG_l(0)$ for the bridge heights, $h_0=h_k=0$. Choose $r_j^*$ with $p(r_j^*)=u h_j$, taking $r_j^*=r_c$ at zero height. These spacings solve the equilibrium equations with exterior pressures zero since
\begin{equation}
 u(G_{j+1}-G_j)+2u h_j-u h_{j-1}-u h_{j+1}=0.
\end{equation}
For fixed $k$, the $r_j^*$ are bounded below by a positive constant, so with probability tending to one, $r_j(-s_1)<r_j^*$ for every internal bond. In physical time, let $y_j=r_c-r_j$, $z_j=r_c-r_j^*$ and $g_j=u(G_j-G_{j+1})$. With $P(y)=p(r_c-y)$ and zero boundary pressures in the Laplacian,
\begin{equation}
 0=\Delta P(z)+g,\qquad
 \dot y=\Delta P(y)+g+p_0e_1+p_ke_{k-1}.
\end{equation}
Write $d_j=y_j-z_j$ and $q_j=P(z_j)-P(y_j)$. Since $\one_{\{d_j<0\}}q_j=(q_j)_+$ by monotonicity, almost everywhere
\begin{align}
 \frac{\dd}{\dd s}\sum_{j=1}^{k-1}(d_j)_-
 &\le\sum_{j=1}^{k-1}\one_{\{d_j<0\}}(\Delta q)_j
 \le\sum_{j=1}^{k-1}\Delta(q_+)_j
 =-(q_1)_+-(q_{k-1})_+\le0 .\label{lone}
\end{align}
The sum on the left starts at zero, so $y\ge z$. For this finite file, the spacings stay positive on the compact time interval, so $P$ has a finite Lipschitz constant $C$ on the attained range and equilibrium values. Monotonicity at the two neighbors now gives in elapsed physical time
\begin{equation}
 \dot d_j\ge-2(P(y_j)-P(z_j))\ge-2Cd_j,\qquad
 d_j(s)\ge e^{-2Cs}d_j(0)>0 .
\end{equation}
Thus, $r_j<r_j^*\le r_c$, even at intermediate zero heights. For $H\downarrow0$ as below, $H<s_1$ eventually. Taking the upper limit and then $s_1\downarrow0$ shows that the word stays connected with width at most $kr_c$ throughout $[-H,T]$.

\subsubsection{First passage times of the two exterior walks}\label{sec:side}
For this calculation only, set $L=\log M$ and
\begin{equation}
 H=L^{-1/10},\quad\rho_*=L^{-5},\quad \lambda=L^{-20},\quad
 B=\ceil{L^{100}},\quad n=\floor{ML^{-200}} .
\end{equation}
Here, $\lambda$ is a duration. In the backward sums, use $G_i^\leftarrow(s)=G_i((-s)-)$, right continuous in $s$. This choice matters at stopping times and leaves time integrals unchanged. For $D\in\{\mathrm L,\mathrm R\}$, define
\begin{equation}
 \sigma_D=\inf\left\{0\le s\le H/2:\min_{B\le b\le n}\frac{S_b^D(-s)}{\sqrt b}\le-2\rho_*\right\},
 \qquad \sigma_*=\min(\sigma_{\rm L},\sigma_{\rm R}),\quad\inf\varnothing=\infty .
\end{equation}
Choose the smaller lag, using a fair independent coin on ties or if either exterior walk has fewer than $n$ steps. Given the two extreme minimum indices, the conditioning at zero factors into the bridge event and the two events that the exterior walks stay strictly positive. Thus, the two walks are independent, each conditioned on $S_i(0)>0$ for $1\le i\le l$, where $l$ is its length. For now, we assume that both lengths are at least $b_*M$ for some fixed $b_*>0$, so $l\asymp M$. Given the signs, the forward and backward Poisson clocks are independent.

\emph{Occurrence and separation of the two excursions.} We show that, with probability tending to one, $\sigma_*\le H/2$ and the following holds. If $\sigma_{\rm R}<\sigma_{\rm L}$, then for some fixed $b\in[B,n]$,
\begin{equation}
S_b^{\rm R}(-s)\le-\rho_*\sqrt b,\qquad
\min_{B\le j\le n}\frac{S_j^{\rm L}(-s)}{\sqrt j}\ge\rho_*
\quad(\sigma_*\le s\le\sigma_*+\lambda).
\end{equation}
If $\sigma_{\rm L}<\sigma_{\rm R}$, the same inequalities hold with left and right interchanged.

We give the details of the walk estimates. Let $p_j(r)$ denote the probability that a free walk from zero is at $r$ after $j$ steps. From $x\ge1$, reflection at zero gives the killed kernel $K_j(x,y)$ and the survival probability $q_j(x)$ as
\begin{align}
 K_j(x,y)&=p_j(y-x)-p_j(y+x),\quad y\ge1,\notag\\
 q_j(x)&=\sum_{y\ge1}K_j(x,y)=\sum_{r=1-x}^x p_j(r)\le\frac{Cx}{\sqrt{1+j}},
 \qquad q_j(1)\asymp(1+j)^{-1/2}.
\end{align}
The last two bounds follow from the central binomial probabilities with the allowed parity. For comparison with survival to a finite rank $l$, use the Doob transform of the walk killed at zero with $h(x)=x$~\cite[Eq.~(1.2) and discussion after (1.3)]{CC}. Start at $+1$ at rank one. The transition probabilities $yK_1(x,y)/x$ sum to one since
\begin{equation}
 \sum_{y\ge1}yK_1(x,y)=\tfrac12(x-1)+\tfrac12(x+1)=x\qquad(x\ge1).
\end{equation}
For a positive nearest-neighbor path $1=x_1,\ldots,x_n=x$, its probabilities under the transformed walk and under the original law conditional on $S_i(0)>0$ for $1\le i\le l$ are, respectively,
\begin{equation}
 \prod_{i=1}^{n-1}\frac{x_{i+1}}{2x_i}=2^{1-n}x,
 \qquad \frac{2^{-n}q_{l-n}(x)}{2^{-1}q_{l-1}(1)}
 =2^{1-n}\frac{q_{l-n}(x)}{q_{l-1}(1)} .
\end{equation}
Dividing the second by the first gives
\begin{equation}\label{walk-density}
 \frac{q_{l-n}(x)}{xq_{l-1}(1)}
 \le C\sqrt{\frac l{1+l-n}}\le C',
\end{equation}
uniformly for $l\ge b_*M$, since $n=o(M)$. The conditional law of the clocks is unchanged, so the bound transfers vanishing probabilities also for marked prefixes.

Under the transformed walk, for $x=S_a(0)$,
\begin{align}
 \E[S_{a+1}(0)^2\mid S_a(0)=x]
 &=\frac{(x+1)^3+(x-1)^3}{2x}=x^2+3,\notag\\
 \E S_a(0)^2&=1+3(a-1).
\end{align}
Given the signs at zero, each sign at $-H/2$ has conditional mean $e^{-H/2}G_i(0)$ and variance $1-e^{-H}$. Thus,
\begin{equation}
 \E S_a(-H/2)^2=a(1-e^{-H})+e^{-H}\E S_a(0)^2\le3a .
\end{equation}
Starting at $B$, take successive indices with ratio $\ceil{L^8}$ up to $n$. Their number is of order $L/\log L$, since $\log(n/B)=L-O(\log L)$. Except with probability $O((L/\log L)L^{-2})$, both absolute sums are at most $L\sqrt a$ at every index $a$.

For consecutive indices $a,b$, condition on the marked prefix through $a$ satisfying these bounds. Write $x=S_a(0)$ and $j=b-a$. Since $L\sqrt a/\sqrt{Hb}\le L^{-3}H^{-1/2}\to0$, we have $x=o(\sqrt{Hb})$. Let $\sqrt{Hb}/64\le y\le\sqrt{Hb}/32$ on the allowed parity. For $d=y-x+2r$, $0\le r<x$, we have $d\asymp y$, $j\asymp b$, so $d^2/j\le CH$. With $v=d/j$, Stirling's bounds give
\begin{align}
 p_j(d)&=2^{-j}\binom{j}{(j+d)/2}\notag\\
 &\ge\frac c{\sqrt j}\exp\left(-\frac j2\big((1+v)\log(1+v)+(1-v)\log(1-v)\big)\right)
 \ge\frac c{\sqrt j}e^{-d^2/j}\ge\frac{c'}{\sqrt b},
\end{align}
where we used $\log(1\pm v)\le\pm v$. Using $p_j(d+2)/p_j(d)=(j-d)/(j+d+2)$ and telescoping yields
\begin{equation}
 K_j(x,y)=\sum_{r=0}^{x-1}p_j(y-x+2r)
       \frac{2(y-x+2r+1)}{j+y-x+2r+2}\ge cxy/b^{3/2}.
\end{equation}
The transformed kernel is $yK_j(x,y)/x$. Hence, the conditional probability of landing in this range is bounded below by
\begin{equation}
 \sum_{\substack{\sqrt{Hb}/64\le y\le\sqrt{Hb}/32\\y\equiv x+j\ (\mathrm{mod}\ 2)}}
       \frac{c y^2}{b^{3/2}}\ge c'\sqrt{Hb}\,\frac{Hb}{b^{3/2}}=c'H^{3/2}.
\end{equation}
Now, condition also on the added signs at zero. Under this conditional law, write $Z_l=G_l(-H/2)-e^{-H/2}G_l(0)$ for $a<l\le b$. They are independent, centered and bounded by two. Put $V=j(1-e^{-H})\sim Hb$ and $Z=V^{-1/2}\sum_{l=a+1}^b Z_l$. Then $\E Z^2=1$ and, for large $M$,
\begin{equation}
 \E Z^4=\frac{\sum_l\E Z_l^4+6\sum_{l<m}\E Z_l^2\,\E Z_m^2}{V^2}
 \le\frac{4V+3V^2}{V^2}\le4 .
\end{equation}
H\"older's inequality gives $1=\E Z^2\le(\E|Z|)^{2/3}(\E Z^4)^{1/3}$. By centering and Cauchy--Schwarz,
\begin{equation}
 \frac14\le\frac12\E|Z|=\E Z_-
 \le\frac18+\Pb(Z\le-1/8)^{1/2}.
\end{equation}
Thus, with conditional probability at least $1/64$,
\begin{equation}
 S_b(-H/2)\le L\sqrt a+e^{-H/2}(y-x)-\sqrt V/8
 \le-\sqrt{Hb}/16\le-2\rho_*\sqrt b .
\end{equation}
For the successive ranks $a_0=B,a_1,\ldots,a_m$, let $E_j$ be the event that, for $0\le i\le j$,
\begin{equation}
\max\big\{|S_{a_i}(0)|,|S_{a_i}(-H/2)|\big\}\le L\sqrt{a_i},
\qquad S_{a_i}(-H/2)>-2\rho_*\sqrt{a_i}.
\end{equation}
On $E_j$, given the marked prefix through $a_j$, the conditional probability that $S_{a_{j+1}}(-H/2)\le-2\rho_*\sqrt{a_{j+1}}$ is at least $cH^{3/2}$. Hence,
\begin{align}
 \Pb(E_{j+1})&\le(1-cH^{3/2})\Pb(E_j),\notag\\
 \Pb(\text{no hit by }H/2)&\le o(1)+\Pb(E_m)
 \le o(1)+\exp(-c'L^{17/20}/\log L)=o(1).
\end{align}
Here, $m\asymp L/\log L$ and $H^{3/2}=L^{-3/20}$. By~\eqref{walk-density}, the same conclusion holds for the walk conditioned on $S_i(0)>0$ for $1\le i\le l$.

We next need separation from zero on the side which has yet to hit. For each \emph{deterministic} $0\le h\le H/2$, we claim, uniformly in $h$, that under this conditional law,
\begin{equation}\label{strip-min}
 \Pb\left(\min_{\substack{B\le b\le n\\0\le s\le h}}
 \frac{S_b(-s)}{\sqrt b}\in[-2\rho_*,2\rho_*]\right)=o(1).
\end{equation}
Consider a dyadic block $[a,2a]\cap[B,n]$ containing a minimizing $b$. If the displayed event holds, the minimum of the unnormalized sums on this block over the same time interval belongs to
$[-2\rho_*\sqrt{2a},2\rho_*\sqrt{2a}]$. Call this latter event $E_a$.

Under the unconditioned law of the walk, condition on the first $m=\floor{a/4}$ paths. Among the next $m'=\floor{a/2}-m$ ranks, let $J$ consist of those without a flip through lag $H$. Since $|J|$ is binomial with parameters $m',p=e^{-H/2}$,
\begin{equation}
 \Pb(|J|<m'p/2)\le\frac{4m'p(1-p)}{(m'p)^2}\le C/a .
\end{equation}
Expose all clocks through rank $2a$ and all signs outside $J$. Since $b\ge a$ and $s\le h\le H$, each $S_b(-s)$ with $b\in[a,2a]\cap[B,n]$ and $0\le s\le h$ is the sum of a known term and $\sum_{i\in J}G_i(0)$. Denoting the minimum of the known terms by $m_*$, we have
\begin{align}
 \min_{b,s}S_b(-s)&=m_*+\sum_{i\in J}G_i(0),\notag\\
 \sup_y\Pb\left(\sum_{i\in J}G_i(0)=y\,\middle|\,\text{exposed data}\right)
 &=2^{-|J|}\binom{|J|}{\floor{|J|/2}}\le C/\sqrt a
 \quad (|J|\ge m'p/2).
\end{align}
There are at most $1+4\rho_*\sqrt{2a}$ integers in the required interval. Averaging over the exposed data therefore gives
\begin{equation}
 \Pb(E_a\mid\text{first }m\text{ paths})
 \le C/a+C(1+\rho_*\sqrt a)/\sqrt a\le C'(\rho_*+a^{-1/2})=:p_a .
\end{equation}

Write $A_j=\{S_i(0)>0\text{ for }1\le i\le j\}$, $x=S_m(0)$ and $Z=S_{2a}(0)-S_m(0)$. Under the unconditioned law of the walk, $E_a$ depends only on the first $2a$ paths. The remaining signs are independent of these paths, so
\begin{equation}
 \Pb(E_a\cap A_l)=\int_{E_a\cap A_{2a}}q_{l-2a}(x+Z)\,\dd\Pb,\qquad
 q_{l-2a}(x+Z)\le C(x+|Z|)/\sqrt l\quad\text{on }A_{2a},
\end{equation}
since $2a\le2n=o(l)$. For the walk started at one, let $\tau_0$ be its first visit to zero. Conditioning on the first step and stopping at $(m-1)\wedge\tau_0$ gives
\begin{equation}
 \E[x\one_{A_m}]=\tfrac12\E_1[S_{(m-1)\wedge\tau_0}]=\tfrac12,
 \qquad \Pb(A_m)=\tfrac12 q_{m-1}(1)\le C/\sqrt a .
\end{equation}
Given the first $m$ paths, $Z$ has second moment $2a-m$. Thus, conditional Cauchy--Schwarz gives
\begin{equation}
 \E[|Z|\one_{E_a}\mid\text{first }m\text{ paths}]
 \le\sqrt{(2a-m)p_a}\le\sqrt{2a p_a}.
\end{equation}
Since $\Pb(A_l)=q_{l-1}(1)/2\asymp l^{-1/2}$, we conclude
\begin{align}
 \Pb(E_a\mid A_l)
 &\le\frac{C}{\sqrt l\,\Pb(A_l)}
 \E[\one_{A_m}\one_{E_a}(x+|Z|)]\notag\\
 &\le C\big(p_a\E[x\one_{A_m}]+\sqrt{2a p_a}\,\Pb(A_m)\big)
 \le C'(p_a+\sqrt{p_a}).
\end{align}
The sum over the blocks is at most $CL(\sqrt{\rho_*}+B^{-1/4})=o(1)$, proving~\eqref{strip-min}.

Condition on the minimum indices. Let $D_{\rm L}(h)$ be the event in~\eqref{strip-min} for the left walk and let $\nu_{\rm R}$ be the conditional law of $\sigma_{\rm R}\wedge(H/2)$. Independence gives, under this conditioning,
\begin{equation}
 \Pb\big(D_{\rm L}(\sigma_{\rm R}\wedge(H/2))\big)
 =\int_0^{H/2}\Pb(D_{\rm L}(h))\,\nu_{\rm R}(\dd h)
 \le\sup_{h\le H/2}\Pb(D_{\rm L}(h))=o(1).
\end{equation}
On $\{\sigma_{\rm R}<\sigma_{\rm L}\}$, the left minimum exceeds $-2\rho_*$ through lag $\sigma_{\rm R}$. Consequently,
\begin{equation}
 \left\{\sigma_{\rm R}<\sigma_{\rm L},\
 \min_{\substack{B\le b\le n\\0\le s\le\sigma_{\rm R}}}
 \frac{S_b^{\rm L}(-s)}{\sqrt b}\le2\rho_*\right\}
 \subset D_{\rm L}(\sigma_{\rm R}\wedge(H/2)).
\end{equation}
The same inclusion holds with left and right interchanged. By independence and continuity of the clock times, $\Pb(\sigma_{\rm L}=\sigma_{\rm R}<\infty)=0$.

For persistence of the signs of these sums, stop at $\sigma_*\wedge(H/2)$, retaining the event of a finite hit. Condition only on the initial signs and the two families of backward clocks up to this stopping time. By the strong Markov property, the subsequent clocks are independent. In either orientation, the processes
\begin{equation}
 Z_i(s)=e^sG_i^\leftarrow(\sigma_*+s)-G_i^\leftarrow(\sigma_*),\qquad 0\le s\le\lambda,
\end{equation}
are conditionally independent martingales with terminal second moments $e^{2\lambda}-1\le C\lambda$. Denote this conditional expectation by $\E_*$. On any finite time grid containing $\lambda$, the supremum norm of the partial sums is a submartingale in rank by convexity. Applying Doob's inequality in rank and then in time gives
\begin{align}
 \E_*\max_{b\le2a}\sup_{s\le\lambda}\left|\sum_{i=1}^b Z_i(s)\right|^2
 &\le4\E_*\sup_{s\le\lambda}\left|\sum_{i=1}^{2a}Z_i(s)\right|^2\notag\\
 &\le16\E_*\left|\sum_{i=1}^{2a}Z_i(\lambda)\right|^2\le Ca\lambda .\label{two-max}
\end{align}
Increasing the grids to a dense set gives~\eqref{two-max} by right continuity. Summing over the dyadic blocks $[a,2a]$ meeting $[B,n]$, we obtain in either orientation
\begin{align}
 &\Pb\left(\max_{B\le b\le n}\sup_{0\le s\le\lambda}
\frac1{\sqrt b}\left|\sum_{i=1}^b Z_i(s)\right|>\frac{\rho_*}2
\,\middle|\,\substack{\text{initial signs and backward clocks}\\
\text{through }\sigma_*\wedge(H/2)}\right)\notag\\
&\qquad\le\sum_a\frac{4Ca\lambda}{a\rho_*^2}\le CL\lambda/\rho_*^2=O(L^{-9}).
\end{align}
Off this event,
\begin{equation}\label{witness-persistence}
 S_b(-\sigma_*-s)=e^{-s}\left(S_b(-\sigma_*)+\sum_{i=1}^bZ_i(s)\right).
\end{equation}
On $\{\sigma_{\rm R}<\sigma_{\rm L}\}$, fix $b$ attaining the minimum of $S_b^{\rm R}(-\sigma_*)/\sqrt b$ over $B\le b\le n$. Outside the exceptional events estimated above, for $0\le s\le\lambda$,
\begin{align}
\frac{S_b^{\rm R}(-\sigma_*-s)}{\sqrt b}
&\le e^{-s}(-2\rho_*+\rho_*/2)\le-\rho_*,\notag\\
\min_{B\le j\le n}\frac{S_j^{\rm L}(-\sigma_*-s)}{\sqrt j}
&\ge e^{-s}(2\rho_*-\rho_*/2)\ge\rho_*,
\end{align}
since $e^{-\lambda}(2-1/2)>1$. The case $\sigma_{\rm L}<\sigma_{\rm R}$ follows by symmetry.

\subsubsection{A measure-preserving exchange}\label{fair}
Exchanging the two entire exterior walks could change the limiting fields. Instead, we exchange initial portions with the same final height.

Set $q=\ceil{\sqrt M L^{-75}}$ and $r=\floor{ML^{-100}}$. On each side, let $J$ be the first rank with $S_J(0)=q$. For the transformed walk, $S_a(0)^2-3a$ is a martingale starting at $-2$ at rank one. Stopping at $J\wedge a$ gives
\begin{align}
 q^2\Pb(J\le n)&\le\E S_{J\wedge n}(0)^2=3\E[J\wedge n]-2\le3n,\notag\\
 3r\Pb(J>r)&\le3\E[J\wedge r]=\E S_{J\wedge r}(0)^2+2\le q^2+2 .
\end{align}
The last inequality uses nearest-neighbor steps. Since $n/q^2,q^2/r=O(L^{-50})$, applying~\eqref{walk-density} with prefix length $r=o(M)$ shows that both hits occur in $(n,r]$ with probability tending to one, uniformly when both exterior walks have length at least $b_*M$.

Write $A_1,A_2$ for the two stopped prefixes in outward order, $W$ for the word and $\epsilon$ for the outcome of the independent coin toss used to break ties. For a list $A=(g_1,\ldots,g_a)$ of paths, put $A^*=(-g_a,\ldots,-g_1)$. In the original rank order, the change is
\begin{equation}
 (A_1^*,W,A_2,\epsilon)\longmapsto (A_2^*,W,A_1,1-\epsilon).
\end{equation}
The two outer endpoints are both at height $q$ above the minimum. Each new exterior walk therefore continues from the same height as before and remains strictly positive. Its first hit of $q$ occurs at the end of the incoming prefix. The two hitting lengths are exchanged, so a second application restores the array. Since both lengths exceed $n$, the two lags are exchanged as well. Complementing the coin reverses the choice even on ties.

Use the identity when either hit fails to occur in $(n,r]$, including for lack of room. This defines an involution $\mathcal T$ on the deterministic window without a restriction on the fields. On a window of $m$ steps, let $g$ be the initial signs and let $\mathcal L_g$ be the conditional law of the paths. Given $(g,\epsilon)$, the transformation of paths is a fixed signed permutation, sending $\mathcal L_g$ to $\mathcal L_{g'}$ for $(g',\epsilon')=\mathcal T(g,\epsilon)$ by symmetry and independence of the flip clocks. Hence, for every bounded test function $f$ of these paths and coin,
\begin{equation}
 \E[f\circ\mathcal T]=2^{-m-1}\sum_{g,\epsilon}\int f(X,\epsilon')\,\mathcal L_{g'}(\dd X)
 =2^{-m-1}\sum_{g',\epsilon'}\int f(X,\epsilon')\,\mathcal L_{g'}(\dd X)=\E f .
\end{equation}
The paths outside the window are independent and unchanged. By~\eqref{survive} on either side of a minimum at rank $a$, the probability that the first or last minimizing bond is within $\delta m$ steps of a window endpoint is at most
\begin{equation}
 2C\sum_{a\le\delta m}\frac1{\sqrt{(1+a)(1+m-a)}}\le C'\sqrt{\delta+1/m}
 \qquad (0<\delta<1/2).
\end{equation}
Taking $M\to\infty$ and then $\delta\downarrow0$ removes this restriction on the distances to the endpoints.

Here, we consider $\xi^M$ through finitely many evaluations of its pinned primitive. For $k=j$ fixed, the changed length is at most $2r+j$. For a sum of $b$ signs at a fixed time, $\E e^{\gamma S_b}=(\cosh\gamma)^b\le e^{b\gamma^2/2}$. Taking $\gamma=\pm a/b$ and summing over all intervals of length at most $2r+j$ in the window bounds the probability of any absolute sum exceeding $a$ by
\begin{equation}
 CM^2\exp\left(-\frac{a^2}{2(2r+j)}\right).
\end{equation}
This applies to both arrays by invariance. A difference of pinned sums involves at most one intersection interval in each array. Thus, at the finitely many times of evaluation, the normalized maximum is
\begin{equation}
 O_{\Pb}\left(\sqrt{\frac{(2r+j)\log M}{M}}\right)=o_{\Pb}(1)
\end{equation}
on $k=j$. For a bounded Lipschitz cylinder function $f$ of the pinned primitive, let $\Delta$ be the change in the coordinates on which $f$ depends. For every $\eta>0$,
\begin{align}
 \E[\one_{\{k=j\}}|f(\xi^M\circ\mathcal T)-f(\xi^M)|]
 &\le\operatorname{Lip}(f)\eta+2\|f\|_\infty\Pb(k=j,\ \|\Delta\|>\eta).
\end{align}
Taking $M\to\infty$ and then $\eta\downarrow0$ gives a vanishing error.

Denote by $I_R,I_L$ the two choice indicators. Since the exchange fails with probability $o(1)$,
\begin{align}
 \E[f(\xi^M)\one_{\{k=j\}} I_R]
 &=\E[f(\xi^M\circ\mathcal T)\one_{\{k=j\}} (I_R\circ\mathcal T)]\notag\\
 &=\E[f(\xi^M)\one_{\{k=j\}} I_L]+o(1)\notag\\
 &=\tfrac12\E[f(\xi^M)\one_{\{k=j\}}]+o(1).\label{fair-law}
\end{align}
Take the joint limit of~\Cref{sec:word}. As the choice and length are discrete and the cylinder functions determine the law of the primitive,~\eqref{fair-law} gives, on each deterministic window $l$,
\begin{equation}
 \E[\one_{\{k_l=j\}}I_{R,l}\mid\xi]
 =\tfrac12\Pb(k_l=j\mid\xi)=\frac{c_j}{2C_*}.
\end{equation}
The same holds on the left. Multiplication by $\one_{\{\mathcal J=l\}}$ and summation as in~\eqref{selected-law} prove the identities at the selected point. Thus, conditional on the noise and the word length at that point alone, each side is chosen with probability $1/2$.

\subsubsection{Motion of the exterior particles}
Fix a selection~$E$. On~$E$, we first take~$s_1$ in~\eqref{word-flip} and the barrier constant~$c$ small. Using the bounds on the velocities and masses on~$E$, we choose constants such that, for every selected~$z$,
\begin{equation}
 A>2+\max(|w_-(z)|,|w_+(z)|),\qquad
 C_2>1+\mu_0(\{z\}),\qquad C_1>C_2+2.
\end{equation}
With~$A$ and~$c$ fixed, we take~$\delta$ sufficiently small. We let~$M\to\infty$ before removing the restrictions.

On $\{\sigma_{\rm R}<\sigma_{\rm L}\}$, we have $\sigma_*\le H/2$ and $\sigma_*+\lambda\le H$ for large $M$. On the left, we control the sums for $B\le b\le n$ only from time $s_0=-\sigma_*-\lambda$ onwards. We first estimate the sums outside this range, then use the penalty in~\eqref{env} to exclude the intermediate ranks before $s_0$. Before restricting to either ordering, we prove the following bounds in both orientations for $-H\le t\le0$, using $G_i^\leftarrow(s)=G_i((-s)-)$ at jumps as above.
\begin{align}
 u S_b(t)&\ge c\sqrt b\big((1+\log(M/b))^{-2}+(b/M)^{\theta/2}\big)
       &&(n\le b\le d),\notag\\
 u S_b(t)&\ge c\sqrt b(1+\log b)^{-2} &&(1\le b\le B).\label{two-barriers}
\end{align}
We first work at zero with $2c$ in place of $c$. For steps $\pm1$, there is no visit to $(0,y]$ if $y<1$, while $1+y\le2y$ if $y\ge1$. Thus,~\eqref{visit} gives for all $y>0$,
\begin{equation}
 \Pb\big(\mathrm{sel},\ \exists b\in[a,2a]:0<S_b(0)\le y\big)\le Cy/\sqrt a\,.
\end{equation}
On each dyadic block $[a,2a]$, take $y$ to be the largest required lower bound for $uS_b(0)$ on the ranks in question, divided by $u$. Since $b\asymp a$, we have
\begin{equation}
 \frac{y}{\sqrt a}\le Cc
 \begin{cases}
 (1+j)^{-2}+(\delta 2^{-j})^{\theta/2}
    & a\asymp d\,2^{-j},\quad [a,2a]\cap[n,d]\ne\varnothing,\\
 (1+j)^{-2} & a=2^j\le B .
 \end{cases}
\end{equation}
Indeed, $\log(M/b)\ge j\log 2+\log(1/\delta)-O(1)$ in the first range and $\log b\ge j\log 2$ in the second. Summing over the blocks bounds the probability of failure by
\begin{align}
 Cc\left(\sum_{j\ge0}(1+j)^{-2}+
 \sum_{j\ge0}(\delta 2^{-j})^{\theta/2}
 +\sum_{j\ge0}(1+j)^{-2}\right)\le C_\theta c .\label{barrier-sum}
\end{align}
Since $M/n\asymp L^{200}$ and $B\asymp L^{100}$, there are $O(1+\log L)$ blocks, and either right side of~\eqref{two-barriers} is at least $c'\sqrt a(1+\log L)^{-2}$ on its block. By~\eqref{two-max} from time zero and Chebyshev's inequality,
\begin{equation}
 \Pb\left(\max_{b\le2a}\sup_{s\le H}u|e^sS_b(-s)-S_b(0)|
 >\frac{c'\sqrt a}{2(1+\log L)^2}\,\middle|\,G(0)\right)
 \le\frac{4Cu^2aH(1+\log L)^4}{(c')^2 a}.
\end{equation}
The sum is $O(H(1+\log L)^5)=o(1)$. Off these events, $uS_b(-s)$ is at least $e^{-H}(2-1/2)$ times the corresponding right side of~\eqref{two-barriers}, proving the bounds for large $M$.

We return to $\{\sigma_{\rm R}<\sigma_{\rm L}\}$. On the left in outward coordinates, we take in~\eqref{env}
\begin{equation}\label{penalty}
 D(s)=C_1Mn\left(1-\frac{2(s-s_0)_+}{\lambda}\right)_+^2,\qquad -H\le s\le0 .
\end{equation}
In the original coordinates, let $X_{\rm L},X_{\rm R}$ be the two neighbors of the word and $U_{\rm L},U_{\rm R}$ the corresponding exterior means. By~\Cref{contact}(1),
\begin{equation}
 U_{\rm R}(0)-U_{\rm L}(0)=X_{\rm R}(0)-X_{\rm L}(0)+o_{\Pb}(M)
 =M\big(\mu_0(\{z\})+o_{\Pb}(1)\big)\,.
\end{equation}
By~\eqref{group-error} at zero,
\begin{equation}
 \sup_{-H\le s\le T}|U_i(s)-U_i(0)|
 \le M(H+T)(|w_\pm|+o_{\Pb}(1))=o_{\Pb}(M)
 \qquad(i={\rm L},{\rm R}),
\end{equation}
with $w_-$ on the left and $w_+$ on the right. Hence, by ordering, $0\le U-\bar Y_b\le U_{\rm R}-U_{\rm L}\le C_2M$. At an active $b$, comparing with $d$ gives
\begin{align}
 \frac{D(s)}b
 &\le U(s)-\bar Y_b(s)+E_b-E_d+\frac{D(s)}d
 \le C_2M+CM^{1-1/40}+\frac{C_1Mn}d
 \le(C_2+1)M .\label{active-penalty}
\end{align}
In the last inequality, we used~$n/d=o(1)$. In particular, for $-H\le s\le s_0$,
\begin{equation}
 b\ \text{active}\quad\Longrightarrow\quad
 C_1Mn=D(s)\le(C_2+1)Mb\quad\Longrightarrow\quad b\ge n .
\end{equation}

At $-H$, an open bond at distance $n\le b\le d$ satisfying the velocity bound~\eqref{vtest} through step $b$ with $L=M$ would give, by~\eqref{two-barriers},
\begin{equation}
 c\sqrt b(b/M)^{\theta/2}\le uS_b
 =\sum_{i=1}^b V_i-p_0\le u\sqrt b(b/M)^\theta ,
\end{equation}
which is impossible for $u\delta^{\theta/2}<c$. By stationarity at $-H$ and~\Cref{sharp}, the probability that~\eqref{vtest} fails for some $j\le d$ at an open bond in the window is $O(\delta^\eta)$. Thus, for $i>n$, all spacings from $Y_i$ to $Y_d$ are capped by $r_c$. Writing $W_{\rm cap}$ for the sum of the capped spacings on the window, we obtain at $-H$, for $n\le b\le d$,
\begin{align}
 b(U-\bar Y_b)
 &=\sum_{i=1}^n(U-Y_i)+\sum_{i=n+1}^b(U-Y_i)\notag\\
 &\le C_2Mn+\sum_{i=n+1}^b(Y_d-Y_i)\le C_2Mn+(b-n)W_{\rm cap}.
\end{align}
At an active $b$, the penalty therefore gives
\begin{align}
 F_D(-H)&=\bar Y_b(-H)-E_b+C_1Mn/b\notag\\
 &\ge U(-H)-W_{\rm cap}-CM^{1-1/40}+(C_1-C_2)Mn/b\notag\\
 &\ge U(-H)-o_{\Pb}(MT),\label{penalty-start}
\end{align}
since $W_{\rm cap}=O_{\Pb}(M^{1-1/64})$ and $1/64>1/200$.

For almost every $s$ and any active $b<d$,~\eqref{envder} gives
\begin{equation}
 \frac{\sqrt b}{\tau}F_D'(s)\ge
 \frac{uS_b(s)}{\sqrt b}-\frac{p(\beta_b)}{\sqrt b}
                 -\frac{|D'(s)|}{\tau\sqrt b}.
\end{equation}
During the decrease of $D$,~\eqref{penalty} and~\eqref{active-penalty} yield
\begin{equation}
 \frac{|D'|}{\tau\sqrt b}
 =\frac{4\sqrt{C_1Mn}}{\lambda\tau}\sqrt{\frac Db}
 \le\frac{CM\sqrt n}{\lambda\tau}
 \le C L^{-100+20}=C L^{-80}.
\end{equation}
At other times, $D'=0$. For $b\ge B$, by the choice of $\beta_b$,
\begin{equation}
 \frac{p(\beta_b)}{\sqrt b}\le C b^{13/40-1/2}
 \le C L^{-100\cdot7/40}=o(\rho_*).
\end{equation}
For $b<B$, we choose the constant in $\beta_b$ large enough that
\begin{equation}
 \frac{p(\beta_b)}{\sqrt b}\le C'C^{-13}b^{-7/40}\le\frac{c}{2(1+\log b)^2}.
\end{equation}
Indeed, $b^{-7/40}(1+\log b)^2$ is bounded, and $p(\beta_b)=0$ when $\beta_b=r_c$.

An active $b<n$ requires $s\ge s_0$. For $B\le b<n$, the left sums exceed $2\rho_*\sqrt b$ up to lag $\sigma_*$ by~\eqref{strip-min} and stay above $\rho_*\sqrt b$ for the next $\lambda$ by~\eqref{two-max}--\eqref{witness-persistence}. Together with~\eqref{two-barriers}, this gives
\begin{equation}
 \frac{uS_b-p(\beta_b)}{\sqrt b}\ge
 \begin{cases}
 c/(2(1+\log B)^2) & b<B,\\
 u\rho_*-o(\rho_*) & B\le b<n .
 \end{cases}
\end{equation}
Since $(1+\log B)^{-2}\gg\rho_*=L^{-5}$, in either case
\begin{equation}
 F_D'\ge\frac{\tau}{\sqrt b}(c'\rho_*-CL^{-80})
 \ge c''\frac{\tau L^{-5}}{\sqrt n}\ge c''ML^{95}.
\end{equation}
For $n\le b<d$, throughout $[-H,0]$,
\begin{equation}
 \frac{p(\beta_b)}{\sqrt b}+\frac{|D'|}{\tau\sqrt b}
 \le C(L^{-35/2}+L^{-80})\le\frac{c}{(1+\log(M/n))^2}
 \le\frac{c}{(1+\log(M/b))^2}.
\end{equation}
The second term in the first line of~\eqref{two-barriers} thus gives
\begin{equation}
 F_D'\ge c\tau b^{-1/2}(b/M)^{\theta/2}
 =cM(M/b)^{(1-\theta)/2}\ge cM\delta^{-(1-\theta)/2}\ge AM
\end{equation}
after decreasing $\delta$ at fixed $A$. This proves $F_D'\ge AM$ whenever $d$ is inactive. Since $E_d\le CM^{1-1/40}=o(MT)$,~\eqref{penalty-start} and~\eqref{last-active} with $a=-H$, $e=0$ yield, for $s_0+\lambda/2\le s\le0$,
\begin{align}
 U(s)\ge Y_1(s)&\ge F_D(s)\ge
 \inf_{-H\le r\le s}\{U(r)+AM(s-r)\}-o_{\Pb}(MT).
\end{align}
Indeed, $D(s)=0$ in this range, so the first entry in~\eqref{env} equals $Y_1(s)$.
On the left, $U=-U_{\rm L}$ and $Y_1=-X_{\rm L}$. We claim that
\begin{equation}\label{left}
 X_{\rm L}(s)=U_{\rm L}(0)+M w_-(z)s+
          o_{\Pb}(1)M\max(|s|,T),\qquad s_0+\lambda/2\le s\le T .
\end{equation}
By~\eqref{group-error} at zero, with $\varepsilon_M=o_{\Pb}(1)$, we have for $-H\le r\le s\le0$,
\begin{equation}
 U(r)+AM(s-r)\ge -U_{\rm L}(0)-Mw_-s-\varepsilon_M M|s|
       +(A+w_--\varepsilon_M)M(s-r).
\end{equation}
With probability tending to one, $A+w_--\varepsilon_M>0$. Taking the infimum in $r$ and using $Y_1(s)\le U(s)$ for the other inequality gives
\begin{equation}
 |X_{\rm L}(s)-U_{\rm L}(0)-Mw_-s|
 \le\varepsilon_M M|s|+o_{\Pb}(MT)\qquad(s_0+\lambda/2\le s\le0).
\end{equation}
For $0\le s\le T$,~\eqref{envelope} and~\eqref{mean-envelope} with $a=0$ yield in either outward orientation, with $w_*=-w_-$ or $w_+$,
\begin{equation}
 |Y_1(s)-U(0)-Mw_*s|
 \le\varepsilon_M Ms+o_{\Pb}(Mh_0)=o_{\Pb}(MT).
\end{equation}
This proves~\eqref{left}.

\subsubsection{Counting the openings}
On $[s_0+\lambda/2,-\sigma_*]$, $S_b\le-\rho_*\sqrt b$ on the right for a fixed $b\le n$. Write $\bar X$ for the center of the word and $\bar X^{(b)}$ for the mean including these $b$ neighbors. The word has zero total drive, so while the left end is open,~\eqref{eq:model} gives
\begin{align}
 \frac{\dd}{\dd s}\bar X^{(b)}
 &=\frac{\tau}{b+k}(u S_b-p_b)
 \le-\frac{\tau u\rho_*\sqrt b}{b+k}
 \le-\frac{u\tau\rho_*}{(k+1)\sqrt n}\le-\frac{uML^{95}}{k+1},
\end{align}
where $p_b$ is the pressure beyond the $b$th neighbor and $b+k\le(k+1)b$. By ordering, $U_{\rm L}\le\bar X^{(b)}\le U_{\rm R}$. If the left end stayed open, integration would give
\begin{equation}
 \frac{uML^{75}}{2(k+1)}
 \le \bar X^{(b)}(s_0+\lambda/2)-\bar X^{(b)}(-\sigma_*)
 \le U_{\rm R}(s_0+\lambda/2)-U_{\rm L}(-\sigma_*)\le CM ,
\end{equation}
a contradiction. Hence, there is a contact on the left at some $s_c$ in this interval.

For $s_c\le s\le T$, let $a=\max\{r\in[s_c,s]:X_1(r)-X_{\rm L}(r)\le r_c\}$. This maximum exists by continuity. By the width bound at $a$ and zero left pressure on $(a,s]$,
\begin{equation}\label{center-max}
 \bar X(s)=\bar X(a)-\frac{\tau}{k}\int_a^s p_{\rm right}(r)\,\dd r
 \le\sup_{s_c\le r\le s}X_{\rm L}(r)+(k+1)r_c .
\end{equation}
Since $s_c\ge s_0+\lambda/2$,~\eqref{left} holds uniformly from this random time. Thus,
\begin{align}
 \sup_{0\le s\le T}(X_k(s)-U_{\rm L}(0))
 &\le \sup_{s_c\le r\le T}(X_{\rm L}(r)-U_{\rm L}(0))+(2k+1)r_c\notag\\
 &\le M\max(H,T)(|w_-|+o_{\Pb}(1))+(2k+1)r_c=o_{\Pb}(M).
\end{align}
As $U_{\rm L}(0)\le X_{\rm L}(0)$,~\eqref{separation} gives
\begin{align}
 \inf_{0\le s\le T}(X_{\rm R}(s)-X_k(s))
 &\ge X_{\rm R}(0)-X_{\rm L}(0)
       -\sup_{0\le s\le T}|X_{\rm R}(s)-X_{\rm R}(0)|-o_{\Pb}(M)\notag\\
 &\ge cM-o_{\Pb}(M).
\end{align}
Hence, the right end stays open on $[0,T]$. We decide the left end on the smaller scale $MT$.

If $w_-<0$, then $\bar X'=\tau p_{\rm left}/k\ge0$ on $[0,T]$ and $\bar X(0)\ge U_{\rm L}(0)$. It follows from~\eqref{left} that, uniformly for $T/2\le s\le T$,
\begin{equation}
 X_1(s)-X_{\rm L}(s)\ge\bar X(0)-kr_c-X_{\rm L}(s)
 \ge \tfrac12 M|w_-|T-kr_c-o_{\Pb}(MT).
\end{equation}
This exceeds $r_c$ with probability tending to one since $MT\to\infty$ and $|w_-|$ is bounded below.

Suppose $w_->0$. By~\eqref{left}, we may take
\begin{equation}
 \varepsilon_M=\sup_{s_c\le r\le T}
 \frac{|X_{\rm L}(r)-U_{\rm L}(0)-Mw_-r|}{M\max(|r|,T)}=o_{\Pb}(1).
\end{equation}
For $0\le s\le T$ and $\varepsilon_M<w_-$, the upper bound in~\eqref{left} gives
\begin{equation}
 X_{\rm L}(r)-U_{\rm L}(0)
 \le\begin{cases}
 -M(w_--\varepsilon_M)|r|+\varepsilon_M MT & s_c\le r<0,\\
 Mw_-s+\varepsilon_M MT & 0\le r\le s .
 \end{cases}
\end{equation}
Taking the supremum in~\eqref{center-max} and using~\eqref{group-error} for the lower bound yields
\begin{align}
 U_{\rm L}(0)+Mw_-s-o_{\Pb}(MT)&\le U_{\rm L}(s)\le X_j(s)\notag\\
 &\le \bar X(s)+kr_c\le U_{\rm L}(0)+Mw_-s+o_{\Pb}(MT).
\end{align}
Reflection puts the open end on the left. In the absence of flips, the reflected grid sums satisfy
\begin{equation}
 -\sum_{l=k-j+1}^kG_l=\sum_{l=1}^{k-j}G_l=h_{k-j}\ge0
 \qquad(1\le j\le k)
\end{equation}
by the zero total. Negating the bounds gives~\eqref{following} with $x_*=-U_{\rm L}(0)$ and $w_*=-w_-<0$. The absence of flips and the lower bound on the original right spacing throughout~$[0,T]$ are imposed before drawing~$t$. Thus,~\Cref{contact}(3) gives contact at the original left end at~$t$ up to probability~$o(1)$ on the retained event.

If the left side hits first, reflect the word. Then $j'=k-j$ and $(w'_-,w'_+)=(-w_+,-w_-)$. The reflected bond $k$ opens, so the original bond zero opens. The original bond $k$ opens precisely when $w'_-<0$, i.e., when $w_+>0$. In all cases, we obtain
\begin{equation}
 \Omega(z)=
 \begin{cases}
 \{0\} & k=0,\\
 \{0,k\} & k>0,\ \text{either }(I_R=1,\ w_-<0)\text{ or }(I_L=1,\ w_+>0),\\
 \{k\} & k>0,\ I_R=1,\ w_->0,\\
 \{0\} & k>0,\ I_L=1,\ w_+<0 .
 \end{cases}
\end{equation}
Fix a selection $E$. For~\eqref{word-test}, let $\mathcal R_M$ require the restrictions of~\Cref{contact}, no flips on the words in $[-s_1,T]$, internal contact throughout $[-H,T]$, the excursion and barrier bounds and validity of~\eqref{vtest} through step $d$ at each exterior open bond at $-H$. At fixed $s_1$, failure of internal contact in the absence of flips has probability $o(1)$ on $E$ by~\eqref{lone} and the strict comparison following it. We sum~\eqref{word-flip} over the deterministic windows before selection. By~\eqref{barrier-sum}, stationarity at $-H$,~\eqref{exterior-zero} and~\eqref{grid-loss},
\begin{align}
 \Pb(E\cap\mathcal R_M^c)&\le\sum_{\rm words}\tfrac12 k(s_1+T)
   +C_E\big(c+\varepsilon(c)+\delta^\eta\big)+o(1)\,.
\end{align}
Here, $c$ is the smaller of the two barrier constants. Taking $s_1,c$ small and then decreasing $\delta$ makes the upper limit at most $\kappa$. On $E\cap\mathcal R_M$, the prescribed ends of every nonempty word stay open throughout $[T/2,T]$ up to probability $o(1)$. The remaining failures at $z$ form the event
\begin{equation}
 Q_z(t)=\{I_R=1,\ w_->0,\ \text{bond }0\text{ open at }t\}
 \cup\{I_L=1,\ w_+<0,\ \text{bond }k\text{ open at }t\}\,.
\end{equation}
Indexing the points by their order on $E$ and applying~\Cref{contact}(3) in the two orientations gives
\begin{equation}
 \Pb(E\cap\mathcal R_M\cap F^{\rm word}(t))
 \le\sum_{z:\,k(z)>0}\Pb(E\cap\mathcal R_M\cap Q_z(t))+o(1)=o(1)\,.
\end{equation}
This proves~\eqref{test-loss}. Only $\{0,k\}$ with $k>0$ contributes a pair. By~\eqref{fair-law} and the conditional identities following it,
\begin{align}
 L_r(z)&=\one_{\{k=r\}}\big(I_R\one_{\{w_-<0\}}+I_L\one_{\{w_+>0\}}\big),\notag\\
 \E[L_r(z)\mid\xi]&=\frac{c_r}{2C_*}
 \big(\one_{\{w_-<0\}}+\one_{\{w_+>0\}}\big).\label{sign-count}
\end{align}
Since $C_*=2$, $c_1=0$ and $\sum_{r\ge1}c_r=1$,~\eqref{count-rule},~\eqref{half} and~\eqref{small-mass} give, with either convention,
\begin{equation}\label{rtp}
 \lim_M\frac MN\E J_r=\frac{c_r}4(m_-+m_+)=\frac m4 c_r,\qquad
 b=\frac m4\sum_{r\ge1}c_r=\frac m4,\qquad \frac b{m+b}=\boxed{\frac15}.
\end{equation}
\subsection{Sampling a frame first}\label{sec:frame}
\begin{prop}\label{pframe}
Under the hypotheses of~\Cref{thm:clusters}, the empirical distribution of sizes divided by $M$ converges weakly in probability to the pooled limit, and its mean converges in probability to the mean of that limit, in each of the following cases. We may take the sequences specified in~\Cref{equal,cor:three}, any subsequence for which the pooled limit has $b=0$, or the full sequence if only sizes above $d_M$ are retained as in~\Cref{thm:clusters}.
\end{prop}
\begin{proof}
Choose the origin uniformly and independently as in~\Cref{sec:limit}. The frame $\mathcal F$ retains its original labeling. If no cluster is retained, we take the empirical law to be $\delta_0$, with mean zero. We first show how a statistic at this origin determines its average over a single frame.

\emph{Averaging over the origin.}
Take for $W_M$ the rational space-time evaluations of $B^M$ and, in~\Cref{sec:e,sec:r}, the word lengths and marks of~\Cref{sec:word} on every deterministic rational window. Use a fixed value for an inapplicable mark. These data involve only the drives and their marks before window selection or time shift. In the joint representation, $W_M\to W$ in the countable product, and $W$ determines $\xi$.

For a real-valued continuous cylinder function $F$ with $|F|\le1$, write $W_M(i,s,\epsilon)$ for the data with origin at fraction $s$ of cell $i$ and outcomes $\epsilon$ of the independent coin tosses used to break ties. Average over $s$ and these outcomes, keeping the drives and their marks fixed. With $\mathcal H_M$ generated by the labeled file, its drive marks and the independent observation time, we have
\begin{equation}
 F_i=\int_0^1\E_\epsilon[F(W_M(i,s,\epsilon))]\,\dd s,\qquad
 \E[F(W_M)\mid\mathcal H_M]=\frac1N\sum_{i=1}^N F_i .
\end{equation}
Indeed, the origin and coins are independent of $\mathcal H_M$. All deterministic windows and intervals of integration used by $F$ lie in some $[-R,R]$, so $F_i$ uses only marked drives within $L=\ceil{RM}+2$ ranks of $i$. Since the frame at zero or at $t$ is $\mathcal H_M$-measurable, for any real frame statistic $|H_M|\le1$ we obtain
\begin{align}
 \big|\E[H_M F(W_M)]-\E H_M\,\E F(W_M)\big|^2
 &=\left|\E\left[H_M\frac1N\sum_{i=1}^N(F_i-\E F_i)\right]\right|^2\notag\\
 &\le\frac1{N^2}\sum_{i,j=1}^N\operatorname{Cov}(F_i,F_j)
 \le\frac{4L+1}N=o(1).
\end{align}
Indeed, $F_i$ and $F_j$ are independent when their cyclic distance exceeds $2L$, leaving at most $4L+1$ covariances per row, each bounded by one. Hence, in any joint limit, $\E[HF(W)]=\E H\,\E F(W)$, or equivalently $\E[H\mid W]=\E H$ since the cylinder functions determine finite measures.

Suppose $Y_M$ is uniformly integrable and each subsequence has a further one with $(Y_M,W_M)\Rightarrow(Y,W)$, where $Y$ is measurable in $W$ and $\E Y=c$ is fixed. Take $H_M=\sgn(\E[Y_M\mid\mathcal F]-c)$. Passing to a further subsequence, we may suppose that $(Y_M,W_M,H_M)\Rightarrow(Y,W,H)$, since $|H_M|\le1$. Then
\begin{align}
 \E|\E[Y_M\mid\mathcal F]-c|
 &=\E[H_M(Y_M-c)]\longrightarrow \E[H(Y-c)]\notag\\
 &=\E[(Y-c)\E[H\mid W]]=(\E Y-c)\E H=0 .\label{local-average}
\end{align}
Truncating $Y_M$ at $\pm K$ introduces an error bounded by $\E[(|Y_M|-K)_+]$, uniformly small for large $K$, with the same bound in the limit by lower semicontinuity. This proves convergence along the full sequence.

\emph{Sizes above a diverging cutoff.}
Take $f\in C_c((0,\infty))$ and extend $g(x)=f(x)/x$ by zero at zero. At time zero, let $I$ be the particle whose cell contains the same uniformly chosen origin used for $W_M$. Then $\Pb(I=i\mid\mathcal F)=1/N$ and $C_I/M=D^M(0)$. Almost surely, $0$ lies in a gap $(z^-,z^+)$ of $\spt\mu_0$ of length $D=z^+-z^-$. Applying~\eqref{bracket-tag} there gives, for every sufficiently small $\delta>0$ and all large $M$,
\begin{equation}
 D-2\delta\le C_I/M\le D+2\delta,\qquad
 (W_M,g(C_I/M))\longrightarrow (W,g(D)).
\end{equation}
By~\Cref{prop:uniq}, $D$ is measurable in $\xi$ and hence in $W$. Since $f$ vanishes on $[0,d_M/M]$ eventually,~\eqref{size-weight} and~\eqref{local-average} yield
\begin{equation}
 \int f\,\dd\widehat\nu_M^>=\E[g(C_I/M)\mid\mathcal F]
 \xrightarrow{L^1}\E g(D)=\int f\,\dd\nu .
\end{equation}

By~\Cref{sec:bias}, $\E\widehat\nu_M^>\Rightarrow\nu$ on $[0,\infty)$. For bounded continuous $f$ there and $0\le\chi\le1$ in $C_c((0,\infty))$, we obtain
\begin{align}
 \limsup_M\E\left|\int f\,\dd(\widehat\nu_M^>-\nu)\right|
 &\le \limsup_M\E\left|\int f\chi\,\dd(\widehat\nu_M^>-\nu)\right|\notag\\
 &\quad+\|f\|_\infty\limsup_M\int(1-\chi)\,\dd(\E\widehat\nu_M^>+\nu)\notag\\
 &=2\|f\|_\infty\int(1-\chi)\,\dd\nu .\label{frame-cutoff}
\end{align}
The last expression tends to zero as $\chi\uparrow1$ on $(0,\infty)$ since $\nu(\{0\})=0$.

\emph{Sizes at most $d_M$.}
Recall $A_{M,r},B_M$ from~\Cref{sec:bias}. For bounded continuous $f$ on $[0,\infty)$,~\eqref{small-mass} gives
\begin{equation}\label{frame-small}
 \E\left|\int f\,\dd(\widehat\nu_M-\widehat\nu_M^>)-f(0)B_M\right|
 \le \E B_M\sup_{0\le x\le d_M/M}|f(x)-f(0)|=o(1).
\end{equation}
When $b=0$, $B_M\ge0$ and $\E B_M\to0$ suffice. In~\Cref{sec:e,sec:r}, keep the common observation time of~\eqref{random-observation}. To identify the limiting counts as functions of $W$, list the $\mathcal N_0$ points of $\mathcal A\cap[0,1)$ as $z_1<\cdots<z_{\mathcal N_0}$. For window $l$, write $L_r(z_i;l)$ for~\eqref{pulse-count} or~\eqref{sign-count} evaluated with the word length and the permutation or side recorded on that window. Then
\begin{equation}
 Y_r=\sum_{i=1}^{\mathcal N_0}\sum_{l\ge1}
       \one_{\{\mathcal J(z_i)=l\}}L_r(z_i;l).
\end{equation}
By~\Cref{prop:uniq} and the selection in~\Cref{sec:word}, $\xi$ determines the points, window indices and incident velocities. The remaining data are coordinates of $W$. Each inner sum selects just one term, even if the windows overlap.

For a metric $d_{\rm prod}$ inducing the product topology, $\eta>0$ and fixed $k$, the coupling in~\Cref{count-lemma} gives
\begin{align}
 &\Pb\big(d_{\rm prod}(W_M,W)>\eta\ \text{or }Y_{M,r}\ne Y_r
                   \text{ for some }r\le k\big)\notag\\
 &\qquad\le\Pb(d_{\rm prod}(W_M,W)>\eta)
          +\Pb(\exists r\le k:\ Y_{M,r}\ne Y_r)\longrightarrow0
\end{align}
by the almost sure convergence of $W_M$ and~\eqref{common-loss}. Thus, along this subsequence,
\begin{equation}
 (W_M,Y_{M,1},\ldots,Y_{M,k})\ \Longrightarrow\ (W,Y_1,\ldots,Y_k).
\end{equation}
Let $A_{M,r}(s)$ denote the normalized count at time $s$. For fixed retained $r$,~\eqref{fixed-count} and~\eqref{open-ui} give uniform integrability of $Y_{M,r}$. The expectations $\E Y_r$ are the same along every such subsequence by~\eqref{fixedE} and~\eqref{rtp}. Passing to a further subsequence to include the sign in~\eqref{local-average} preserves the displayed joint law. Applying~\eqref{local-average} to the frame at $t$ gives, for $d_M\ge r$,
\begin{equation}
 A_{M,r}(t)=\E[Y_{M,r}\mid\mathcal F]\xrightarrow{L^1}\E Y_r=a_r .
\end{equation}
By stationarity and independence of $t$,
\begin{equation}
 \E|A_{M,r}(0)-a_r|=\frac2T\int_{T/2}^T\E|A_{M,r}(s)-a_r|\,\dd s
 =\E|A_{M,r}(t)-a_r|\longrightarrow0 .
\end{equation}
With $a_1=0$ if needed, $\sum_r a_r=b$ by~\eqref{small-mass}, whence
\begin{align}
 \E\sum_r|A_{M,r}-a_r|
 &=\E B_M+b-2\sum_r\E\min(A_{M,r},a_r)
 \longrightarrow b+b-2b=0 .
\end{align}
Indeed, $0\le a_r-\E\min(A_{M,r},a_r)\le\min(a_r,\E|A_{M,r}-a_r|)$, so dominated convergence applies. Thus, $B_M\to b$ in $L^1$. For $b>0$, the conditional pooled law of the unscaled size up to $d_M$ converges in total variation, since
\begin{equation}
 \sum_r\left|\frac{\E A_{M,r}}{\E B_M}-\frac{a_r}b\right|
 \le\frac{\E\sum_r|A_{M,r}-a_r|+|\E B_M-b|}{\E B_M}\longrightarrow0 .
\end{equation}
For run-and-tumble propulsion, the limit is $(c_r)_{r\ge1}$ by~\eqref{catalan} and~\eqref{rtp}.

\emph{Normalization.} For the cases in the statement, we have $L^1$ convergence against bounded continuous test functions to $\nu+b\delta_0$, with $b=0$ for the cutoff. The same holds for $f(x)=x$ by~\eqref{removed-first}. Write $F_M,F$ for the integrals of either type of test function and $Z_M$ for the total mass of the rescaled counting measure. On $Z_M\ge(m+b)/2$,
\begin{equation}
 \left|\frac{F_M}{Z_M}-\frac F{m+b}\right|
 \le\frac{2|F_M-F|}{m+b}+\frac{2|F|\,|Z_M-m-b|}{(m+b)^2}.
\end{equation}
The complement has probability at most $2\E|Z_M-m-b|/(m+b)=o(1)$. This proves both claims, since one can test weak convergence on a countable determining class. Bounded test functions may also be averaged over frames.

Convergence of the empirical means in probability does not imply convergence of their expectations. Under the hypotheses of \Cref{thm:clusters}, Jensen's inequality gives $\E[N/J]\ge N/\E J\ge cM$. On $J>J_1$,
\begin{equation}
 \frac{N-J_1}{J-J_1}-\frac N J=\frac{J_1(N-J)}{J(J-J_1)}\ge0.
\end{equation}
On $J=J_1$, we have $J=N$, so assigning zero to the empty sample decreases this lower bound by at most one. Also, $\Pb(J=J_1)\le\E[J_1/N]=o(1)$. Conditioning on nonemptiness preserves the lower bound.
\end{proof}

\begin{remark}[Sampling a frame along a general subsequence]
Suppose the pooled laws converge along the given subsequence. If $C_M$ counts all open bonds in $[0,1)$ from the uniformly chosen origin, then
\begin{equation}
 B_M\le (M/N)J\le \E[C_M\mid\mathcal F]+M/N ,
 \qquad \E[(\E[C_M\mid\mathcal F]-K)_+]\le\E[(C_M-K)_+] .
\end{equation}
By~\eqref{open-ui}, $B_M$ is uniformly integrable. Since $0\le A_{M,r}\le B_M$, we may extract a further subsequence with $(B_M,(A_{M,r})_{r\ge1})\Rightarrow(B',(A_r)_{r\ge1})$ in the product topology. Then $\E B'=b$ and $a_r\coloneqq\lim_M\E A_{M,r}=\E A_r$ by uniform integrability. For every $k$, $\sum_{r\le k}A_r\le B'$ almost surely. Hence, by monotone convergence and~\eqref{small-mass},
\begin{equation}
 \E\Big[B'-\sum_{r\ge1}A_r\Big]=b-\sum_{r\ge1}a_r=0,
 \qquad B'=\sum_{r\ge1} A_r\quad\text{almost surely}.
\end{equation}
For every bounded continuous $f$,~\eqref{frame-cutoff}--\eqref{frame-small} give
\begin{equation}
 \int f\,\dd\widehat\nu_M-\int f\,\dd\nu-f(0)B_M\longrightarrow0
 \quad\text{in }L^1 .
\end{equation}
Taking $f$ and $1$ with the same $B_M$ gives along this further subsequence
\begin{equation}
 \left(\int f\,\dd\widehat\nu_M,\int1\,\dd\widehat\nu_M\right)
 \ \Longrightarrow\
 \left(\int f\,\dd\nu+f(0)B',\,m+B'\right).
\end{equation}
The ratio converges in law since $m+B'\ge m>0$, and is bounded by $\|f\|_\infty$ even on the empty frame. Taking expectations gives the limiting law along this further subsequence when sampling a frame first,
\begin{equation}
 \E\left[\frac{\nu+B'\delta_0}{m+B'}\right].
\end{equation}
Its mass on $(0,\infty)$ is $m\,\E[(m+B')^{-1}]$. The identity $\E B'=b$ alone does not determine this quantity. Whether $B'$ can be nonconstant is open.
\end{remark}

\section{Failure of the scaling laws under exponential autocorrelation and mixing}\label{sec:x}
In~\Cref{sec:e}, the only parameter of the pooled limit that varied was the coefficient $b$ in~\eqref{eq:mean}. It changes both the mass at zero and the normalization on $(0,\infty)$. We now prove~\Cref{thm:failure}. The idea is to give the largest propulsions the smallest angular velocities. A particle with a large amplitude then pushes for long enough to affect the pressure throughout the file. We first explain how to arrange this while keeping the covariance exactly exponential.

\subsection{Two mixing processes}
Here, $x$ denotes a positive parameter of one particle and $\phi$ its angle. Its propulsion is $G=a(x)\cos\phi$.
We seek $\omega(x)\asymp x$ and $0<\lambda(x)\lesssim\min(x^{32},1)$ on $(0,\infty)$ satisfying
\begin{equation}\label{eq:mix}
 \frac2\pi\int_0^\infty e^{-t\lambda(x)}\cos(t\omega(x))\,\frac{\dd x}{1+x^2}=e^{-t}
 \qquad(t\ge0).
\end{equation}
We construct them by the mean value formula on the disk. Write
\begin{equation}
 \sin^{32}(\theta/2)=d_0+\sum_{j=1}^{16}d_j\cos(j\theta)\,,\quad
 P(z)=d_0+\sum_{j=1}^{16}d_j z^j\,,\quad
 F(z)=(1-\varepsilon d_0)\frac{1-z}{1+z}+\varepsilon P(z)\,.
\end{equation}
For $|z|<1$, $\Re((1-z)/(1+z))=(1-|z|^2)/|1+z|^2>0$. The real part of $P$ is nonnegative on the boundary by construction and hence in the disk by the minimum principle. With $\varepsilon\in(0,1)$ sufficiently small, we therefore have $\Re F\ge0$ and $F(0)=1$. For $\theta=2\arctan x$, we have $(1-e^{\mathrm i\theta})/(1+e^{\mathrm i\theta})=-\mathrm i x$. Define
\begin{equation}\label{eq:freq}
 \lambda(x)-\mathrm i\omega(x)=F(e^{\mathrm i\theta})\,,\qquad
 \lambda(x)=\varepsilon\left(\frac{x^2}{1+x^2}\right)^{16}\,.
\end{equation}
Indeed, $\sin^2(\theta/2)=x^2/(1+x^2)$. Moreover,
\begin{equation}
 \omega(x)=(1-\varepsilon d_0)x-\varepsilon\Im P(e^{2\mathrm i\arctan x}),
 \qquad |\omega'(x)-1|\le\varepsilon\left(|d_0|+2\sum_{j=1}^{16}j|d_j|\right).
\end{equation}
Taking $\varepsilon$ small gives $1/2\le\omega'\le2$, hence $x/2\le\omega(x)\le2x$ since $\omega(0)=0$. The holomorphic function $e^{-tF}$ is bounded by one and continuous up to the circle except at $-1$. Its Taylor coefficients are real. By the mean value formula, dominated convergence and $\dd\theta=2\,\dd x/(1+x^2)$,
\begin{align}
 e^{-t}
 &=\lim_{r\uparrow1}\frac1{2\pi}\int_{-\pi}^{\pi}e^{-tF(re^{\mathrm i\theta})}\,\dd\theta\notag\\
 &=\frac1\pi\int_0^\pi\Re e^{-tF(e^{\mathrm i\theta})}\,\dd\theta
 =\frac2\pi\int_0^\infty e^{-t\lambda(x)}\cos(t\omega(x))\,\frac{\dd x}{1+x^2}.
\end{align}
Between jumps, keep $x$ fixed and rotate the angle by $\dot\phi=\omega(x)$ in persistence time. At rate $\lambda(x)$, resample the angle uniformly and the parameter independently from $q=\lambda\mu/\int\lambda\dd\mu$. This gives a piecewise deterministic Markov process~\cite{Davis}. For the parameter alone, this is the resampling rule of~\cite[Eq.~(6)]{Srokowski}. The factor $\lambda$ compensates for the mean holding time $1/\lambda(x)$. Both parameter-amplitude pairs
\begin{align}
 \mu(\dd x)&=c_0 x^{15/16}\frac{\dd x}{1+x^2},\quad
 c_0=\frac2\pi\sin(\pi/32),\quad a(x)=\frac{2x^{-15/32}}{\sqrt{\pi c_0}},
\notag\\
 \text{or}\qquad\mu(\dd x)&=\frac{2\dd x}{\pi(1+x^2)},\quad a=\sqrt2
\end{align}
give $a^2\mu/2=2\,\dd x/(\pi(1+x^2))$. For the normalization of the first law, the substitution $y=x^2$ and Euler's beta integral give, for $0<b<2$,
\begin{equation}
 \int_0^\infty\frac{x^{b-1}}{1+x^2}\,\dd x
 =\frac12\int_0^\infty\frac{y^{b/2-1}}{1+y}\,\dd y
 =\frac{\pi}{2\sin(\pi b/2)} .
\end{equation}
Take $b=31/16$ and use $\sin(31\pi/32)=\sin(\pi/32)$. In this section, $\nu$ denotes the amplitude tail exponent. Indeed, for the first pair and large $z$,
\begin{equation}\label{amplitude-tail}
 \Pb(a>z)=\int_0^{(2/(z\sqrt{\pi c_0}))^{32/15}}
           c_0\frac{x^{15/16}}{1+x^2}\,\dd x
 \asymp z^{-(32/15)(31/16)}=z^{-\nu},\qquad \nu=62/15>4 .
\end{equation}
The uniform angle gives zero mean and $\E G^2=\int a^2\,\dd\mu/2=1$ in either case.

At rate $\varepsilon$, propose a new state and accept it if an independent random variable uniformly distributed on $[0,1]$ is at most $\lambda(x)/\varepsilon$. Let $\pi_0=\mu\otimes\frac{\dd\phi}{2\pi}$, let $Q$ be the law of the proposed state and let $K$ be the transition kernel of one proposal. By the definition of $q$, for every bounded test function $f$,
\begin{align}
 \int Kf\,\dd\pi_0
 &=\int f\,\dd\pi_0-\varepsilon^{-1}\int\lambda f\,\dd\pi_0
  +\varepsilon^{-1}\left(\int\lambda\,\dd\mu\right)\int f\,\dd Q
 =\int f\,\dd\pi_0 .
\end{align}
Rotation at fixed parameter also preserves $\pi_0$. The proposal process is locally finite, so this construction gives stationary paths with finitely many jumps on compact intervals.

Start a second copy at an independent stationary state, using the same future proposal times, uniformly distributed random variables and proposed states. Given the proposal times, both marginals before each proposal are $\pi_0$. Let $D_k$ mean no simultaneous acceptance through $k$ proposals, and $p_k$ its probability in this conditional law. Writing $\lambda_1,\lambda_2$ for the rates before proposal $k+1$, for $0<\delta<\varepsilon$ we have
\begin{align}
 p_{k+1}
 &=\E[\one_{D_k}(1-\min(\lambda_1,\lambda_2)/\varepsilon)]\notag\\
 &\le (1-\delta/\varepsilon)p_k+
 \frac{\delta}{\varepsilon}\sum_{j=1}^2\Pb(\lambda_j<\delta)
 =(1-\delta/\varepsilon)p_k+2(\delta/\varepsilon)\mu(\lambda<\delta).
\end{align}
Subtracting $2\mu(\lambda<\delta)$ on both sides gives $p_k-2\mu(\lambda<\delta)\le(1-\delta/\varepsilon)^k$. After a common acceptance, the copies coincide. For a past event $A$ and a future event $B$ from time $t$, its copy $B'$ \mbox{is independent of $A$}. Thus,
\begin{align}
 |\Pb(A\cap B)-\Pb(A)\Pb(B)|
 &\le\Pb(B\mathbin\triangle B')\notag\\
 &\le e^{-\varepsilon t}\sum_{k\ge0}\frac{(\varepsilon t)^k}{k!}
        (1-\delta/\varepsilon)^k+2\mu(\lambda<\delta)
 =e^{-\delta t}+2\mu(\lambda<\delta).
\end{align}
This tends to zero as $t\to\infty$ and then $\delta\downarrow0$ since $\lambda>0$ almost surely.
At any deterministic time, almost surely there is no jump there and $G\ne0$. Then the left derivatives give
\begin{equation}
 -G''/G=\omega(x)^2,\qquad
 (\cos\phi,\sin\phi)=a(x)^{-1}(G,-G'/\omega(x)).
\end{equation}
Strict increase of $\omega$ identifies $x$. Taking a countable dense set of such times and using right continuity recovers the state history, with the endpoint recovered by the same derivative formula. Nonanticipation thus applies also to predictions formed from the state. After each resampling, the angle is uniform conditional on the parameter path. Only the event that no resampling occurs contributes to the conditional mean, so at a state $(x,\phi)$ at time zero,
\begin{equation}\label{prediction-state}
 m_s=\E[G(s)\mid\text{past}]=a(x)e^{-s\lambda(x)}\cos(\phi+s\omega(x)).
\end{equation}
Since
\begin{equation}
 \frac1{2\pi}\int_0^{2\pi}\cos(\phi+s\omega)\cos(\phi+t\omega)\,\dd\phi
 =\tfrac12\cos((s-t)\omega),
\end{equation}
integration in $x$ gives the same covariance of predictions in both examples, for all $s,t\ge0$,
\begin{equation}
 \E[m_sm_t]=\frac2\pi\int_0^\infty e^{-(s+t)\lambda(x)}
 \cos((s-t)\omega(x))\frac{\dd x}{1+x^2}.
\end{equation}
This also determines the covariances for predictions made at different times. Indeed, for starting times $a\le b$ and lags $s,t\ge0$, the tower property gives
\begin{align}
 \E\big[\E[G(a+s)\mid\mathcal H_a]\E[G(b+t)\mid\mathcal H_b]\big]
 &=\E\big[\E[G(a+s)\mid\mathcal H_a]\E[G(b+t)\mid\mathcal H_a]\big]\notag\\
 &=\E[m_s m_{b-a+t}]\label{prediction-covariance}
\end{align}
by stationarity. Setting $t=0$ in the formula for predictions based at zero gives $\E[G(s)G(0)]=e^{-s}$ by~\eqref{eq:mix}. For $s=t\ge1$, $\lambda(x)\asymp x^{32}$ on $(0,1)$ and $\lambda(x)\ge c$ for $x\ge1$. Hence,
\begin{align}
 c\int_0^{s^{-1/32}}\dd x
 \le \E[m_s^2]
 &\le C\int_0^1 e^{-csx^{32}}\,\dd x+Ce^{-cs}\notag\\
 &\le C s^{-1/32}\int_0^\infty e^{-cy^{32}}\,\dd y+Ce^{-cs}
 \le C' s^{-1/32}.
\end{align}
Regression would give $\E[m_s^2]=e^{-2s}$, so in particular the bounded example fails regression. Conversely, the stationary Ornstein--Uhlenbeck drive satisfies regression and is unbounded. This proves incomparability under the common hypotheses.

\subsection{Where the length of the file is carried}
For the unbounded drive, let $N=\ceil{M^\nu}$ and $a_*=\max_i a_i$. We shall prove
\begin{equation}\label{length-goal}
 \E a_*\asymp M,\qquad
 \E p_I=(u/\pi)\E a_*+O(M^{12/13}),\qquad
 \E[a_*(\ell-S)]\le CM^{12/13},
\end{equation}
where $S$ is the sum of the spacings near ranks of large amplitude divided by $N$, defined below. The lower bound on the pressure comes from the work at a rank attaining $a_*$. For the upper bound, we estimate the total work.

Write $\dot Y$ for physical velocity relative to the center of mass. At fixed $N$, $\|Y\|_\infty\le CN$ and $\|\bar p\|_2\le CN$ by the finite-file estimates. Here, $x_i$ is the parameter of rank $i$.
For the bounded state observables used below at fixed cutoffs, write
\begin{equation}
 \mathcal L f=\sum_i\big(\omega_i\partial_{\phi_i}f+
          \lambda_i(Q_i f-f)\big),\qquad
\tau\E[f\dot Y_j]=-\E[Y_j\mathcal L f],\label{state-work}
\end{equation}
where $Q_i$ averages over the new state sampled at $i$. Let $R_h$ denote rotation for $h$ persistence units with parameters fixed. The observables below have bounded rotational derivative at fixed cutoffs. In time $h$, the probability of a single proposal at $i$ and none elsewhere is $\varepsilon h e^{-N\varepsilon h}$, and that of two or more proposals is $O_N(h^2)$. On acceptance, the remaining rotation leaves the new angle uniform. Since acceptance has probability $\lambda_i/\varepsilon$, conditioning on the joint past gives
\begin{align}
 \frac{\E[f(h)-f(0)\mid\mathcal F_0]}h
 &=\frac{R_h f-f}h+\sum_i\lambda_i(Q_iR_h f-R_h f)+O_{N,f}(h)
 \longrightarrow\mathcal L f .
\end{align}
These quotients are bounded even for parameter cutoffs since rotation fixes the parameters. Stationarity and $\partial_sY_j=\tau\dot Y_j$ give
\begin{align}
 0&=\frac{\E[f(h)Y_j(h)-f(0)Y_j(0)]}h\notag\\
 &=\E\left[Y_j(0)\frac{\E[f(h)-f(0)\mid\mathcal F_0]}h\right]
   +\frac{\tau}h\int_0^h\E[f(h-s)\dot Y_j(0)]\,\dd s
 \longrightarrow \E[Y_j\mathcal L f]+\tau\E[f\dot Y_j].
\end{align}
The last term uses right continuity and domination by $\|f\|_\infty|\dot Y_j(0)|$.

Call rank~$i$ slow if~$x_i\in\mathcal S\coloneqq(0,M^{-1/2}]$. For a bounded weight $L$ of the parameters, let $\rho(L)$ denote the expected sum of its absolute changes per persistence unit. With $\mathbf x^{i,y}$ obtained by replacing $x_i$ by $y$, we have
\begin{equation}
 \E|\mathcal L L|
 \le\sum_i\E\left[\lambda_i\int |L(\mathbf x^{i,y})-L(\mathbf x)|\,q(\dd y)\right]
 =\rho(L).
\end{equation}
Since, conditional on the parameters, the angles are independent and uniformly distributed on $[0,2\pi)$, $\E[L(G_i-\bar G)]=0$. Thus,~\eqref{eq:centered} and~\eqref{state-work} give, summing on cyclic intervals,
\begin{align}
 |\E[L(p_i-p_{i-1})]|&=|\E[L\dot Y_i]|=\tau^{-1}|\E[Y_i\mathcal L L]|
 \le CN\rho(L)/\tau,\notag\\
 |\E[L(p_j-\bar p)]|&\le\frac1N\sum_l\sum_{i\in(l,j]}|\E[L(p_i-p_{i-1})]|
 \le CN^2\rho(L)/\tau .\label{weight}
\end{align}
By~\eqref{eq:freq} and the definition of~$q$, the rate per rank of resampling events at which the old or the new parameter belongs to~$\mathcal S$ is at most
\begin{equation}\label{slow-rate}
 \int_{\mathcal S}\lambda\,\dd\mu+q(\mathcal S)\int\lambda\,\dd\mu
 =2\int_{\mathcal S}\lambda\,\dd\mu
 \le 2\varepsilon\int_{\mathcal S} x^{32}\,\mu(\dd x)\le 2\varepsilon M^{-16}\,.
\end{equation}
If~$L$ depends only on~$x_i$ and vanishes off~$\mathcal S$, then
\begin{align}
 \rho(L)&=\int\mu(\dd x)\,\lambda(x)\int q(\dd y)\,|L(y)-L(x)|\notag\\
 &\le\|L\|_\infty\int\mu(\dd x)\,\lambda(x)\int q(\dd y)
 \big(\one_{\mathcal S}(y)+\one_{\mathcal S}(x)\big)
 \le C\|L\|_\infty M^{-16}\,.
\end{align}

Let~$k$ be the almost surely unique index minimizing~$x_i$, so~$a_k=a_*$. Put~$L_i=\one_{\{i=k,\,x_k\in\mathcal S\}}$. Only the resampling events counted in~\eqref{slow-rate} can change~$(L_i)_i$, and each changes this vector by at most two in~$\ell^1$. Hence,~$\sum_i\rho(L_i)\le 4N\varepsilon M^{-16}$.

For $f_i=L_i\tanh(D\cos\phi_i)$, the sum of absolute changes at any such resampling time is again at most two, including when the same selected rank receives a new angle. The rotation term is bounded in mean using
\begin{equation}
 \int_0^{2\pi}|\partial_\phi\tanh(D\cos\phi)|\,\dd\phi
 =4\tanh D\le4\qquad(D>0).
\end{equation}
Consequently, $\sum_i\E|\mathcal L f_i|\le C\E[x_k\one_{\{x_k\le M^{-1/2}\}}]+CNM^{-16}$ by $\omega(x)\le2x$. Applying~\eqref{state-work} with $\|Y\|_\infty\le CN$ gives
\begin{equation}
 \left|\E\sum_i f_i\dot Y_i\right|\le
 C\frac N\tau\E[x_k\one_{\{x_k\le M^{-1/2}\}}]
       +C N^2 M^{-16}/\tau\le C M^{1/2}.
\end{equation}
For the last bound, $\mu((0,y])\ge c y^{31/16}$ for $0<y\le1$, so
\begin{align}
 \Pb(x_k>y)&=(1-\mu((0,y]))^N\le e^{-cNy^{31/16}},\notag\\
 \E[x_k\one_{\{x_k\le M^{-1/2}\}}]
 &\le\int_0^{M^{-1/2}}e^{-cNy^{31/16}}\,\dd y\le C N^{-16/31}.
\end{align}
Thus, the first term on the right in the bound for $\left|\E\sum_i f_i\dot Y_i\right|$ is $O(N^{15/31}/\tau)=O(M^{1/2})$. The probability of no slow rank is at most $\exp(-cNM^{-31/32})$. On that event, $a_*\le CM^{15/64}$, so its contribution to $\E a_*$ is negligible.

Let $D\to\infty$, using domination by $\sum_i|\dot Y_i|$ at fixed $N$, and write $f_i=L_i\sgn(\cos\phi_i)$ for the limit. Conditional angular integration gives
\begin{align}
 u\E\sum_i f_i(G_i-\bar G)
 &=u(1-1/N)\E\sum_i L_i a_i\,\frac1{2\pi}\int_0^{2\pi}|\cos\phi|\,\dd\phi\notag\\
 &=\frac{2u}\pi(1-1/N)\E a_*+o(1).
\end{align}
Indeed, all terms with two different angular indices vanish. For the pressure contribution, first use $|f_i|\le L_i$. Then~\eqref{weight} applies to the parameter weights $L_i$, giving
\begin{align}
 \left|\E\sum_i f_i(p_i-p_{i-1})\right|
 &\le\E\sum_i L_i(p_i+p_{i-1})\notag\\
 &\le 2\E\bar p+CN^3 M^{-16}/\tau .
\end{align}
Here, $\sum_i L_i\le1$ and $(N^2/\tau)\sum_i\rho(L_i)\le CN^3M^{-16}/\tau=O(M^{-51/10})$. By~\eqref{amplitude-tail},
\begin{align}
 \Pb(a_*>M)&=1-(1-\Pb(a>M))^N\ge1-e^{-cNM^{-\nu}}\ge c',\notag\\
 \E a_*&\le M+CN\int_M^\infty z^{-\nu}\,\dd z\le C'M.
\end{align}
In particular, $\E a_*\asymp M$. Using $\sum_i f_i\dot Y_i$ to estimate the work of the rank of largest amplitude, we obtain
\begin{align}
 \frac{2u}\pi(1-1/N)\E a_*+o(1)
 &=\E\sum_i f_i\dot Y_i+\E\sum_i f_i(p_i-p_{i-1})
 \le CM^{1/2}+2\E p_I,\notag\\
 \E p_I&\ge(u/\pi)\E a_*-C M^{1/2}.\label{slow}
\end{align}

Deterministically partition the ring into intervals of lengths $w$ to $2w$, $w=\floor{M^{7/4}}$. Let $E$ be the union of precisely the partition intervals meeting an interval of radius $w$ about an $a_i>\sqrt w$, and $S=N^{-1}\sum_{i\in E}r_i$. Write $Y_i^\pm$ for the mean of the $w$ next or previous centered positions. We call a rank exceptional if $a_i>\sqrt w$. We will see that almost the entire length lies in $E$, although its expected fraction of ranks tends to zero.

\emph{Estimating the work away from and near exceptional ranks.}
Let $H_i=G_i\one_{\{a_i\le\sqrt w\}}$. The fast parameters $x_i>M^{-1/2}$ satisfy $a_i\le CM^{15/64}<\sqrt w$ for large $M$. Thus, with
\begin{equation}
 A_i'=\one_{\{x_i\le M^{-1/2},\,a_i\le\sqrt w\}},
 \qquad A_i''=\one_{\{\sqrt w<a_i\le M^{9/8}\}},
\end{equation}
we have $H_i=(\one_{\{x_i>M^{-1/2}\}}+A_i')G_i$ and all ranks with $A_i''=1$ are slow. Adding and subtracting $H_i Y_i^+$ gives
\begin{align}
 \pair{G}{Y}&=W_1+W_2+W_3+W_4+W_5,\notag\\
 W_1&=\frac1N\E\sum_iH_i(Y_i-Y_i^+),&
 W_2&=\frac1N\E\sum_i\one_{\{x_i>M^{-1/2}\}}G_iY_i^+,\notag\\
 W_3&=\frac1N\E\sum_iA_i'G_iY_i^+,&
 W_4&=\frac1N\E\sum_iA_i''G_iY_i,\notag\\
 W_5&=\frac1N\E\sum_i\one_{\{a_i>M^{9/8}\}}G_iY_i .\label{work-split}
\end{align}
In $W_1$, we estimate the error of replacing the position by the forward average. For $1\le h\le w$,
\begin{align}
 \sum_i H_i(Y_i-Y_{i+h})
 &=\sum_i H_i\sum_{j=i}^{i+h-1}(\ell-r_j)
 =\sum_j(\ell-r_j)\sum_{i=j-h+1}^j H_i .
\end{align}
Since $\sum_j|\ell-r_j|\le\sum_j(\ell+r_j)=2N\ell$, averaging over $h$ gives
\begin{equation}
 \left|\frac1N\sum_i H_i(Y_i-Y_i^+)\right|\le 2\ell\max_{j,\,h\le w}\left|\sum_{i=j-h+1}^j H_i\right|\,.
\end{equation}
By $\E H_i=0$, $\E H_i^2\le1$ and $|H_i|\le\sqrt w$, Taylor's formula on $[-1,1]$ gives
\begin{equation}
 \E e^{\pm H_i/\sqrt w}\le 1+\frac{e}{2w}\E H_i^2\le e^{C/w}.
\end{equation}
Let $Z$ be the maximum in the preceding bound. By independence for each fixed interval,
\begin{align}
 e^{\E Z/\sqrt w}\le \E e^{Z/\sqrt w}
 &\le\sum_{j=1}^N\sum_{h=1}^w\sum_\pm
      \prod_{i=j-h+1}^j\E e^{\pm H_i/\sqrt w}
 \le 2Nw e^C.
\end{align}
This bounds the expected error by $C\sqrt w\log(2N)$.

For the exceptional ranks, we first discard the largest amplitudes. For $z\ge1$, integration of~\eqref{amplitude-tail} gives
\begin{equation}\label{tail-first}
 \E[a\one_{\{a>z\}}]=z\Pb(a>z)+\int_z^\infty\Pb(a>y)\,\dd y
 \le C z^{1-\nu}.
\end{equation}
Using $\|Y\|_\infty\le CN$ and $N\asymp M^\nu$, we obtain
\begin{align}
 \frac1N\E\sum_i|G_iY_i|\one_{\{a_i>M^{9/8}\}}
 &\le CN\E[a\one_{\{a>M^{9/8}\}}]
 \le CM^{\nu+(9/8)(1-\nu)}=CM^{73/120}.
\end{align}
For $1\le h\le w$, the identities $Y_{i+1}-Y_i=r_i-\ell$ and $r_i>0$ imply $Y_{i-h}-h\ell\le Y_i\le Y_{i+h}+h\ell$. Writing $z_\pm=\max(\pm z,0)$, we have
\begin{equation}
\E[(\cos\phi_i)_+]=\E[(\cos\phi_i)_-]=\frac1{2\pi}\int_0^{2\pi}(\cos\phi)_+\,\dd\phi=\frac1\pi.
\end{equation}
Averaging over $h$ and subtracting these expectations, we obtain
\begin{align}
 G_iY_i
 &\le a_i\big((\cos\phi_i)_+Y_i^+-(\cos\phi_i)_-Y_i^-+w\ell\big)\notag\\
 &=\frac{a_i}\pi(Y_i^+-Y_i^-)+a_i w\ell
    +a_i\sum_{\pm}(\pm1)\big((\cos\phi_i)_\pm-1/\pi\big)Y_i^\pm .
\end{align}
The middle term in the estimate of~$W_4$ contributes at most~$w\ell\E[a\one_{\{a>\sqrt w\}}]\le Cw^{(3-\nu)/2}$ by~\eqref{tail-first}. For the first term, we have
\begin{equation}
 Y_i^+-Y_i^-=\frac1w\sum_{h=1}^w\left(\sum_{j=i-h}^{i+h-1}r_j-2h\ell\right)
 \le\sum_{j=i-w}^{i+w-1}r_j .
\end{equation}
Let~$\mathcal B_i$ be the event that another exceptional rank lies within cyclic distance~$2w$ of~$i$. The intervals~$[i-w,i+w-1]$ with~$A_i''\one_{\mathcal B_i^c}=1$ are disjoint subsets of~$E$, so
\begin{equation}
 \frac1{\pi N}\sum_i A_i''\one_{\mathcal B_i^c}a_i(Y_i^+-Y_i^-)
 \le\frac{a_*}{\pi N}\sum_{j\in E}r_j=\frac{a_*S}\pi\,.
\end{equation}
On~$\mathcal B_i$, we use~$\sum_{j=i-w}^{i+w-1}r_j\le N\ell$. Since~$\mathcal B_i$ is independent of~$a_i$ and~$\Pb(\mathcal B_i)\le4w\Pb(a>\sqrt w)$,~\eqref{amplitude-tail} and~\eqref{tail-first} give
\begin{align}
 \frac1{\pi N}\E\sum_i A_i''\one_{\mathcal B_i}a_i(Y_i^+-Y_i^-)
 &\le\frac{\ell}{\pi}\sum_i\E[a_i\one_{\{a_i>\sqrt w\}}]\Pb(\mathcal B_i)\notag\\
 &\le CNw^{(1-\nu)/2}w\,w^{-\nu/2}\le CM^{-19/40}\,.\label{overlap-work}
\end{align}

\emph{Angular averaging.} For $W_2$, put
\begin{equation}
 T_i=\one_{\{x_i>M^{-1/2}\}}a_i\Re\left(\frac{e^{\mathrm i\phi_i}}{\mathrm i\omega_i-\lambda_i}\right).
\end{equation}
For fixed $M$, this is a bounded test function with bounded rotational derivative. Since the new angle is uniformly distributed, $Q_iT_i=0$. Thus,
\begin{align}
 \mathcal L T_i
 &=(\omega_i\partial_{\phi_i}-\lambda_i)T_i
 =\one_{\{x_i>M^{-1/2}\}}a_i\Re\left(
   \frac{(\mathrm i\omega_i-\lambda_i)e^{\mathrm i\phi_i}}{\mathrm i\omega_i-\lambda_i}\right)
 =\one_{\{x_i>M^{-1/2}\}}G_i .
\end{align}
The $T_i$ are independent and centered and, by angular integration,
\begin{align}
 \E T_i^2
 &=\frac2\pi\int_{M^{-1/2}}^\infty
    \frac{\dd x}{(\omega(x)^2+\lambda(x)^2)(1+x^2)}
 \le C\int_{M^{-1/2}}^\infty\frac{\dd x}{x^2(1+x^2)}
 \le C M^{1/2}.
\end{align}
Applying~\eqref{state-work} and changing the order of summation gives
\begin{align}
 \frac1N\E\sum_i G_i\one_{\{x_i>M^{-1/2}\}}Y_i^+
 &=-\frac{\tau}{Nw}\E\sum_i\sum_{h=1}^w T_i\dot Y_{i+h}\notag\\
 &=-\frac{\tau}N\E\sum_j\dot Y_j\frac1w\sum_{h=1}^w T_{j-h}.
\end{align}
For each $j$, the expectation of the square of the inner mean is $w^{-2}\sum_{h=1}^w\E T_{j-h}^2=\E T_1^2/w$. As $\|\dot Y\|_2\le v\le u$, Cauchy--Schwarz bounds the absolute value by
\begin{equation}
 \tau v\left(\frac{\E[T_1^2]}w\right)^{1/2}\le C\tau vM^{1/4}/\sqrt w\le CM^{7/8}.
\end{equation}

\emph{Slow parameters.} Take $A_i=A_i'$ for $W_3$ and $A_i=A_i''$ for $W_4$. For $g=\cos,(\cos)_+,(\cos)_-$, write $\langle g\rangle$ for angular mean. Put
\begin{equation}
 F_g(\phi)=\int_0^\phi(g(s)-\langle g\rangle)\,\dd s,\qquad
 L_i=A_i a_i/\omega_i\le C A_i a_i^{1+32/15}\le CB,\qquad B=M^{9(\nu-1)/8}.
\end{equation}
Indeed,~$\omega_i\asymp x_i\asymp a_i^{-32/15}$ and~$1+32/15=\nu-1$. Both choices of~$L_i$ depend only on~$x_i$ and vanish off~$\mathcal S$. The integrand defining~$F_g$ is even with zero mean, so~$F_g$ is odd and periodic. Hence,~$\langle F_g\rangle=\langle F_g\cos\rangle=0$. For~$f=L_iF_g(\phi_i)$, we obtain from~\eqref{slow-rate} and the estimate following it
\begin{equation}
 Q_i f=0,\qquad \rho(L_i)\le CBM^{-16},\qquad
 \E|R_i|=\E[\lambda_i|f|]\le CB\int_{\mathcal S}\lambda\,\dd\mu\le C'BM^{-16}\,,
\end{equation}
where~$R_i=-\lambda_i f$ is the resampling term. Since~$\omega_i\partial_{\phi_i}f=A_i a_i(g(\phi_i)-\langle g\rangle)$,~\eqref{state-work} gives
\begin{align}
 \E[A_i a_i(g(\phi_i)-\langle g\rangle)Y_i^\pm]
 &=-\tau\E[L_i F_g(\phi_i)\dot Y_i^\pm]-\E[R_iY_i^\pm].\label{slow-angular}
\end{align}
Writing $\bar G_i^\pm$ for the corresponding means of the drives, the two velocity identities are
\begin{align}
 \dot Y_i^+&=u(\bar G_i^+-\bar G)+(p_i-p_{i+w})/w,\notag\\
 \dot Y_i^-&=u(\bar G_i^--\bar G)+(p_{i-w-1}-p_{i-1})/w .
\end{align}
Upon pairing with $L_iF_g(\phi_i)$, each propulsion term vanishes by conditional angular integration, including rank $i$ in $\bar G$ by $\langle F_g\cos\rangle=0$. For each pressure at a boundary rank $j$, positivity and~\eqref{weight} give
\begin{align}
 |\E[L_i F_g(\phi_i)p_j]|
 &\le C\E[L_i p_j]
  \le C\E[L_i\bar p]+C N^2 B M^{-16}/\tau\,.
\end{align}
Substituting in~\eqref{slow-angular} and using~$|Y_i^\pm|\le CN$ gives
\begin{align}
 \big|\E[A_i a_i(g(\phi_i)-\langle g\rangle)Y_i^\pm]\big|
 &\le C\frac{\tau}w\E[L_i\bar p]+C(N+N^2/w)BM^{-16}\,.
\end{align}
Since $B=M^{141/40}$, the second term is $O(M^{2\nu-7/4+141/40-16})=O(M^{-143/24})$. To sum the first term, put $Z_i=a_i^{\nu-1}\one_{\{a_i\le M^{9/8}\}}$ and $Z=N^{-1}\sum_i Z_i$. By~\eqref{amplitude-tail}, $\E Z_i\le C$ uniformly. For $0\le Z_i\le B$, convexity gives
\begin{align}
 \E e^{Z_i/B}&\le 1+(e-1)\E Z_i/B\le e^{C/B},\notag\\
 \Pb(Z>C_0)&\le e^{-C_0N/B}\prod_i\E e^{Z_i/B}
             \le e^{-N/B}
\end{align}
upon choosing $C_0\ge C+1$. As $N/B\gtrsim M^{73/120}$, Cauchy--Schwarz and the finite-file pressure bound yield
\begin{equation}
 \E[Z\bar p]\le C_0\E\bar p+B\|\bar p\|_2\,\Pb(Z>C_0)^{1/2}
 \le C_0\E p_I+CBN e^{-N/(2B)}=C_0\E p_I+o(1).
\end{equation}
For either choice of~$A_i$, we have~$L_i\le C Z_i$, whence
\begin{align}
 \frac{\tau}{Nw}\sum_i\E[L_i\bar p]
 &\le C\frac{\tau}w\E[Z\bar p]
 \le C\frac{\tau}w\E p_I+C\frac{\tau}w BN e^{-N/(2B)}
 =O(M^{-1/4}\E p_I)+o(1)\,.
\end{align}
We return to~\eqref{work-split}. The maximal sum estimate for~$H_i$, the average of~$T_i$,~\eqref{slow-angular} with~$g=\cos$, and~\eqref{tail-first} give, respectively,
\begin{align}
 |W_1|&\le C\sqrt w\log(2N),& |W_2|&\le CM^{7/8},\notag\\
 |W_3|&\le C(\tau/w)\E p_I+o(1),& |W_5|&\le CM^{73/120}.
\end{align}
For~$W_4$, the split according to~$\mathcal B_i$ in~\eqref{overlap-work} and~\eqref{slow-angular} with~$g=(\cos)_\pm$ give
\begin{align}
 W_4&\le\frac1{\pi N}\E\sum_iA_i''a_i(Y_i^+-Y_i^-)+\frac{w\ell}N\E\sum_iA_i''a_i\notag\\
 &\qquad+\frac1N\sum_{i,\pm}\left|\E\Big[A_i''a_i\big((\cos\phi_i)_\pm-\tfrac1\pi\big)Y_i^\pm\Big]\right|\notag\\
 &\le\frac1\pi\E[a_*S]+CM^{-19/40}+Cw^{(3-\nu)/2}+C\frac\tau w\E p_I+o(1).
\end{align}
Since~$\nu>3$, summing the five estimates and multiplying by~$u$ gives
\begin{align}
 u\pair{G}{Y}
 &\le (u/\pi)\E[a_*S]+C(\tau/w)\E p_I\notag\\
 &\quad+C\big(\sqrt w\log(2N)+M^{73/120}+1+M^{7/8}\big).\label{work-sum}
\end{align}
Let $P=\E p_I$. As $rp(r)\le Cp(r)^{12/13}$, Jensen's inequality,~\eqref{base} and~\eqref{work-sum} give
\begin{align}
 \ell P&=u\pair{G}{Y}+\E[r_Ip_I]\notag\\
 &\le(u/\pi)\E[a_*S]+C\big(M^{-1/4}P+M^{7/8}\log M+P^{12/13}\big)\notag\\
 &\le CM+\tfrac\ell2 P .
\end{align}
Here, $\tau/w=O(M^{-1/4})$, $S\le\ell$, $\E a_*\le CM$ and $CP^{12/13}\le(\ell/4)P+C_\ell$. Thus, $P=O(M)$, reducing the error in the second line to $O(M^{12/13})$. Combining with~\eqref{slow} gives the remaining assertions of~\eqref{length-goal},
\begin{align}
 (u/\pi)\ell\E a_*-CM^{1/2}
 &\le\ell P\le (u/\pi)\E[a_*S]+CM^{12/13}
 \le (u/\pi)\ell\E a_*+CM^{12/13},\notag\\
 \E p_I&=(u/\pi)\E a_*+O(M^{12/13}),\qquad
 \E[a_*(\ell-S)]\le CM^{12/13}.\label{length}
\end{align}
\subsection{Consequences for pressure, clusters and displacement}
Let $\eta=M^{-1/15}$. By~\eqref{amplitude-tail}, for any $z\ge1$ large enough,
$\Pb(a_*<z)\le\exp(-cN z^{-\nu})$. Splitting at $M^{99/100}$ in~\eqref{length} gives
\begin{align}
 \E(\ell-S)
 &\le M^{-99/100}\E[a_*(\ell-S)]+\ell\Pb(a_*<M^{99/100})\notag\\
 &\le C M^{12/13-99/100}+\ell e^{-c M^{\nu/100}}\le C\eta ,
\end{align}
since $99/100-12/13=87/1300>1/15$. For fixed small $\delta>0$, all sufficiently large $M$ depending on $\delta$, and $K\ge1$, we also have
\begin{equation}\label{scale}
 \Pb(r_I>K M^{-1/13})\le
 Cw^{1-\nu/2}+e^{-c\delta^{-\nu}}+\frac C{\delta K}.
\end{equation}
Indeed, any $i\in E$ lies within $3w$ of an exceptional rank. Thus, $\Pb(I\in E)\le(6w+1)\Pb(a>\sqrt w)\le Cw^{1-\nu/2}$. Also, $\Pb(a_*<\delta M)\le e^{-c\delta^{-\nu}}$. On the remaining event, use the identity $N^{-1}\sum_{i\notin E}r_i=\ell-S$ to obtain
\begin{align}
 \Pb(I\notin E,\ a_*\ge\delta M,\ r_I>K M^{-1/13})
 &\le \frac{\E[a_*r_I\one_{\{I\notin E\}}]}{\delta M K M^{-1/13}}\notag\\
 &=\frac{\E[a_*(\ell-S)]}{\delta K M^{12/13}}\le\frac C{\delta K}.
\end{align}
This proves~\eqref{scale}. Let $M\to\infty$ and then choose $\delta$ small and $K$ large. Thus, $M^{1/13}r_I$ is tight. For fixed $K$ and large $M$, $r_I\le K M^{-1/13}$ implies $p_I/M\ge cK^{-13}$ by the formula for $p$. Consequently, $p_I/M$ is bounded away from zero in probability. By~\eqref{length} and Markov's inequality, $p_I/M$ is also bounded in probability. In particular, $p_I/\sqrt M\to\infty$ in probability.

Return to physical time. Write $D_h=Y(h)-Y(0)$, $v_0^2=\|\dot Y\|_2^2=v^2-u^2/N$ and $d_h=\|D_h\|_2\le h v_0$. For $0<s=h/\tau\le1$, denote by $K_i(h)$ the conditional mean of $G_i(2h)-G_i(h)$ given the past through $h$. At the state $(x,\phi)$ of particle $i$ at $h$,~\eqref{prediction-state} gives
\begin{equation}
 K_i(h)=a(x)\Re\left(e^{\mathrm i\phi}
       (e^{s(\mathrm i\omega(x)-\lambda(x))}-1)\right).
\end{equation}
Since $\lambda+\omega\le Cx$, the exponential difference is bounded by $C\min(1,sx)$, using integration of its derivative for the second bound. Thus, by the first choice of $a,\mu$,
\begin{align}
 \E|K_i(h)|^4
 &\le C\int_0^\infty\frac{x^{-15/16}}{1+x^2}\min(1,(sx)^4)\,\dd x\notag\\
 &\le C s^4\left(1+\int_1^{1/s}x^{17/16}\,\dd x\right)
       +C\int_{1/s}^\infty x^{-47/16}\,\dd x
 \le C s^{31/16}.
\end{align}
Both $H=G(h)$ and $H=s^{-31/64}K(h)$ are therefore centered independent arrays with uniformly bounded fourth moments. For the first array, there is no restriction on $h$.

Put $\mathcal V=E(0)\cup E(h)$. The contribution to $\E[H_i^2\one_{\{i\in\mathcal V\}}]$ from $i$ itself being exceptional at either endpoint is at most $(\E H_i^4)^{1/2}(2\Pb(a>\sqrt w))^{1/2}$. Otherwise, some \emph{other} rank within $3w$ is exceptional at an endpoint, independently of $H_i$. By the union bound,
\begin{equation}
 \E[H_i^2\one_{\{i\in\mathcal V\}}]
 \le C(w^{-\nu/4}+w^{1-\nu/2})\le C/w .
\end{equation}
The complement of $\mathcal V$ is a union of intervals of the fixed partition. Since $\nabla(D_h)_i=r_i(h)-r_i(0)$, the expected internal variation per rank is at most
\begin{equation}
 \frac1N\E\sum_{i\notin\mathcal V}|r_i(h)-r_i(0)|
 \le \E[\ell-S(h)]+\E[\ell-S(0)]\le C\eta .
\end{equation}
By Cauchy--Schwarz on $\mathcal V$ and~\eqref{spatial} on its complement, for $1\le m\le w$,
\begin{align}
 |\pair{H}{D_h}|
 &\le\|\one_{\mathcal V}H\|_2d_h+|\pair{\one_{\mathcal V^c}H}{D_h}|
 \le C(d_h/\sqrt w+d_h/\sqrt m+\eta\sqrt m).\label{smallspace}
\end{align}
Fix $b>0$. For $h\le\max(1,b)\tau$, we have $d_h/\eta\le u\max(1,b)\tau/\eta=O_b(M^{47/30})=o(w)$. Hence, for $d_h\ge\eta$, the choice $m=\floor{d_h/\eta}\asymp d_h/\eta$ is admissible. Thus, for either array in its stated range,
\begin{equation}\label{optimized-space}
 |\pair{H}{D_h}|\le C\sqrt{\eta d_h},
\end{equation}
since $d_h/\sqrt{d_h/\eta}=\eta\sqrt{d_h/\eta}=\sqrt{\eta d_h}$, and for $d_h<\eta$ we have $\|H\|_2d_h\le C\sqrt{\eta d_h}$.

\emph{Velocity.}
Put $B(h)=\pair{G(h)}{D_h}/h$. Stationarity on the second half of $[0,2h]$ and conditioning at $h$ on the first half give
\begin{align}
 2hB(2h)&=\pair{G(2h)}{D_h}+\pair{G(h)}{D_h},\notag\\
 2h(B(2h)-B(h))&=\pair{G(2h)-G(h)}{D_h}=\pair{K(h)}{D_h}.
\end{align}
By~\eqref{optimized-space} with $H=s^{-31/64}K(h)$ and $H=G(\tau)$, respectively, and $d_h\le hv_0$,
\begin{align}
 |B(2h)-B(h)|&\le C s^{31/64}\sqrt{\eta hv_0}/h
 =C s^{-1/64}\sqrt{\eta v_0/\tau},\qquad 0<s=h/\tau\le1,\notag\\
 |B(\tau)|&\le C\sqrt{\eta\tau v_0}/\tau=C\sqrt{\eta v_0/\tau}.
\end{align}
For the shortest lag,~\eqref{base} gives $u\pair{G}{\dot Y}=v^2-u^2/N=v_0^2$, so
\begin{align}
 |B(h)-v_0^2/u|
 &\le\frac1h\int_0^h|\pair{G(h)-G(r)}{\dot Y(r)}|\,\dd r\notag\\
 &\le\frac{v_0}h\int_0^h\sqrt{2(1-e^{-(h-r)/\tau})}\,\dd r
 \le v_0\sqrt{2s}.
\end{align}
To balance the two errors when $v_0$ is of order $R^{-1/2}$, we choose $R$ so that $\sqrt{\eta/\tau}\,R^{1/64-1/4}=R^{-1}$. Thus, $R=(\tau/\eta)^{32/49}=M^{752/735}$. Put $h_j=2^{-j}\tau$ for $0\le j\le J_*=\ceil{\log_2 R}$. Since $R\le2^{J_*}<2R$ and $\sqrt{\eta/\tau}=R^{-49/64}$,
\begin{align}
 \frac{v_0^2}u
 &\le |B(\tau)|+\sum_{j=1}^{J_*}|B(h_{j-1})-B(h_j)|+|B(h_{J_*})-v_0^2/u|\notag\\
 &\le C\sqrt{v_0}\,R^{-49/64}\sum_{j=0}^{J_*}2^{j/64}+C v_0R^{-1/2}
 \le C(\sqrt{v_0}\,R^{-3/4}+v_0R^{-1/2}).
\end{align}
Multiplying by $R$ gives $(v_0\sqrt R)^2\le C(\sqrt{v_0\sqrt R}+v_0\sqrt R)$, hence $v_0\sqrt R\le C'$. Thus, $v^2=v_0^2+u^2/N\le C/R$. Since $R=o(N)$,~\eqref{weak-count} applies with $L=R$ and $\epsilon=1/1000$, giving
\begin{equation}
 \frac{\E J}N\le\frac1N+\Pb(p_I=0)
 \le\frac1N+C R^{-999/1000}\le C'M^{-50/49},
\end{equation}
since $(752/735)(999/1000)>50/49$. As the number of particles in clusters of size at most $DM$ is at most $DM J$, it follows that
\begin{equation}
 N/\E J\ge c M^{50/49},\qquad
\Pb(C_I\le DM)\le DM\,\E J/N\to0\quad(0<D<\infty).
\end{equation}

\emph{Displacement.}
Convexity at the terminal point and stationarity give
\begin{equation}
 \pair{\nabla_Y\mathcal U(Y(h))}{D_h}
 \ge\frac1N\E[\mathcal U(Y(h))-\mathcal U(Y(0))]=0 .
\end{equation}
Since $\sum_i(D_h)_i=0$, the chain rule, Fubini's theorem and~\eqref{optimized-space} with $H=G(h)$ yield
\begin{equation}
 \tfrac12(d_h^2)'=u\pair{G(h)}{D_h}-\pair{\grad_Y\mathcal U(Y(h))}{D_h}
 \le C\sqrt{\eta d_h}
\end{equation}
almost everywhere for $0<h\le b\tau$. Thus, for every $\varepsilon>0$,
\begin{equation}
 \frac{\dd}{\dd h}(d_h^2+\varepsilon)^{3/4}
 \le C\eta^{1/2}\frac{d_h^{1/2}}{(d_h^2+\varepsilon)^{1/4}}
 \le C\eta^{1/2}.
\end{equation}
Integrating and letting $\varepsilon\downarrow0$ gives $d_h^{3/2}\le C\eta^{1/2}h$, i.e., $d_h^2\le C\eta^{2/3}h^{4/3}$. Restoring the center of mass produces no cross term, since $D_h$ is centered in rank. Thus,
\begin{align}
 \E|X_I(h)-X_I(0)|^2
 &=d_h^2+u^2\E\left|\int_0^h\bar G(r)\,\dd r\right|^2
 \le C\eta^{2/3}h^{4/3}+u^2 h^2/N .
\end{align}
Taking $h=b\tau$, with $\eta=M^{-1/15}$ and $\tau=M^{3/2}$, gives for every fixed $b>0$
\begin{equation}\label{better}
 \E[Z_M(b)^2]\le C_b\big(M^{-2/45}+M/N\big)\le C'_b M^{-2/45},
 \qquad \E|X_I(b\tau)-X_I(0)|^2\le C'_b M^{2-2/45}.
\end{equation}
Together with the cluster bounds, this proves~\Cref{thm:failure} for every stationary solution. We make no claim of optimality.
\appendix
\section{Time averages of velocity}\label[appendix]{app:time}
We prove~\Cref{ptime}. The main problem is to control the work of propulsion increments over short time intervals. In both cases, we first exploit the scarcity of open bonds in short intervals of ranks.

\subsection{A common estimate}
\begin{lemma}[Work over a short time]\label{common}
Suppose $L\to\infty$, $L\le M$, $Lv^2\le C$ and $0<t\le1$. Let $U=U_t^+$ start at any fixed time. Assume that the $H_i$ are centered, independent over ranks and satisfy $\E H_i^2\le Ct$. Set
\begin{equation}
 \beta=1/1024,\qquad e(t,L)=t^\beta+L^{-\gamma_0/2}\log(2L).
\end{equation}
\begin{enumerate}
\item If $\sup_i\|H_i\|_{L^8}\le C\sqrt K$ for $K\ge1$, then
\begin{equation}
 L|\pair{H}{U}|\le C\big(e(t,L)+(K/\sqrt L)^{1/2}t^{-3/4}\big).
 \label{common-truncated}
\end{equation}
\item Suppose $|H_i|\le C$. Let $A$ be the orthogonal projection onto fields constant on the deterministic blocks of~\Cref{sec:space} at the depth $r$ with $\floor L\,2^{-r}\in[k,2k)$, $k=\floor{L^\beta}$. Then
\begin{equation}
 L|\pair{AH}{U}|\le C\big(e(t,L)+L^{-\beta/4}\big).
 \label{common-bounded}
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Translate the time origin to the start of the average. In the decomposition of~\Cref{sec:space}, we stop at singletons in the first case and at the blocks defining $A$ in the second. By independence and the bound $\|\sqrt L U\|_2\le C$, the means of $\sqrt L H$ on the coarsest blocks of length $\floor L$ contribute at most $C\sqrt t$. At length $j$, put $x=j/L$. Pair the child minus parent mean $f$ of $\sqrt L H$ with the deviation $w'$ of $\sqrt L U$ from the parent mean, using cancellation on each parent.

Let $E$ be the union of parents with an internal open bond at time zero or $t$. For $i$ in a parent $\mathcal B$,
\begin{equation}
 |w'_i|\le\sqrt L\sum_{l,l+1\in\mathcal B}|\nabla U_l|
 \le\frac{\sqrt L}{t\tau}\sum_{l,l+1\in\mathcal B}(r_l(t)+r_l(0)).
\end{equation}
Off $E$, both spacings equal their capped values $\widetilde r_l=\min(r_l,r_c)$. A parent contains at most $Cj$ ranks. Cauchy--Schwarz on each parent gives
\begin{align}
 \|\one_{E^c}w'\|_2^2
 &\le\frac{CLj}{Nt^2\tau^2}\E\sum_{\mathcal B}|\mathcal B|
       \sum_{l,l+1\in\mathcal B}(\widetilde r_l(t)^2+\widetilde r_l(0)^2)
 \le\frac{C'L j^2}{t^2\tau^2}\E[\widetilde r_I^2].
\end{align}
We use the pointwise bound for $|w'_i|$ to estimate $\|w'\|_1$ and orthogonal projection to estimate $\|w'\|_2$. By~\eqref{coarse} and $\tau\ge L^{3/2}$, we obtain
\begin{align}
 \|w'\|_2&\le\sqrt L v,\qquad
 \|w'\|_1\le C j\sqrt L\,\ell/(t\tau)\le C x/t,\notag\\
 \|\one_{E^c}w'\|_2^2&\le
 C (x/t)^2 L^{-2\gamma_0},\qquad
 \Pb(I\in E)\le Cx^{\gamma_0} .\label{parent}
\end{align}
For the last inequality, $I\in E$ requires an open bond within $Cj$ of $I$ at one of the two times. If $Cj>L$, we use the bound one.
Off $E$, pair the variance estimate $\|f\|_2\le C\sqrt{t/x}$ with the two bounds for $\|\one_{E^c}w'\|_2$ in~\eqref{parent}. Their geometric mean gives
\begin{equation}
 |\pair{f}{\one_{E^c}w'}|
 \le C\sqrt{t/x}\min(1,(x/t)L^{-\gamma_0})
 \le C L^{-\gamma_0/2}.
\end{equation}
There are at most $C\log(2L)$ levels.

On $E$, use H\"older's inequality with an even $p\ge8$. By~\eqref{child},
\begin{equation}
 \|f\|_p\le C_p\big(\sqrt{t/x}+\sqrt L B_p j^{-1+1/p}\big),
 \qquad B_p=\sup_i\|H_i\|_{L^p}.
\end{equation}
Applying H\"older's inequality on $E$ with the $L^2$ bound in~\eqref{parent}, or interpolating the $L^1$ and $L^2$ bounds there, gives
\begin{equation}
 \|\one_E w'\|_{p/(p-1)}
 \le C\min\{\Pb(I\in E)^{1/2-1/p},(x/t)^{1-2/p}\}.
\end{equation}
For the variance term, split at $y=t^{1+\gamma_0/4}$. Since $1/2-2/p\ge1/4$ and $1/2-1/p\ge1/4$, the two geometric sums give
\begin{align}
 \sum_x\sqrt{t/x}\,\|\one_Ew'\|_{p/(p-1)}
 &\le C\sum_{x\le y}(x/t)^{1/4}
      +C\sqrt t\sum_{x>y}x^{-1/2+\gamma_0/4}\notag\\
 &\le C\big((y/t)^{1/4}+\sqrt{t/y}\,y^{\gamma_0/4}\big)
 \le C t^{\gamma_0/16}=C t^{1/1024}.
\end{align}
For the other term, we use one of the following two estimates.

\begin{enumerate}
\item Take $p=8$ and use the $L^1$ interpolation on every scale. Since $j^{-7/8}(j/L)^{3/4}=L^{-3/4}j^{-1/8}$ and $\sum_j j^{-1/8}\le C$ on the geometric levels, the contribution through singletons is at most
\begin{equation}\label{terr}
 C\sqrt L K^{1/2}\sum_j j^{-7/8}(x/t)^{3/4}
 \le C (K/\sqrt L)^{1/2}t^{-3/4}.
\end{equation}
\item For bounded increments, the final blocks have lengths between $k$ and $4k$. Use the weak count $\Pb(I\in E)\le C_\epsilon j L^{-1+\epsilon}$ from \S\ref{sec:count}. Taking $p=8192$ and $\epsilon=\beta/4$, the sum is bounded by
\begin{equation}
 C_p\sqrt L\sum_{j\gtrsim k} j^{-1+1/p}
       (jL^{-1+\epsilon})^{1/2-1/p}
 \le C_p L^{1/p+\epsilon/2}k^{-1/2}\le C L^{-\beta/4}.
\end{equation}
Indeed, the powers of $j$ combine to $j^{-1/2}$, which sums to $C k^{-1/2}$, and $1/p+\epsilon/2-\beta/2=\beta/8+\beta/8-\beta/2=-\beta/4$. The large fixed moment imposes no further condition on a bounded drive.
\end{enumerate}
The coarsest means contribute at most $C\sqrt t\le Ct^{1/1024}$ and the sum over all levels off $E$ is bounded by $CL^{-\gamma_0/2}\log(2L)$. Adding the two contributions on $E$ proves both assertions.
\end{proof}

We apply~\eqref{common-truncated} to $H_i=G_i^K(t)-G_i^K(0)$ and its time translates, where $G_i^K=G_i\one_{\{|G_i|\le K\}}$ and $K^{-2}\le Ct$. These differences are centered by stationarity and independent over ranks. Since $\E|G|^4\le C$,
\begin{align}
 \E|G-G^K|^2&\le K^{-2}\E|G|^4,\qquad \E|G^K|^8\le K^4\E|G|^4,\notag\\
 \E H_i^2&\le 3\E|G(t)-G(0)|^2+6\E|G-G^K|^2
 \le C(1-e^{-t}+K^{-2})\le C't,\notag\\
 \|H_i\|_{L^8}&\le 2\|G^K\|_{L^8}\le C\sqrt K .
\end{align}

\subsection{Bounded drives}\label{sec:bounded}
Set $L=\min(M,v^{-2})$, which tends to infinity by the argument following~\eqref{spacetime}. Use $A$ and $\beta=1/1024$ from~\Cref{common}. Splitting $[0,2t]$ at $t$ and translating the second half gives
\begin{align}
 \pair{AG(0)}{U_t^+-U_{2t}^+}
 &=\frac1{2t}\int_0^t\pair{AG(0)}{V(r)-V(t+r)}\,\dd r\notag\\
 &=\tfrac12\pair{A(G(0)-G(-t))}{U_t^+} .\label{tel}
\end{align}
Fix $L^{-\beta}\le s\le1$ and choose $J$ with $t_J=2^{-J}s\in[L^{-2}/2,L^{-2}]$, writing $t_j=2^{-j}s$. Shifting the time difference to the drive and using contraction of $A$,
\begin{align}
 L|\pair{AG}{V-U_{t_J}^+}|
 &\le\frac{Lv}{t_J}\int_0^{t_J}\|G(0)-G(-r)\|_2\,\dd r
 \le C\sqrt{Lt_J}\le C L^{-1/2}.
\end{align}
Use~\eqref{tel} with $t=t_j$ for $1\le j\le J$. The increments on the right are centered, bounded, independent over ranks and of variance $2(1-e^{-t_j})\le2t_j$. By~\eqref{common-bounded},
\begin{align}
 L|\pair{AG}{V-U_s^+}|
 &\le CL^{-1/2}+\frac L2\sum_{j=1}^J|\pair{A(G(0)-G(-t_j))}{U_{t_j}^+}|\notag\\
 &\le C L^{-1/2}+C\sum_{j=1}^J t_j^\beta
   +C J\big(L^{-\gamma_0/2}\log(2L)+L^{-\beta/4}\big)\notag\\
 &\le C(s^{c_1}+L^{-c_1}),\label{bounded-low}
\end{align}
where we may take $c_1=\beta/8$ and $J\le C\log(2L)$. For a bounded field $F$ of zero sum on each finest block, write $F_i=Q_i-Q_{i-1}$ with $Q$ zero at the ends of these blocks. Then $|Q_i|\le4k\sup_l|F_l|$. Summation by parts and the spacing identity give
\begin{align}
 L|\pair{F}{U_s^+}|
 &=\frac{L}{s\tau}|\pair{Q}{r(s)-r(0)}|
 \le\frac{CLk}{s\tau}\|F\|_\infty .\label{block-parts}
\end{align}
For $F=(1-A)G$, we obtain $L|\pair{F}{U_s^+}|\le CL^{-1/2+2\beta}$. In view of~\eqref{bounded-low}, to control the forward work it remains to prove
\begin{equation}\label{fine}
 L|\pair{(1-A)G}{V}|\le C D(s)/\sqrt{\log L}+C L^{-c_1}
\end{equation}
after decreasing $c_1$. We prove this by estimating how often a bond can open close to a rank at which the drive has changed appreciably.

\emph{Open bonds near marked ranks.}
Mark each rank by the same rule on its drive path with probability $O(L^{-1/16})$. Among the open bonds within $4k$ of a mark, select a maximal set of cardinality $K_0$ with mutual distances greater than $10k$. Choose a window of $n=\floor{L^{1-1/64}}$ bonds uniformly and independently, and let $j$ be the number of selected bonds in it. For $j\ge1$, consider the two exterior walks of length $n$ starting at the outermost selected bonds in the window. Between consecutive selected bonds at distance $d$, consider the two inward walks of length $\floor{d/2}$.

For each walk, with $b$ as in~\eqref{soft}, count the dyadic blocks $(m,2m]$ within its length for which $\min_{m<l\le2m} S_l<-b\sqrt m$. Denote the total number of such blocks over all the walks by $F$, taking $F=0$ for $j=0$.

Condition on the window. For a deterministic tuple $\mathbf b=(b_1,\ldots,b_j)$ with the required separation, let $F(\mathbf b)$ count failures in the same walks started at $\mathbf b$, whether or not those bonds are open. When the selected bonds in the window are $\mathbf b$, we have $F=F(\mathbf b)$. Write $A(\mathbf b)$ for the event of a mark within $4k$ of each $b_i$. Then
\begin{equation}
 \one_{\{\mathbf b\ {\rm selected},\ qF\le(j/64)\log L\}}
 \le L^{j/64}\one_{A(\mathbf b)}e^{-qF(\mathbf b)} .
\end{equation}
The paths within~$4k$ of the fixed bonds~$b_i$ generate a $\sigma$-field~$\mathcal G$ containing~$A(\mathbf b)$. The neighborhoods are disjoint, so~$\Pb(A(\mathbf b))\le(CkL^{-1/16})^j$. Revealing these paths fixes at most~$4k+1$ initial steps of each walk. Between~$b_i$ and~$b_{i+1}$, the two walks stop after~$\floor{d_i/2}$ steps each, where~$d_i=b_{i+1}-b_i>10k$. Thus, the unrevealed stretches of all~$2j$ walks are disjoint. Applying~\eqref{soft} with~$\epsilon=\beta$ to the two exterior walks and each interior pair gives
\begin{align}
 \E[e^{-qF(\mathbf b)}\mid\mathcal G]
 &\le\big[Ck(1+n)^{-1/2+\beta}\big]^2
 \prod_{i<j}\big[Ck(1+\floor{d_i/2})^{-1/2+\beta}\big]^2\notag\\
 &\le(Ck)^{2j}n^{-1+2\beta}\prod_{i<j}d_i^{-1+2\beta}\,.
\end{align}
For tuples of length~$l$, there are at most~$n$ choices of~$b_1$. Summing over each distance separately and using~$k\le L^\beta$ gives
\begin{align}
 \E[j\one_{\{qF\le(j/64)\log L\}}]
 &\le\sum_{l\ge1}l\big(CL^{1/64}k^3L^{-1/16}\big)^l
 n^{2\beta}\left(\sum_{d=1}^n d^{-1+2\beta}\right)^{l-1}\notag\\
 &\le\sum_{l\ge1}l\big(C_\beta L^{1/64-1/16+3\beta}n^{2\beta}\big)^l
 \le\sum_{l\ge1}l\big(C_\beta L^{-43/1024}\big)^l
 \le CL^{-1/32}\,,
\end{align}
since~$n\le L$ and~$\beta=1/1024$.

On the complementary event, we estimate $F$ by the velocity error and the variation of the averaged velocity. Write $W_s=V-U_s^+$. For any such walk of length $d'$ starting at an open bond, failure on $(m,2m]$ gives some $l\in(m,2m]$ with $S_l<-b\sqrt m$, for the fixed $b$ in~\eqref{soft}. The oriented velocity sum is at most $uS_l$ by~\eqref{eq:block}. Consequently,
\begin{equation}
 ub\sqrt m\le\sum_{i\le2m}|W_{s,i}|+2m\max_{i\le d'}|U_{s,i}^+|.
\end{equation}
Either the first term is at least $ub\sqrt m/2$, or $\sqrt m\max_{i\le d'}|U_{s,i}^+|\ge ub/4$. We claim that the number of failed blocks in this walk is at most
\begin{equation}
 C\sum_{i\le d'}W_{s,i}^2+C\log(1+C\sqrt{d'}\max_{i\le d'}|U_{s,i}^+|).
\end{equation}
For the first alternative, use Cauchy--Schwarz with weights $i^{-1/2}$ and interchange the sums to obtain
\begin{align}
 \sum_{2m\le d'}\frac1m\left(\sum_{i\le2m}|W_{s,i}|\right)^2
 &\le C\sum_{2m\le d'}m^{-1/2}\sum_{i\le2m}\sqrt i\,W_{s,i}^2\notag\\
 &\le C\sum_{i\le d'}\sqrt i\,W_{s,i}^2
                    \sum_{\substack{m\ge i/2\\m\ {\rm dyadic}}}m^{-1/2}
 \le C'\sum_{i\le d'} W_{s,i}^2 .
\end{align}
The sums over $m$ are dyadic. For the second alternative, writing $U_*=\max_{i\le d'}|U_{s,i}^+|$, only $m\ge c/U_*^2$ can contribute. Counting the dyadic scales up to $d'$ gives at most $C\log(1+C\sqrt{d'}U_*)$, with zero contribution when $U_*=0$.

We use a simultaneous bound in the tripled window to allow the endpoints to depend on the paths. If $|G|\le B_0$, convexity and centering give $\E e^{\lambda G}\le\cosh(\lambda B_0)\le e^{\lambda^2B_0^2/2}$. For each interval $B$, applying Markov's inequality to $\exp(\pm\lambda\sum_B G)$ with $\lambda=a/(B_0^2|B|)$ gives
\begin{equation}
 \Pb\left(\left|\sum_B G\right|>a\right)
 \le 2e^{-\lambda a+|B|\lambda^2B_0^2/2}
 =2e^{-a^2/(2B_0^2|B|)}.
\end{equation}
Taking $a=B_0\sqrt{26|B|\log L}$ and summing over all intervals in the tripled window, we obtain
\begin{equation}
\Pb\left(\exists B:\ \left|\sum_B G\right|>B_0\sqrt{26|B|\log L}\right)\le18n^2L^{-13}.
\end{equation}
On a full stretch $B$ between selected bonds, both end pressures vanish. With $\bar U_B$ the average of $U_s^+$ there,
\begin{equation}
 |\bar U_B|\le\frac{u}{|B|}\left|\sum_B G\right|
       +|B|^{-1/2}\left(\sum_B W_s^2\right)^{1/2},
 \qquad |U_{s,i}^+-\bar U_B|\le\sum_{l,l+1\in B}|\nabla U_{s,l}^+|
\end{equation}
for $i\in B$. For an exterior walk starting at an open bond $i$, let $B_-,B_+$ be the $n$ ranks immediately to its left and right. In the original orientation,~\eqref{eq:block} gives
\begin{equation}
 \sum_{B_-} V=u\sum_{B_-}G+p_{i-n}\ge u\sum_{B_-}G,\qquad
 \sum_{B_+} V=u\sum_{B_+}G-p_{i+n}\le u\sum_{B_+}G .
\end{equation}
For $B=B_-\cup B_+$ and $i'\in B$, this gives the two bounds
\begin{align}
 \frac1n\sum_{B_-}(uG-W_s)-\sum_{B}|\nabla U_s^+|
 \ \le\ U_{s,i'}^+\ \le\
 \frac1n\sum_{B_+}(uG-W_s)+\sum_{B}|\nabla U_s^+| .
\end{align}
Here, variation sums are over internal bonds. Consequently, in either case,
\begin{equation}
 \sqrt{d'}\max|U_s^+|\le
 C\sqrt{\log L}+C\Big(\sum_B W_s^2\Big)^{1/2}
 + C\sqrt n\sum_B|\nabla U_s^+| ,
\end{equation}
where $B$ is the full gap or $B_-\cup B_+$. For a walk $e$ of length $d_e$ with corresponding interval $B_e$, put $\mathcal W_e=\sum_{B_e}W_s^2$ and $\mathcal V_e=\sqrt n\sum_{B_e}|\nabla U_s^+|$. We use $\log(1+x+y+z)\le\log(1+x)+\log(1+y)+\log(1+z)$ for $x,y,z\ge0$, then $\log(1+y)\le1+y^2$ and $\log(1+z)\le z$. For large $L$, this gives
\begin{align}
 \log\Big(1+C\sqrt{d_e}\max_{i\le d_e}|U_{s,i}^+|\Big)
 &\le\log\big(1+C'\sqrt{\log L}\big)+\log\big(1+C'\mathcal W_e^{1/2}\big)+\log(1+C'\mathcal V_e)\notag\\
 &\le C''\big(\log\log L+\mathcal W_e+\mathcal V_e\big).
\end{align}
There are $2j$ walks, two in each of the $j-1$ gaps and two exterior walks. Each rank belongs to at most two intervals $B_e$ coming from its gap and at most two coming from the exterior walks. Summing the bound for the number of failed blocks over the walks, we find on $qF>(j/64)\log L$
\begin{align}
 \frac j{64}\log L<qF
 &\le Cq\sum_e\Big(\sum_{i\le d_e}W_{s,i}^2+\log\Big(1+C\sqrt{d_e}\max_{i\le d_e}|U_{s,i}^+|\Big)\Big)\notag\\
 &\le Cj\log\log L+C\sum_{\rm tripled}W_s^2
         +C\sqrt n\sum_{\rm tripled}|\nabla U_s^+| .
\end{align}
Since $\log\log L=o(\log L)$, we absorb $Cj\log\log L$ into the left side for large $L$. On failure of the simultaneous interval bound, use $j\le n$. The independent window gives $\E j=n\E K_0/N$. Also, $\|W_s\|_2^2\le2D(s)/L$ by~\eqref{work} and $\E|\nabla U_{s,I}^+|\le2\ell/(s\tau)$. Including the previous estimate on $qF\le(j/64)\log L$ gives
\begin{align}
 \frac{L\E K_0}N
 &=\frac L n\E j\notag\\
 &\le\frac{CL}n(L^{-1/32}+nL^{-10})
   +\frac C{\log L}\left(D(s)+\frac{L\sqrt n}{s\tau}\right).
\end{align}
Since $L/n\le C L^{1/64}$ and $L\sqrt n/(s\tau)\le L^{-1/128+\beta}$, we obtain
\begin{equation}\label{rare}
 L\E K_0/N\le C D(s)/\log L+C L^{-c_1}.
\end{equation}

We next apply~\eqref{rare} to the fine part of the work. In persistence units, set $b=L^{-1/8}$, $a=L^{-1-\gamma_0}$ and
\begin{equation}
 H(t)=G(t)-\frac1b\int_0^bG(t+r)\,\dd r,\qquad F(t)=(1-A)H(t).
\end{equation}
We suppress the time argument at zero. Stationarity gives
\begin{align}
 \pair{(1-A)G}{V}
 &=\pair{(1-A)G}{U_b^-}+\pair{F}{U_a^+}+\pair{F}{V-U_a^+},\notag\\
 \pair{F}{V-U_a^+}
 &=\frac1a\int_0^a\pair{F(0)-F(-r)}{V(0)}\,\dd r .
\end{align}
The first term on the right in the first line, multiplied by $L$, is bounded by $CLk/(b\tau)$ by the backward version of~\eqref{block-parts}. For the last term, the covariance identity, Jensen's inequality and the contraction property of $1-A$ give $\|F(0)-F(-r)\|_2\le2\sqrt{2r}$. Thus, after multiplication by $L$, the last term is bounded by $CLv\sqrt a$. The two bounds are, respectively, $O(L^{-3/8+\beta})$ and $O(L^{-\gamma_0/2})$.

On a finest block $[l,r]$, put $Q_{l-1}(t)=0$ and
\begin{equation}
 Q_i(t)=\sum_{j=l}^i H_j(t)-\frac{i-l+1}{r-l+1}\sum_{j=l}^r H_j(t).
\end{equation}
Then $Q_r=0$, $F_i=Q_i-Q_{i-1}$ and $|Q_i|\le Ck$. Each coefficient in the expression for $Q_i$ has magnitude at most one, and the differences $H_j(a)-H_j(0)$ are independent, centered, with second moment at most $8a$. Hence, $\|Q(a)-Q(0)\|_2^2\le Cka$. Writing $\widetilde r=\min(r,r_c)$ and using~\eqref{coarse} after shifting time, we find
\begin{align}
 L\pair{F}{U_a^+}
 &=-\frac{L}{a\tau}\pair{Q(0)}{r(a)-r(0)},\notag\\
 \frac{L}{a\tau}\left|\pair{Q(0)}{\widetilde r(a)-\widetilde r(0)}\right|
 &=\frac{L}{a\tau}\left|\pair{Q(-a)-Q(0)}{\widetilde r(0)}\right|
 \le\frac{CL}{a\tau}\sqrt{ka}\,L^{-\gamma_0}.
\end{align}
The last bound is $O(L^{(\beta-\gamma_0)/2})$ since $\tau\ge L^{3/2}$. Let $E$ now denote the union of finest blocks with an internal open bond at zero or $a$. The primitive $Q$ vanishes at block boundaries. On all other internal bonds, $r(a)-r(0)=\widetilde r(a)-\widetilde r(0)$. Therefore,
\begin{align}
 L\pair{F}{U_a^+}
 &=L\pair{\one_E F}{U_a^+}
   -\frac L{a\tau}\pair{Q}{\widetilde r(a)-\widetilde r(0)}
   +\frac L{a\tau}\pair{\one_E Q}{\widetilde r(a)-\widetilde r(0)} .
\end{align}
By~\eqref{weak-count}, $\Pb(I\in E)\le C_\epsilon k L^{-1+\epsilon}$. The last term is thus bounded by
\begin{equation}
 \frac{CLk}{a\tau}\Pb(I\in E)
 \le C_\epsilon\frac{k^2 L^\epsilon}{a\tau}
 \le C_\epsilon L^{-1/2+\gamma_0+2\beta+\epsilon}.
\end{equation}
All these errors decay by a power of $L$ for $\epsilon=\beta/4$.

Mark the rank $i$ when $|H_i|>L^{-1/32}$. Jensen's inequality and the covariance give
\begin{equation}
 \E H_i^2\le\frac2b\int_0^b(1-e^{-r})\,\dd r\le b,\qquad
 \Pb(i\text{ marked})\le L^{1/16}b=L^{-1/16}.
\end{equation}
Let~$m_B$ count the marks in a finest block~$B$, and~$B(I)$ be the block of the uniformly chosen rank~$I$. By independence in rank, for fixed~$l$ sufficiently large,
\begin{equation}
 \Pb(m_{B(I)}\ge l)\le\binom{4k}l L^{-l/16}
 \le (4kL^{-1/16})^l=O(L^{-10})\,.
\end{equation}
Write~$K_0(0),K_0(a)$ for the counts in~\eqref{rare} using the same marks at both times, i.e., translating the marking rule back by~$a$ at the second time. Each~$B\subset E$ with~$0<m_B<l$ contains an open bond within~$4k$ of a mark, hence within~$10k$ of a selected bond by maximality. As~$k\le |B|\le4k$, disjointness gives
\begin{equation}
 \sum_{\substack{B\subset E\\0<m_B<l}}m_B
 \le\frac lk\sum_{\substack{B\subset E\\0<m_B<l}}|B|
 \le\frac{l(28k+1)}k\big(K_0(0)+K_0(a)\big)\,.
\end{equation}
Indeed, each such block lies within~$14k$ of a selected bond. Separating the unmarked entries gives
\begin{equation}
 \sum_{i\in E}|H_i|^2
 \le L^{-1/16}|E|+C\sum_{B:\,m_B\ge l}|B|
       +Cl\big(K_0(0)+K_0(a)\big)\,.
\end{equation}
Since~$\one_E F=(1-A)(\one_E H)$ and~$\Pb(I\in E)\le C_\epsilon kL^{-1+\epsilon}$, averaging over~$I$ and applying~\eqref{rare} yields
\begin{align}
 L\|\one_E F\|_2^2
 &\le L\|\one_E H\|_2^2\notag\\
 &\le L^{1-1/16}\Pb(I\in E)+CL\Pb(m_{B(I)}\ge l)
     +\frac{ClL}{N}\E[K_0(0)+K_0(a)]\notag\\
 &\le C_\epsilon kL^{\epsilon-1/16}+CL^{-9}
     +C D(s)/\log L+C L^{-c_1}
 \le C D(s)/\log L+C' L^{-c_1}\,,\label{marked-norm}
\end{align}
after decreasing~$c_1$ if necessary.

Write $\bar U=a^{-1}\int_0^a U_s^+(t)\,\dd t$, with the starting time shown explicitly. Since $\one_E F$ is bounded and has zero sum on each block,~\eqref{block-parts} on each shifted interval gives $L|\pair{\one_E F}{\bar U}|\le CLk/(s\tau)$. Further, by Jensen's inequality and stationarity,
\begin{align}
 \|U_a^+-\bar U\|_2^2
 &\le\frac1a\int_0^a\|V(t)-U_s^+(t)\|_2^2\,\dd t\le 2D(s)/L .
\end{align}
Cauchy--Schwarz and~\eqref{marked-norm} now give
\begin{align}
 L|\pair{\one_E F}{U_a^+-\bar U}|
 &\le C\sqrt{D(s)}\left(\sqrt{D(s)/\log L}+L^{-c_1/2}\right)\notag\\
 &\le C D(s)/\sqrt{\log L}+C L^{-c_1}\sqrt{\log L}.
\end{align}
This proves~\eqref{fine} after decreasing the exponent if needed.

Collecting~\eqref{bounded-low}, \eqref{block-parts} and~\eqref{fine}, then using the forward inequality in~\eqref{sign}, we find
\begin{equation}
 0\le D(s)\le Lu\pair{G}{V-U_s^+}
 \le C(s^{c_1}+L^{-c_1})+\frac C{\sqrt{\log L}}D(s).
\end{equation}
For $L$ large, the last coefficient is at most $1/2$. Moving this term to the left and using the resulting estimate once more on the right gives
\begin{equation}\label{abs}
 D(s)+L|\pair{G}{V-U_s^+}|\le C(s^{c_1}+L^{-c_1})
 \qquad (L^{-\beta}\le s\le1).
\end{equation}
If $L=v^{-2}$, then~\eqref{base}, \eqref{abs} and~\eqref{spacetime} give
\begin{align}
 1=Lv^2
 &\le uL|\pair{G}{V-U_s^+}|+uL|\pair{G}{U_s^+}|\notag\\
 &\le C\left(s^{c_1}+L^{-c_1}+\sqrt{L/M}+\frac{L}{sM}\right).
\end{align}
Choose $s>0$ fixed so that $Cs^{c_1}<1/4$, then $L$ large so that $CL^{-c_1}<1/4$ and $s\ge L^{-\beta}$. The remaining terms force $L/M\ge c_s>0$. This holds also if $L=M$, so in either case $Mv^2\le C$. For $s=(d/M)^{1/2000}$ with $1\le d\le M$, we have $s\ge M^{-1/2000}\ge L^{-\beta}$ for large $M$. Thus, by~\eqref{work} and~\eqref{abs},
\begin{equation}
 M\|V-U_s^+\|_2^2\le 2(M/L)D(s)
 \le C(s^{c_1}+L^{-c_1})\le C's^{c_1},
\end{equation}
which proves~\eqref{input} and~\eqref{exc} with $\chi=1$ and the untruncated velocity average.

\subsection{Regression with a fourth moment}\label{sec:marks}

Here, regression gives the velocity estimate but large values of the propulsion can obstruct the velocity approximation at a shrinking mesh. We localize the work identity using moving averages on either side of selected ranks.

Use the variables of~\eqref{res}. Under regression,~\eqref{past-average} and the argument after~\eqref{spacetime} already give $\|w\|_2^2+\E P_I\le C$. For $r<r_c$, the potential formula gives $W(r)\le Crp(r)$ and $r p(r)^{1/13}\le C$. Hence,
\begin{equation}\label{potential-cost}
 \E[W(r_I)/\sqrt M+P_Ir_I]
 \le CM^{-1/2}(\E p_I)^{12/13}\le C M^{-1/26}.
\end{equation}
Fix
\begin{equation}\label{powers}
 n=\ceil{M^{1/3}},\qquad K=M^{7/15}.
\end{equation}
On $[0,2]$, put $H_i=\sup |G_i|$. By regression, $e^tG_i(t)$ is a martingale in its own past, so Doob's inequality gives
\begin{equation}
 \E H_i^4\le (4/3)^4 e^8\E|G_i(2)|^4\le C .
\end{equation}
Write $Z_i^*=H_i\one_{\{H_i>K\}}$. At rational times in $[0,2]$, including the endpoints, form the martingale of conditional expectations of $Z_i^*$ given the past of drive $i$. Let $T_i$ be the infimum of those rational times when it exceeds $n$, with $\inf\emptyset=\infty$. Call a finite $T_i$ a mark. On any finite set of these times, stop at the first exceedance. By conditioning separately on each possible stopping time,
\begin{equation}
 n\,\Pb(\text{an exceedance on the finite set})
 \le\E[Z_i^*\one_{\{\text{an exceedance on the finite set}\}}]
 \le K^{-3}\E H_i^4 .
\end{equation}
Increasing the sets to exhaust the rational times gives independent marks with
\begin{equation}
 q=\Pb(T_i\le2)\le CK^{-3}/n\le C M^{-26/15}.
\end{equation}
Let~$\mathcal F_b^0$ be the joint past through~$b$, $\mathcal F_b=\bigcap_{s>b}\mathcal F_s^0$ and~$\mathcal H_b^i$ the past of drive~$i$. For rational~$r\in[0,2]$, nonanticipation and independence of the drive paths give, respectively,
\begin{equation}
 \E[Z_i^*\mid\mathcal F_r^0]
 =\E\Big[Z_i^*\Bigm|\bigvee_j\mathcal H_r^j\Big]
 =\E[Z_i^*\mid\mathcal H_r^i]\,.
\end{equation}
For~$0\le b<2$, take rational~$b_j\downarrow b$ strictly above~$b$. Then
\begin{equation}
 \{T_i\le b\}=\bigcap_j\ \bigcup_{\substack{r\in\mathbb Q\\0\le r<b_j}}
 \{\E[Z_i^*\mid\mathcal H_r^i]>n\}\in\mathcal F_b\,.
\end{equation}
On~$\{T_i>b\}$, we have~$b_j<T_i$ eventually. Reverse martingale convergence therefore gives
\begin{equation}\label{pre-mark}
 \one_{\{T_i>b\}}\E[Z_i^*\mid\mathcal F_b]
 =\one_{\{T_i>b\}}\lim_{j\to\infty}\E[Z_i^*\mid\mathcal H_{b_j}^i]
 \le n\one_{\{T_i>b\}}\,.
\end{equation}
At~$b=2$, the mark is determined by the past and, by the definition of~$T_i$, we have $Z_i^*=\E[Z_i^*\mid\mathcal H_2^i]\le n$ on~$\{T_i>2\}$. For~$b<c$, take~$b_j\downarrow b$ with~$b<b_j<c$. Regression and right continuity give
\begin{equation}
 \E[G_i(c)\mid\mathcal F_b]
 =\lim_{j\to\infty}\E[G_i(c)\mid\mathcal F_{b_j}^0]
 =\lim_{j\to\infty}e^{b_j-c}G_i(b_j)=e^{b-c}G_i(b)\,.
\end{equation}

Order the marks chronologically, breaking ties by a fixed order of ranks. Accept a mark when its cyclic distance from every previously accepted mark exceeds $5n$. A rejected mark has a different mark within $5n$. Decisions made by each time are measurable in the joint past at that time. All accepted rank intervals $[i-2n,i+2n]$ are disjoint even at the final time. On each such interval, use a consistent lift, and let
\begin{equation}
 l_i=\frac1n\sum_{j=i-2n}^{i-n-1}x_j,\qquad
 h_i=\frac1n\sum_{j=i+n+1}^{i+2n}x_j .
\end{equation}
These functions may be evaluated before acceptance when deriving bounds. Take a smooth nondecreasing function $f$ equal to zero on $(-\infty,1]$ and one on $[2,\infty)$. On the interval of an accepted $i$ at and after acceptance, put
\begin{equation}
 \phi_i(y)=f((y-l_i)/n) f((h_i-y)/n),\qquad
 \chi_j=1-\phi_i(x_j).
\end{equation}
Elsewhere, put $\chi_j=1$. Both extreme ranks have weight one, translating the lift changes no weight, and each jump is downward. Between acceptances, disjointness and Jensen's inequality give
\begin{align}
 \sum_{i\ {\rm accepted}}(|l_i'|^2+|h_i'|^2)
 &\le\frac1n\sum_jw_j^2,\notag\\
 \sum_j|\chi_j'|^2
 &\le\frac C{n^2}\sum_{i\ {\rm accepted}}\sum_{|j-i|\le2n}
   (w_j^2+|l_i'|^2+|h_i'|^2)
 \le\frac{C'}{n^2}\sum_jw_j^2 .\label{chi}
\end{align}
Indeed, the derivative of either factor of $\phi_i(x_j)$ is bounded in absolute value by $\|f'\|_\infty(|w_j|+|l_i'|+|h_i'|)/n$.

If every internal bond is closed, the width in the $x$ coordinates is at most $4nr_c/M<n$ for large $M$. Then $\phi_i$ and its derivatives vanish there. Thus, wherever $\chi_j'\ne0$, or $\chi_{j+1}\ne\chi_j$ at a closed bond, there is an open bond within $4n$ ranks. On closed bonds, the spatial Lipschitz bound for $\phi_i$ gives $M|\chi_{j+1}-\chi_j|\le Cr_c/n$, including the ends where both adjoining exterior weights are one.

Let $E_j$ be the event of an open bond within $4n$ of $j$. Telescoping~\eqref{res} from such an open bond in either direction gives
\begin{align}
 \one_{E_j} P_j
 &\le \frac1M\sum_{|l|\le4n}|w_{j+l}|
 +\frac u{\sqrt M}\max_{b\le4n}\left(\left|\sum_{l=1}^bG_{j+l}\right|
 +\left|\sum_{l=0}^{b-1}G_{j-l}\right|\right),\notag\\
 \|\one_{E_I}P_I\|_{L^2}
 &\le\frac{8n+1}{M}\|w\|_2+\frac{4u\sqrt{4n}}{\sqrt M}
 \le C(n/M+\sqrt{n/M}).\label{near-zero}
\end{align}
We used Doob's inequality in rank before selecting the open bond.

For a starting time $0\le t\le1$ and $0<s\le1$, put
\begin{equation}
 U=\frac1s\int_t^{t+s}w,\qquad Y^\chi=\frac1s\int_t^{t+s}\chi w,\qquad
 B_{t,s}=\frac1s\int_t^{t+s}\E[\chi_I w_I^2]\dd b .
\end{equation}
Multiplying the velocity equation by $\chi_j w_j$ and summing, the pressure term is
\begin{align}
 M\sum_j(P_{j-1}-P_j)\chi_jw_j
 &=M\sum_jP_j(\chi_{j+1}w_{j+1}-\chi_jw_j)\notag\\
 &= M\sum_jP_j\chi_j(w_{j+1}-w_j)
    +M\sum_jP_j(\chi_{j+1}-\chi_j)w_{j+1}.
\end{align}
Since $\partial_t r_j=M(w_{j+1}-w_j)$ and $W'=-p$, this gives
\begin{equation}
 \sum_j\chi_jw_j^2
 =u\sum_j\xi_j^M\chi_j w_j
 -\sum_j\chi_j\partial_t W(r_j)/\sqrt M+
 M\sum_jP_j(\chi_{j+1}-\chi_j)w_{j+1}.
\end{equation}
Multiply by $\zeta(b)=e^{b-t-s}$ for $t\le b\le t+s$ and integrate. To keep track of the sign at the acceptance times, put $e_j=W(r_j)/\sqrt M$. Integration by parts, with $\chi_j'$ the absolutely continuous derivative between acceptances, gives
\begin{align}
 -\int_t^{t+s}\zeta\chi_j e_j'\,\dd b
 &=\zeta(t)\chi_j(t)e_j(t)-\chi_j(t+s)e_j(t+s)\notag\\
 &\quad+\int_t^{t+s}\zeta e_j(\chi_j+\chi_j')\,\dd b
   +\sum_{t<b\le t+s}\zeta(b)e_j(b)\big(\chi_j(b)-\chi_j(b-)\big).
\end{align}
The terminal term and the jump sum are nonpositive. The initial term and the integral containing $\chi_j$ together contribute at most $C(1+s)M^{-1/26}$ in normalized expectation. Since $W(r)=\int_r^{r_c}p(y)\,\dd y\le r_c p(r)$ for $r<r_c$, the other two errors at almost every time are bounded using~\eqref{chi} and~\eqref{near-zero} by
\begin{align}
 \E[e_I|\chi_I'|]
 &\le r_c\|\one_{E_I} P_I\|_{L^2}\|\chi'\|_2\le C/n,\notag\\
 M\E[P_I|\chi_{I+1}-\chi_I|\,|w_{I+1}|]
 &\le (C/n)\|\one_{E_I}P_I\|_{L^2}\|w\|_2\le C/n .
\end{align}
The open bonds give zero in the last expectation. The weight $\chi_j(b)$ and $w_j(b)$ are measurable in $\mathcal F_b$. Regression therefore gives
\begin{align}
 \frac1s\int_t^{t+s}\zeta(b)\pair{\xi^M(b)}{\chi(b)w(b)}\,\dd b
 &=\frac1s\int_t^{t+s}\pair{\xi^M(t+s)}{\chi(b)w(b)}\,\dd b
 =\pair{\xi^M(t+s)}{Y^\chi}.
\end{align}
Finally, $0\le1-\zeta\le s$ and $\|w\|_2^2\le C$, so after division by $s$, removing the multiplier on the left introduces an error of at most $Cs$. This proves
\begin{equation}\label{weighted}
 B_{t,s}\le u\pair{\xi^M(t+s)}{Y^\chi}+ C(s+M^{-1/26}/s+n^{-1}).
\end{equation}

\emph{The terminal drive.}
Let $\mathcal I$ be the final set of accepted centers and $D_i=\int_0^2(|l_i'|+|h_i'|)\,\dd b$. Their rank intervals are disjoint even when evaluated before acceptance. Thus,
\begin{align}
 \sum_{i\in\mathcal I}(h_i(0)-l_i(0))
 &\le\sum_{i\in\mathcal I}(x_{i+2n}(0)-x_{i-2n}(0))\le N\ell/M,\notag\\
 \sum_{i\in\mathcal I}D_i^2&\le4\int_0^2\sum_{i\in\mathcal I}(|l_i'|^2+|h_i'|^2)\,\dd b
 \le\frac4n\int_0^2\sum_j w_j^2\,\dd b\,,
\end{align}
where the sums on the left run over final accepted centers. On any interval after its acceptance,
\begin{align}
 \left|\int\chi_i w_i\right|&\le 8n+C D_i, &
 \left|\int(1-\chi_i)w_i\right|&\le2(h_i(0)-l_i(0))+C D_i .\label{primitive}
\end{align}
Indeed, for $g=1-\phi_i$ or $\phi_i$, use the function
\begin{equation}
 \Psi(x,l,h)=\int_l^x g(y;l,h)\,\dd y,\qquad l\le x\le h ,
\end{equation}
where $l,h$ stand for the two arguments $l_i,h_i$ in the cutoff. The integrand $1-\phi_i$ is supported, within $[l,h]$, in the union of two intervals of length $2n$ at the ends. Its primitive is bounded by $4n$ and the primitive of $\phi_i$ by $h-l$. For either function,
\begin{equation}
 |\partial_l\Psi|\le1+\int_l^h n^{-1} f'((y-l)/n)\,\dd y\le2,\quad
 |\partial_h\Psi|\le\int_l^h n^{-1}f'((h-y)/n)\,\dd y\le1 .
\end{equation}
On a subinterval $[a,b]$ after acceptance, the chain rule gives
\begin{align}
 \int_a^b g(x_i;l_i,h_i)w_i\,\dd v
 &=\Psi(x_i,l_i,h_i)\big|_a^b
  -\int_a^b\big(\partial_l\Psi\,l_i'+\partial_h\Psi\,h_i'\big)\,\dd v .
\end{align}
The last term is bounded by $2D_i$ and at either endpoint $h_i-l_i\le h_i(0)-l_i(0)+D_i$, proving~\eqref{primitive}.

We claim
\begin{equation}\label{transfer}
 \left|\pair{\xi^M(t+s)}{Y^\chi}-
       \pair{\sqrt M G^K(t+s)}{U}\right|\le C M^{-1/30}/s .
\end{equation}
Here, $G^K$ is the uncentered truncation $G\one_{\{|G|\le K\}}$. Writing $c=t+s$ and $R_i=G_i(c)-G_i^K(c)$, split the difference before taking absolute values as
\begin{align}
 \frac{\sqrt M}s\int_t^c
 \E\big[R_I\chi_I(b)w_I(b)-G_I^K(c)(1-\chi_I(b))w_I(b)\big]\,\dd b.\label{transfer-split}
\end{align}
Let~$A_i$ be the event that by time two there is a mark at another rank within~$5n$ of~$i$. A rejection at~$i$ requires such a mark, and~$\chi_i(b)<1$ requires an accepted center within~$2n$ of~$i$ by time~$b$. Thus,
\begin{equation}
 \{T_i\le b,\,i\notin\mathcal I\}\cup
 \big(\{\chi_i(b)<1\}\setminus\{i\in\mathcal I,\,T_i\le b\}\big)\subset A_i .
\end{equation}
For~$i\in\mathcal I$, we integrate over~$[t,c]\cap[T_i,c]$ before taking absolute values, since~$R_i$ and~$G_i^K(c)$ do not depend on~$b$. Using~$0\le\chi_i\le1$ and~$|G_i^K(c)|\le K$ in~\eqref{transfer-split}, we obtain
\begin{align}
 &\left|\pair{\xi^M(c)}{Y^\chi}-\pair{\sqrt M G^K(c)}{U}\right|\notag\\
 &\quad\le\frac{\sqrt M}s\int_t^c
 \Big|\E[\one_{\{T_I>b\}}R_I\chi_I(b)w_I(b)]\Big|\,\dd b\notag\\
 &\qquad+\frac{\sqrt M}s\int_t^c
 \E\big[\one_{A_I}(|R_I|+|G_I^K(c)|)|w_I(b)|\big]\,\dd b\notag\\
 &\qquad+\frac{\sqrt M}{sN}\E\sum_{i\in\mathcal I}|R_i|
 \left|\int_{[t,c]\cap[T_i,c]}\chi_i(b)w_i(b)\,\dd b\right|\notag\\
 &\qquad+\frac{\sqrt M K}{sN}\E\sum_{i\in\mathcal I}
 \left|\int_{[t,c]\cap[T_i,c]}(1-\chi_i(b))w_i(b)\,\dd b\right|.
\end{align}
We estimate the four terms in turn.

\emph{Before the mark.} On $T_i>b$,~\eqref{pre-mark} bounds the conditional expectation of $|R_i|$ by $n$ since $|R_i|\le Z_i^*$. Its unconditional first moment is at most $CK^{-3}$. Thus,
\begin{align}
 \E\left[\one_{\{T_I>b\}}\E[|R_I|\mid\mathcal F_b,I]^2\right]
 &\le n\E|R_I|\le CnK^{-3},\notag\\
 \sqrt M\left|\E[\one_{\{T_I>b\}}R_I\chi_I(b)w_I(b)]\right|
 &\le C\sqrt{MnK^{-3}},
\end{align}
by conditional expectation followed by Cauchy--Schwarz. Averaging over $b$ gives the same bound.

\emph{A different nearby mark.} The decision to accept a neighbor may depend on the drive at~$i$. The event~$A_i$ involves only the other drives. For $F_i=R_i$ or $G_i^K(c)$,
\begin{align}
 \E[\one_{A_i} F_i^2]&=\Pb(A_i)\E F_i^2\le Cnq,\notag\\
 \sqrt M\,\E[\one_{A_I}|F_I w_I(b)|]&\le C\sqrt{Mnq}.
\end{align}

\emph{The tail at an accepted center.} Applying the first estimate of~\eqref{primitive} on~$[t,c]\cap[T_i,c]$, we bound the third term by
\begin{align}
 \frac{C\sqrt M}{sN}\E\sum_{i\in\mathcal I}|R_i|(n+D_i)
 &\le\frac{C\sqrt M}s\left(n\E|R_I|
     +(\E R_I^2)^{1/2}
       \left(\frac1N\E\sum_{i\in\mathcal I}D_i^2\right)^{1/2}\right)\notag\\
 &\le\frac{C\sqrt M}s\big(nK^{-3}+K^{-1}/\sqrt n\big).
\end{align}
We used $\E R_I^2\le CK^{-2}$ and the square sum bound for $D_i$.

\emph{The truncated value at an accepted center.} By the other estimate of~\eqref{primitive} and $\E|\mathcal I|\le Nq$, the contribution from the accepted centers is bounded by
\begin{align}
 \frac{C\sqrt M K}{sN}\E\sum_{i\in\mathcal I}(h_i(0)-l_i(0)+D_i)
 &\le\frac{C\sqrt M K}s\left(\frac\ell M+
   \sqrt{\frac{\E|\mathcal I|}{N}}\left(\frac1N\E\sum_{i\in\mathcal I}D_i^2\right)^{1/2}\right)\notag\\
 &\le\frac{C\sqrt M K}s\left(\frac\ell M+\sqrt{q/n}\right).
\end{align}
For clarity, substituting~\eqref{powers} and $q\le CM^{-26/15}$ gives
\begin{align}
 \sqrt{MnK^{-3}}&\le CM^{-1/30},\qquad
 \sqrt{Mnq}\le CM^{-1/5},\notag\\
 \sqrt M(nK^{-3}+K^{-1}/\sqrt n)&\le C(M^{-17/30}+M^{-2/15}),\notag\\
 \sqrt M K(\ell/M+\sqrt{q/n})&\le C(M^{-1/30}+M^{-1/15}).
\end{align}
Since $s\le1$, this proves~\eqref{transfer}. Finally, $\chi_i(b)<1$ requires a mark within $2n$ by time two. Thus, $\Pb(\chi_I(b)<1)\le(4n+1)q$ and
\begin{equation}
 \|U-Y^\chi\|_1\le\frac1s\int_t^{t+s}\Pb(\chi_I(b)<1)^{1/2}\|w(b)\|_2\,\dd b
 \le C\sqrt{nq}.
\end{equation}

\emph{Closing the estimate.}
Take $M^{-1/1000}\le s\le1$ and $Z=\Pi_K(U)$ as in~\eqref{clip-average}. We separate truncation of the drive from projection of the velocity,
\begin{align}
 &\pair{\sqrt M G^K(t+s)}{U}-\pair{\xi^M(t)}{Z}\notag\\
 &\quad=\pair{\sqrt M(G^K(t+s)-G^K(t))}{U}
       +\pair{\sqrt M G^K(t)}{U-Z}
       +\pair{\sqrt M(G^K(t)-G(t))}{Z}.\label{clip-three}
\end{align}
The first difference is centered by stationarity. For it, use~\eqref{common-truncated} with $L=M$, since $K^{-2}\le s$ and $U=\sqrt M U_s^+(t)$. For the second term, use~\eqref{clip} with $a=C/K$, $b=C/s$ by~\eqref{clip-average}. For the mean and the last term, respectively, we have
\begin{align}
 \sqrt M|\E G^K|\,\|U-Z\|_1&\le C\sqrt M K^{-3}K^{-1},\notag\\
 \sqrt M\left|\pair{G^K(t)-G(t)}{Z}\right|
 &\le\sqrt M K\E[|G|\one_{\{|G|>K\}}]\le C\sqrt M K^{-2}.
\end{align}
Indeed, $|\E G^K|\le\E[|G|\one_{\{|G|>K\}}]\le K^{-3}\E G^4$. Since $(K/\sqrt M)^{1/2}=M^{-1/60}$, summing in~\eqref{clip-three} gives
\begin{align}
 \left|\pair{\sqrt M G^K(t+s)}{U}-\pair{\xi^M(t)}{Z}\right|
 &\le C\big(s^{1/1024}+M^{-1/128}\log(2M)+ M^{-1/60}s^{-3/4}\notag\\
 &\hspace{30mm}+K^{-1/4}s^{-1/2}+\sqrt M K^{-2}\big)
 \le C s^c .\label{trclose}
\end{align}
For the last inequality, we used $M^{-a}s^{-b}\le s^{1000a-b}$ in this range of $s$, absorbing the logarithm by a smaller positive power. In particular, $M^{-1/30}/s$ from~\eqref{transfer} is also $O(s^c)$.

By~\eqref{weighted},~\eqref{transfer} and~\eqref{trclose}, followed by the initial-time inequality~\eqref{tag-upper} and~\eqref{potential-cost},
\begin{align}
 B_{t,s}
 &\le u\pair{\sqrt M G^K(t+s)}{U}+C(s+M^{-1/30}/s+n^{-1})\notag\\
 &\le u\pair{\xi^M(t)}{Z}+Cs^c
 \le\pair{w(t)}{Z}+\E[P_Ir_I]/s+Cs^c
 \le\pair{w(t)}{Z}+C's^c .
\end{align}
To restore the initial weight, we estimate the error by
\begin{equation}
 |\pair{(1-\chi(t))w(t)}{Z}|
 \le K\|w\|_2\Pb(\chi_I(t)<1)^{1/2}\le CK\sqrt{nq}\le C M^{-7/30}.
\end{equation}
Moreover, $y\mapsto\Pi_K(y)^2$ is $2K$-Lipschitz. By the bound on $\|U-Y^\chi\|_1$, Jensen's inequality and $0\le\chi\le1$,
\begin{align}
 \E[\chi_I(t)Z_I^2]
 &\le\|\Pi_K(Y^\chi)\|_2^2+2K\|U-Y^\chi\|_1\notag\\
 &\le\frac1s\int_t^{t+s}\E[\chi_I(b)^2w_I(b)^2]\,\dd b+CK\sqrt{nq}
 \le B_{t,s}+Cs^c .
\end{align}
Writing $B_{t,0}=\E[\chi_I(t)w_I(t)^2]$, expansion of the square gives
\begin{align}
 \E[\chi_I(t)|w_I(t)-Z_I|^2]
 &=B_{t,0}-2\pair{\chi(t)w(t)}{Z}+\E[\chi_I(t)Z_I^2]\notag\\
 &\le B_{t,0}-2B_{t,s}+B_{t,s}+Cs^c .
\end{align}
The marks on $[0,2]$ need not be stationary. Since $0\le B_{t,0}\le C$, averaging the preceding bound over the independent uniform starting time gives
\begin{align}
 \int_0^1\E[\chi_I(t)|w_I(t)-Z_I|^2]\,\dd t
 &\le Cs^c+\int_0^1(B_{t,0}-B_{t,s})\,\dd t\notag\\
 &= Cs^c+\frac1s\int_0^s\left(\int_0^r B_{t,0}\,\dd t
                   -\int_1^{1+r}B_{t,0}\,\dd t\right)\dd r
 \le C'(s^c+s).
\end{align}
This proves~\eqref{input}, since $s=(d/M)^{1/2000}\ge M^{-1/2000}$. For~\eqref{exc}, if $\chi_i<1$ somewhere in $Q$, a mark must occur in its $2n$ enlargement. Using $h=\ceil{M(d/M)^{3/5}}$ and $d/M\ge M^{-1}$, the probability is at most
\begin{align}
 C(h+n)q
 &\le C\big(M^{-11/15}(d/M)^{3/5}+M^{-7/5}\big)\notag\\
 &\le C\big((d/M)^{11/15+3/5}+(d/M)^{7/5}\big)\le C'(d/M)^{4/3}.
\end{align}
The uniform placement of the interval in~\Cref{ptime} permits the deterministic tie rule.

\subsection{The common time estimate at fixed mesh}\label{sec:fixed}
Under regression, take $L=M$ and $K=\delta\sqrt M$ with $0<\delta<1$. At fixed $s>0$, we have $K^{-2}\le s$ eventually. The omitted centered tails at the two times contribute $o_M(1)$ by~\eqref{centered-tail}, since $\|U\|_2\le C$. Hence,~\eqref{common-truncated} gives
\begin{align}
 \limsup_M|\pair{\xi^M(t+s)-\xi^M(t)}U|
 &\le C\big(s^{1/1024}+\delta^{1/2}s^{-3/4}\big)
 \xrightarrow{\delta\downarrow0} C s^{1/1024}.
\end{align}
Multiplying~\eqref{past-average} by $M$ yields $u\pair{\xi^M(t+s)}U=c_s\|w\|_2^2$. Thus,
\begin{align}
 \left|\|w\|_2^2-u\pair{\xi^M(t)}U\right|
 &\le \frac{\|w\|_2^2}s\int_0^s(1-e^{-r})\,\dd r
   +u|\pair{\xi^M(t+s)-\xi^M(t)}U|\notag\\
 &\le Cs/2+Cs^{1/1024}+o_M(1).
\end{align}
For bounded drives, the left side is $Mu|\pair{G}{V-U_s^+}|$ by~\eqref{base}, at most $C(s^{c_1}+L^{-c_1})$ by~\eqref{abs} and $M/L\le C$. In both cases,~\eqref{sign} gives
\begin{equation}
 0\le (M/L)D(s)\le \|w\|_2^2-u\pair{\xi^M(t)}U\le Cs^c+o_M(1)
\end{equation}
at fixed $s$, with $L=M$ in the regression case.
For $0\le b\le s$, stationarity and~\eqref{work} give
\begin{align}
 \|w(b)-w(0)\|_2^2
 &\le \frac2s\int_0^s\big(\|w(b)-w(a)\|_2^2+\|w(a)-w(0)\|_2^2\big)\dd a\notag\\
 &\le\frac6s\int_0^s\|w(a)-w(0)\|_2^2\dd a=12(M/L)D(s).
\end{align}
Indeed, the first integral on the right splits at $b$ into integrals over lags in $[0,b]$ and $[0,s-b]$. The order of limits is important. The estimate at a fixed mesh does not supply~\eqref{input} at a mesh shrinking with $M$.
This concludes the proof of~\Cref{ptime}.
\section{Pressure comparison at the contact distance}\label[appendix]{sec:compare}
We prove~\Cref{contact}. Positions and pressures are in physical units, time in persistence units. We work on the event~$E$ of~\Cref{contact}, including the sign restrictions for the assertion under consideration. All restrictions are imposed before drawing the independent observation time~$t$. Constants may depend on them. The letter~$A$ in the exterior motion estimate denotes the prescribed slope in~\eqref{envelope}. The potential parameters in~\eqref{eq:model} remain fixed.

We begin with an estimate on the positions of the two exterior particles. It permits us to keep an open bond fixed on short time intervals. We then bound the pressure excess on successively shorter rank intervals, down to the individual bonds of the word.

The linear tilt in~\eqref{reference} changes the comparison pressure by order~$M^{-1/2}$ per bond. To distinguish opening from contact, we therefore need the averaged excess at the last step to be~$o(M^{-1/2})$, as in~\eqref{final-excess}. This is why in the first stage of the outward comparison we stop at~$K_0=\ceil{M^{.55}}$, while the boundary term is still~$O(K_0^{-1})=o(M^{-1/2})$.

\subsection{Exterior positions}
Apply~\Cref{prefix-lemma} in the outward orientation on either side with $D=0$ and $\beta_i=\min(r_c,Ci^{-1/40})$. The exterior grid barrier~\eqref{grid-barrier} holds with a possibly smaller $c$ throughout $[0,T]$. Since $p(r)\le C' r^{-13}$ and $13/40<1/2-\epsilon$, increasing the constant in $\beta_b$ ensures
\begin{equation}
 p(\beta_b)\le C'C^{-13}b^{13/40}\le(c/2)b^{1/2-\epsilon}
\end{equation}
whenever $\beta_b<r_c$. Otherwise, $p(\beta_b)=0$. Hence, by~\eqref{envder} at an active $b<d$,
\begin{align}
 F_0'&\ge c\tau b^{-1/2}(b/M)^{\theta/2}
          -C\tau\sum_{\rm window}|G_i-\widehat G_i|\notag\\
 &\ge AM-C\tau\sum_{\rm window}|G_i-\widehat G_i| ,
\end{align}
after decreasing $\delta$ so that $c\delta^{-(1-\theta)/2}\ge A$. The integral of the last error over $[0,T]$ is $o_{\Pb}(1)$ by~\eqref{grid-error}.

On $E$, all bonds inside the group are closed at time zero. By~\eqref{coarse},
\begin{equation}
 \E\big[\one_E (Y_d(0)-Y_1(0))\big]
 \le\E\sum_{\rm window}\min(r_i(0),r_c)\le C M^{1-1/64}\,.
\end{equation}
Every prefix mean is at least $Y_1$ and $U\le Y_d$. Thus, on $E$, since $d\le M$,
\begin{align}
 E_b&\le\sum_{i<b}\beta_i\le C b^{1-1/40},\notag\\
 F_0(0)&\ge Y_1(0)-\max_{b\le d} E_b
 \ge U(0)-(Y_d-Y_1)(0)-Cd^{1-1/40}
 \ge U(0)-O_{\Pb}(M^{1-1/64})\,.
\end{align}
By~\eqref{last-active} with $a=0$, we obtain uniformly for $0\le s\le T$,
\begin{align}
 Y_1(s)&\ge F_0(s)\ge\inf_{0\le v\le s}\{U(v)+AM(s-v)\}
             -O_{\Pb}(M^{1-1/64})-o_{\Pb}(1).
\end{align}
Here, $1/64>.014$ and $h_0=M^{-.014}$. This proves~\eqref{envelope} since $Y_1\le U$.

For either group~$\mathcal J$ of~$d$ ranks, the identity~$\partial_s X_i=Mw_i$ gives
\begin{align}
 \frac1M\E\left[\one_E\int_0^T |U'(s)|\,\dd s\right]
 &\le\frac1d\int_0^T\E\left[\one_E\sum_{i\in\mathcal J}|w_i(s)|\right]\dd s\notag\\
 &\le\frac1d\int_0^T\E\sum_{\rm window}|w_i(s)|\,\dd s\le C_\delta T\,.
\end{align}
Let $a_M,b_M$ be the extreme bonds of the word and $z$ their common limit in rescaled rank. On $E$, choose a rational interval $I$ about $z$ inside the exterior groups, with no other atom of $\mu_0$ and neither endpoint an atom. For large $M$, both extreme bonds lie in $I$. By~\eqref{exterior-zero}, at time zero on the retained event
\begin{equation}\label{initial-jump}
 0\le\mu_0^M(I)-\frac1M\sum_{j=a_M}^{b_M}r_j(0)
 \le\frac1M\sum_{\rm window}\min(r_j(0),r_c)=O_{\Pb}(M^{-1/64}).
\end{equation}
The term $\mu_0^M(I)$ converges to $\mu_0(\{z\})$ simultaneously for all such intervals. In each outward orientation,~\eqref{envelope} now gives
\begin{equation}\label{outer-motion}
 \sup_{0\le s\le T}|Y_1(s)-Y_1(0)|
 \le |Y_1(0)-U(0)|+\int_0^T|U'(s)|\,\dd s+o_{\Pb}(Mh_0)=o_{\Pb}(M).
\end{equation}
In a common lift, the two exterior positions are~$X_{-k}$ and~$X_1$. By~\eqref{initial-jump} and~\eqref{outer-motion}, on~$E$,
\begin{align}
 &\sup_{0\le s\le T}\left|\frac{X_1(s)-X_{-k}(s)}M-\mu_0(\{z\})\right|\notag\\
 &\qquad\le \left|\frac1M\sum_{i=-k}^0r_i(0)-\mu_0(\{z\})\right|
 +\sum_{j\in\{-k,1\}}\frac{\sup_{0\le s\le T}|X_j(s)-X_j(0)|}M
 =o_{\Pb}(1)\,.
\end{align}
Together with~\eqref{outer-motion}, this proves~\eqref{separation} and completes part~(1). Choose $c,C$ with $2c\le\mu_0(\{z\})\le C/2$ on the restrictions. We use the event
\begin{equation}\label{separation-event}
 E_M=E\cap\big\{cM\le X_1(s)-X_{-k}(s)\le CM\ \text{for all }0\le s\le T\big\},
 \qquad \Pb(E\setminus E_M)=o(1)\,.
\end{equation}
On~$E_M$, at each~$s$ a maximizing bond~$i_*$ satisfies
\begin{equation}
 r_{i_*}(s)\ge\frac1{k+1}\sum_{i=-k}^0r_i(s)
 =\frac{X_1(s)-X_{-k}(s)}{k+1}\ge\frac{cM}{k+1}>r_c\,.
\end{equation}
Thus,~$p_{i_*}=0$. Telescoping~$p_j-p_{j-1}=uG_j-V_j$ from~$i_*$ in either direction gives
\begin{equation}
 \max_{-k\le i\le0}p_i
 =\max_{-k\le i\le0}|p_i-p_{i_*}|
 \le\sum_{j=-k+1}^0|p_j-p_{j-1}|
 \le\sum_{j=-k+1}^0(u|G_j|+|V_j|)\,.
\end{equation}
By~\eqref{word-weight} applied to~$|G_j(s)|$ on the word and Cauchy--Schwarz on the window,
\begin{align}
 \frac1T\E\left[\one_{E_M}\int_0^T\sum_{i=-k}^0p_i(s)\,\dd s\right]
 &\le C_k\left(u\E|G|+\sup_{0\le s\le T}
 \left(\E\sum_{\rm window}V_j(s)^2\right)^{1/2}\right)\notag\\
 &\le C_k(1+\sqrt M\,v)\le C'_k\,.\label{wordp}
\end{align}

We partition a deterministic interval of length comparable to~$T$ into pieces~$I=[a,a+b]$ with~$M^{-.55}\le b\le2M^{-.55}$. On each piece, we fix the bond maximizing~$r_i(a)$, resolving ties by rank. If it closes during~$I$, one endpoint must move at least~$(cM/(k+1)-r_c)/2\ge c_k M$ on~$E_M$. Thus,
\begin{align}
 c_k^2M^2\Pb(E_M\cap\{\text{closure on }I\})
 &\le\E\max_{j\ {\rm in\ window}}\ \sup_{a\le s\le a+b}|X_j(s)-X_j(a)|^2\notag\\
 &\le\tau^2 b\int_a^{a+b}\E\sum_{\rm window} V_j(s)^2\,\dd s
 \le C\tau^2 b^2\,.\label{piece-closure}
\end{align}
Since~$\tau^2=M^3$, the expected fraction discarded is bounded by
\begin{equation}
 \frac1T\sum_I |I|\,\Pb(E_M\cap\{\text{closure on }I\})
 \le\frac{C_k}T\sum_I |I|\,M|I|^2\le C'_k M^{-.10}\,.
\end{equation}

\subsection{Two comparison pressures}
Number the word bonds from $-k$ through $0$, with positive indices in the right exterior. Pin the primitive $S$ of the oriented drives at zero, $S_i-S_{i-1}=G_i$. In particular, $P_i$ below denotes a comparison pressure in physical units, distinct from~\eqref{res}. Define
\begin{align}
 P_{\rm off}(t)&=\max_{-k\le i\le0}(-u\widehat S_i(t))_+,\notag\\
 P_i(t)&=u\widehat S_i(t)+P_{\rm off}(t)\notag\\
 &\quad+
 \begin{cases}
 -v_* i_+/\sqrt M &\text{for an outward right velocity above }2v_*>0,\\
 -w_*(i+k)/\sqrt M &\text{for an inward right velocity }w_*<0 .
 \end{cases}\label{reference}
\end{align}
The primitive is pinned at bond~$0$. For inward motion, we further restrict the event~$E_M$ of~\eqref{separation-event} before averaging in time. Put
\begin{align}
 E_M^{\rm in}=E_M\cap\big\{&p_{-k}(s)=0,\quad \widehat S_i(s)-\widehat S_{-k}(s)\ge0\notag\\
 &\text{for all }-k<i\le0\text{ and }T/4\le s\le T\big\}.\label{inward-event}
\end{align}
By~\eqref{separation-event} and the hypotheses of~\Cref{contact}(3),
\begin{equation}
 \Pb(E\setminus E_M^{\rm in})
 =\Pb(E\setminus E_M)+\Pb(E_M\setminus E_M^{\rm in})=o(1).
\end{equation}
We use the inward comparison only on $E_M^{\rm in}$ and for $T/4\le s\le T$. There $\widehat S_{-k}\le\widehat S_0=0$ and $\widehat S_{-k}$ is the minimum on the word, whence
\begin{equation}
 P_{\rm off}=-u\widehat S_{-k},\qquad
 P_i=u(\widehat S_i-\widehat S_{-k})-w_*(i+k)/\sqrt M .
\end{equation}
In the outward case, the offset $P_{\rm off}$ vanishes whenever the grid word equals its initial bridge. In either case, $|P_{\rm off}(t)-P_{\rm off}(a)|\le C_k B(a,h)$ on a block $[a,a+h]$, by the Lipschitz property of a finite maximum and summation over the word.

Both comparison pressures are nonnegative on the word. For $1\le i\le d$, the grid barrier~\eqref{grid-barrier} gives, after reducing $c$, $u\widehat S_i\ge c\sqrt i(i^{-\epsilon}+(i/M)^{\theta/2})$. The only negative tilt on these ranks is $-v_* i/\sqrt M$, which consumes at most half the second summand when $v_*\delta^{(1-\theta)/2}\le c/2$. The tilt has zero second difference in the inward case. In the outward case, its second difference equals $-v_*/\sqrt M$ at zero and is zero elsewhere. The rank-independent offset has zero second difference throughout.

Let $g$ invert $p$ on $(0,r_c]$, with $g(0)=r_c$. Indeed, for $0<r<r_c$,
\begin{equation}
 p(r)=6A\sigma^6 r^{-13}(2\sigma^6-r^6),\qquad
 -p'(r)=6A\sigma^6r^{-14}(26\sigma^6-7r^6).
\end{equation}
Thus, $-p'(r)\asymp r^{-14}$ on $(0,r_c)$ and $1+p(r)\asymp r^{-13}$ there. Inverting, with $g'(0+)=1/p'(r_c-)$ at zero pressure, gives
\begin{equation}
 g(p)\asymp(1+p)^{-1/13},\qquad
 -g'(p)=\frac1{-p'(g(p))}\asymp(1+p)^{-14/13}.
 \label{inverse-pressure}
\end{equation}
For the pressure estimates, write $\zeta=7/13$, $z_i=1+i_+$, and put
\begin{equation}\label{excess-and-deficit}
 Q_i=(p_i-P_i)_+,\qquad D_i=(g(P_i)-r_i)_+,\qquad
 \mathcal D_K=K^{-2}\sum_{L<i\le K}Q_i.
\end{equation}
Here, $D_i$ is the spacing deficit and $L$ the left boundary index. Only the pressure excess is iterated. We shall bound the initial spacing deficit in terms of the pressure excess at the start of each time block.

\subsection{A time block}
Take integers $4\le K\le d$ and $K/2\le J\le K$ and $h=M^{.19}K^{50/39}/\tau$. Set $L=0$ on the large outward scales. Otherwise, $L\in[-k,-1]$ is an open bond throughout the block $[a,a+h]$. With $B=B(a,h)$, set
\begin{equation}
 f_i(t)=P_i(t)-P_i(a),\qquad P_i^*=P_i(a)+C_k(B+M^{-10})\sqrt K,\qquad L\le i\le J .
\end{equation}
By the grid barrier and the normalized maximum of~\Cref{sec:osc},
$cM^{-\epsilon}\sqrt{z_i}\le1+P_i(t)\le CM^\epsilon\sqrt{z_i}$.
The tilt in~\eqref{reference} is constant in time, so $|f_i|\le u|\widehat S_i(t)-\widehat S_i(a)|+|P_{\rm off}(t)-P_{\rm off}(a)|\le C_k'B\sqrt{z_i}$. Taking $C_k\ge4\sqrt2 C_k'$ and using $z_i\le2K$ and $B\le1$ gives
\begin{equation}\label{refbounds}
 |f_i|\le P_i^*/4,\qquad
 c M^{-\epsilon}\sqrt{z_i}\le1+P_i^*\le C M^\epsilon\sqrt K .
\end{equation}

Prescribe the auxiliary boundary pressures $P_i^*+f_i(t)=P_i(t)+C_k(B+M^{-10})\sqrt K$ at $i=L,J$. In the interior, take initial spacings $\widetilde r_i(a)=g(P_i^*)$ and solve
\begin{equation}
 \partial_t\widetilde y_i=\tau\Delta(q-f)_i,\qquad
 \widetilde y_i=g(P_i^*)-\widetilde r_i,\qquad
 q_i=p(\widetilde r_i)-P_i^* .
\end{equation}
At the boundaries, $q=f$, so $q-f$ has zero Dirichlet data. Write $\mathsf L=-\Delta$ with those data, $p^{\rm int}$ for the interior pressure vector and $H=P^*+f$ on the interior. Then $\partial_t\widetilde r=\tau \mathsf L(p^{\rm int}-H)$. This equation is locally Lipschitz for positive spacings on each grid interval. Since $W'=-p$,
\begin{align}
 \frac1\tau\frac{\dd}{\dd t}\sum_{L<i<J}W(\widetilde r_i)
 &=-(p^{\rm int}-H/2)^{\mathsf T}\mathsf L(p^{\rm int}-H/2)+\tfrac14 H^{\mathsf T}\mathsf L H
 \le \tfrac14 H^{\mathsf T}\mathsf L H .
\end{align}
The right side is bounded at fixed grid and size. Thus, no spacing reaches zero, the pressures and then the derivatives remain bounded, and the solution continues across the block.

To measure departures from the reference profile, pair the equation with $\mathsf L^{-1}\widetilde y$ to get
\begin{equation}
 \frac1{2\tau}\frac{\dd}{\dd t}\big(\widetilde y^{\mathsf T}\mathsf L^{-1}\widetilde y\big)
 =-\sum_{L<i<J}\widetilde y_i q_i+\sum_{L<i<J}\widetilde y_i f_i .
\end{equation}
Write a bar for the average over $[a,a+h]$ and sum on the interior. As $\widetilde y(a)=0$, integration gives
\begin{equation}
 0\le\sum_i\av{\widetilde y_i q_i}\le\sum_i\av{\widetilde y_i f_i}.
\end{equation}
Here, $\widetilde y_iq_i\ge0$ by monotonicity. If $|q_i|>2|f_i|$, then $|\widetilde y_i f_i|\le\widetilde y_i q_i/2$. Otherwise, $P_i^*+q_i\ge P_i^*/2>0$ by~\eqref{refbounds}, so~\eqref{inverse-pressure} yields
\begin{align}
 |\widetilde y_i f_i|
 &=|g(P_i^*)-g(P_i^*+q_i)|\,|f_i|
 \le C(1+P_i^*)^{-14/13}|f_i|^2
 \le C M^{2\epsilon}B^2 z_i^{1-\zeta}.
\end{align}
Consequently,
\begin{equation}
 \tfrac12\sum_i\av{\widetilde y_i q_i}
 \le C M^{2\epsilon}B^2\sum_i z_i^{1-\zeta}
 \le C_k M^{2\epsilon}B^2 K^{2-\zeta} .\label{aux-energy}
\end{equation}
For $B=0$, the initial spacings solve the equation throughout. For $B>0$, split at $B\sqrt K$. Whenever $q_i>B\sqrt K$, we have, since $B\le1$,
\begin{equation}
 \widetilde y_i=\int_0^{q_i}-g'(P_i^*+r)\,\dd r
 \ge\int_0^{B\sqrt K}\frac{c\,\dd r}{(1+P_i^*+r)^{14/13}}
 \ge cM^{-2\epsilon}K^{-\zeta} B\sqrt K .
\end{equation}
Using the threshold itself for the remaining terms and~\eqref{aux-energy} above it gives
\begin{align}
 \sum_i\av{(q_i)_+}
 &\le (J-L) B\sqrt K+
 \frac{CM^{2\epsilon}K^{\zeta-1/2}}{B}\sum_i\av{\widetilde y_i q_i}
 \le C_k M^{4\epsilon} B K^{3/2} .\label{aux}
\end{align}

Set $\widetilde D_i=(\widetilde r_i-r_i)_+$, $A_i=(p_i-p(\widetilde r_i))_+$ and $e_i=u|\Delta(S-\widehat S)_i|$. In the pressure differences, the auxiliary pressure at either boundary is $P_i^*+f_i$. By~\eqref{reference}, $P^*+f-P(t)$ is constant in rank, and the tilt has nonpositive second difference. Subtracting $\tau^{-1}\partial_t r_i=\Delta(uS-p)_i$ on $\{\widetilde D_i>0\}$ gives
\begin{align}
 \tau^{-1}\partial_t\widetilde D_i
 &=\Delta(p-p(\widetilde r))_i+\Delta(P^*+f-uS)_i\notag\\
 &\le\Delta A_i+u\Delta(\widehat S-S)_i\le\Delta A_i+e_i .
\end{align}
Indeed, $p_i-p(\widetilde r_i)\ge0$ there, and replacing the two neighboring differences by positive parts only increases the Laplacian. On $\{\widetilde D_i=0\}$, $A_i=0$ and $\partial_t\widetilde D_i=0$ almost everywhere, so the same inequality holds. Since $P_i^*\ge P_i(a)$, we have $\widetilde D_i(a)\le D_i(a)$ by monotonicity of $g$. Integration gives
\begin{equation}
 -\Delta\av A_i\le\frac{\widetilde D_i(a)-\widetilde D_i(a+h)}{\tau h}+\av e_i
 \le\frac{D_i(a)}{\tau h}+\av e_i .
\end{equation}
For $L<i,j<J$, put
\begin{equation}
 \mathcal G_{ij}=\frac{(\min(i,j)-L)(J-\max(i,j))}{J-L},
 \qquad 0\le\mathcal G_{ij}\le i-L\le C_k z_i .
\end{equation}
For fixed $j$, this vanishes at both boundaries. Its slope drops at $j$ from $(J-j)/(J-L)$ to $-(j-L)/(J-L)$, so $-\Delta_i\mathcal G_{ij}=\one_{\{i=j\}}$. Restoring the linear boundary interpolant after applying this nonnegative inverse gives
\begin{align}
 \av A_i
 &\le\frac{J-i}{J-L}\av A_L+\frac{i-L}{J-L}\av A_J
 +\sum_{L<j<J}\mathcal G_{ij}\left(\frac{D_j(a)}{\tau h}+\av e_j\right).
\end{align}
Here, $A_L=0$ at the fixed open boundary if $L<0$, and $A_0\le p_0$ if $L=0$. Also, $A_J\le Q_J$ since $P_J^*+f_J\ge P_J(t)$, and $(i-L)/(J-L)\le C_k z_i/K$. Consequently,
\begin{equation}\label{green}
 \av{A_i}\le \one_{\{L=0\}}\av{p_0}+
 C_k z_i\left(\frac{\av{Q_J}}{K}
       +\frac{\sum_{L<j<J}D_j(a)}{\tau h}+\sum_{L<j<J}\av{e_j}\right).
\end{equation}
Finally, $P_i^*-P_i(t)=C_k(B+M^{-10})\sqrt K-f_i(t)$, whence
\begin{align}
 Q_i&=\big(p_i-p(\widetilde r_i)+q_i+P_i^*-P_i(t)\big)_+
 \le A_i+(q_i)_++C_k'(B+M^{-10})\sqrt K .\label{back}
\end{align}

\subsection{Iteration}
Where $D_i>0$, $r_i<g(P_i)$ gives $p_i=P_i+Q_i>P_i$. By~\eqref{inverse-pressure},
\begin{align}
 D_i
 &=\int_0^{Q_i}-g'(P_i+r)\,\dd r
 \le C\min\big((1+P_i)^{-14/13}Q_i,(1+P_i)^{-1/13}\big)\notag\\
 &\le C M^{2\epsilon}z_i^{-\zeta}\min(Q_i,\sqrt{z_i}).
\end{align}
We integrated to infinity for the second bound. This estimate also holds for $D_i=0$. Choose $R=M^{-1/3}K^{4/3}$ so that $R^{3/2}=M^{-1/2}K^2$. Summing over $L<i\le K$ at the block start and using $\tau h=M^{.19}K^{50/39}$ gives
\begin{align}
 \frac{\sum_iD_i}{\tau h}
 &\le\frac{C M^{2\epsilon}}{\tau h}
 \left(\sum_{z_i\le R}z_i^{1/2-\zeta}+R^{-\zeta}\sum_{z_i>R}Q_i\right)\notag\\
 &\le\frac{C_k M^{2\epsilon}R^{-\zeta}}{\tau h}
 \big(R^{3/2}+K^2\mathcal D_K\big)
 =C_kM^{-\kappa}\big(M^{-1/2}+\mathcal D_K\big) .\label{split}
\end{align}
The first sum vanishes for $R<1$ and otherwise is at most $C_k R^{3/2-\zeta}$. The power of $K$ cancels since
\begin{equation}
 \frac{M^{2\epsilon}R^{-\zeta}K^2}{\tau h}
 =M^{2\epsilon+7/39-.19}K^{2-28/39-50/39}=M^{-\kappa},\qquad
 \kappa=.19-7/39-2\epsilon>0 .
\end{equation}

\emph{Averaging in the right endpoint and the starting time.}
For a fixed~$L$, take disjoint deterministic intervals~$I=[b,c]$ of length at least~$2h$. For inward motion, take $I=[T/4,T]$ and $E_I=E_M^{\rm in}$ as in~\eqref{inward-event}. Thus, the same bond $L=-k$ is open on the whole interval. For the first outward stage, take $E_I=E_M$. On the short outward pieces, we further require that~$L$ was chosen at the start of the piece and stays open throughout it. For time integrals and integrals over block starts, respectively, write
\begin{equation}
 \mathcal I(Z)=\frac1T\sum_I\E\left[\one_{E_I}\int_b^c Z(t)\,\dd t\right],
 \qquad
 \mathcal A_h(Z)=\frac1T\sum_I\E\left[\one_{E_I}\int_b^{c-h}Z(a)\,\dd a\right].
\end{equation}
In~$\mathcal I'$, we integrate over~$I'=[b+h,c-h]$. We keep the same event~$E_I$ at every trimming. In particular, the choice of bond is made only once on the original piece. Each~$t\in I$ receives weight~$|[t-h,t]\cap[b,c-h]|/h$ upon averaging over starts. This is one on~$I'$ and at most one everywhere. Hence, for~$Z\ge0$,
\begin{equation}\label{coverage}
 \mathcal I'(Z)\le\mathcal A_h(\av Z)\le\mathcal I(Z),\qquad
 \av Z(a)=\frac1h\int_a^{a+h}Z(t)\,\dd t .
\end{equation}

Take $4K'\le K\le M^{.001}K'$. Since $-k\le L\le0$ and $K'<J$, we have
\begin{equation}
 \sum_{L<i\le K'}z_i=K'-L+\frac{K'(K'+1)}2\le C_k K'^2,\qquad
 (K'-L)\one_{\{L=0\}}=K'\one_{\{L=0\}}\,.
\end{equation}
Averaging~\eqref{back} over the block and extending the sum of the positive parts to $i<J$, we obtain by~\eqref{green} and~\eqref{aux}
\begin{align}
 K'^2\av{\mathcal D_{K'}}
 &\le\sum_{L<i\le K'}\av{A_i}+\sum_{L<i<J}\av{(q_i)_+}
    +C'_k(K'-L)(B+M^{-10})\sqrt K\notag\\
 &\le K'\one_{\{L=0\}}\av{p_0}
   +C_k\bigg(\sum_{L<i\le K'}z_i\bigg)
      \bigg(\frac{\av{Q_J}}K+\frac{\sum_{L<j<J}D_j(a)}{\tau h}
                         +\sum_{L<j<J}\av{e_j}\bigg)\notag\\
 &\quad+C_k M^{4\epsilon} B K^{3/2}+C_kK'(B+M^{-10})\sqrt K\,.
\end{align}
Since $K'\sqrt K\le K^{3/2}$ and $D_j(a)\ge0$, division by $K'^2$ gives
\begin{align}
 \av{\mathcal D_{K'}}
 &\le C_k\left(\one_{\{L=0\}}\frac{\av{p_0}}{K'}
       +\frac{\av{Q_J}}K+\frac{\sum_{L<i\le K}D_i(a)}{\tau h}
       +\sum_{L<i<J}\av{e_i}\right)\notag\\
 &\quad+C_k M^{4\epsilon}(B+M^{-10})\frac{K^{3/2}}{K'^2}.\label{block-output}
\end{align}
Averaging uniformly in $J\in[\ceil{K/2},K]\cap\Z$ gives
\begin{equation}
 \frac1{K-\ceil{K/2}+1}\sum_{J=\ceil{K/2}}^K\frac{\av{Q_J}}K
 \le \frac2{K^2}\sum_{L<i\le K}\av{Q_i}=2\av{\mathcal D_K}.
\end{equation}
For the initial term, we use~\eqref{split} and $\mathcal A_h(\mathcal D_K)\le\mathcal I(\mathcal D_K)$. The boundary and grid terms satisfy, by~\eqref{wordp} and~\eqref{grid-error},
\begin{equation}
 \mathcal I(p_0)\le C_k,\qquad
 \mathcal I\Big(\sum_i e_i\Big)
 \le 2u\,\mathcal I\Big(\sum_{\rm window}|G_i-\widehat G_i|\Big)\le C M^{-49} .
\end{equation}
For $M^{-2}\le h\le T$, we bound the oscillation before integrating over deterministic starts. Since $B(a,h)\ge0$ and $E_I\subset\mathrm{sel}$ in all three cases, we can enlarge the event before applying~\eqref{osc}. This gives
\begin{equation}
 \mathcal A_h(B)\le\frac1T\sum_I\int_b^{c-h}\E[\one_{\rm sel}B(a,h)]\,\dd a
 \le C\sqrt h(\log M)^2.
\end{equation}
Combining~\eqref{coverage} and~\eqref{block-output} therefore gives
\begin{align}
 \mathcal I'(\mathcal D_{K'})
 &\le\mathcal A_h(\av{\mathcal D_{K'}})\notag\\
 &\le C\mathcal I(\mathcal D_K)+CM^{-1/2-\kappa}+C\one_{\{L=0\}}/K'+CM^{-49}\notag\\
 &\quad+CM^{4\epsilon}(K/K')^2 K^{-1/2}\big(M^{-10}+\sqrt h(\log M)^2\big).\label{iterate}
\end{align}
After multiplication by $\sqrt M$, the last line is bounded by
\begin{equation}
 CM^{.002+4\epsilon}\big(M^{-9.5}+M^{-.155}K^{11/78}(\log M)^2\big)=o(1)
\end{equation}
since $\sqrt{Mh/K}=M^{-.155}K^{11/78}$, $K\le M$ and $.002+4\epsilon-.155+11/78<0$.

\emph{The initial scale.}
At $K=d$, put $(L,\alpha)=(0,v_*)$ outward and $(L,\alpha)=(-k,w_*)$ inward. In either case, $\alpha\le w_+$, where $w_+$ denotes the incident velocity in the chosen right orientation. By~\eqref{reference} and telescoping the equations of motion, for $L<i\le d$,
\begin{align}
 P_i&\ge u(\widehat S_i-\widehat S_L)-\alpha(i-L)/\sqrt M,\notag\\
 p_i-P_i&\le p_L+u\sum_{j=L+1}^i|G_j-\widehat G_j|
             +\frac1{\sqrt M}\sum_{j=L+1}^i(\alpha-w_j).
\end{align}
Write $a_M,b_M$ for the rescaled rank coordinates of bonds $L,d$, respectively. Then
\begin{equation}
 \max_{L<i\le d}\frac1M\left(\sum_{j=L+1}^i(\alpha-w_j(t))\right)_+
 \le \int_{a_M}^{b_M}(\alpha-w^M(x,t))_+\,\dd x=:R_M(t).
\end{equation}
At time zero, the endpoints converge to $z,z+\delta$, and $w(x,0)=w_+\ge \alpha$ almost everywhere between them. By local $L^1$ convergence and absolute continuity of the integral,
\begin{align}
 R_M(0)&\le\int_{\rm window}|w^M(x,0)-w(x,0)|\,\dd x
 +\int_{a_M}^{b_M}(\alpha-w(x,0))_+\,\dd x
 \longrightarrow0
\end{align}
on $E$ in the joint representation. The bound $R_M(0)^2\le C_k\int_{\rm window}(|\alpha|^2+|w^M(x,0)|^2)\,\dd x$ has bounded expectation by the restrictions and $Mv^2\le C$. Thus,~$\E[\one_{E_M}R_M(0)]=o(1)$. By~\eqref{fixed}, for any $s>0$ and $M$ large enough that $T<s$,
\begin{align}
 \mathcal I(R_M)&\le \E[\one_{E_M}R_M(0)]
 +\frac1T\int_0^T\E\int_{\rm window}|w^M(x,t)-w^M(x,0)|\,\dd x\,\dd t\notag\\
 &\le o(1)+C\sup_{0\le t\le s}\|w^M(t)-w^M(0)\|_2 .
\end{align}
The upper limit tends to zero as $s\downarrow0$. Since $p_L=0$ inward,~\eqref{wordp} and~\eqref{grid-error} give
\begin{equation}
 \mathcal I(\mathcal D_d)
 \le\frac{d-L}{d^2}\left(C_k+CM^{-49}+\sqrt M\,\mathcal I(R_M)\right)
 =o(M^{-1/2}).
\end{equation}

\emph{Choice of the intervals and scales.}
We apply~\eqref{iterate} in three cases. Put $K_0=\ceil{M^{.55}}$. In a row with $m$ steps, the successive scales are
\begin{equation}
 K(j)=\ceil{K_{\rm in}^{1-j/m}K_{\rm out}^{j/m}},\qquad 0\le j\le m .
\end{equation}
The last column gives the order of the successive ratios before rounding.
\begin{center}\small
\begin{tabular}{@{}llclrc@{}}
\toprule
Motion & Left boundary & Time interval & Scales & Steps & Ratio\\
\midrule
Inward & $-k$, open & $[T/4,T]$ & $d$ to $1$ & $2000$ & $M^{.0005}$\\
Outward, first & $0$ & $[0,T]$ & $d$ to $K_0$ & $1000$ & $M^{.00045}$\\
Outward, second & chosen open bond & length $\asymp M^{-.55}$ & $K_0$ to $1$ & $1000$ & $M^{.00055}$\\
\bottomrule
\end{tabular}
\end{center}
Rounding changes each ratio by at most a factor of two, so~$4\le K/K'\le M^{.001}$ eventually. In the first outward stage, the boundary term in~\eqref{iterate} is at most~$C/K_0=o(M^{-1/2})$. In the other two rows, it vanishes. Thus, at each step,
\begin{equation}
 \mathcal I'(\mathcal D_{K'})\le\mathcal A_h(\av{\mathcal D_{K'}})
 \le C\mathcal I(\mathcal D_K)+o(M^{-1/2})\,.
\end{equation}

We run the first outward stage in both orientations. Fix one of them and let~$J$ be the interval left after this stage. We partition~$J$ as in~\eqref{piece-closure}, choosing the same physical bond for both orientations. On each piece~$I$, let~$E_{I,L}$ be the part of~$E_M$ on which the chosen bond is~$L$ and stays open throughout~$I$. For~$L=0$, the end under consideration is already open. Reflection sends~$L$ to~$-k-L$, so an internal bond serves in both orientations and an open end serves as boundary~$-k$ for the opposite end.

We indicate the left boundary by a superscript in~\eqref{excess-and-deficit}. Since the choice is unique and the outward comparison pressure in~\eqref{reference} is independent of~$L$,
\begin{equation}
 \sum_{L=-k}^{-1}\one_{E_{I,L}}\le\one_{E_M},\qquad
 \mathcal D_{K_0}^{(L)}-\mathcal D_{K_0}^{(0)}
 =K_0^{-2}\sum_{L<i\le0}Q_i\le K_0^{-2}\sum_{i=-k}^0p_i\,.
\end{equation}
Summing over the disjoint pieces and using~\eqref{wordp}, we obtain
\begin{align}
 &\frac1T\sum_I\sum_{L=-k}^{-1}\E\left[\one_{E_{I,L}}\int_I\mathcal D_{K_0}^{(L)}(s)\,\dd s\right]\notag\\
 &\qquad\le\frac1T\E\left[\one_{E_M}\int_J\mathcal D_{K_0}^{(0)}(s)\,\dd s\right]
 +\frac1{TK_0^2}\E\left[\one_{E_M}\int_J\sum_{i=-k}^0p_i(s)\,\dd s\right]\notag\\
 &\qquad\le o(M^{-1/2})+C_k K_0^{-2}=o(M^{-1/2})\,.
\end{align}
Here, the first term is the estimate at the end of the first stage. In the second stage, we take~$E_I=E_{I,L}$ for each fixed~$L<0$ and sum the resulting bounds over these~$k$ choices.

The total lengths trimmed on each long interval and on each short piece, respectively, are bounded by
\begin{align}
 C M^{.19+50/39-1.5}&=o(M^{-.005})=o(T),\notag\\
 C M^{.19+.55(50/39)-1.5}&=o(M^{-.55})\,.\label{lengths-trimmed}
\end{align}
There are~$O(TM^{.55})$ short pieces, so the intervals removed from these pieces have total length~$o(T)$. In either direction of motion, after at most~$2000$ steps, we have
\begin{equation}
 \mathcal I'(\mathcal D_1)\le\mathcal A_h(\av{\mathcal D_1})
 \le C^{2000}\,o(M^{-1/2})+\sum_{j=0}^{2000} C^j\,o(M^{-1/2})
 =o(M^{-1/2})\,.\label{final-excess}
\end{equation}

\subsection{From small excess pressure to opening or contact}\label{sec:ends}
\emph{Outward motion.}
At the last step $K'=1$, $4\le K\le M^{.001}$. Write $\chi(t)$ for the indicator that the grid word equals its original bridge. On any full block containing a time $r$ with $\chi(r)=1$, we have $P_{\rm off}(r)=0$ and hence $0\le P_{\rm off}(t)\le C_kB(a,h)$ throughout. The spacing equation at zero is
\begin{equation}
 \tau^{-1}\partial_t r_0
 =u\Delta S_0-p_{-1}-p_1+2p_0.
\end{equation}
By~\eqref{reference}, we have $P_0=P_{\rm off}$ and
$P_{-1}+P_1-2P_0=u\Delta\widehat S_0-v_*/\sqrt M$
since $\Delta i_+=1$ at zero. Replacing each neighboring pressure by its upper bound $P_i+Q_i$ therefore gives
\begin{equation}
 \tau^{-1}\partial_t r_0\ge
 v_*/\sqrt M-Q_{-1}-Q_1-e_0+2(p_0-P_{\rm off}).
\end{equation}
If $L=-1$, then $Q_{-1}=0$. On multiplying by $\one_{\{r_0<r_c\}}$, the left side integrates as follows.
\begin{equation}
 \int_a^{a+h}\one_{\{r_0<r_c\}}\partial_t r_0\,\dd t
 =(r_c-r_0(a))_+-(r_c-r_0(a+h))_+
 \le (r_c-r_0(a))_+ .
\end{equation}
Since~$P_0(a)=P_{\rm off}(a)\le C_k B(a,h)$ on this block,~\eqref{inverse-pressure} and~\eqref{excess-and-deficit} give
\begin{align}
 (r_c-r_0(a))_+
 &=\big(g(P_0(a))-r_0(a)+g(0)-g(P_0(a))\big)_+\notag\\
 &\le D_0(a)+g(0)-g(P_0(a))\le D_0(a)+C_k B(a,h)\,.
\end{align}
Dropping~$2p_0\ge0$ and dividing the integrated inequality by~$h$, we obtain
\begin{equation}\label{last}
 \frac{v_*}{\sqrt M}\av{\one_{\{r_0<r_c\}}}
 \le \frac{D_0(a)+C_k B(a,h)}{\tau h}
       +\av{Q_{-1}+Q_1+e_0}+C_k B(a,h)\,.
\end{equation}
With~$\chi\one_{\{r_0<r_c\}}$ on the left,~\eqref{last} holds on every block, since the left side vanishes if there is no exact time. Here,~$L<0$, so by~\eqref{split},
\begin{equation}
 \frac{D_0(a)}{\tau h}\le\frac1{\tau h}\sum_{L<i\le K}D_i(a)
 \le C_kM^{-\kappa}\big(M^{-1/2}+\mathcal D_K(a)\big)\,.
\end{equation}
Also,~$Q_{-1}+Q_1\le\mathcal D_1$, since~$Q_{-1}=0$ if~$L=-1$. Averaging over starts and using~\eqref{coverage} and~$\tau h\ge1$, we find
\begin{align}
 \frac{v_*}{\sqrt M}\mathcal I'\big(\chi\one_{\{r_0<r_c\}}\big)
 &\le\frac{v_*}{\sqrt M}\mathcal A_h\big(\av{\chi\one_{\{r_0<r_c\}}}\big)\notag\\
 &\le CM^{-\kappa}\big(M^{-1/2}+\mathcal I(\mathcal D_K)\big)
       +\mathcal A_h(\av{\mathcal D_1})\notag\\
 &\quad+\mathcal I(e_0)+C_k\mathcal A_h(B)
 =o(M^{-1/2}).
\end{align}
Indeed,~\eqref{final-excess} controls the average over whole blocks,~\eqref{grid-error} gives~$\mathcal I(e_0)=O(M^{-49})$, and~$h\le M^{-1.31+.001(50/39)}$ gives~$\mathcal A_h(B)\le C\sqrt h(\log M)^2=o(M^{-1/2})$.

For the end numbered~$0$, we need to estimate the time spent in contact only on the pieces with~$L<0$. By~\eqref{piece-closure},~\eqref{lengths-trimmed} and~\eqref{letter-loss} at the left grid points,
\begin{align}
 \frac1T\E\left[\one_{E_M}\int_{T/2}^T\one_{\{r_0(s)<r_c\}}\,\dd s\right]
 &\le\mathcal I'\big(\chi\one_{\{r_0<r_c\}}\big)
 +\frac1T\E\left[\one_{E_M}\int_0^T(1-\chi(s))\,\dd s\right]\notag\\
 &\quad+C_k M^{-.10}+o(1)=o(1)\,.
\end{align}
The same bound in the reflected orientation estimates the other end. We now remove the additional restriction by~\eqref{random-observation},
\begin{align}
 \Pb\big(E\cap\{\min(r_{-k}(t),r_0(t))<r_c\}\big)
 &\le\Pb(E\setminus E_M)\notag\\
 &\quad+\frac2T\E\left[\one_{E_M}\int_{T/2}^T
 \sum_{i\in\{-k,0\}}\one_{\{r_i(s)<r_c\}}\,\dd s\right]=o(1)\,.
\end{align}
This proves the second assertion of~\Cref{contact}.

\Needspace{8\baselineskip}
\emph{Inward motion.}
We work on $E_M^{\rm in}$, where the left end stays open throughout $[T/4,T]$. Number the particles of the word from this end as in~\eqref{following}. Let $I_M$ be the deterministic trimmed interval and $S_i^*$ the actual primitive from $-k$. For $-k<i\le0$, put $l=i+k$. Since $p_{-k}=0$, summation from this open bond gives
\begin{equation}
 p_i-u S_i^*=-\sum_{j=1}^l V_j=-\tau^{-1}\partial_s\sum_{j=1}^l X_j .
\end{equation}
Integrating, using $\sqrt M/\tau=1/M$ and $|I_M|\asymp T$, we find
\begin{equation}
 \frac{\sqrt M}{|I_M|}\int_{I_M}(p_i-u S_i^*)\dd s
 =-\frac{\sum_{j=1}^l(X_j(\sup I_M)-X_j(\inf I_M))}{M|I_M|}
 =-lw_*+o_{\Pb}(1).
\end{equation}
On the other hand, $P_i=u\widehat S_i^*-lw_*/\sqrt M$. By~\eqref{grid-error} and $|I_M|\asymp T$,
\begin{equation}
\frac{\sqrt M}{|I_M|}\E\left[\one_E\int_{I_M}|\widehat S_i^*-S_i^*|\,\dd s\right]
\le C\sqrt M\,M^{-49}=o(1).
\end{equation}
Since $(P_i-p_i)_+=P_i-p_i+Q_i$, we obtain
\begin{align}
 \frac{\sqrt M}{|I_M|}\int_{I_M}(P_i-p_i)_+\,\dd s
 &=-lw_*-\frac{\sqrt M}{|I_M|}\int_{I_M}(p_i-u S_i^*)\,\dd s\notag\\
 &\quad+\frac{\sqrt M}{|I_M|}\int_{I_M}Q_i\,\dd s+o_{\Pb}(1)
 =o_{\Pb}(1).
\end{align}
Indeed, the first two terms cancel up to $o_{\Pb}(1)$ by the displacement identity, and the third is $o_{\Pb}(1)$ by~\eqref{final-excess} with~$L=-k$, since~$Q_i\le\mathcal D_1$. At an opening, $p_i=0$ and the grid primitive from $-k$ is nonnegative, so $\sqrt M(P_i-p_i)_+\ge l|w_*|$. Thus,
\begin{equation}
 \frac1{|I_M|}\int_{I_M}\one_{\{p_i=0\}}\,\dd s
 \le\frac{\sqrt M}{l|w_*|\,|I_M|}\int_{I_M}(P_i-p_i)_+\,\dd s
 \longrightarrow0
\end{equation}
in probability on~$E_M^{\rm in}$. The fraction is bounded by one, so its expectation on~$E_M^{\rm in}$ tends to zero. Since $E_M^{\rm in}$ was fixed before drawing~$t$ and $|[T/2,T]\setminus I_M|=o(T)$,~\eqref{random-observation} gives
\begin{align}
 \Pb\big(E\cap\{\exists\,i\in(-k,0]\colon p_i(t)=0\}\big)
 &\le\Pb(E\setminus E_M^{\rm in})+\frac2T|[T/2,T]\setminus I_M|\notag\\
 &\quad+\frac2T\sum_{i=-k+1}^0\E\left[\one_{E_M^{\rm in}}\int_{I_M}\one_{\{p_i(s)=0\}}\,\dd s\right]=o(1)\,.
\end{align}
This proves strict contact for all the required bonds. The positive lower bound on $|w_*|$ is removed last.

\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}